\documentclass[reqno,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsthm,amsmath}
\usepackage[english]{babel}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The isomorphism problem for enveloping algebras in characteristic zero},
 pdfauthor={Xabier García-Martínez and Diego García-Lucas}}
\theoremstyle{plain}
\newtheorem{theorem}[subsection]{Theorem}
\newtheorem{proposition}[subsection]{Proposition}
\newtheorem{corollary}[subsection]{Corollary}
\newtheorem{lemma}[subsection]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[subsection]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\defn}{\textbf}

\newcommand{\g}{\mathfrak{g}}
\newcommand{\h}{\mathfrak{h}}
\newcommand{\s}{\mathfrak{s}}
\newcommand{\rr}{\mathfrak{r}}
\newcommand{\n}{\mathfrak{n}}
\newcommand{\m}{\mathfrak{m}}
\newcommand{\tq}{\mathfrak{t}}
\newcommand{\ka}{\mathfrak{k}}
\newcommand{\aaa}{\mathfrak{a}}
\newcommand{\bbb}{\mathfrak{b}}
\newcommand{\dd}{\mathfrak{d}}
\newcommand{\uu}{\mathfrak{u}}
\newcommand{\lL}{\mathfrak{l}}
\newcommand{\q}{\mathfrak{q}}
\newcommand{\pp}{\mathfrak{p}}
\newcommand{\car}{\mathfrak{c}}
\newcommand{\nm}{\mathfrak{n}^{-}}
\newcommand{\Lo}{L^{\circ}}
\newcommand{\sltwo}{\mathfrak{sl}_2}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\Fp}{\mathbb{F}_p}

\newcommand{\kb}{\bar{k}}
\newcommand{\kk}{\Bbbk}
\newcommand{\Om}{\Omega}
\newcommand{\Gk}{\Gamma_k}
\newcommand{\Ox}{\mathcal{O}_x}
\newcommand{\Kx}{\mathcal{K}_x}
\newcommand{\OO}{\mathcal{O}}

\newcommand{\iso}{\cong}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\Tor}{\mathbb{T}}
\newcommand{\Bs}{\mathcal{B}}
\newcommand{\Jid}{\mathcal{J}}
\newcommand{\lc}{\lambda_1}

\newcommand{\W}{\mathcal{W}}          
\newcommand{\Sb}{\bar{S}}             
\newcommand{\cZ}{\mathcal{Z}}         
\newcommand{\cT}{\mathcal{T}}         
\newcommand{\cR}{\mathcal{R}}         
\newcommand{\Bl}{\mathfrak{B}}        
\newcommand{\pth}{\mathbf{e}}         
\newcommand{\pk}{\mathsf{P}}          
\newcommand{\D}{\mathcal{D}}          
\newcommand{\LL}{\mathcal{L}}         
\newcommand{\ev}{\mathrm{ev}}

\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\lin}{lin}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Skew}{Skew}
\DeclareMathOperator{\Nrd}{Nrd}

\newtheorem*{maintheorem}{Theorem}
\newcommand{\leanchar}[1]{\makebox[\fontcharwd\font`0][c]{\ensuremath{#1}}}
\DeclareUnicodeCharacter{03A6}{\leanchar{\Phi}}
\DeclareUnicodeCharacter{2243}{\leanchar{\simeq}}
\DeclareUnicodeCharacter{2090}{\leanchar{{}_{\mathrm{a}}}}
\DeclareUnicodeCharacter{2097}{\leanchar{{}_{\mathrm{l}}}}
\DeclareUnicodeCharacter{2045}{\makebox[\fontcharwd\font`0][l]{\rlap{\texttt{[}}\kern0.25em\rule[0.27em]{0.17em}{0.55pt}}}
\DeclareUnicodeCharacter{2046}{\makebox[\fontcharwd\font`0][l]{\rlap{\texttt{]}}\kern0.10em\rule[0.27em]{0.17em}{0.55pt}}}

\begin{document}

\title[The isomorphism problem for enveloping algebras]{The isomorphism problem\\
for enveloping algebras\\ in characteristic zero}
\author{Xabier García-Martínez}
\address[Xabier García-Martínez]{CITMAga \& Universidade de Santiago de
Compostela, Departamento de Matemáticas, E--15782 Santiago de Compostela,
Spain}
\email{xabier.garcia@usc.gal}

\author{Diego García-Lucas}
\address[Diego García-Lucas]{CITMAga \& Universidade de Santiago de
Compostela, Departamento de Matemáticas, E--15782 Santiago de Compostela,
Spain}
\email{diego.garcia.lucas@usc.gal}

\thanks{The first author is supported by Agencia Estatal de Investigación
(Spain), grant PID2024-155502NB-I00. The second author is partially supported by Grant
PID2024-155576NB-I00 funded by MICIU/AEI/10.13039/501100011033/FEDER, UE}

\begin{abstract}
We prove that two finite-dimensional Lie algebras over a field of characteristic zero are isomorphic
as soon as their universal enveloping algebras are isomorphic as associative algebras. No condition
on the field or on the Lie algebras is needed. The Poisson structure which the centre acquires
modulo large primes reduces the problem to the Levi factors, and for semisimple Lie algebras we show
that every isomorphism between the enveloping algebras agrees on the centre with an isomorphism of
Lie algebras defined over the ground field.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In characteristic zero the universal enveloping algebra $U(\g)$ of a Lie algebra $\g$ determines
$\g$ if its coproduct is remembered, since $\g$ is the space of primitive elements. The
\emph{isomorphism problem for enveloping algebras} asks whether the algebra structure alone is
enough: if two finite-dimensional Lie algebras $\g$ and $\h$ over a field $k$ have enveloping
algebras which are isomorphic as associative $k$-algebras, are $\g$ and $\h$ isomorphic? Nothing is
assumed about filtrations, augmentations or coproducts. In positive characteristic the answer is
negative; we refer to the survey of Usefi~\cite{Usefi} for this and for the history of the question.
In characteristic zero the answer was known to be positive for nilpotent Lie algebras, by Campos,
Petersen, Robert-Nicoud and Wierstra~\cite{CPRW}, for Lie algebras of small
dimension~\cite{SchneiderUsefi,VSU}, and for reductive Lie algebras over an algebraically closed
field, by Polo~\cite{Polo}. We prove that it is positive without any restriction.

\begin{maintheorem}
Let $k$ be a field of characteristic zero and let $\g$ and $\h$ be finite-dimensional Lie algebras
over $k$. If the enveloping algebras $U(\g)$ and $U(\h)$ are isomorphic as associative $k$-algebras,
then $\g$ and $\h$ are isomorphic as Lie algebras over $k$.
\end{maintheorem}

This is Theorem~\ref{thm:main}. The Lie isomorphism which it provides is defined over $k$. Thus two
real forms of a complex semisimple Lie algebra which are not isomorphic have nonisomorphic
enveloping algebras over $\R$, although these algebras become isomorphic over $\CC$. On the other
hand an isomorphism between enveloping algebras need not be the extension of a Lie isomorphism,
even for $\g=\sltwo$ with its standard basis $e,h,f$: the derivation $\ad(e^2)$ of $U(\g)$ is
locally nilpotent, and its exponential is an automorphism of $U(\g)$ which does not preserve $\g$.
The theorem only asserts that some Lie isomorphism exists, and most of the proof consists in
finding one over the ground field: the Lie isomorphisms between $\g$ and $\h$ over an algebraic
closure $\kb$ of $k$ form a torsor under the group of automorphisms of $\g$, and we have to show
that this torsor has a point over $k$.

All Lie algebras in this article are finite-dimensional. Let $\s$ and $\s'$ be semisimple Lie
algebras over $k$. An isomorphism of $k$-algebras $\varphi\colon U(\s)\to U(\s')$ is said to be
\emph{induced on the centre by a Lie isomorphism over $k$} if there is an isomorphism of Lie
algebras $\theta\colon\s\to\s'$ over $k$ such that $U(\theta)$ and $\varphi$ agree on the centre of
$U(\s)$. Over $\kb$ such a $\theta$ always exists and is unique up to inner automorphisms, by the
work of Polo, so that the condition only concerns its field of definition. The main theorem follows
from two results. If $\g$ and $\h$ have no nonzero semisimple ideals, an isomorphism between
$U(\g)$ and $U(\h)$ gives rise to an isomorphism between the enveloping algebras of their Levi
factors, and Theorem~\ref{thm:reduction} says that $\g$ and $\h$ are isomorphic over $k$ as soon as
the latter isomorphism is induced on the centre by a Lie isomorphism over $k$.
Theorem~\ref{thm:comparison} says that this is always the case: every isomorphism between the
enveloping algebras of two semisimple Lie algebras over $k$ is induced on the centre by a Lie
isomorphism over $k$. A cancellation argument, given in Section~\ref{sec:main}, takes care of the
semisimple ideals.

\subsection*{The modular Lie isomorphism}
Sections~\ref{sec:prelim} to~\ref{sec:lin} construct a Lie isomorphism in large positive
characteristic. Let $\Phi\colon U(\g)\to U(\h)$ be an isomorphism, which we may assume to preserve
the augmentations. The finite-dimensional simple modules are intrinsic to the associative algebra,
and this allows us to show that $\Phi$ matches the ideals generated by the largest semisimple ideals
and by the commutator of the Lie algebra with its radical and, once the semisimple ideals have been
split off, the ideals generated by the nilradicals (Section~\ref{sec:ideals}). For a solvable Lie
algebra this is already enough: the graded Lie algebras attached to the nilradicals correspond to
each other, and an isomorphism between them lifts to an isomorphism of Lie algebras
(Section~\ref{sec:solv}). In general the obstruction to reading the Lie algebra from its enveloping
algebra is the semisimple part of the action of the radical on the nilradical. We remove it by
passing to the \emph{nilshadow}, a Lie algebra with the same Levi factor and a nilpotent radical
$\uu$, from which $\g$ is recovered by a twist, and we embed the nilshadow in an algebraic Lie
algebra $L$, its \emph{hull} (Section~\ref{sec:repl}). The isomorphism $\Phi$ is then transported
to an isomorphism $\Psi\colon U(L)\to U(L')$ between the enveloping algebras of the hulls
(Section~\ref{sec:transport}).

Modulo a large prime $p$ the centre of $U(L)$ contains the $p$-centre, a polynomial algebra
generated by elements $\xi_x$ which depend semilinearly on $x\in L$, and it carries a Poisson
bracket with $\{\xi_x,\xi_y\}=-\xi_{[x,y]}$ (Section~\ref{sec:modp}). If $\Psi$ preserved the
$p$-centres, its linear part at the augmentation would be a Lie isomorphism. In general it does not,
because the centre contains elements which are separable over the $p$-centre and come from a torus
in a generic coadjoint stabiliser. We show that these elements can be expanded in power series along
a slice for the coadjoint action (Sections~\ref{sec:geom} and~\ref{sec:slice}), and that for $x$ in
the nilshadow the coefficient of first order of the expansion of $\Psi(\xi_x)$ is again of the form
$\xi_{Ax}$. The map $A$ is a Lie isomorphism between the nilshadows in characteristic $p$ which
respects the nilpotent radicals and the projections which enter the twist (Section~\ref{sec:lin}).

\subsection*{Descent to the ground field}
Over an algebraically closed field the Nullstellensatz would turn these modular solutions into a
solution in characteristic zero. Over a number field this fails for a simple reason: the residue
fields of the reductions are finite, and over a finite field there is nothing to descend.
Sections~\ref{sec:levi} to~\ref{sec:twist} prove Theorem~\ref{thm:reduction} by extracting from the
modular Lie isomorphisms a finite amount of information which lives in characteristic zero. Two
tools come first: the invariants of the simply connected group in $U(\s)$ in large characteristic
(Section~\ref{sec:levi}), and a descent statement, by which $\g$ and $\h$ are isomorphic over $k$ as
soon as there is, over $\kb$, an isomorphism between the nilshadows whose components on the Levi
factor and on the first layer $\uu/[\uu,\uu]$ are defined over $k$ (Section~\ref{sec:closed}). Once
the Levi factors are identified over $k$, the isomorphism $\Psi$ induces an automorphism $\alpha$
of $U(\s)$ which fixes the centre, and a bijection $b$, twisted by $\alpha$, between the bimodules
generated by the first layers of the nilpotent radicals (Section~\ref{sec:layer}). The modular Lie
isomorphism is determined on the Levi factor and on the first layer by an element of the simply
connected group and by a tuple of scalars, one for each nontrivial simple type which occurs in the
first layer. Let $\Sb$ be the image of the simply connected group in the linear group of the first
layer. A Lie isomorphism over $k$ exists as soon as a tuple of scalars which comes from a Lie
isomorphism over $\kb$ can be made rational by an element of $\Sb$ (Section~\ref{sec:scalars}).

We determine the scalars through a calculation with baby Verma modules. Tensoring with a simple
constituent of the first layer moves the highest weight of a baby Verma module by an extremal
weight, and $b$ attaches a coefficient to each such step (Section~\ref{sec:verma}). The product of
the coefficients along a closed path of steps is the value of a rational function defined in
characteristic zero, whereas the product along $p$ equal steps is a power series whose constant
term is the $p$th power of the corresponding scalar. Comparing the two gives monomial equations for
the scalars with constants in characteristic zero (Section~\ref{sec:paths}). They determine the
scalars up to the centre of $\Sb$ and up to finitely many signs, and each sign is found by a
computation at a reflection wall, where two Verma modules are glued (Section~\ref{sec:walls}). The
outcome is a tuple of scalars whose Galois conjugates differ from it by a cocycle with values in
the centre of $\Sb$.

No vanishing theorem for Galois cohomology shows that this cocycle is a coboundary in $\Sb$. We
argue as follows (Section~\ref{sec:twist}). The scalars and the map $b$ define a homomorphism from
the coordinate ring of the twist of $\Sb$ by the cocycle to the division ring of fractions of the
ring of differential operators on $\Sb$. This division ring carries a valuation, given by the order
of an operator, whose residue division ring embeds into the field of rational functions on a
variety with a rational point. A commutative subfield inherits the valuation, and the theorem of
Grothendieck and Serre on torsors over regular local rings, applied twice, produces a rational point
on the twist.

\subsection*{Semisimple Lie algebras}
Sections~\ref{sec:semisimple} to~\ref{sec:classical} prove Theorem~\ref{thm:comparison}, entirely in
characteristic zero. Let $\varphi\colon U(\s)\to U(\s')$ be an isomorphism between the enveloping
algebras of two semisimple Lie algebras over $k$, which we may assume to be absolutely simple. If
$\s$ contains no nonzero nilpotent element, a comparison of leading terms shows that $\varphi$ maps
$\s$ onto $\s'$ (Section~\ref{sec:semisimple}). In general we first recover from the enveloping
algebra the types of the parabolic subalgebras which are defined over $k$
(Section~\ref{sec:parabolic}). Let $X_I$ be the variety of the parabolic subalgebras of $\s$ of a
given type $I$. It carries a sheaf of filtered algebras generated by the functions and by $\s$, and
$A_I$ is the algebra generated by $U(\s)$ and by the global sections which commute with $\s$. On
the one hand these sections are central in $A_I$, and $\varphi$ extends to an isomorphism between
$A_I$ and the corresponding algebra for $\s'$. On the other hand the division ring of fractions of
$A_I$ contains the field of rational functions on $X_I$, and the order of an element defines a
valuation on it. As a consequence $X_I$ has a point over $k$ if and only if the corresponding
variety for $\s'$ has one, and the same holds over every extension of $k$.

Let $\ka$ and $\ka'$ be the anisotropic kernels of $\s$ and $\s'$, that is, the derived algebras of
the Levi subalgebras of minimal parabolic subalgebras over $k$. Since $\ka$ contains no nonzero
nilpotent element, leading terms may be compared again, now with respect to two successive
filtrations. The outcome is not a Lie isomorphism but a morphism $f$ from the generic adjoint orbit
of $\ka$ to that of $\ka'$ which respects the Poisson brackets (Section~\ref{sec:kernel}). The
class of the symplectic form of a generic orbit in de Rham cohomology is so general that $f$ acts
on line bundles in the same way as a Lie isomorphism. Hence there are Lie isomorphisms $\psi_x$
over an algebraically closed field which map $x$ to $f(x)$ and depend algebraically on the point
$x$ of the orbit. By means of the central extensions of Brylinski and
Deligne~\cite{BrylinskiDeligne} we attach to each such family a class in the cohomology of the sheaf
$\mathcal{K}_2$ on the orbit, and the families of class zero agree on the simply laced components
of $\ka$. Their common restriction is therefore defined over the field of definition of $f$, and it
specialises to a Lie isomorphism over $k$ (Section~\ref{sec:ktwo}).

The remaining component of $\ka$, if any, is of type $B$ or $C$ (Section~\ref{sec:classical}). A
component of type $B$ is the Lie algebra of the orthogonal group of a quadratic form of odd
dimension, and it is determined by the types of its parabolic subalgebras over all the extensions
of $k$, by a theorem of Izhboldin~\cite{Izhboldin}. A component of type $C$ is given by a central
simple algebra with a symplectic involution. The parabolic subalgebras determine the algebra, by a
theorem of Amitsur~\cite{Amitsur}, and the morphism $f$ provides an identity between the two
involutions from which, by the theory of hermitian forms over quaternion algebras and a theorem of
Tignol~\cite{Tignol}, we deduce that they are isomorphic. Finally Hilbert's Theorem~90 extends the
isomorphism between $\ka$ and $\ka'$ to an isomorphism between $\s$ and $\s'$.

\tableofcontents

\section{Preliminaries}\label{sec:prelim}

We fix the conventions on enveloping algebras and prove two elementary results on a nilpotent ideal
of a Lie algebra. Lemma~\ref{lem:PBW} describes the filtration of the enveloping algebra by the
powers of the ideal which it generates. Its first layer~\eqref{eq:diag} is the main tool of
Sections~\ref{sec:ideals}, \ref{sec:solv} and~\ref{sec:transport}. Lemma~\ref{v2:nil} is a
criterion for an element to lie in the nilradical. The last subsection, on valuations of division
rings, is used from Section~\ref{sec:twist} on.

\subsection{Conventions}\label{ssec:conventions}
All Lie algebras are finite-dimensional. For a Lie algebra $\g$ over a field $K$ we write $U(\g)$
for its universal enveloping algebra, and an isomorphism $U(\g)\iso U(\h)$ always means an
isomorphism of associative $K$-algebras. No compatibility with filtrations, augmentations or
coproducts is assumed. In Sections~\ref{sec:prelim} to~\ref{sec:transport} the ground field is
denoted by $K$, and each section says which hypotheses are made on it. We write $\bar{K}$ for an
algebraic closure of $K$, and $X_E=X\otimes_KE$ for a vector space $X$ over $K$ and an extension
field $E$ of $K$. For the theorems of Engel, Lie, Weyl and Levi we refer to~\cite{Jacobson}.

We write ``PBW'' for the Poincar\'e--Birkhoff--Witt theorem: the ordered monomials in a totally
ordered basis of $\g$ form a basis of $U(\g)$, over any field~\cite[Theorem~10.36]{Milne}. It
implies that the associated graded algebra of $U(\g)$ for the filtration by the degree is the
symmetric algebra, $\gr U(\g)\iso\Sym\g$, and that $U(\g)$ is a domain. The \defn{symbol} of a
nonzero element of $U(\g)$ of degree $d$ is its class in $\Sym^d\g$. If $\mathfrak{i}$ is an ideal
of $\g$, then the left ideal $U(\g)\mathfrak{i}$ is a two-sided ideal, because $yx=xy+[y,x]$ and
$[y,x]\in\mathfrak{i}$ for $y\in\mathfrak{i}$ and $x\in\g$. It is the kernel of the natural
surjection $U(\g)\to U(\g/\mathfrak{i})$.

For $a\in U(\g)$ we write $\ad a$ for the derivation $u\mapsto au-ua$ of $U(\g)$. An endomorphism
of a vector space is \emph{locally nilpotent} if every vector is killed by some power of it. By
the Leibniz rule, a derivation of an algebra which preserves a generating subspace and is
nilpotent on it is locally nilpotent. In particular, if $x\in\g$ and $\ad x$ is nilpotent on $\g$,
then $\ad x$ is locally nilpotent on $U(\g)$.

In characteristic zero the \defn{symmetrisation map} is the linear map
\[
    \sym\colon\Sym\g\to U(\g),
    \qquad
    x_1\cdots x_m\mapsto\frac{1}{m!}\sum_{\pi}x_{\pi(1)}\cdots x_{\pi(m)},
\]
where $\pi$ runs through the permutations of $\{1,\dots,m\}$. It is bijective, because $\sym(f)$
has symbol $f$ for every homogeneous element $f$ of $\Sym\g$. It commutes with the isomorphisms
induced by an isomorphism of Lie algebras, and with the derivations of $\Sym\g$ and of $U(\g)$
which extend a derivation of $\g$. In particular it is an isomorphism of $\g$-modules for the
adjoint actions.

The \defn{augmentation} of $U(\g)$ is the homomorphism of algebras
$\varepsilon\colon U(\g)\to K$ which vanishes on $\g$. Primes denote the objects attached to $\h$
in the same way as the unprimed objects are attached to $\g$. For instance $\varepsilon'$ is the
augmentation of $U(\h)$.

Let $K$ have characteristic zero, and let $\rr$ and $\n$ be the radical and the nilradical of
$\g$, that is, its largest solvable ideal and its largest nilpotent ideal. Then the radical and
the nilradical of $\g_{\bar{K}}$ are $\rr_{\bar{K}}$ and $\n_{\bar{K}}$. Indeed, the nilradical of
$\g_{\bar{K}}$ is stable under the action of the Galois group of $\bar{K}$ over $K$ on the second
factor of $\g\otimes_K\bar{K}$, so that it is of the form $\n_0\otimes_K\bar{K}$ for a subspace
$\n_0$ of $\g$. This subspace is a nilpotent ideal of $\g$, whence $\n_0\subseteq\n$, and
$\n_{\bar{K}}$ is a nilpotent ideal of $\g_{\bar{K}}$, whence $\n\subseteq\n_0$. The same argument
applies to the radical.

\subsection{Augmented isomorphisms}
An isomorphism $\Phi\colon U(\g)\to U(\h)$ is \defn{augmented} if $\varepsilon'\Phi=\varepsilon$.
If the enveloping algebras of two Lie algebras are isomorphic, there is an augmented isomorphism
between them. Indeed, let $\Phi\colon U(\g)\to U(\h)$ be an isomorphism. The restriction of
$\varepsilon'\Phi$ to $\g$ is a linear form $\lambda$ which vanishes on $[\g,\g]$, so that the
linear map $x\mapsto x-\lambda(x)$ from $\g$ to $U(\g)$ preserves brackets. It extends to an
endomorphism $\tau$ of the algebra $U(\g)$, a \emph{translation}, which is an automorphism because
the map $x\mapsto x+\lambda(x)$ provides its inverse. The homomorphisms $\varepsilon'\Phi\tau$ and
$\varepsilon$ both vanish on $\g$, and therefore $\Phi\tau$ is augmented.

The \defn{commutator ideal} of $U(\g)$ is the two-sided ideal generated by the commutators $ab-ba$
of all elements $a$ and $b$ of $U(\g)$. It is equal to $U(\g)[\g,\g]$, because this ideal is
generated by commutators and is the kernel of the surjection of $U(\g)$ onto the commutative
algebra $\Sym(\g/[\g,\g])$. Hence every isomorphism $U(\g)\to U(\h)$ maps $U(\g)[\g,\g]$ onto
$U(\h)[\h,\h]$.

\subsection{Filtrations by nilpotent ideals}
The following lemma holds over any field.

\begin{lemma}\label{lem:PBW}
Let $\dd$ be a nilpotent ideal of $\g$ with lower central series $\gamma_1\dd=\dd$ and
$\gamma_{i+1}\dd=[\dd,\gamma_i\dd]$, and put $D=U(\g)\dd$. Choose a totally ordered basis of $\g$
adapted to the flag $\g\supseteq\gamma_1\dd\supseteq\gamma_2\dd\supseteq\cdots$. Give a basis
vector the weight $i$ if it lies in $\gamma_i\dd$ and not in $\gamma_{i+1}\dd$, and the weight $0$
if it lies outside $\dd$, and give an ordered monomial the sum of the weights of its letters.
\begin{enumerate}
\item The left ideal $D$ is a two-sided ideal, its power $D^j$ is spanned by the ordered monomials
of weight at least $j$, and $\bigcap_jD^j=0$.
\item The associated graded algebra $\gr_DU(\g)=\bigoplus_{j\geq0}D^j/D^{j+1}$ is isomorphic, as a
graded algebra, to $U(G)$, where
\[
    G=(\g/\dd)\ltimes\gr\dd,
    \qquad
    \gr\dd=\bigoplus_{i\geq1}\gamma_i\dd/\gamma_{i+1}\dd,
\]
is the graded Lie algebra associated with the flag, with $\g/\dd$ in degree $0$ and
$\gamma_i\dd/\gamma_{i+1}\dd$ in degree $i$. The isomorphism is induced by the inclusion of $\g$ in
$U(\g)$.
\item The quotient $D/D^2$ is the free right $U(\g/\dd)$-module
$(\dd/[\dd,\dd])\otimes U(\g/\dd)$, in which the class of $va$ corresponds to $v\otimes a$ for
$v\in\dd$ and $a\in U(\g)$. An element $x\in\g$ acts on it on the left by
\begin{equation}\label{eq:diag}
    x\cdot(v\otimes a)=[x,v]\otimes a+v\otimes\bar{x}a,
\end{equation}
where $\bar{x}$ is the class of $x$ in $\g/\dd$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $F^0\g=\g$ and $F^i\g=\gamma_i\dd$ for $i\geq1$. The $\gamma_i\dd$ are ideals of $\g$ and
$[\gamma_i\dd,\gamma_j\dd]\subseteq\gamma_{i+j}\dd$, so that $[F^i\g,F^j\g]\subseteq F^{i+j}\g$
for all $i$ and $j$. The space $F^i\g$ is spanned by the basis vectors of weight at least $i$. Let
$F^jU$ be the span of all products of basis vectors, in any order, whose total weight is at least
$j$, so that $F^jU\cdot F^lU\subseteq F^{j+l}U$. If $x_a$ and $x_b$ are basis vectors of weights
$w_a$ and $w_b$, then $x_ax_b=x_bx_a+[x_a,x_b]$, and $[x_a,x_b]$ is a combination of basis vectors
of weight at least $w_a+w_b$. Hence a product of basis vectors of total weight $w$ is the sum of
the product with two adjacent letters exchanged and of shorter products of total weight at least
$w$. By induction on the length and on the number of inversions, $F^jU$ is spanned by the ordered
monomials of weight at least $j$. By PBW these form a basis of $F^jU$, and the classes of the
ordered monomials of weight $j$ form a basis of $F^jU/F^{j+1}U$.

We show that $D^j=F^jU$. The ideal $D$ is two-sided because $\dd$ is an ideal of $\g$. We have
$\dd\subseteq F^1U$, so that $D\subseteq F^1U$ and $D^j\subseteq F^jU$. Conversely, an element of
$\gamma_i\dd$ is a sum of iterated brackets of $i$ elements of $\dd$, hence a sum of products of
$i$ elements of $\dd$, and it lies in $D^i$. Thus a basis vector of weight $i\geq1$ lies in
$D^i$, and every product of basis vectors of total weight at least $j$ lies in $D^j$. Finally a
nonzero element of $U(\g)$ involves finitely many ordered monomials, so that it does not lie in
$D^j$ for $j$ large. This proves the first assertion.

Let $G=\bigoplus_{i\geq0}F^i\g/F^{i+1}\g$ be the graded Lie algebra associated with the filtration
of $\g$. Its component of degree zero is the subalgebra $\g/\dd$, and its components of positive
degree form the ideal $\gr\dd$, so that $G=(\g/\dd)\ltimes\gr\dd$. The inclusion of $\g$ in
$U(\g)$ maps $F^i\g$ into $D^i$. It induces a homomorphism of graded Lie algebras from $G$ to
$\gr_DU(\g)$, the latter with the commutator as bracket, and hence a homomorphism of graded
algebras $U(G)\to\gr_DU(\g)$. The classes of the basis vectors of $\g$ form a basis of $G$. By PBW
the ordered monomials in these classes form a basis of $U(G)$, and the homomorphism maps them to
the classes of the corresponding ordered monomials of $U(\g)$, which form a basis of $\gr_DU(\g)$
by the above. This proves the second assertion.

For the last one we order the basis so that the vectors of positive weight come before the
vectors of weight zero. The classes of the basis vectors of weight zero form a basis of $\g/\dd$,
the classes of the basis vectors of weight one form a basis of $\dd/[\dd,\dd]$, and an ordered
monomial of weight one is of the form $va$, where $v$ is a basis vector of weight one and $a$ is
an ordered monomial in the basis vectors of weight zero. For $v\in\dd$ and $a\in U(\g)$ the class
of $va$ in $D/D^2$ only depends on the class of $v$ modulo $[\dd,\dd]\subseteq D^2$ and on the
class of $a$ modulo $D$, because $\dd D\subseteq D^2$. Hence $v\otimes a\mapsto va$ defines a
linear map from $(\dd/[\dd,\dd])\otimes U(\g/\dd)$ to $D/D^2$, which is compatible with the right
multiplication by $U(\g)$. It maps the basis formed by the elements $v\otimes a$, with $v$ and $a$
as above, bijectively onto the basis of $D/D^2$ formed by the classes of the ordered monomials of
weight one. Finally, the identity $xva=[x,v]a+vxa$ in $U(\g)$ gives~\eqref{eq:diag}.
\end{proof}

In the situation of the lemma, $\dd$ acts trivially on $\dd/[\dd,\dd]$, which is therefore a
module over $\g/\dd$, and~\eqref{eq:diag} describes $D/D^2$ as a bimodule over
$U(\g)/D=U(\g/\dd)$. We call $D/D^2$, and by extension $\dd/[\dd,\dd]$, the \defn{first layer} of
the filtration.

Let $\dd'$ be a nilpotent ideal of $\h$, put $D'=U(\h)\dd'$, and let
$\Phi\colon U(\g)\to U(\h)$ be an augmented isomorphism such that $\Phi(D)=D'$. Then
$\Phi(D^2)=D'^2$. Hence $\Phi$ induces an augmented isomorphism
$\bar\Phi\colon U(\g/\dd)\to U(\h/\dd')$ and a bijection $D/D^2\to D'/D'^2$ which is an
isomorphism of bimodules along $\bar\Phi$: the image of $a\cdot m\cdot c$ is the image of $m$
multiplied on the left by $\bar\Phi(a)$ and on the right by $\bar\Phi(c)$. We tensor this
bijection on the right with the trivial module $K$, on which $U(\g/\dd)$ and $U(\h/\dd')$ act
through their augmentations. By the third assertion of Lemma~\ref{lem:PBW} the tensor product
$(D/D^2)\otimes_{U(\g/\dd)}K$ is $\dd/[\dd,\dd]$, on which $x\in\g$ acts by $v\mapsto[x,v]$,
because the second term of~\eqref{eq:diag} is killed by the augmentation. We obtain an
isomorphism of left $U(\g/\dd)$-modules
\begin{equation}\label{eq:firstlayer}
    \dd/[\dd,\dd]\iso\bar\Phi^{\,*}\bigl(\dd'/[\dd',\dd']\bigr),
\end{equation}
where $\bar\Phi^{\,*}$ denotes the restriction of scalars along $\bar\Phi$.

\begin{lemma}\label{v2:nil}
Let $\dd$ be a nilpotent ideal of a Lie algebra $\g$ over a field $K$, and let $x\in\g$ be such
that $[x,\g]\subseteq\dd$ and $\ad x$ is nilpotent on $\dd/[\dd,\dd]$. Then $\dd+Kx$ is a
nilpotent ideal of $\g$. In particular $x$ lies in the nilradical of $\g$.
\end{lemma}

\begin{proof}
The iterated bracket $(v_1,\dots,v_i)\mapsto[v_1,[v_2,\dots,[v_{i-1},v_i]\dots]]$ induces a
surjective linear map from the tensor power $(\dd/[\dd,\dd])^{\otimes i}$ onto
$\gamma_i\dd/\gamma_{i+1}\dd$. It commutes with the action of $\ad x$, which is a derivation, and
$\ad x$ acts on the tensor power as a sum of commuting nilpotent operators. Hence $\ad x$ is
nilpotent on every quotient $\gamma_i\dd/\gamma_{i+1}\dd$. An element $y$ of $\dd$ acts by zero on
these quotients. Therefore $\ad(y+cx)$ is nilpotent on $\dd$ for all $y\in\dd$ and $c\in K$. It
maps $\dd+Kx$ into $\dd$, because $[x,\g]\subseteq\dd$, so that it is nilpotent on $\dd+Kx$. For
the same reason $\dd+Kx$ is an ideal of $\g$. It is a nilpotent Lie algebra by Engel's theorem.
\end{proof}

\subsection{Filtered rings and valuations}\label{v2:ssec:orders}
The rings of this subsection need not be algebras over a field. A domain $A$ is an \defn{Ore domain}
if it satisfies the \emph{Ore conditions}: any two nonzero elements of $A$ have a nonzero common
right multiple and a nonzero common left multiple. It then has a division ring of fractions $\Frac
A$, every element of which is of the form $ab^{-1}$ with $a,b\in A$ and $b\neq0$. Noetherian rings
are understood to be noetherian on both sides, and by Goldie's theorem every noetherian domain is an
Ore domain~\cite{McConnellRobson}.

By a \defn{valuation} on a division ring $Q$ we mean a map $v$ from the set of nonzero elements of
$Q$ to $\Z$ such that $v(ab)=v(a)+v(b)$ for all $a,b$, and $v(a+b)\geq\min(v(a),v(b))$ whenever
$a+b\neq0$. The elements $a$ with $a=0$ or $v(a)\geq0$ form a subring $\OO_v$, those with $a=0$ or
$v(a)>0$ form a two-sided ideal $\m_v$ of $\OO_v$, and $\OO_v/\m_v$ is a division ring, the
\defn{residue division ring} of $v$. If $Q$ contains a field $k$ in its centre and $v$ vanishes on
the nonzero elements of $k$, then $\OO_v/\m_v$ contains $k$ in its centre. The valuations which we
use come from filtered rings, through the following lemma.

\begin{lemma}\label{lem:orderextension}
Let $A$ be a ring with an increasing filtration by additive subgroups $F_n$, $n\in\Z$, such that
$F_nF_m\subseteq F_{n+m}$, $1\in F_0$, $F_{-1}=0$ and $\bigcup_nF_n=A$. Suppose that $A$ and $\gr
A=\bigoplus_nF_n/F_{n-1}$ are Ore domains, and let $Q$ be the division ring of fractions of $A$.
For a nonzero $a\in A$ let $\ord(a)$ be the least $n$ with $a\in F_n$, and let $\varsigma(a)$ be
the class of $a$ in $F_n/F_{n-1}$ for $n=\ord(a)$.
\begin{enumerate}
\item The maps $\ord$ and $\varsigma$ extend in a unique way to homomorphisms from the
multiplicative group of $Q$ to $\Z$ and to the multiplicative group of $\Frac(\gr A)$.
\item Let $a,b\in Q$ be nonzero. If $\ord(a)<\ord(b)$, then $a+b$ has the same order and the same
symbol $\varsigma$ as $b$. If $\ord(a)=\ord(b)$ and $\varsigma(a)+\varsigma(b)\neq0$, then $a+b$
has the order $\ord(a)$ and the symbol $\varsigma(a)+\varsigma(b)$. If $\ord(a)=\ord(b)$ and
$\varsigma(a)+\varsigma(b)=0$, then $a+b$ is zero or has an order less than $\ord(a)$.
\end{enumerate}
In particular $-\ord$ is a valuation of $Q$, and $\varsigma$ induces an embedding of its residue
division ring into $\Frac(\gr A)$.
\end{lemma}

\begin{proof}
For a nonzero $a\in A$ put $\chi(a)=(\ord(a),\varsigma(a))$. Since $\gr A$ is a domain, $\chi$ is
multiplicative, with values in the product of $\Z$ and of the multiplicative group of $\Frac(\gr
A)$, and the second statement holds for elements of $A$ by definition. We are forced to put
$\chi(ab^{-1})=\chi(a)\chi(b)^{-1}$ for nonzero $a,b\in A$. If $ab^{-1}=a_1b_1^{-1}$, the Ore
condition gives nonzero $s,s_1\in A$ with $bs=b_1s_1$, and then $as=a_1s_1$. Therefore
$\chi(a)\chi(b)^{-1}=\chi(as)\chi(bs)^{-1}$ is equal to
$\chi(a_1s_1)\chi(b_1s_1)^{-1}=\chi(a_1)\chi(b_1)^{-1}$, so that the extension is well defined. To
compute the product of $a_1b_1^{-1}$ and $a_2b_2^{-1}$ we choose nonzero $a_3,b_3\in A$ with
$a_2b_3=b_1a_3$. Then $b_1^{-1}a_2=a_3b_3^{-1}$, and the product is $(a_1a_3)(b_2b_3)^{-1}$. Since
$\chi(a_3)\chi(b_3)^{-1}=\chi(b_1)^{-1}\chi(a_2)$, its image under $\chi$ is the product of
$\chi(a_1)\chi(b_1)^{-1}$ and $\chi(a_2)\chi(b_2)^{-1}$. This proves the first statement. Two
elements of $Q$ can be written with a common denominator, as $ab^{-1}$ and $a_1b^{-1}$, and their
sum is $(a+a_1)b^{-1}$. Hence the second statement for $Q$ follows from the statement for $A$. It
shows that $-\ord$ is a valuation. The map which sends an element of order zero to its symbol, and
zero and the elements of negative order to zero, is a homomorphism from the valuation ring to
$\Frac(\gr A)$, whose kernel is the maximal ideal.
\end{proof}

\section{Ideals determined by the enveloping algebra}\label{sec:ideals}

In this section $K$ is a field of characteristic zero, $\g$ and $\h$ are Lie algebras over $K$,
and $\Phi\colon U(\g)\to U(\h)$ is an augmented isomorphism. We show that $\Phi$ matches three
ideals: the ideal generated by the commutator of the Lie algebra with its radical, the ideal
generated by the largest semisimple ideal, and, when there is no semisimple ideal, the ideal
generated by the nilradical. The first fact provides the isomorphism $\beta$ between the
enveloping algebras of the reductive quotients, which is used in Section~\ref{sec:semisimple}. The
second one reduces the isomorphism problem to Lie algebras without semisimple ideals. The third
one provides the linear isomorphism $\iota$ between the abelian quotients of the radicals by the
nilradicals, on which the constructions of Sections~\ref{sec:repl} and~\ref{sec:transport} rest.

We fix a Levi decomposition $\g=\s\ltimes\rr$, where $\rr$ is the radical of $\g$ and $\s$ is a
semisimple subalgebra, and we write $\n$ for the nilradical of $\g$. We put
\[
    \m=[\g,\rr],
    \qquad
    \tq=\rr/\n,
    \qquad
    E=\rr/\m,
    \qquad
    M=\m/[\m,\m],
    \qquad
    V=\n/[\n,\n],
\]
and we consider the ideals $J=U(\g)\m$ and $N=U(\g)\n$ of $U(\g)$. The corresponding objects for
$\h$ are $\s'$, $\rr'$, $\n'$, $\m'$, $\tq'$, $E'$, $M'$, $V'$, $J'$ and $N'$. A statement of
the form $\Phi(I)=I'$, for subspaces $I\subseteq U(\g)$ and $I'\subseteq U(\h)$, may be checked
after extension of scalars to $\bar{K}$, because $I'$ is the intersection of $I'_{\bar{K}}$ with
$U(\h)$. We use this without further comment.

\subsection{The reductive quotient}

\begin{lemma}\label{lem:simples}
On every finite-dimensional simple module of $\g_{\bar{K}}$, the radical $\rr$ acts by scalars
and $\m$ acts by $0$. Consequently $\m\subseteq\n$, the quotient $\q=\g/\m$ is the direct sum
$\s\oplus E$ with $E$ central, and $\rr$ acts on $M$ and on $V$ through $E$ and through $\tq$,
respectively, by operators which commute with the action of $\s$.
\end{lemma}

\begin{proof}
We may assume that $K$ is algebraically closed. Let $X$ be a finite-dimensional simple
$\g$-module. By Lie's theorem there is a linear form $\lambda$ on $\rr$ such that the space
$X_\lambda$ of the vectors $v$ with $yv=\lambda(y)v$ for all $y\in\rr$ is nonzero. We show that
$X_\lambda$ is stable under $\g$, so that $X_\lambda=X$ by simplicity.

Let $v$ be a nonzero element of $X_\lambda$ and let $x\in\g$. Let $n$ be the dimension of the
span $W$ of the vectors $v,xv,x^2v,\dots$, so that $v,xv,\dots,x^{n-1}v$ is a basis of $W$. For
$y\in\rr$ we have $yx^iv=xyx^{i-1}v+[y,x]x^{i-1}v$ and $[y,x]\in\rr$. By induction on $i$ it
follows that $yx^iv$ is equal to $\lambda(y)x^iv$ plus a combination of the vectors $x^jv$ with
$j<i$. Hence $W$ is stable under $\rr$, and $y$ acts on $W$ with trace $n\lambda(y)$. Now $[y,x]$
acts on $W$ as the commutator of two operators, so that its trace $n\lambda([y,x])$ is zero. Thus
$\lambda([y,x])=0$, and $yxv=xyv+[y,x]v=\lambda(y)xv$. This proves that $xv\in X_\lambda$. We
have shown that $\rr$ acts on $X$ by the scalars $\lambda$ and that $\lambda$ vanishes on
$[\g,\rr]=\m$.

As a consequence, $\m$ acts by nilpotent operators on every finite-dimensional $\g$-module, in
particular on $\g$ itself. By Engel's theorem the ideal $\m$ is nilpotent, and therefore
$\m\subseteq\n$. Since $[\g,\rr]=\m$, the ideal $E=\rr/\m$ is central in $\q$, so that
$\q=\s\oplus E$. The ideals $\m$ and $\n$ act trivially on $M$ and on $V$, respectively, so that
the actions of $\rr$ factor through $E$ and through $\tq$. Finally $[\s,\rr]\subseteq\m$ acts
trivially on $M$ and on $V$, so that these actions commute with the action of $\s$.
\end{proof}

In particular $\q$ is a reductive Lie algebra with centre $E$ and derived algebra $\s$, the
quotient $\tq$ is abelian, $M$ is a module over $\q=\s\oplus E$, and $V$ is a module over
$\g/\n=\s\oplus\tq$. In the next lemma $\q$ and $M$ denote an arbitrary reductive Lie algebra and
an arbitrary module.

\begin{lemma}\label{lem:mindeg}
Let $\q$ be a reductive Lie algebra over a field of characteristic zero, let $B=U(\q)$, and let
$M$ be a $\q$-module whose kernel lies in the centre $\mathfrak{z}$ of $\q$. Let $I\subseteq B$ be
an ideal which is mapped to $0$ in $\Sym(\q/[\q,\q])$ and such that
$I\cdot(M\otimes B)\subseteq M\otimes I$ for the diagonal left action of $B$ on $M\otimes B$,
given by $x\cdot(v\otimes b)=xv\otimes b+v\otimes xb$ for $x\in\q$. Then $I=0$.
\end{lemma}

\begin{proof}
Let $x_1,\dots,x_r\in\q$, $v\in M$ and $b\in B$. For a subset $A$ of $\{1,\dots,r\}$ we write $x_A$
for the product of the $x_i$ with $i\in A$, in increasing order of the indices, and $A^c$ for the
complement of $A$. Then
\begin{equation}\label{v2:expand}
    x_1\cdots x_r\cdot(v\otimes b)=\sum_{A}x_Av\otimes x_{A^c}b,
\end{equation}
and the empty subset contributes $v\otimes x_1\cdots x_rb$.

Suppose that $I\neq0$ and let $z$ be a nonzero element of $I$ of least degree $d$. We have $d>0$,
because a nonzero scalar is not mapped to $0$ in $\Sym(\q/[\q,\q])$. Let $v\in M$. The element
$z\cdot(v\otimes1)-v\otimes z$ lies in $M\otimes I$ by hypothesis, and by~\eqref{v2:expand} it
lies in $M\otimes B_{d-1}$, where $B_{d-1}$ is the space of the elements of degree at most $d-1$.
By the minimality of $d$ it vanishes.

Let $f\in\Sym^d\q$ be the symbol of $z$, let $(b_i)$ be a basis of $\q$, and write $\rho$ for the
representation of $\q$ on $M$. In~\eqref{v2:expand} the subsets with one element give the
component of $z\cdot(v\otimes1)-v\otimes z$ in $M\otimes\Sym^{d-1}\q$, and we obtain
\[
    \sum_i\rho(b_i)\otimes\partial_if=0,
\]
where $\partial_i$ is the partial derivative with respect to $b_i$. We take the basis adapted to
the decomposition $\q=\mathfrak{z}\oplus[\q,\q]$. The operators $\rho(b_i)$ with
$b_i\in[\q,\q]$ are linearly independent modulo $\rho(\mathfrak{z})$, because the kernel of
$\rho$ lies in $\mathfrak{z}$ and $\mathfrak{z}\cap[\q,\q]=0$. Hence $\partial_if=0$ for these
$i$, and $f\in\Sym^d\mathfrak{z}$. But then the image of $z$ in
$\Sym(\q/[\q,\q])=\Sym\mathfrak{z}$ has $f\neq0$ as its component of degree $d$, which is a
contradiction.
\end{proof}

\begin{proposition}\label{prop:J}
The ideal $J_{\bar{K}}$ is the intersection of the annihilators of the finite-dimensional simple
modules of $U(\g_{\bar{K}})$. In particular $\Phi(J)=J'$, and $\Phi$ induces an augmented
isomorphism $\beta\colon U(\q)\to U(\q')$.
\end{proposition}

\begin{proof}
We may assume that $K$ is algebraically closed. By Lemma~\ref{lem:simples} the finite-dimensional
simple modules of $\g$ are those of $\q$. Let $I\subseteq U(\q)$ be the intersection of their
annihilators. We show that $I=0$ by means of Lemma~\ref{lem:mindeg}, applied to the module $\q$
with the adjoint action, whose kernel is the centre of $\q$.

The characters of $\q$ are one-dimensional simple modules. Hence the image of an element of $I$ in
$\Sym(\q/[\q,\q])$ vanishes at all points of the dual of $\q/[\q,\q]$, and it is zero. Let now
$X$ be a finite-dimensional simple module. The centre of $\q$ acts on $\q\otimes X$ by scalars, so
that $\q\otimes X$ is a completely reducible $\q$-module by Weyl's theorem, and it is killed by
$I$. Let $z\in I$, let $v\in\q$ and $b\in U(\q)$, and write
$z\cdot(v\otimes b)=\sum_lv_l\otimes c_l$ with linearly independent $v_l\in\q$. For $w\in X$ the
map $v\otimes b\mapsto v\otimes bw$ from $\q\otimes U(\q)$ to $\q\otimes X$ commutes with the
diagonal actions. It follows that $\sum_lv_l\otimes c_lw=z\cdot(v\otimes bw)=0$, whence
$c_lw=0$ for all $w$ and all $X$. Thus $c_l\in I$. This shows that
$I\cdot(\q\otimes U(\q))\subseteq\q\otimes I$, and Lemma~\ref{lem:mindeg} gives $I=0$.

Finally $\Phi$ induces a bijection between the finite-dimensional simple modules of
$U(\g_{\bar{K}})$ and those of $U(\h_{\bar{K}})$. Hence $\Phi(J)=J'$, and $\Phi$ induces an
isomorphism between the quotients $U(\g)/J=U(\q)$ and $U(\h)/J'=U(\q')$, which is augmented
because $\Phi$ is.
\end{proof}

\subsection{The largest semisimple ideal}\label{ssec:s0}
The sum of two semisimple ideals of $\g$ is a semisimple ideal, so that $\g$ has a largest
semisimple ideal $\s_0$. Let $\g_1$ be the centraliser of $\s_0$ in $\g$. Since every derivation
of $\s_0$ is inner and the centre of $\s_0$ is zero, we have $\g=\s_0\oplus\g_1$ as a direct sum
of ideals, and $\g_1\iso\g/\s_0$. A semisimple ideal of $\g_1$ is an ideal of $\g$, so that
$\g_1$ has no nonzero semisimple ideal. The radical $\rr$ commutes with $\s_0$, because
$\rr\cap\s_0=0$, so that it is contained in $\g_1$. We choose the Levi factor of the form
$\s=\s_0\oplus\s_1$, where $\s_1\subseteq\g_1$ is a Levi factor of $\g_1$. Since
$\m=[\g,\rr]=[\g_1,\rr]$, the objects $\rr$, $\n$, $\m$, $M$ and $V$ are the same for $\g$ and for
$\g_1$. The corresponding objects for $\h$ are $\s'_0$, $\h_1$ and $\s'_1$.

\begin{lemma}\label{lem:faithful0}
If $\g$ has no nonzero semisimple ideal, then $\s$ acts faithfully on $M$, and $\s_{\bar{K}}$ acts
faithfully on $M_{\bar{K}}$.
\end{lemma}

\begin{proof}
Let $\mathfrak{c}$ be the kernel of the action of $\s$ on $M$. It is an ideal of $\s$, hence a
semisimple Lie algebra. It acts trivially on the quotients of the lower central series of $\m$,
which are quotients of tensor powers of $M$, and on $E=\rr/\m$, because $[\s,\rr]\subseteq\m$. By
complete reducibility $\mathfrak{c}$ acts trivially on $\rr$. Hence $\mathfrak{c}$ is a
semisimple ideal of $\g=\s\ltimes\rr$, and $\mathfrak{c}=0$. The second assertion follows,
because an injective linear map remains injective after extension of scalars.
\end{proof}

\begin{proposition}\label{prop:s0}
We have $\Phi(U(\g)\s_0)=U(\h)\s'_0$. Hence $\Phi$ induces an augmented isomorphism
$U(\g_1)\iso U(\h_1)$.
\end{proposition}

\begin{proof}
Put $D=U(\g)\s_0$ and $D'=U(\h)\s'_0$. Since $[\s_0,\m]\subseteq\s_0\cap\rr=0$, the elements of
$\s_0$ commute with those of $\m$, so that $DJ=JD$. By Proposition~\ref{prop:J} it follows that
$\Phi(D)J'=J'\Phi(D)$.

Let $\q'_1=\h/(\m'+\s'_0)$, which is the reductive Lie algebra $\s'_1\oplus E'$, let
$B'=U(\q'_1)$, and let $I$ be the image of $\Phi(D)$ in $B'$. As $\s_0=[\s_0,\s_0]$, the ideal
$D$ is contained in the commutator ideal of $U(\g)$, which $\Phi$ maps onto the commutator ideal
of $U(\h)$. Hence $I$ is mapped to $0$ in $\Sym(\q'_1/[\q'_1,\q'_1])$. The module $M'$ is a
module over $\q'_1$, because $\s'_0$ commutes with $\m'$. By Lemma~\ref{lem:PBW}, applied to the
nilpotent ideal $\m'$ of $\h$, the quotient $J'/J'^2$ is $M'\otimes U(\q')$, so that
\[
    (J'/J'^2)\otimes_{U(\q')}B'=M'\otimes B',
\]
and by~\eqref{eq:diag} the left action of $B'$ on it is the diagonal action. This bimodule is the
quotient of $J'$ by $J'^2+J'D'$. The image in it of $\Phi(D)J'$ is $I\cdot(M'\otimes B')$, and
the image of $J'\Phi(D)$ is $(M'\otimes B')\cdot I=M'\otimes I$. The relation
$\Phi(D)J'=J'\Phi(D)$ therefore gives $I\cdot(M'\otimes B')=M'\otimes I$.

The kernel of the action $\rho$ of $\q'_1$ on $M'$ is central. Indeed, let $y\in\s'_1$ and
$e\in E'$ be such that $\rho(y+e)=0$. Then $\rho(y)=-\rho(e)$ commutes with $\rho(\s'_1)$, because
$e$ is central in $\q'_1$. Thus $\rho(y)$ lies in the centre of the semisimple Lie algebra
$\rho(\s'_1)$, and $\rho(y)=0$. Now $\h_1$ has no nonzero semisimple ideal, $\s'_1$ is a Levi
factor of $\h_1$, and $M'$ is the module attached to $\h_1$. By Lemma~\ref{lem:faithful0} the
action of $\s'_1$ on $M'$ is faithful, and therefore $y=0$.

Lemma~\ref{lem:mindeg} now gives $I=0$, that is, $\Phi(D)\subseteq J'+D'$. Since
$\s_0=[\s_0,\s_0]$ we have $D=D^2$, and therefore $\Phi(D)\subseteq(J'+D')^i$ for all $i$. The
image of $J'+D'$ in $U(\h)/D'=U(\h_1)$ is the ideal generated by the nilpotent ideal $\m'$ of
$\h_1$, and the intersection of its powers is zero by Lemma~\ref{lem:PBW}. Hence
$\Phi(D)\subseteq D'$. By symmetry $\Phi(D)=D'$. The last assertion follows, because
$U(\g)/D=U(\g/\s_0)=U(\g_1)$.
\end{proof}

\subsection{The nilradical}
By Lemma~\ref{lem:simples} we have $\g/\n=\s\oplus\tq$, so that $U(\g)/N=U(\s\oplus\tq)$.

\begin{proposition}\label{prop:N}
Suppose that $\g$ has no nonzero semisimple ideal. Then $\Phi(N)=N'$, and the induced isomorphism
$\alpha\colon U(\s\oplus\tq)\to U(\s'\oplus\tq')$ maps $\tq$ onto $\tq'$ by a linear isomorphism
$\iota$. Moreover $V\iso\iota^*V'$ as $\tq$-modules.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:s0} the Lie algebra $\h$ has no nonzero semisimple ideal either, and by
Lemma~\ref{lem:faithful0} the Levi factors $\s$ and $\s'$ act faithfully on $M$ and on $M'$, also
over $\bar{K}$. We extend the scalars to $\bar{K}$ and keep the notation. Let
$E_0=\n/\m\subseteq E$ and let $\rho$ be the action of $\q=\s\oplus E$ on $M$.

An element $x$ of $\rr$ lies in $\n$ if and only if it acts nilpotently on $M$. Indeed, the
elements of $\n$ act nilpotently on $\g$. Conversely, if $x\in\rr$ acts nilpotently on $M$, then
$\m+\bar{K}x$ is a nilpotent ideal of $\g$ by Lemma~\ref{v2:nil}, because $[x,\g]\subseteq\m$, and
therefore $x\in\n$. Thus an element $e$ of $E$ lies in $E_0$ if and only if $\rho(e)$ is
nilpotent.

For $z\in U(\q)$ let $L_z$ and $R_z$ be the left and the right multiplication by $z$ on
$J/J^2=M\otimes U(\q)$. By~\eqref{eq:diag} we have $L_x-R_x=\rho(x)\otimes1$ for $x\in E$. We
claim the following. Let $z$ be an element of the centre of $U(\q)$. If $L_z-R_z$ is annihilated
by a nonzero polynomial, then $z\in E+\Sym E_0$, where $\Sym E_0=U(E_0)\subseteq U(\q)$. If
$L_z-R_z$ is nilpotent, then $z\in\Sym E_0$.

We prove the claim by induction on the degree $d$ of $z$. If $d\leq1$, then $z$ is the sum of a
scalar and of a central element $x$ of $\q$, that is, an element of $E$. If moreover
$L_z-R_z=\rho(x)\otimes1$ is nilpotent, then $x\in E_0$. Suppose now that $d>1$, let
$b\in\Sym^d\q$ be the symbol of $z$, and let $(x_i)$ be a basis of $\q$. Since $z$ is central,
$L_z-R_z$ maps $v\otimes a$ to $z\cdot(v\otimes a)-v\otimes za$. By~\eqref{v2:expand} it maps
$M\otimes U(\q)_e$ into $M\otimes U(\q)_{e+d-1}$, where the index bounds the degree, and the map
which it induces on the associated graded space $M\otimes\Sym\q$ is the multiplication by the
element
\[
    \sigma=\sum_i\rho(x_i)\otimes\frac{\partial b}{\partial x_i}
\]
of $\End(M)\otimes\Sym\q$. If $L_z-R_z$ is annihilated by a polynomial of degree $r$, then
$(L_z-R_z)^r$ is a combination of lower powers, which raise the degree by at most
$(r-1)(d-1)<r(d-1)$. Hence $\sigma^r=0$. We regard $\Sym\q$ as the algebra of polynomial functions
on $\q^*$. The value of $\sigma$ at $\zeta\in\q^*$ is $\rho(db(\zeta))$, where $db(\zeta)\in\q$
is the differential of $b$ at $\zeta$. Thus $\rho(db(\zeta))$ is nilpotent for all $\zeta$.

Let $h$ be a regular semisimple element of $\s$, and let $\zeta\in\q^*$ be such that its
restriction to $\s$ is $x\mapsto\kappa(h,x)$, where $\kappa$ is the Killing form of $\s$. The
symbol $b$ is invariant under the adjoint action of $\q$, because $z$ is central, and
differentiating this invariance at $\zeta$ gives $\zeta([x,db(\zeta)])=0$ for all $x\in\q$. Let
$y$ and $e$ be the components of $db(\zeta)$ in $\s$ and in $E$. Since $\kappa$ is invariant and
nondegenerate, we get $[h,y]=0$, so that $y$ lies in a Cartan subalgebra and is semisimple. On
each generalised weight space $M_\delta$ of $E$ in $M$ the operator $\rho(y+e)$ is nilpotent and
$\rho(y)$ has trace $0$. Hence $\delta(e)=0$ for all $\delta$, so that $\rho(e)$ is nilpotent and
$e\in E_0$. Then $\rho(y)=\rho(y+e)-\rho(e)$ is the difference of two commuting nilpotent
operators, and it is nilpotent. It is also semisimple, whence $\rho(y)=0$, and $y=0$ because $\s$
acts faithfully on $M$. We have shown that $db(\zeta)\in E_0$ for all $\zeta$ in a dense open
subset of $\q^*$, and therefore for all $\zeta$. In other words $b\in\Sym E_0$.

The operators $L_x$ and $R_x$ with $x\in E_0$ commute with each other, and the differences
$L_x-R_x=\rho(x)\otimes1$ are nilpotent. Hence $L_f-R_f$ is nilpotent for every $f\in\Sym E_0$.
Regard $b$ as an element of $U(E_0)\subseteq U(\q)$. Then $z-b$ is a central element of degree
less than $d$. The operator $L_b-R_b$ is nilpotent and commutes with $L_z-R_z$, so that
$L_{z-b}-R_{z-b}$ is again annihilated by a nonzero polynomial, and it is nilpotent if $L_z-R_z$
is. The claim follows by induction on $d$.

We apply the claim to $\h$. For $x\in E$ the operator $L_x-R_x=\rho(x)\otimes1$ is annihilated by a
nonzero polynomial, and it is nilpotent if $x\in E_0$. By Proposition~\ref{prop:J} the isomorphism
$\Phi$ induces a bijection $J/J^2\to J'/J'^2$ which is an isomorphism of bimodules along $\beta$,
and $\beta(x)$ is central in $U(\q')$. Hence $L_{\beta(x)}-R_{\beta(x)}$ has the same properties on
$J'/J'^2$. As $\beta$ is augmented, the claim gives
\[
    \beta(E)\subseteq E'+\Sym^{\geq1}E'_0
    \qquad\text{and}\qquad
    \beta(E_0)\subseteq\Sym^{\geq1}E'_0,
\]
where $\Sym^{\geq1}$ denotes the polynomials without constant term. The symmetric inclusions
hold for $\beta^{-1}$. Hence $\beta(U(\q)E_0)=U(\q')E'_0$. The preimages of these ideals in
$U(\g)$ and $U(\h)$ are $N$ and $N'$, so that $\Phi(N)=N'$. The first inclusion and its
symmetric counterpart show that the induced isomorphism $\alpha$ maps $\tq=E/E_0$ onto
$\tq'=E'/E'_0$. Since these statements hold over $\bar{K}$, they hold over $K$, to which we return.
Let $\iota$ be the restriction of $\alpha$ to $\tq$. Finally,~\eqref{eq:firstlayer} for the
nilradicals gives an isomorphism $V\iso\alpha^*V'$ of modules over $U(\s\oplus\tq)$. The restriction
of $\alpha$ to $U(\tq)$ is the homomorphism $U(\iota)$ induced by $\iota$, so that $V\iso\iota^*V'$
as $\tq$-modules.
\end{proof}

\section{Solvable Lie algebras}\label{sec:solv}

In this section $K$ is a field of characteristic zero. We prove Theorem~\ref{thm:solvable}, by
which a solvable Lie algebra over $K$ is determined by its enveloping algebra, and which settles
the case of a zero Levi factor in the proof of Theorem~\ref{thm:reduction}. By
Proposition~\ref{prop:N} an isomorphism of enveloping algebras induces an isomorphism between the
graded algebras attached to the nilradicals. We show that it maps the graded Lie algebra of one
side onto that of the other, and that such a graded isomorphism always lifts to an isomorphism of
Lie algebras. The description~\eqref{v2:symD} of the powers of the ideal $D$ through the
symmetrisation map is used again in Section~\ref{sec:transport}.

\subsection{The symmetrised product}
Let $H$ be a vector space over $K$ with basis $e_1,\dots,e_n$, and let $E$ be an extension field
of $K$. A Lie bracket on $H_E$ is determined by its structure constants $c_{ij}^l\in E$, defined
by $[e_i,e_j]=\sum_lc_{ij}^le_l$. For such a bracket the \defn{symmetrised product}
$m(a,b)=\sym^{-1}\bigl(\sym(a)\cdot\sym(b)\bigr)$ makes $\Sym H_E$ an associative algebra,
isomorphic to $U(H_E)$ through $\sym$. We write $e^\alpha=e_1^{\alpha_1}\cdots e_n^{\alpha_n}$ for
the monomials, which form a basis of $\Sym H$.

\begin{lemma}\label{lem:universal}
For all multi-indices $\alpha$, $\beta$ and $\gamma$ there is a polynomial with rational
coefficients in indeterminates indexed like the structure constants, independent of $E$ and of the
bracket, whose value at the structure constants $c_{ij}^l$ of a Lie bracket on $H_E$ is the
coordinate of $m(e^\alpha,e^\beta)$ on $e^\gamma$ in the monomial basis of $\Sym H_E$.
\end{lemma}

\begin{proof}
A product of basis vectors in $U(H_E)$ is brought into ordered form by the rewriting rule
$e_je_i=e_ie_j+\sum_lc_{ji}^le_l$ for $j>i$, applied always at the leftmost possible place. Each
step lowers the length or the number of inversions, so that the procedure stops. Its output is a
combination of ordered monomials whose coefficients are polynomials with integer coefficients in
the structure constants, and by PBW it is the expression of the product in the basis of ordered
monomials. Consequently $\sym(e^\gamma)$ is the ordered monomial $e^\gamma$ of $U(H_E)$ plus a
combination of ordered monomials of lower degree, whose coefficients are polynomials with
rational coefficients in the structure constants. Inverting this unitriangular relation, we
express every ordered monomial as a combination of the elements $\sym(e^\gamma)$, with
coefficients of the same kind. To compute $m(e^\alpha,e^\beta)$ we write $\sym(e^\alpha)$ and
$\sym(e^\beta)$ in terms of ordered monomials, we multiply and reorder, and we write the result
in terms of the elements $\sym(e^\gamma)$.
\end{proof}

\subsection{Lifting graded isomorphisms}
We use the notation of Lemma~\ref{lem:PBW} for nilpotent ideals $\dd$ of $\g$ and $\dd'$ of
$\h$. An isomorphism $\Phi\colon U(\g)\to U(\h)$ with $\Phi(D)=D'$ maps $D^j$ onto $D'^j$ for all
$j$, and therefore induces an isomorphism of graded algebras $\gr\Phi\colon U(G)\to U(G')$.

\begin{proposition}\label{prop:lift}
Let $\dd\subseteq\g$ and $\dd'\subseteq\h$ be nilpotent ideals of Lie algebras over a field $K$ of
characteristic zero, and let $\Phi\colon U(\g)\to U(\h)$ be an isomorphism with $\Phi(D)=D'$. If
the isomorphism $\gr\Phi\colon U(G)\to U(G')$ maps $G$ onto $G'$, then $\g\iso\h$.
\end{proposition}

\begin{proof}
We put the brackets of $\g$ and of $\h$ on the same graded vector space, we deform them by a
parameter $t$ so that they coincide at $t=0$, and we correct the map induced by $\Phi$ between the
symmetric algebras, order by order in $t$, by a linear change of coordinates.

Let $c$ be an integer such that $\gamma_{c+1}\dd=0$ and $\gamma_{c+1}\dd'=0$. Choose a complement
$H_0$ of $\dd$ in $\g$ and, for $1\leq i\leq c$, a complement $H_i$ of $\gamma_{i+1}\dd$ in
$\gamma_i\dd$. Then $\g$ is the graded vector space $H=\bigoplus_{i=0}^cH_i$, and $H_i$ is
identified with the component of degree $i$ of $G$. Give $S=\Sym H$ the grading by the weight, for
which a product of elements of $H_{i_1},\dots,H_{i_r}$ has weight $i_1+\dots+i_r$, and write $S_j$
for the part of weight $j$. Since $H_i\subseteq D^i$, the symmetrisation map
$\sym\colon S\to U(\g)$ sends $S_j$ into $D^j$. By the second assertion of Lemma~\ref{lem:PBW} the
class of $\sym(f)$ in $D^j/D^{j+1}$, for $f\in S_j$, is the image of $f$ under the symmetrisation
map of $G$, which is a bijection from $S_j$ onto the component of degree $j$ of $U(G)$. As $\sym$
is bijective, we find by looking at the component of lowest weight of $\sym^{-1}(u)$, for
$u\in D^j$, that
\begin{equation}\label{v2:symD}
    \sym\Bigl(\bigoplus_{i\geq j}S_i\Bigr)=D^j
    \qquad\text{for all }j\geq0 .
\end{equation}

In the same way $\h$ is a graded vector space $H'$, identified with $G'$. By hypothesis $\gr\Phi$
restricts to a bijection $G\to G'$, which preserves the degrees and the brackets. We identify $H'$
with $H$ through this bijection. The Lie algebras $\g$ and $\h$ then become two brackets $\beta$
and $\beta'$ on $H$. Since $[\gamma_i\dd,\gamma_j\dd]\subseteq\gamma_{i+j}\dd$ we can write
$\beta=\sum_{a\geq0}\beta_a$ and $\beta'=\sum_{a\geq0}\beta'_a$, where $\beta_a$ and $\beta'_a$
raise the weight by $a$, that is, they map $H_i\times H_j$ into $H_{i+j+a}$. The components
$\beta_0$ and $\beta'_0$ are the brackets of $G$ and of $G'$, so that $\beta_0=\beta'_0$.

Let $\sym$ and $\sym'$ be the symmetrisation maps of $\beta$ and of $\beta'$, let $m$ and $m'$ be
their symmetrised products, and put $F=\sym'^{-1}\circ\Phi\circ\sym$. It is an isomorphism of
algebras from $(S,m)$ onto $(S,m')$. By~\eqref{v2:symD} for $\g$ and for $\h$, and since
$D^iD^j\subseteq D^{i+j}$ and $\Phi(D^j)=D'^j$, we can write $m=\sum_{a\geq0}m^{(a)}$,
$m'=\sum_{a\geq0}m'^{(a)}$ and $F=\sum_{a\geq0}F^{(a)}$, where the terms of index $a$ raise the
weight by $a$, and on a given element only finitely many terms are nonzero. The component
$F^{(0)}$ is the map induced by $\gr\Phi$ through the symmetrisation maps of $G$ and of $G'$.
Since $\gr\Phi$ is the homomorphism of enveloping algebras induced by the Lie isomorphism
$G\to G'$ which we used to identify $H'$ with $H$, we have $F^{(0)}=\id$.

Let $t$ be an indeterminate, and let $s_t$ be the automorphism of the vector space $H_{K(t)}$
which multiplies $H_i$ by $t^i$. The transport of $\beta$ by $s_t$ is the Lie bracket
\[
    \beta_t(x,y)=s_t\beta(s_t^{-1}x,s_t^{-1}y)=\sum_{a\geq0}t^a\beta_a(x,y)
\]
on $H_{K(t)}$. Since symmetrisation commutes with isomorphisms of Lie algebras, the symmetrised
product of $\beta_t$ is the transport of $m$ by $\Sym(s_t)$, which multiplies $S_j$ by $t^j$, and
it is therefore equal to $m_t=\sum_at^am^{(a)}$. We define $\beta'_t$ and $m'_t$ in the same way.
The transport $F_t=\sum_at^aF^{(a)}$ of $F$ is then an isomorphism of algebras from
$(S_{K(t)},m_t)$ onto $(S_{K(t)},m'_t)$.

In the rest of the proof we consider formal power series $\sum_{a\geq0}t^aX_a$ whose coefficients
$X_a$ are $K$-linear maps between the spaces $H$, $S$ and $S\otimes S$. They are composed by the
usual product of power series. Let $P\colon S\to H$ be the projection onto the symmetric degree
one. We construct a series $C=1+\sum_{a\geq1}t^aC_a$, where $C_a$ is an endomorphism of $H$ which
raises the weight by $a$, with the following property. Let $\Sym(C)$ be the automorphism of the
commutative algebra $S$, with coefficients in power series, which extends $C$, and put
$G_t=F_t\circ\Sym(C)$ and $D_t=\log G_t$. The logarithm is defined because $G_t-1$ is divisible
by $t$. We require that $PD_t$ vanishes on $H$. Suppose that $C_1,\dots,C_{a-1}$ are known. The
coefficient of $t^a$ in the restriction of $G_t$ to $H$ is $C_a+\sum_{i=1}^aF^{(i)}C_{a-i}$, with
$C_0=1$, and the coefficient of $t^a$ in $D_t$ is the coefficient of $t^a$ in $G_t$ plus a
polynomial in the coefficients of lower order of $G_t$, which only involve $C_1,\dots,C_{a-1}$.
Hence the coefficient of $t^a$ in the restriction of $PD_t$ to $H$ is the sum of $C_a$ and of an
endomorphism of $H$ which only depends on $C_1,\dots,C_{a-1}$. This determines $C_a$. By
induction on $a$, the endomorphism $C_a$ raises the weight by $a$, and so does the coefficient of
$t^a$ in each of the series $\Sym(C)$, $G_t$ and $D_t$, because $P$ preserves the weight. In
particular $C_a=0$ for $a>c$. Thus $C$ is a polynomial in $t$ with coefficients in $\End H$. It
is invertible, and so is its value $C(1)$ at $t=1$, because $C-1$ and $C(1)-1$ raise the weight
and are therefore nilpotent.

Let $\beta^C=C^{-1}\beta_t(C\,\cdot,C\,\cdot)$. It is a Lie bracket on $H_{K(t)}$, with structure
constants in $K[t]$, for which $C$ is an isomorphism onto $(H_{K(t)},\beta_t)$. Let $m^C$ be its
symmetrised product, whose coordinates are polynomials in $t$ by Lemma~\ref{lem:universal}. Then
$\Sym(C)$ is an isomorphism of algebras from $(S_{K(t)},m^C)$ onto $(S_{K(t)},m_t)$, so that $G_t$
is an isomorphism from $(S_{K(t)},m^C)$ onto $(S_{K(t)},m'_t)$. In other words
\[
    m'_t=G_t\,m^C\,(G_t^{-1}\otimes G_t^{-1})=e^{\mathcal{L}}m^C,
\]
where $\mathcal{L}$ is the operator on series of bilinear maps defined by
$\mathcal{L}\mu=D_t\,\mu-\mu\,(D_t\otimes1)-\mu\,(1\otimes D_t)$. The second equality holds
because $G_t=e^{D_t}$ and because the three operations which make up $\mathcal{L}$ commute with
each other.

Suppose that $\beta^C\neq\beta'_t$. Both are polynomials in $t$ with the same constant term
$\beta_0=\beta'_0$. Let $a\geq1$ be the least order at which they differ. By
Lemma~\ref{lem:universal} the coordinates of $m^C$ and of $m'_t$ are the values of the same
polynomials with rational coefficients at the structure constants of $\beta^C$ and of $\beta'_t$,
so that $m^C\equiv m'_t$ modulo $t^a$. We have $e^X-1=X\varphi(X)$ for a power series $\varphi$
with constant term $1$. The operator $\mathcal{L}$ raises the order in $t$, because $D_t$ is
divisible by $t$, so that $\varphi(\mathcal{L})$ is invertible and preserves the congruences
modulo powers of $t$. Hence $\mathcal{L}m^C\equiv0$ modulo $t^a$, and then
\[
    m'_t-m^C\equiv\mathcal{L}m^C
    \qquad\text{modulo }t^{a+1}.
\]

We evaluate this congruence at two elements $x$ and $y$ of $H$, we antisymmetrise, and we apply
$P$. For every Lie bracket, the symmetrised product satisfies $m(x,y)-m(y,x)=[x,y]$, so that the
left-hand side gives $\beta'_t(x,y)-\beta^C(x,y)$. On the right-hand side we obtain three terms.
The first one is $PD_t(\beta^C(x,y))$, which is zero because $PD_t$ vanishes on $H$. For the
other two, let $u\in S$. The commutator $m^C(u,y)-m^C(y,u)$ is $-\ad_y(u)$, where $\ad_y$ is the
derivation of $\Sym H_{K(t)}$ which extends $\beta^C(y,-)$, because the symmetrisation map
commutes with the adjoint actions. This derivation preserves the symmetric degree, so that the
projection of the commutator is $\beta^C(Pu,y)$. Applied to the coefficients of the series
$u=D_tx$, this shows that the second term vanishes, since $PD_tx=0$, and the third one vanishes in
the same way. Hence $\beta'_t\equiv\beta^C$ modulo $t^{a+1}$, which contradicts the choice of $a$.

Therefore $\beta^C=\beta'_t$, that is, $C\beta'_t(x,y)=\beta_t(Cx,Cy)$ for all $x,y\in H$. This is
a polynomial identity in $t$. At $t=1$ it says that the invertible map $C(1)$ is an isomorphism of
Lie algebras from $(H,\beta')$, which is $\h$, onto $(H,\beta)$, which is $\g$.
\end{proof}

\subsection{The first layer}

\begin{lemma}\label{lem:LND}
Let $\partial$ be a locally nilpotent derivation of a commutative domain $A$ of characteristic
zero, and let $f$ be a nonzero element of $A$ which divides $\partial f$. Then $\partial f=0$.
\end{lemma}

\begin{proof}
For a nonzero element $a$ of $A$ let $\nu(a)$ be the largest integer $j$ such that
$\partial^ja\neq0$. By the Leibniz rule,
\[
    \partial^{\nu(a)+\nu(b)}(ab)
    =\binom{\nu(a)+\nu(b)}{\nu(a)}\,\partial^{\nu(a)}a\cdot\partial^{\nu(b)}b\neq0
\]
for nonzero $a$ and $b$, and the derivatives of higher order of $ab$ vanish. Hence
$\nu(ab)=\nu(a)+\nu(b)$. If $\partial f=fg$ were nonzero, we would have
$\nu(f)-1=\nu(\partial f)=\nu(f)+\nu(g)$, which is absurd because $\nu(g)\geq0$.
\end{proof}

\begin{lemma}\label{lem:layer}
Let $\tq$ be an abelian Lie algebra over $K$ acting on a finite-dimensional vector space $V$ in
such a way that the weights of $\tq$ on $V_{\bar{K}}$ span $\tq^*_{\bar{K}}$, and consider the
enveloping algebra $U(\tq\ltimes V)$, where $V$ is an abelian ideal. If $b\in V\cdot U(\tq)$ and
$\ad b$ is locally nilpotent on $U(\tq\ltimes V)$, then $b\in V$.
\end{lemma}

\begin{proof}
We may assume that $K$ is algebraically closed. Suppose that $b\notin V$. By PBW the subspace
$V\cdot U(\tq)$ is $V\otimes\Sym\tq$, so that $b$ has degree $d\geq2$ and its symbol $\beta$ lies
in $V\otimes\Sym^{d-1}\tq\subseteq\Sym^d(\tq\oplus V)$. Let $\{\,,\}$ be the Poisson bracket of
$\Sym(\tq\oplus V)$ which extends the bracket of $\tq\ltimes V$. For an element $u$ of
$U(\tq\ltimes V)$ of degree at most $e$, the commutator $[b,u]$ has degree at most $d+e-1$, and
its component in that degree is the Poisson bracket of $\beta$ with the component of degree $e$
of $u$. By induction, the component of degree $e+j(d-1)$ of $(\ad b)^ju$ is the image of the
component of degree $e$ of $u$ under the $j$th power of the derivation $\partial=\{\beta,-\}$.
Since $\ad b$ is locally nilpotent, so is $\partial$.

Let $v_\chi\in V$ be a weight vector of weight $\chi$. For $g\in\Sym\tq$ we have
$\{g,v_\chi\}=(\partial_\chi g)\,v_\chi$, where $\partial_\chi$ is the derivative in the direction
$\chi$ of the polynomial function $g$ on $\tq^*$, because $\{x,v_\chi\}=\chi(x)v_\chi$ for
$x\in\tq$. As $V$ is abelian, it follows that $\partial v_\chi=v_\chi\cdot\partial_\chi\beta$,
where $\partial_\chi$ acts on the factor $\Sym^{d-1}\tq$ of $V\otimes\Sym^{d-1}\tq$. Thus
$v_\chi$ divides $\partial v_\chi$, and Lemma~\ref{lem:LND} gives $\partial_\chi\beta=0$ for all
weights $\chi$. Since the weights span $\tq^*$, all the directional derivatives of $\beta$ along
$\tq^*$ vanish, so that $\beta\in V\otimes\Sym^0\tq$. This contradicts $d\geq2$.
\end{proof}

\subsection{The isomorphism theorem for solvable Lie algebras}
For a solvable Lie algebra $\g$ over $K$ we have $\rr=\g$ and $\s=0$ in the notation of
Section~\ref{sec:ideals}, so that $\q=\g/[\g,\g]$, and the abelian Lie algebra $\tq=\g/\n$ acts on
$V=\n/[\n,\n]$.

\begin{lemma}\label{lem:span}
If $\g$ is solvable, then the weights of $\tq$ on $V_{\bar{K}}$ span $\tq^*_{\bar{K}}$.
\end{lemma}

\begin{proof}
Let $x$ be an element of $\g_{\bar{K}}$ on whose image in $\tq_{\bar{K}}$ all the weights vanish.
Then $\ad x$ is nilpotent on $V_{\bar{K}}$, and $[x,\g_{\bar{K}}]\subseteq\n_{\bar{K}}$ by
Lemma~\ref{lem:simples}. By Lemma~\ref{v2:nil}, applied to $\g_{\bar{K}}$, the element $x$ lies in
the nilradical of $\g_{\bar{K}}$, which is $\n_{\bar{K}}$. Thus its image in $\tq_{\bar{K}}$ is
zero, and the weights span $\tq^*_{\bar{K}}$.
\end{proof}

\begin{theorem}\label{thm:solvable}
Let $K$ be a field of characteristic zero and let $\g$ and $\h$ be finite-dimensional Lie algebras
over $K$, with $\g$ solvable. If $U(\g)\iso U(\h)$, then $\g\iso\h$.
\end{theorem}

\begin{proof}
As explained in Section~\ref{sec:prelim}, there is an augmented isomorphism
$\Phi\colon U(\g)\to U(\h)$. By Proposition~\ref{prop:J} it induces an isomorphism from $U(\q)$
onto $U(\q')$, and $\q$ is abelian because $\s=0$. Hence $U(\q')$ is commutative, so that $\s'=0$
and $\h$ is solvable. A solvable Lie algebra has no nonzero semisimple ideal. By
Proposition~\ref{prop:N} we have $\Phi(N)=N'$, and the induced isomorphism
$\alpha\colon\Sym\tq\to\Sym\tq'$ maps $\tq$ onto $\tq'$. Hence Lemma~\ref{lem:PBW}, applied to the
nilradicals, provides an isomorphism of graded algebras
\[
    \gr\Phi\colon U(\tq\ltimes\gr\n)\to U(\tq'\ltimes\gr\n'),
\]
which is $\alpha$ in degree zero. We show that $\gr\Phi$ maps $\tq\ltimes\gr\n$ onto
$\tq'\ltimes\gr\n'$.

Let $v\in V$, the component of degree one of $\gr\n$. The derivation $\ad v$ raises the degree of
the graded Lie algebra $\tq\ltimes\gr\n$ by one, so that it is nilpotent on this Lie algebra and
locally nilpotent on $U(\tq\ltimes\gr\n)$. Hence $\ad\gr\Phi(v)$ is locally nilpotent on
$U(\tq'\ltimes\gr\n')$. Moreover $\gr\Phi(v)$ lies in the component of degree one, which is
$V'\otimes\Sym\tq'$. The components of degree at least two of $\gr\n'$ form an ideal of
$\tq'\ltimes\gr\n'$, and the quotient is the Lie algebra $\tq'\ltimes V'$, where $V'$ is abelian.
The induced surjection $U(\tq'\ltimes\gr\n')\to U(\tq'\ltimes V')$ is injective in degree one, and
the image of $\gr\Phi(v)$ has a locally nilpotent adjoint action. By Lemma~\ref{lem:span} for $\h$
and Lemma~\ref{lem:layer} this image lies in $V'$. Hence $\gr\Phi(v)\in V'$.

The Lie algebra $\tq\ltimes\gr\n$ is generated by $\tq\oplus V$, because $\gr\n$ is generated by
its component of degree one. Since $\gr\Phi$ is a homomorphism of algebras which maps $\tq\oplus V$
into $\tq'\oplus V'$, it maps $\tq\ltimes\gr\n$ into $\tq'\ltimes\gr\n'$. By symmetry it maps it
onto $\tq'\ltimes\gr\n'$. Proposition~\ref{prop:lift}, applied to the nilpotent ideals $\n$ and
$\n'$, gives $\g\iso\h$.
\end{proof}

\section{The nilshadow and its algebraic hull}\label{sec:repl}

We keep the notation of Section~\ref{sec:ideals}, and we assume that $\g$ and $\h$ have no nonzero
semisimple ideal. Thus $K$ is a field of characteristic zero, $\Phi\colon U(\g)\to U(\h)$ is an
augmented isomorphism, and $\iota\colon\tq\to\tq'$ is the linear isomorphism of
Proposition~\ref{prop:N}. We attach to $\g$ its \emph{nilshadow} $\Lo$, in which the semisimple part
of the action of the radical is removed, and an algebraic Lie algebra $L$ containing $\Lo$, the
\emph{hull}. Later sections use the twist formula of Proposition~\ref{prop:twist}, which recovers
$\g$ from $\Lo$, and Lemmas~\ref{lem:nosemi} and~\ref{lem:faithful} on the hull. Every construction
is made for $\g$ and for $\h$, and we say how $\iota$ matches the two sides.

\subsection{Normal elements}
A nonzero element $f$ of $U(\g)$ is \defn{normal} if $fU(\g)=U(\g)f$. A nonzero element $f$ of
$U(\g)$ or of $\Sym\g$ is a \defn{semi-invariant} of weight $\chi\in\g^*$ if $[x,f]=\chi(x)f$ for
all $x\in\g$, where the bracket is the adjoint action.

\begin{lemma}\label{lem:normal}
A nonzero element $f$ of $U(\g)$ is normal if and only if it is a semi-invariant. Its weight
$\chi$ vanishes on $[\g,\g]+\n$, so that $\chi\in\tq^*$, and $af=f\tau_\chi(a)$ for all
$a\in U(\g)$, where $\tau_\chi$ is the automorphism of $U(\g)$ which maps $x\in\g$ to
$x+\chi(x)$.
\end{lemma}

\begin{proof}
Let $f$ be normal and let $x\in\g$. Then $fx=af$ for some $a\in U(\g)$. Comparing symbols in the
domain $\Sym\g$ we find that $a$ has symbol $x$, that is, $a=x+c$ for a scalar $c$. Hence
$[x,f]=-cf$, and $f$ is a semi-invariant. Conversely, let $f$ be a semi-invariant of weight
$\chi$. For $x,y\in\g$ we have $\chi([x,y])f=[x,[y,f]]-[y,[x,f]]=0$, so that $\chi$ is a character
of $\g$ and $\tau_\chi$ is defined. The relation $xf=f\tau_\chi(x)$ for $x\in\g$ gives
$af=f\tau_\chi(a)$ for all $a\in U(\g)$, and $f$ is normal. For $x\in\n$ the derivation $\ad x$ is
locally nilpotent on $U(\g)$ and $(\ad x)^if=\chi(x)^if$ for all $i$, so that $\chi(x)=0$. Finally
$[\g,\g]+\n=\s+\n$, and a linear form on $\g$ which vanishes on $\s+\n$ is a linear form on
$\rr/\n=\tq$.
\end{proof}

The weights of the semi-invariants of $U(\g_{\bar{K}})$ are the \defn{normal weights} of $\g$.
They are elements of $\tq^*_{\bar{K}}$. Let $f$ be a semi-invariant of $U(\g_{\bar{K}})$ of weight
$\chi$. Then $\Phi(f)$ is normal, hence a semi-invariant of some weight $\chi'$. Applying $\Phi$
to the relation $af=f\tau_\chi(a)$ and cancelling $\Phi(f)$ we obtain
$\Phi\tau_\chi=\tau_{\chi'}\Phi$. We evaluate this equality at a lift of $t\in\tq$ and reduce
modulo $N'$, which is preserved by $\tau_{\chi'}$. By Proposition~\ref{prop:N} the two sides give
$\iota t+\chi(t)$ and $\iota t+\chi'(\iota t)$. Hence, by symmetry, \emph{the normal weights of
$\h$ are the linear forms $\chi'=\chi\circ\iota^{-1}$, where $\chi$ runs through the normal
weights of $\g$, and $\Phi\tau_\chi=\tau_{\chi'}\Phi$}.

The set of normal weights is stable under the Galois group of $\bar{K}$ over $K$, so that their
common kernel is $\aaa_{\bar{K}}$ for a subspace $\aaa$ of $\tq$. We choose a complement $\bbb$ of
$\aaa$ in $\tq$, and we let $\ka$ be the preimage of $\s\oplus\aaa$ under the projection
$\g\to\g/\n=\s\oplus\tq$. It is an ideal of $\g$, because it contains $[\g,\g]$. For $\h$ the
common kernel of the normal weights is $\aaa'=\iota\aaa$. We choose the complement
$\bbb'=\iota\bbb$ and define $\ka'$ accordingly. Let $I=U(\ka)\n$ and $I'=U(\ka')\n'$ be the
ideals of $U(\ka)$ and of $U(\ka')$ generated by the nilradicals.

\begin{proposition}\label{prop:fixed}
The elements of $U(\g_{\bar{K}})$ which are fixed by $\tau_\chi$ for all normal weights $\chi$
form the subalgebra $U(\ka_{\bar{K}})$. Hence $\Phi$ restricts to an isomorphism
$\phi\colon U(\ka)\to U(\ka')$. Moreover $U(\ka)\cap N=I$, so that $\phi(I)=I'$.
\end{proposition}

\begin{proof}
We work over $\bar{K}$. The normal weights vanish on $\ka$, so that the elements of $U(\ka)$ are
fixed by all $\tau_\chi$. Conversely, lift a basis $b_1,\dots,b_q$ of $\bbb$ to elements
$\tilde{b}_1,\dots,\tilde{b}_q$ of $\g$. By PBW every element of $U(\g)$ can be written uniquely
as $F=\sum_eu_e\tilde{b}^e$ with $u_e\in U(\ka)$, where
$\tilde{b}^e=\tilde{b}_1^{e_1}\cdots\tilde{b}_q^{e_q}$ for $e\in\Z_{\geq0}^q$. The automorphism
$\tau_\chi$ fixes the $u_e$ and replaces $\tilde{b}_i$ by $\tilde{b}_i+\chi(b_i)$. Suppose that
$F$ is fixed by all $\tau_\chi$ and that its degree $d$ in the $\tilde{b}_i$ is positive. For an
exponent $e$ of degree $d-1$, the coefficient of $\tilde{b}^e$ in $\tau_\chi(F)-F$ is
$\sum_i\chi(b_i)(e_i+1)u_{e+\epsilon_i}$, where $\epsilon_i$ is the $i$th basis vector of $\Z^q$.
It vanishes for all $\chi$. As $\aaa$ is the common kernel of the normal weights, the vectors
$(\chi(b_i))_i$ span $\bar{K}^q$. Hence $(e_i+1)u_{e+\epsilon_i}=0$ for all $i$ and $e$, that is,
$u_e=0$ for all $e$ of degree $d$, which is a contradiction. Thus $F\in U(\ka)$.

Since $\Phi\tau_\chi=\tau_{\chi'}\Phi$ and $\chi\mapsto\chi'$ is a bijection between the normal
weights of $\g$ and of $\h$, the isomorphism $\Phi$ maps $U(\ka)$ onto $U(\ka')$. Finally
$U(\ka)\cap N=I$ by PBW, and similarly for $\h$, so that $\phi(I)=I'$ follows from $\Phi(N)=N'$.
\end{proof}

\subsection{Lifts of the torus and the twist formula}
Let $\rr^\s$ be the centraliser of $\s$ in $\rr$. Since $\rr$ is a completely reducible
$\s$-module, we have $\rr=\rr^\s+[\s,\rr]$. Choose $x\in\rr^\s$ such that the generalised null
space $\mathfrak{c}$ of $\ad x$ on $\rr^\s$ has the least possible dimension. Then $\mathfrak{c}$
is a Cartan subalgebra of $\rr^\s$, and in particular a nilpotent
subalgebra~\cite[Chapter~III, \S1]{Jacobson}. The space $\rr^\s$ is the sum of $\mathfrak{c}$ and
of the image of a power of $\ad x$, which lies in $[\rr^\s,\rr^\s]$. As $[\g,\rr]=\m\subseteq\n$,
it follows that $\rr=\mathfrak{c}+\n$. We choose a $K$-linear map $t\mapsto x_t$ from $\tq$ to
$\mathfrak{c}$ which is a section of the projection of $\mathfrak{c}$ onto $\tq=\rr/\n$. For
$t,u\in\tq$ let $S_t$ be the semisimple part of the operator $\ad x_t$ on $\g$, and put
\[
    \nu_t=\ad x_t-S_t
    \qquad\text{and}\qquad
    C_{tu}=[x_t,x_u] .
\]
The same choices for $\h$ give a nilpotent subalgebra $\mathfrak{c}'$, lifts
$x'_{t'}\in\mathfrak{c}'$ for $t'\in\tq'$, and operators $S'_{t'}$ and $\nu'_{t'}$.

\begin{lemma}\label{lem:lifts}
The operators $S_t$ are commuting derivations of $\g$, linear in $t$, which commute with all
$\ad x_u$ and with $\ad\s$. They preserve $\n$ and vanish on $\s$, on the elements $x_u$ and on
the elements $C_{uv}$. The operators $\nu_t$ are nilpotent derivations of $\g$ which preserve
$\n$ and commute with the $S_u$ and with $\ad\s$, and $[\nu_t,\nu_u]=\ad C_{tu}$. Finally
$\Phi(x_t)=x'_{\iota t}+u_t$ with $u_t\in I'$.
\end{lemma}

\begin{proof}
We work over $\bar{K}$. Since $\mathfrak{c}$ is nilpotent, $\g$ is the direct sum of its weight
spaces $\g^\omega$ for $\ad\mathfrak{c}$. Here $\g^\omega$ is the space of the elements which
are killed by a power of $\ad y-\omega(y)$ for every $y\in\mathfrak{c}$, it is stable under
$\ad\mathfrak{c}$, and
$[\g^\omega,\g^{\omega'}]\subseteq\g^{\omega+\omega'}$~\cite[Chapter~II, \S4, and
Chapter~III, \S2]{Jacobson}. Since $\omega(y)\dim\g^\omega$ is the trace of $\ad y$ on
$\g^\omega$, the weights $\omega$ are linear forms on $\mathfrak{c}$.

The operator $S_t$ acts on $\g^\omega$ by the scalar $\omega(x_t)$. Hence the $S_t$ are commuting
derivations of $\g$ which are linear in $t$ and commute with $\ad\mathfrak{c}$, in particular
with the $\ad x_u$. Since $[\mathfrak{c},\s]=0$, the operators $\ad s$ with $s\in\s$ preserve the
spaces $\g^\omega$ and commute with the $S_t$. The space $\g^0$ contains $\s$, for the same
reason, and it contains $\mathfrak{c}$, because $\mathfrak{c}$ is nilpotent. Hence $S_t$ vanishes
on $\s$, on the $x_u$ and on the $C_{uv}$, which lie in $\mathfrak{c}$. Moreover $S_t$ is a
polynomial in $\ad x_t$ without constant term, so that it preserves the ideal $\n$. It follows
that $\nu_t$ is a derivation of $\g$ which preserves $\n$ and commutes with the $S_u$ and with
$\ad\s$. It is nilpotent, being the nilpotent part of $\ad x_t$, and
$[\nu_t,\nu_u]=[\ad x_t,\ad x_u]=\ad C_{tu}$.

Finally, $\Phi(x_t)-x'_{\iota t}$ lies in $N'$ by Proposition~\ref{prop:N}. For a normal weight
$\chi$ of $\g$, with $\chi'=\chi\circ\iota^{-1}$, we have
$\tau_{\chi'}\Phi(x_t)=\Phi\tau_\chi(x_t)=\Phi(x_t)+\chi(t)$ and
$\tau_{\chi'}(x'_{\iota t})=x'_{\iota t}+\chi(t)$. Hence $\Phi(x_t)-x'_{\iota t}$ is fixed by all
$\tau_{\chi'}$, and by Proposition~\ref{prop:fixed} for $\h$ it lies in $U(\ka')\cap N'=I'$.
\end{proof}

Let $Y=\{y_t:t\in\tq\}$ be a copy of the vector space $\tq$, and let $\uu=\n\oplus Y$ with the
bracket which extends that of $\n$ by
\[
    [y_t,v]=\nu_t(v)
    \qquad\text{and}\qquad
    [y_t,y_u]=C_{tu}
\]
for $v\in\n$ and $t,u\in\tq$. Here $C_{tu}\in[\rr,\rr]\subseteq\n$. By Lemma~\ref{lem:lifts} this
bracket satisfies the Jacobi identity: the $\nu_t$ are derivations of $\n$, we have
$[\nu_t,\nu_u]=\ad C_{tu}$, and $\nu_t(C_{uw})=[x_t,C_{uw}]$, so that the identity for $y_t$,
$y_u$ and $y_w$ is that of $\g$ for $x_t$, $x_u$ and $x_w$. The Lie algebra $\uu$ is
nilpotent. Indeed $[\uu,\uu]\subseteq\n$, and by Lie's theorem $\n_{\bar{K}}$ has a flag of
subspaces with one-dimensional quotients which is stable under $\ad\rr$. The operators $\ad v$
with $v\in\n$ and the operators $\nu_t$, which are polynomials in $\ad x_t$, preserve this flag
and are nilpotent, so that they map each of its terms into the next one. The Lie algebra $\s$ acts
on $\uu$ by derivations, through the adjoint action on $\n$ and trivially on $Y$, because the
$\nu_t$ commute with $\ad\s$ and the $C_{tu}$ are centralised by $\s$. The semidirect product
$\Lo=\s\ltimes\uu$ is the \defn{nilshadow} of $\g$. We extend $S_t$ to $\Lo$ by zero on $\s+Y$,
and we let $\pi\colon\Lo\to\tq$ be the linear map which kills $\s+\n$ and sends $y_t$ to $t$. The
same construction for $\h$, with the lifts $x'_{t'}$, gives $Y'=\{y'_{t'}:t'\in\tq'\}$, the
nilpotent Lie algebra $\uu'=\n'\oplus Y'$, the nilshadow $(L')^\circ=\s'\ltimes\uu'$ of $\h$, and
the map $\pi'\colon(L')^\circ\to\tq'$.

\begin{proposition}[Twist formula]\label{prop:twist}
The linear bijection $\g\to\Lo$ which is the identity on $\s\oplus\n$ and sends $x_t$ to $y_t$
transports the bracket of $\g$ to the bracket
\[
    [a,b]_\g=[a,b]_{\Lo}+S_{\pi(a)}b-S_{\pi(b)}a
\]
on $\Lo$. Consequently, a Lie isomorphism $A\colon\Lo\to(L')^\circ$ such that $\pi'A=\iota\pi$ and
$AS_t=S'_{\iota t}A$ for all $t\in\tq$ is, through these bijections, a Lie isomorphism
$\g\to\h$.
\end{proposition}

\begin{proof}
Both sides of the formula are bilinear and antisymmetric, so that it suffices to compare them on
the elements of $\s\oplus\n$ and on the $y_t$. If $a$ and $b$ lie in $\s\oplus\n$ the correction
terms vanish, and the brackets of $\g$ and of $\Lo$ agree. For $v\in\n$ we have
$[x_t,v]=\nu_tv+S_tv=[y_t,v]_{\Lo}+S_tv$. Next $[x_t,x_u]=C_{tu}=[y_t,y_u]_{\Lo}$, and $S_ty_u=0$.
Finally, for $s\in\s$ the terms $[x_t,s]$, $[y_t,s]_{\Lo}$ and $S_ts$ vanish. For the last
assertion, the formula for $\g$, the hypotheses on $A$ and the formula for $\h$ give
\[
    A[a,b]_\g=[Aa,Ab]_{(L')^\circ}+S'_{\iota\pi(a)}Ab-S'_{\iota\pi(b)}Aa=[Aa,Ab]_\h .\qedhere
\]
\end{proof}

\subsection{The algebraic hull}
By Lemma~\ref{lem:lifts} the operators $S_t$ are commuting derivations of $\Lo$: they are
derivations of $\n$, they commute with the $\nu_u$ and with $\ad\s$, and they kill the $C_{uv}$.
They are simultaneously diagonalisable over $\bar{K}$, so that $\Lo_{\bar{K}}$ is graded, as a
Lie algebra, by their joint weights $\omega\in\tq^*_{\bar{K}}$, with $\s+Y$ in weight zero. Let
$\Lambda\subseteq\aaa^*_{\bar{K}}$ and $\Lambda_\bbb\subseteq\bbb^*_{\bar{K}}$ be the groups
generated by the restrictions of these weights to $\aaa$ and to $\bbb$. They are free of finite
rank and stable under the Galois group. Let $D$ and $T_\bbb$ be the tori over $K$ with character
groups $\Lambda$ and $\Lambda_\bbb$, and put
\[
    \Tor=D\times T_\bbb .
\]
The torus $\Tor$ acts on $\Lo$ by automorphisms: on the weight space of weight $\omega$ it acts
by the character $(\omega|_\aaa,\omega|_\bbb)$. Let $\dd=\Lie D$. The letters $D$ and $\dd$ no
longer have the meaning which they had in Lemma~\ref{lem:PBW}. An element $\delta$ of $\dd$ is a
homomorphism of groups $\Lambda\to\bar{K}$, $\mu\mapsto\delta(\mu)$, which commutes with the Galois
group, and it acts on $\Lo$ by the derivation which multiplies the weight space of weight $\omega$
by $\delta(\omega|_\aaa)$. Let $j\colon\aaa\to\dd$ be the linear map with $j(a)(\mu)=\mu(a)$, so
that $j(a)$ acts on $\Lo$ as $S_a$. It is injective. Indeed, if $j(a)=0$ then $S_a=0$, so that
$\ad x_a$ is nilpotent on $\n$, while $[x_a,\g]\subseteq\n$. By Lemma~\ref{v2:nil} the element
$x_a$ lies in $\n$, that is, $a=0$.

We put
\[
    \lL=\s\oplus\dd
    \qquad\text{and}\qquad
    L=\lL\ltimes\uu ,
\]
where $\dd$ acts on $\uu$ as above. The Lie algebra $L$ is the \defn{algebraic hull}, or simply
the \defn{hull}, of the nilshadow. It contains $\Lo=\s\ltimes\uu$ as an ideal. We let $\Tor$ act
trivially on $\dd$, and we extend the operators $S_t$ to $L$ by zero on $\dd$. Thus $\Tor$ acts on
$L$ by automorphisms, trivially on $\lL+Y$, and the $S_t$ are derivations of $L$. A linear form
$\omega$ on $\tq$ is determined by the pair $(\omega|_\aaa,\omega|_\bbb)$. Hence the weight spaces
of $\Tor$ in $L_{\bar{K}}$ and in $U(L_{\bar{K}})$ are the joint weight spaces of the $S_t$.

Since the $S_t$ are derivations, their weights on $\n$ are sums of weights on $V=\n/[\n,\n]$, and
the latter are the weights of the $\tq$-module $V$. By Proposition~\ref{prop:N} these are the
forms $\omega'\circ\iota$, where $\omega'$ runs through the weights of the $\tq'$-module $V'$.
Hence the composition with $\iota$ identifies the groups $\Lambda'$ and $\Lambda'_{\bbb'}$
attached to $\h$ with $\Lambda$ and $\Lambda_\bbb$. Accordingly $D'=D$, $\dd'=\dd$ and
$\Tor'=\Tor$, and we have $j'\circ\iota=j$. With these identifications $\Tor$ acts on the joint
weight space of weight $\omega'$ of the $S'_{t'}$ in $U(L'_{\bar{K}})$ by the character
$((\omega'\circ\iota)|_\aaa,(\omega'\circ\iota)|_\bbb)$. Hence a linear map from a subquotient of
$U(L)$ to a subquotient of $U(L')$, both stable under $\Tor$, commutes with $\Tor$ if and only if
it intertwines $S_t$ and $S'_{\iota t}$ for all $t\in\tq$.

We write $x_a$ for the lift of $a\in\aaa$, so that $\ka=\s\oplus\n\oplus\{x_a:a\in\aaa\}$. Let
$\kappa\colon\ka\to L$ be the linear map which is the identity on $\s\oplus\n$ and sends $x_a$ to
$y_a+j(a)$. It is an injective homomorphism of Lie algebras. Indeed $y_a+j(a)$ acts on $\n$ as
$\nu_a+S_a=\ad x_a$, it commutes with $\s$, and $[y_a+j(a),y_c+j(c)]=C_{ac}$ for $a,c\in\aaa$.
Moreover $\kappa$ commutes with the $S_t$. The \defn{marking} is the linear map
\[
    q\colon L\to\dd\oplus\bbb
\]
defined by $q(\s+\n)=0$, by $q(\delta)=(\delta,0)$ for $\delta\in\dd$, and by
$q(y_{a+b})=(-j(a),b)$ for $a\in\aaa$ and $b\in\bbb$. It is a homomorphism of Lie algebras onto
an abelian Lie algebra, because $[L,L]\subseteq\s+\n$. Its kernel is $\kappa(\ka)$. Hence
$\kappa(\ka)$ is an ideal of $L$, and a complement is $\dd\oplus Y_\bbb$, where
$Y_\bbb=\{y_b:b\in\bbb\}$. Moreover $q|_{\Lo}=(-j\oplus\id)\circ\pi$, and
$-j\oplus\id\colon\aaa\oplus\bbb\to\dd\oplus\bbb$ is injective. The markings $q$ and $q'$ have the
same target, once $\bbb'$ is identified with $\bbb$ through $\iota$. We write $V_L=\uu/[\uu,\uu]$
for the first layer of $\uu$, which is a module over $\lL$, and $V'_L=\uu'/[\uu',\uu']$.

\begin{lemma}\label{lem:nosemi}
The algebras $\Sym L_{\bar{K}}$ and $U(L_{\bar{K}})$ have no semi-invariants of nonzero weight.
\end{lemma}

\begin{proof}
We work over $\bar{K}$ and in $\Sym L$, since the symmetrisation map matches the semi-invariants
of $\Sym L$ and of $U(L)$. Let $f$ be a semi-invariant of weight $\chi$. As in the proof of
Lemma~\ref{lem:normal}, $\chi$ is a character of $L$ which vanishes on the nilpotent ideal $\uu$.
It also vanishes on $\s$. We show that it vanishes on $\dd$.

Expand $f$ in monomials in a basis of the complement $\dd\oplus Y_\bbb$ of the ideal
$\kappa(\ka)$, with coefficients in $\Sym\kappa(\ka)$. The adjoint action of an element of
$\kappa(\ka)$ lowers the degree of these monomials. Hence a nonzero coefficient of a monomial of
top degree is a semi-invariant for $\ka$, of weight $\psi=\chi\circ\kappa$. The linear form
$\psi$ vanishes on $\s+\n$, which contains $[\g,\ka]$. It follows that, for each $d$, the
semi-invariants of weight $\psi$ in the elements of degree at most $d$ of $\Sym\ka$ form,
together with $0$, a subspace which is stable under $\g$ and on which $\s+\n$ acts trivially. For
$d$ large this subspace is nonzero, and it contains a common eigenvector of the abelian Lie
algebra $\g/(\s+\n)$. This eigenvector is a semi-invariant of $\Sym\g$ whose weight restricts to
$\psi$ on $\ka$. By symmetrisation its weight is a normal weight of $\g$, and therefore vanishes
on $\aaa$.

We have shown that $\psi(x_a)=0$ for $a\in\aaa$, that is, $\chi(y_a+j(a))=0$. As $\chi$ vanishes
on $\uu$, we get $\chi(j(a))=0$. Now $\dd$ acts on $\Sym L$ diagonally, with weights in
$\Lambda$. Hence the restriction of $\chi$ to $\dd$ is the evaluation at some $\mu\in\Lambda$,
and $\mu(a)=\chi(j(a))=0$ for all $a\in\aaa$. Thus $\mu=0$ and $\chi$ vanishes on $\dd$. Since
$L=\s+\dd+\uu$, we conclude that $\chi=0$.
\end{proof}

\begin{lemma}\label{lem:faithful}
The Lie algebra $\lL$ acts faithfully on $V_L=\uu/[\uu,\uu]$.
\end{lemma}

\begin{proof}
The action of $\lL=\s\oplus\dd$ on $\uu$ is completely reducible, because $\s$ is semisimple and
$\dd$ acts diagonally over $\bar{K}$ and commutes with $\s$. Let $x\in\s$ and $\delta\in\dd$ be
such that $x+\delta$ acts trivially on $V_L$. Then $x+\delta$ acts trivially on the quotients of
the lower central series of $\uu$, and therefore on $\uu$, by complete reducibility. On the
weight space of weight $\omega$ of the $S_t$ in $\n_{\bar{K}}$ the element $x$ acts by the scalar
$-\delta(\omega|_\aaa)$, and it has trace $0$. Hence $\delta$ vanishes on a set of generators of
$\Lambda$, and $\delta=0$. Then $x$ acts trivially on $\m$, and $x=0$ by
Lemma~\ref{lem:faithful0}.
\end{proof}

\section{Transport of the isomorphism}\label{sec:transport}

We extend the isomorphism $\phi\colon U(\ka)\to U(\ka')$ of Proposition~\ref{prop:fixed} to an
isomorphism $\Psi\colon U(L)\to U(L')$ between the enveloping algebras of the hulls. The four
properties of Theorem~\ref{thm:transport} and Corollary~\ref{cor:locnil}, which describes the map
induced by $\Psi$ on the first layer, are all that the later sections use of the construction.

We keep the notation and the assumptions of Section~\ref{sec:repl}. The objects attached to
$\h$ are indexed by $\tq$ through the isomorphism $\iota\colon\tq\to\tq'$: for $t,u\in\tq$ we
write $x'_t$, $y'_t$, $S'_t$, $\nu'_t$ and $C'_{tu}$ for $x'_{\iota t}$, $y'_{\iota t}$,
$S'_{\iota t}$, $\nu'_{\iota t}$ and $C'_{\iota t,\iota u}$. We identify $\ka$ and $\ka'$ with
their images under $\kappa$ and $\kappa'$ when no confusion can arise. Let $N_L=U(L)\uu$ and
$N'_L=U(L')\uu'$, and let $U(q)\colon U(L)\to U(\dd\oplus\bbb)$ be the homomorphism of algebras
induced by the marking $q$.

\begin{theorem}\label{thm:transport}
There is an augmented isomorphism of $K$-algebras $\Psi\colon U(L)\to U(L')$ with the following
properties.
\begin{enumerate}
\item We have $\Psi(N_L)=N'_L$, and $\Psi(\delta)\equiv\delta$ modulo $N'_L$ for all
$\delta\in\dd$.
\item We have $U(q')\circ\Psi=U(q)$.
\item The bijection $N_L/N_L^2\to N'_L/N_L'^2$ induced by $\Psi$ commutes with the actions of
$\Tor$.
\item We have $\Psi\circ\kappa=\kappa'\circ\phi$ on $U(\ka)$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:lifts}, $\phi$ intertwines $\ad x_t$ and $\ad x'_t$ up to the inner derivation
$\ad u_t$; we remove the part of $u_t$ of nonzero weight by a conjugation in a completion, extend
the conjugated map to the hulls, undo the conjugation and truncate. To separate the weights by
one element we work over the field $F=K(z_1,\dots,z_m)$ of rational functions in $m=\dim\tq$
indeterminates, and we put $t_*=\sum_iz_it_i$ for a basis $(t_i)$ of $\tq$. In Steps~1 to~5 all
Lie algebras and enveloping algebras are extended to $F$, without change of notation, and $x_t$,
$S_t$, $\nu_t$ and $u_t$ are defined for $t\in\tq_F$ by linearity. Lemma~\ref{lem:lifts} and its
proof apply over $F$ to the nilpotent subalgebra $\mathfrak{c}_F$ and to the lift $t\mapsto x_t$
of $\tq_F$. As the semisimple part of $\ad x_t$ is linear in $t$, the operators $S_t$ and $\nu_t$
are still the semisimple and the nilpotent part of $\ad x_t$ for $t\in\tq_F$, and they have the
properties stated in the lemma. The same holds for $\h$. In Step~6 we specialise the
indeterminates.

\emph{Step 1: completions.} The nilradical $\n'$ is a nilpotent ideal of $\ka'$, of $\h$ and of
$L'$. Let $\widehat{U}(\ka')$, $\widehat{U}(\h)$ and $\widehat{U}(L')$ be the completions of the
three enveloping algebras at the ideals $I'$, $N'$ and $U(L')\n'$ generated by $\n'$. By
Lemma~\ref{lem:PBW}, applied with bases of $\h$ and of $L'$ which extend a basis of $\ka'$ by
vectors of weight zero, we have $I'^n=U(\ka')\cap N'^n=U(\ka')\cap(U(L')\n')^n$ for all $n$.
Hence $\widehat{U}(\ka')$ is a subalgebra of $\widehat{U}(\h)$ and of $\widehat{U}(L')$. We write
$\widehat{I}'_n$ for the closure of $I'^n$ in $\widehat{U}(\ka')$. The elements of
$1+\widehat{I}'_1$ are invertible.

Let $\mathcal{S}=\Sym\ka'$, with the grading by the weight attached to complements of the terms
of the lower central series of $\n'$, as in the proof of Proposition~\ref{prop:lift}, and write
$\mathcal{S}_i$ for its part of weight $i$. By~\eqref{v2:symD} the map $\sym$ sends
$\bigoplus_{i\geq n}\mathcal{S}_i$ onto $I'^n$. Therefore $\sym$ identifies $\widehat{U}(\ka')$
with $\prod_i\mathcal{S}_i$ and $\widehat{I}'_n$ with $\prod_{i\geq n}\mathcal{S}_i$. For
$n\geq0$ let $\pi_n$ be the projection of $U(\ka')$ onto the symmetric degree $n$, transported by
$\sym$. It preserves the weights, and a monomial of symmetric degree $n$ has weight at most $n$
times the nilpotency class of $\n'$. Hence $\pi_n$ vanishes on a power of $I'$, it extends by
continuity to a map $\widehat{U}(\ka')\to U(\ka')$, and it maps $\widehat{I}'_i$ into $I'^i$ for
all $i$. Every element $w$ of $\widehat{U}(\ka')$ is the sum of the convergent series
$\sum_n\pi_n(w)$, because its component of each weight is a polynomial. A derivation of the Lie
algebra $\ka'$ which preserves $\n'$ induces a continuous derivation of $\widehat{U}(\ka')$
which commutes with the $\pi_n$, because it commutes with the symmetrisation map and preserves
the symmetric degree. This applies to $\ad v$ for $v\in\ka'$.

\emph{Step 2: conjugation.} Let $D_t$ and $D'_t$ be the derivations of $U(\ka)$ and of $U(\ka')$
induced by $\ad x_t$ and $\ad x'_t$. The derivations $S_t$ and $\nu_t$ of $\g$ preserve $\ka$ and
$\n$. They induce commuting derivations of $U(\ka)$ which preserve the powers of $I$, the first
one is diagonalisable over an algebraic closure of $F$, the second one is locally nilpotent, and
$D_t=S_t+\nu_t$. The same holds for $D'_t=S'_t+\nu'_t$ on $U(\ka')$, and these derivations extend
by continuity to $\widehat{U}(\ka')$.

The joint weights of the $S_t$ on $U(\ka)$ and of the $S'_t$ on $U(\ka')$ are sums of joint
weights on $\g_{\bar{K}}$ and on $\h_{\bar{K}}$, hence $K$-linear maps
$\omega\colon\tq\to\bar{K}$. Since the $z_i$ are linearly independent over $\bar{K}$, such a map
is determined by the element $\omega(t_*)=\sum_iz_i\omega(t_i)$. Hence the eigenspaces of
$S_{t_*}$ and of $S'_{t_*}$ are the joint weight spaces of the $S_t$ and of the $S'_t$, and a
weight is determined by its value at $t_*$. Since $S'_{t_*}$ is diagonalisable on the quotients
$U(\ka')/I'^n$, each of them is the direct sum of the kernel and of the image of $S'_{t_*}$, and
so is their limit $\widehat{U}(\ka')$. Let $P$ be the projection onto the image. It preserves the
ideals $\widehat{I}'_n$ and commutes with every operator which commutes with $S'_{t_*}$. We say
that $w$ has \defn{weight zero} if $Pw=0$. Then $S'_tw=0$ for all $t$.

By Lemma~\ref{lem:lifts} we have $\phi D_t=(D'_t+\ad u_t)\phi$. For $a\in1+\widehat{I}'_1$ put
\[
    U_t(a)=a^{-1}D'_t(a)+a^{-1}u_ta\in\widehat{I}'_1 .
\]
A direct computation gives
\begin{equation}\label{v2:conj}
    \Ad(a)^{-1}\bigl(D'_t+\ad u_t\bigr)\Ad(a)=D'_t+\ad U_t(a),
\end{equation}
where $\Ad(a)$ is the conjugation $b\mapsto aba^{-1}$. If $w\in\widehat{I}'_n$ with $n\geq1$,
then
\begin{equation}\label{v2:step}
    U_t\bigl(a(1+w)\bigr)=(1+w)^{-1}U_t(a)(1+w)+(1+w)^{-1}D'_t(w)
    \equiv U_t(a)+D'_t(w)
\end{equation}
modulo $\widehat{I}'_{n+1}$. On $I'^n/I'^{n+1}$ the operator $D'_{t_*}$ is bijective on the image
of $S'_{t_*}$, because it differs from $S'_{t_*}$ by a commuting locally nilpotent operator.
Suppose that $PU_{t_*}(a)\in\widehat{I}'_n$, which holds for $a=1$ and $n=1$. Then there is
$w\in I'^n$ with $Pw=w$ and $D'_{t_*}(w)\equiv-PU_{t_*}(a)$ modulo $\widehat{I}'_{n+1}$,
and~\eqref{v2:step} gives $PU_{t_*}(a(1+w))\in\widehat{I}'_{n+1}$. Successive choices give a
convergent infinite product $a_0\in1+\widehat{I}'_1$. For each $n$ it is of the form $a(1+w)$
with $PU_{t_*}(a)\in\widehat{I}'_n$ and $w\in\widehat{I}'_n$, so that
$PU_{t_*}(a_0)\in\widehat{I}'_n$ by~\eqref{v2:step}. Hence $U_{t_*}(a_0)$ has weight zero.

Put $\phi_0=\Ad(a_0)^{-1}\phi$ and $U_t=U_t(a_0)$. The homomorphism
$\phi_0\colon U(\ka)\to\widehat{U}(\ka')$ induces isomorphisms $U(\ka)/I^n\to U(\ka')/I'^n$ for
all $n$, and by~\eqref{v2:conj}
\begin{equation}\label{v2:phi0}
    \phi_0D_t=(D'_t+\ad U_t)\phi_0 .
\end{equation}
Let $X=D'_{t_*}+\ad U_{t_*}$. On each quotient $U(\ka')/I'^n$ the operator $X$ commutes with
$S'_{t_*}$, since $D'_{t_*}$ does and $S'_{t_*}$ kills $U_{t_*}$. Moreover
$X-S'_{t_*}=\nu'_{t_*}+\ad U_{t_*}$ is locally nilpotent there. Indeed, it preserves the powers
of $I'$ and it induces the locally nilpotent operator $\nu'_{t_*}$ on their successive quotients,
because $U_{t_*}\in\widehat{I}'_1$. Hence $X$ is locally finite with semisimple part $S'_{t_*}$,
and it is bijective on the image of $S'_{t_*}$. By~\eqref{v2:phi0} it is also the transport by
$\phi_0$ of the operator $D_{t_*}$ of $U(\ka)/I^n$, whose semisimple part is $S_{t_*}$. By the
uniqueness of the Jordan decomposition we get $\phi_0S_{t_*}=S'_{t_*}\phi_0$. Thus $\phi_0$ maps
each eigenspace of $S_{t_*}$ into the eigenspace of $S'_{t_*}$ for the same eigenvalue, and by
the choice of $t_*$ it follows that $\phi_0S_t=S'_t\phi_0$ for all $t\in\tq$.

In $\widehat{U}(\h)$ we have $a_0^{-1}x'_ta_0=x'_t+a_0^{-1}D'_t(a_0)$, and therefore
$a_0^{-1}\Phi(x_t)a_0=x'_t+U_t$ by Lemma~\ref{lem:lifts}. Conjugating the relation
$[\Phi(x_t),\Phi(x_u)]=\Phi(C_{tu})$ by $a_0$ we obtain
\begin{equation}\label{eq:Cid}
    \phi_0(C_{tu})=C'_{tu}+D'_t(U_u)-D'_u(U_t)+[U_t,U_u] .
\end{equation}
We apply $P$ to this identity for $u=t_*$. The elements $C_{tt_*}$ and $C'_{tt_*}$ are killed by
$S_{t_*}$ and by $S'_{t_*}$, so that $P$ kills $C'_{tt_*}$ and $\phi_0(C_{tt_*})$. It also kills
$D'_t(U_{t_*})$, and it commutes with $D'_{t_*}$ and with $\ad U_{t_*}$. We obtain $X(PU_t)=0$,
and therefore $PU_t=0$. In other words, every $U_t$ has weight zero.

\emph{Step 3: extension to the hull.} The Lie algebra $L$ is the sum of the ideal $\ka$ and of
the complement $\dd\oplus Y_\bbb$. For $v\in\ka$, for $b,c\in\bbb$ and for
$\delta,\delta_1\in\dd$ we have
\[
    [y_b,v]=\nu_bv,
    \qquad
    [\delta,v]=\hat\delta v,
    \qquad
    [\delta,\delta_1]=[\delta,y_b]=0,
    \qquad
    [y_b,y_c]=C_{bc},
\]
where $\hat\delta$ is the derivation of $\ka$ which multiplies the weight space of weight
$\omega$ of the $S_t$ by $\delta(\omega|_\aaa)$. A linear map from $L$ to an associative algebra
is a homomorphism of Lie algebras if and only if its restriction to $\ka$ is one and it respects
these brackets. Consider the linear map $L\to\widehat{U}(L')$ which is $\phi_0$ on $\ka$ and maps
$y_b$ to $y'_b+U_b$ and $\delta$ to $\delta$. It respects the first bracket because
$\phi_0\nu_b=(\nu'_b+\ad U_b)\phi_0$, which is the difference between~\eqref{v2:phi0} and the
relation $\phi_0S_b=S'_b\phi_0$. It respects the second one because $\phi_0$ preserves the
weights, and $\hat\delta$ and $\hat\delta'$ multiply the elements of weight $\omega$ by the same
scalar. The brackets $[\delta,\delta_1]$ and $[\delta,y_b]$ are respected because $\dd$ is
abelian and commutes with $y'_b$, and $\hat\delta'U_b=0$ since $U_b$ has weight zero. For the
last one, \eqref{eq:Cid} gives $[y'_b+U_b,y'_c+U_c]=\phi_0(C_{bc})$, since
$D'_b(U_c)=\nu'_b(U_c)$ for the element $U_c$ of weight zero. We obtain a homomorphism of
algebras $\Psi_0\colon U(L)\to\widehat{U}(L')$ which extends $\phi_0$. It satisfies
$\Psi_0S_t=S'_t\Psi_0$ for all $t\in\tq$, where $S_t$ and $S'_t$ now denote the derivations of
$U(L)$ and of $\widehat{U}(L')$ induced by those of $L$ and $L'$. Indeed, this holds on $\ka$,
and $S_t$ and $S'_t$ kill the elements $y_b$ and $\delta$ and their images.

\emph{Step 4: truncation.} Put $\Psi_1=\Ad(a_0)\Psi_0$, a homomorphism which extends $\phi$. Let
$e$ run through a basis of $\dd\oplus Y_\bbb$, and let $e'$ be the corresponding element of
$\dd\oplus Y'_\bbb$. Let $\delta_e$ and $\delta'_e$ be the derivations of $U(\ka)$ and of
$\widehat{U}(\ka')$ induced by $\ad e$ and $\ad e'$, and let $c_{ef}=[e,f]\in\ka$ and
$c'_{ef}=[e',f']\in\ka'$. We have $\Psi_0(e)\in e'+\widehat{I}'_1$ and
$a_0e'a_0^{-1}=e'-\delta'_e(a_0)a_0^{-1}$, with $a_0\in1+\widehat{I}'_1$. Hence
$\Psi_1(e)=e'+w_e$ with $w_e\in\widehat{I}'_1$. The fact that $\Psi_1$ is a homomorphism which
extends $\phi$ means that
\begin{equation}\label{eq:rel}
\begin{aligned}
    {}[w_e,\phi(a)]&=\phi(\delta_ea)-\delta'_e\phi(a),\\
    \phi(c_{ef})-c'_{ef}-[w_e,w_f]&=\delta'_e(w_f)-\delta'_f(w_e),
\end{aligned}
\end{equation}
for all $a\in U(\ka)$ and all basis elements $e$ and $f$. Conversely, elements $w_e$ of
$U(\ka')$ which satisfy these two relations define a homomorphism $U(L)\to U(L')$ which extends
$\phi$ and maps $e$ to $e'+w_e$.

For $r\geq0$ let
\[
    w_e^{(r)}=\sum_{n\leq r}\pi_n(w_e)\in U(\ka')
    \qquad\text{and}\qquad
    \zeta_e=w_e-w_e^{(r)}=\sum_{n>r}\pi_n(w_e) .
\]
Since $\phi$ is surjective, the first relation in~\eqref{eq:rel} shows that $[w_e,v]$ lies in
$U(\ka')$ for every $v\in\ka'$. Applying $\pi_n$, which commutes with $\ad v$, we see that
$[\pi_n(w_e),v]=0$ for $n$ large. As $\ka'$ is finite-dimensional, there is an integer $r_0$ such
that for $r\geq r_0$ every $\zeta_e$ commutes with $\ka'$, hence with $\widehat{U}(\ka')$. Then
the elements $w_e^{(r)}$ satisfy the first relation, and the difference between the two sides of
the second relation for these elements is $\Delta_{ef}=\delta'_f(\zeta_e)-\delta'_e(\zeta_f)$.
For $r=r_0$ this is an element of $U(\ka')$, so that $\pi_n(\Delta_{ef})=0$ for $n$ larger than
some integer $r_1\geq r_0$. Since $\pi_n$ commutes with $\delta'_e$ and $\delta'_f$, this means
that $\delta'_f\pi_n(w_e)=\delta'_e\pi_n(w_f)$ for $n>r_1$. Consequently $\Delta_{ef}=0$ for
every $r\geq r_1$. Finally the component of $w_e$ in $\mathcal{S}_1$ is a polynomial, so that
$\pi_n(w_e)\in I'^2$ for $n$ large. We fix $r$ so large that the elements $w_e^{(r)}$ satisfy
both relations in~\eqref{eq:rel} and that every $\zeta_e$ lies in $\widehat{I}'_2$, and we let
$\Psi\colon U(L)\to U(L')$ be the homomorphism of algebras which extends $\phi$ and maps $e$ to
$e'+w_e^{(r)}$.

\emph{Step 5: the properties of $\Psi$.} Filter $U(L)$ by the number of letters from
$\dd\oplus Y_\bbb$ in the ordered monomials, for a basis of $L$ which consists of a basis of
$\ka$ followed by the elements $e$, and $U(L')$ similarly. Since $w_e^{(r)}\in U(\ka')$, the
homomorphism $\Psi$ preserves these filtrations, and its associated graded map is
$\phi\otimes\id$ on $U(\ka)\otimes\Sym(\dd\oplus Y_\bbb)$. Hence $\Psi$ is an isomorphism. As
$w_e\in\widehat{I}'_1$, the element $w_e^{(r)}$ lies in $I'$, and its augmentation is zero. As
$\phi$ is augmented, so is $\Psi$. The fourth property holds by construction. For the second
one we compare the two homomorphisms on generators. On $\ka$ both vanish, because
$U(q')\circ\kappa'$ is the augmentation of $U(\ka')$ and $\phi$ is augmented. On a basis element
$e$ we find $q'(e')$ and $q(e)$, which are equal.

For the first property, we have $\Psi(\n)\subseteq I'$ and $\Psi(e)\in e'+I'$. For $a\in\aaa$ we
have $y_a=x_a-j(a)$ in $L$, and Lemma~\ref{lem:lifts} gives
$\Psi(y_a)=\phi(x_a)-\Psi(j(a))\in x'_a-j(a)+I'=y'_a+I'$. Since $I'\subseteq N'_L$, it follows
that $\Psi(N_L)\subseteq N'_L$ and that $\Psi(\delta)-\delta\in N'_L$ for $\delta\in\dd$. Let
$\bar\Psi\colon U(\lL)\to U(\lL')$ be the homomorphism induced by $\Psi$ modulo $N_L$ and $N'_L$.
The algebra $U(\lL)$ is $U(\s\oplus\aaa)\otimes_{\Sym\aaa}\Sym\dd$, where $\Sym\aaa$ acts on
$\Sym\dd$ through $j$, and the fourth property, together with the congruence
$\Psi(\delta)\equiv\delta$, shows that $\bar\Psi=\bar\phi\otimes_{\Sym\aaa}\id$. Here
$\bar\phi\colon U(\s\oplus\aaa)\to U(\s'\oplus\aaa')$ is the isomorphism induced by $\phi$
modulo $I$ and $I'$, which restricts to $U(\iota)$ on $\Sym\aaa$ by Proposition~\ref{prop:N}.
Thus $\bar\Psi$ is an isomorphism, whence $\Psi(N_L)=N'_L$.

For the third property, let $p\colon\widehat{U}(L')\to U(L')/N_L'^2$ be the natural homomorphism,
which exists because $U(L')\n'\subseteq N'_L$. It commutes with the derivations $S'_t$, it kills
$\widehat{I}'_2$, and it maps $\widehat{I}'_1$ into $N'_L/N_L'^2$. By the choice of $r$ the
homomorphisms $p\Psi$ and $p\Psi_1$ agree on $\ka$ and on the elements $e$, so that they are
equal. In particular $p\Psi_1$ maps $N_L$ into $N'_L/N_L'^2$. The product of two elements of
$N'_L/N_L'^2$ is zero, so that the conjugation by $p(a_0)$ is trivial on this space. Hence
$p\Psi_0=p\Psi_1=p\Psi$ on $N_L$. Since $\Psi_0S_t=S'_t\Psi_0$, the map induced by $\Psi$ on
$N_L/N_L^2$ intertwines $S_t$ and $S'_t$ for all $t\in\tq$. As we saw in
Section~\ref{sec:repl}, this means that it commutes with $\Tor$.

\emph{Step 6: specialisation.} We return to the Lie algebras over $K$, and we write $\Psi_F$ for
the isomorphism over $F$ of Steps~4 and~5. Let $h\in K[z_1,\dots,z_m]$ be a nonzero common
denominator of the coefficients of the elements $\Psi_F(x)$ and $\Psi_F^{-1}(x')$ in the bases
of ordered monomials, where $x$ and $x'$ run through bases of $L$ and of $L'$ over $K$, and put
$R=K[z_1,\dots,z_m,h^{-1}]$. Then $\Psi_F$ and $\Psi_F^{-1}$ restrict to homomorphisms of
$R$-algebras $\Psi_R$ and $\Psi_R^{-1}$ between $U(L)\otimes_KR$ and $U(L')\otimes_KR$, which are
inverse to each other. Since $K$ is infinite, there is a point $c\in K^m$ with $h(c)\neq0$. Let
$\Psi\colon U(L)\to U(L')$ be the base change of $\Psi_R$ along the homomorphism $R\to K$ which
maps $z$ to $c$. It is an isomorphism of $K$-algebras, whose inverse is the base change of
$\Psi_R^{-1}$.

Each property of $\Psi_F$ is expressed by equalities between $F$-linear maps which are composed
of $\Psi_F$, of $\Psi_F^{-1}$ and of maps defined over $K$. The augmentation and the second and
fourth properties are of this form. Let $p_L$, $p_{L'}$ and $p_2$ be the projections of
$U(L)$, of $U(L')$ and of $U(L')$ onto their quotients by $N_L$, by $N'_L$ and by $N_L'^2$. The
first property says that $p_{L'}\Psi_F$ vanishes on $N_L$ and maps each $\delta\in\dd$ to
$\delta$, and that $p_L\Psi_F^{-1}$ vanishes on $N'_L$. Given the first property, the third one
says that $p_2\Psi_FS_t=S'_tp_2\Psi_F$ on $N_L$ for $t$ in a basis of $\tq$ over $K$, by the
remark of Section~\ref{sec:repl} used in Step~5, which holds over every extension of $K$. For
every vector space $W$ over $K$ the map $W\otimes_KR\to W\otimes_KF$ is injective. Hence these
equalities hold for the $R$-linear maps obtained from $\Psi_R$ and $\Psi_R^{-1}$, and therefore for
their base changes, which are the corresponding maps obtained from $\Psi$ and $\Psi^{-1}$. Thus
$\Psi$ is augmented and has the four properties.
\end{proof}

\subsection{The map induced on the first layer}\label{ssec:locnil}
By Lemma~\ref{lem:PBW}, applied to the nilpotent ideal $\uu$ of $L$, the quotient $N_L/N_L^2$ is
the bimodule $V_L\otimes U(\lL)$, and similarly for $L'$. By PBW the map $w\otimes a\mapsto wa$
identifies $V'_L\otimes U(\lL')$ with a subspace of the enveloping algebra $U(\lL'\ltimes V'_L)$
of the semidirect product in which $V'_L$ is an abelian ideal.

\begin{corollary}\label{cor:locnil}
Let $\Psi\colon U(L)\to U(L')$ be an isomorphism of algebras, over an extension field of $K$, such
that $\Psi(N_L)=N'_L$, for instance the isomorphism of Theorem~\ref{thm:transport}. Let
$\bar\Psi\colon U(\lL)\to U(\lL')$ be the isomorphism induced by $\Psi$ modulo $N_L$ and $N'_L$,
and let
\[
    b\colon V_L\otimes U(\lL)\to V'_L\otimes U(\lL')
\]
be the bijection induced by $\Psi$ on $N_L/N_L^2$.
\begin{enumerate}
\item The map $b$ is twisted by $\bar\Psi$, that is,
$b(x\cdot m\cdot a)=\bar\Psi(x)\cdot b(m)\cdot\bar\Psi(a)$ for all $x,a\in U(\lL)$ and all
$m\in V_L\otimes U(\lL)$.
\item For $v\in V_L$ put $b(v)=b(v\otimes1)$ and regard it as an element of
$U(\lL'\ltimes V'_L)$. Then $\ad b(v)$ is locally nilpotent on $U(\lL'\ltimes V'_L)$.
\end{enumerate}
The same statements hold for $\Psi^{-1}$, which induces $b^{-1}$, with the roles of $L$ and $L'$
exchanged.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:PBW} the graded algebra $\gr_{N_L}U(L)$ is $U(\lL\ltimes\gr\uu)$, where
$\gr\uu=\bigoplus_{i\geq1}\gamma_i\uu/\gamma_{i+1}\uu$ and the Lie algebra $\lL\ltimes\gr\uu$ is
graded, with $\lL$ in degree zero and $V_L=\gamma_1\uu/\gamma_2\uu$ in degree one. Its components
of degree zero and one are $U(\lL)$ and the bimodule $N_L/N_L^2=V_L\otimes U(\lL)$. The same
holds for $L'$. Since $\Psi(N_L^i)=N_L'^i$ for all $i$, the isomorphism $\Psi$ induces an
isomorphism of graded algebras
\[
    \gr\Psi\colon U(\lL\ltimes\gr\uu)\to U(\lL'\ltimes\gr\uu'),
\]
which is $\bar\Psi$ in degree zero and $b$ in degree one. The first assertion expresses that
$\gr\Psi$ is multiplicative on the products of three elements of degrees zero, one and zero.

Let $v\in V_L$. The derivation $\ad v$ of the graded Lie algebra $\lL\ltimes\gr\uu$ raises the
degree by one, and the degrees are bounded because $\uu$ is nilpotent. Hence $\ad v$ is nilpotent
on $\lL\ltimes\gr\uu$ and locally nilpotent on $U(\lL\ltimes\gr\uu)$, as recalled in
Subsection~\ref{ssec:conventions}. Its transport $\ad b(v)$ by $\gr\Psi$ is locally nilpotent on
$U(\lL'\ltimes\gr\uu')$. The components of degree at least two of $\gr\uu'$ form an ideal of the
Lie algebra $\lL'\ltimes\gr\uu'$, with quotient $\lL'\ltimes V'_L$. The induced homomorphism
$U(\lL'\ltimes\gr\uu')\to U(\lL'\ltimes V'_L)$ is surjective, and it is the identity on the
components of degree one, which are both equal to $V'_L\otimes U(\lL')$. If $\rho$ is a
surjective homomorphism of algebras and $\ad c$ is locally nilpotent, then so is $\ad\rho(c)$.
This proves the second assertion. The last sentence of the statement holds because $\Psi^{-1}$
is an isomorphism with $\Psi^{-1}(N'_L)=N_L$.
\end{proof}

\section{Coadjoint geometry in characteristic zero}\label{sec:geom}

We find a torus $T$ in a generic coadjoint stabiliser of the hull $L$. We attach to it a polynomial
chart of $L^*$ through the slice $W=(L^*)^T$ and a finite-dimensional space of derivations of
$U(L)$. Sections~\ref{sec:modp} to~\ref{sec:lin} use Theorem~\ref{thm:slice}, the
chart~\eqref{eq:chart} with Corollary~\ref{cor:chart}, and the spaces $\mathcal D_c$ and
$\widetilde{\mathcal D}$ of derivations defined at the end of the section.

Throughout the section $\Om$ is an algebraic closure of the ground field, and $L=\lL\ltimes\uu$,
with $\lL=\s\oplus\dd$, is the Lie algebra of Section~\ref{sec:repl} with scalars extended to
$\Om$. Lemma~\ref{lem:nosemi} holds over $\Om$, since its proof is carried out over an algebraic
closure of the ground field.

\subsection{The group and the Poisson structure}
Let $S$ be the simply connected semisimple algebraic group with
$\Lie S=\s$~\cite[Theorem~23.70]{Milne}. By the same theorem the representation of $\s$ on $\uu$ is
the differential of a representation of $S$. The functor from the representations of $S$ to the
representations of $\s$ is fully faithful~\cite[Theorem~22.53]{Milne}. Hence the bracket
$\uu\otimes\uu\to\uu$, which is $\s$-equivariant, is $S$-equivariant, and so is every element of
the torus $D$ of Section~\ref{sec:repl}, which acts on $\uu$ by automorphisms commuting with $\s$.
Thus $S\times D$ acts on $\uu$ by automorphisms of Lie algebras, and the differential of this
action is the action of $\lL$. Let $U$ be the unipotent group with Lie algebra $\uu$, that is, the
variety $\uu$ with the Baker--Campbell--Hausdorff product~\cite[Theorem~14.37]{Milne}. In this
section the letter $U$ without an argument denotes this group. Automorphisms of the Lie algebra
$\uu$ are automorphisms of $U$. Therefore $L$ is the Lie algebra of the connected algebraic group
$G=(S\times D)\ltimes U$, and the subgroup $G_{\rm red}=S\times D$ is reductive.

The group $G$ acts on $L$ by the adjoint action, on $L^*$ by the coadjoint action
$(g\cdot w)(x)=w(\Ad(g)^{-1}x)$, and on the algebra $\Bs_0=\Sym L=\Om[L^*]$ of polynomial functions
on $L^*$ by $(g\cdot f)(w)=f(g^{-1}\cdot w)$. We give $\Bs_0$ the Poisson bracket which extends the
Lie bracket of $L$, and we write $H_f=\{f,-\}$ for $f\in\Bs_0$. The action of $G$ on $\Bs_0$ extends
the adjoint action on $L$, and its differential lets $x\in L$ act as $H_x$, since both are
derivations which agree on $L$. As $G$ is connected, the invariants $\Bs_0^G$ are the elements $f$
with $H_xf=0$ for all $x\in L$, that is, the Poisson centre of $\Bs_0$. Moreover, a nonzero
$f\in\Bs_0$ such that $g\cdot f\in\Om f$ for all $g\in G$ is invariant. Indeed, $g\cdot f=\chi(g)f$
for a character $\chi$ of $G$, so that $H_xf=d\chi(x)f$ for $x\in L$, and
Lemma~\ref{lem:nosemi} gives $d\chi=0$.

A derivation $\delta$ of $\Bs_0$ is a \emph{Poisson derivation} if
$\delta\{f,g\}=\{\delta f,g\}+\{f,\delta g\}$ for all $f$ and $g$. The difference of the two sides
is a derivation in each argument, so that it suffices to test the condition on $L$, where it reads
\begin{equation}\label{eq:cocycle}
    \delta([x,y])=H_x\delta(y)-H_y\delta(x)\qquad(x,y\in L).
\end{equation}
Hence a linear map $L\to\Bs_0$ which satisfies~\eqref{eq:cocycle} extends to a unique Poisson
derivation of $\Bs_0$.

For a derivation $\delta$ of $\Bs_0$ and a point $w\in L^*$ we write $\delta(w)\in L^*$ for the
linear form $x\mapsto\delta(x)(w)$. In particular $H_x(w)$ is the linear form $y\mapsto w([x,y])$.
We put $\h_w=\{x\in L\mid w([x,L])=0\}$, the stabiliser of $w$ in $L$. The Lie algebra $\h$ of the
other sections does not occur in this section. The linear map $x\mapsto H_x(w)$ from $L$ to $L^*$ is
the map attached to the alternating form $(x,y)\mapsto w([x,y])$, and its kernel is $\h_w$. Hence
the vectors $H_x(w)$ with $x\in L$ span the annihilator of $\h_w$ in $L^*$.

\subsection{The slice}
For a torus $T\subseteq G_{\rm red}$ we write $\tq_0=\Lie T$ and $L_0=L^T$. The subalgebra $L_0$ is
the centraliser of $\tq_0$ in $L$, and $\tq_0$ is central in it. The space $W=(L^*)^T$ consists of
the linear forms which vanish on the weight spaces of $T$ in $L$ of nonzero weight, so that
restriction to $L_0$ identifies $W$ with $L_0^*$. We call $W$ the \defn{slice}. The
\emph{projection} of $L^*$ to $W$ is the restriction of linear forms to $L_0$. It is
$T$-equivariant.

\begin{theorem}\label{thm:slice}
There are a torus $T\subseteq G_{\rm red}$, with $\tq_0=\Lie T$, $L_0=L^T$ and $W=(L^*)^T$, and a
finite-dimensional space $\mathcal D$ of Poisson derivations of $\Bs_0$ which vanish on $\lL$, such
that the following hold for all $w$ in a dense open subset of $W$.
\begin{enumerate}
\item The stabiliser $\h_w$ is contained in $L_0$.
\item The vectors $H_x(w)$ with $x\in L_0$, together with the projections to $W$ of the vectors
$\delta(w)$ with $\delta\in\mathcal D$, span the annihilator of $\tq_0$ in $W$.
\end{enumerate}
\end{theorem}

The proof occupies the rest of this subsection. Let $\mathsf K=\Om(L^*)^G$ be the field of
invariant rational functions, and let $f/g\in\mathsf K$ be written in lowest terms in the factorial
ring $\Bs_0$. For $g_0\in G$ the fraction $(g_0\cdot f)/(g_0\cdot g)$ is equal to $f/g$ and is in
lowest terms, so that $g_0\cdot f\in\Om f$ and $g_0\cdot g\in\Om g$. Hence $f$ and $g$ are
invariants, and $\mathsf K=\Frac\Bs_0^G$. We write $\mathsf K\Bs_0$ for the subalgebra of
$\Om(L^*)$ generated by $\mathsf K$ and $\Bs_0$, we fix an algebraic closure $\bar{\mathsf K}$ of
$\mathsf K$, and we let $X=\Spec(\mathsf K\Bs_0\otimes_{\mathsf K}\bar{\mathsf K})$. It is a scheme
of finite type over $\bar{\mathsf K}$, on which the group $G_{\bar{\mathsf K}}$ acts.

\begin{lemma}\label{lem:genfibre}
The scheme $X$ is smooth and irreducible, and it is a single orbit of $G_{\bar{\mathsf K}}$.
\end{lemma}

\begin{proof}
The algebra $\mathsf K\Bs_0$ is a localisation of a polynomial ring, hence regular, and it is of
finite type over the field $\mathsf K$ of characteristic zero. Therefore it is smooth over
$\mathsf K$, and $X$ is smooth. Let $h\in\Frac\Bs_0$ be algebraic over $\mathsf K$. Its translates
by the elements of $G$ are roots of its minimal polynomial over $\mathsf K$. Hence the stabiliser
of $h$ is a closed subgroup of finite index in the connected group $G$, and $h\in\mathsf K$. Thus
$\mathsf K$ is algebraically closed in $\Frac\Bs_0$. It follows that
$\Frac\Bs_0\otimes_{\mathsf K}\bar{\mathsf K}$ is a field, and its subring $\bar{\mathsf K}[X]$ is a
domain.

By Rosenlicht's theorem~\cite[Theorem~2]{Rosenlicht}, in the form of~\cite[Theorem~1.1]{BGR},
there are a dense open $G$-stable subset $X_0\subseteq L^*$ and a $G$-invariant morphism
$\phi\colon X_0\to Z$ to a variety $Z$ with $\Om(Z)=\mathsf K$ such that, for every field
$K'\supseteq\Om$ and every $K'$-point $x$ of $X_0$, the orbit $G\cdot x$ is the fibre
$\phi^{-1}(\phi(x))$. A point $P$ of the scheme $X_0$, that is, a prime ideal of $\Bs_0$, is mapped
by $\phi$ to the generic point of $Z$ if and only if it contains no nonzero invariant. Indeed, if
$\phi(P)$ is the generic point, then $\mathsf K$ is contained in the local ring of $L^*$ at $P$,
so that the nonzero invariants are invertible in this ring and do not belong to $P$. Otherwise
some nonzero $h\in\mathsf K$ is regular at $P$ and vanishes there. If $h=f/g$ in lowest terms,
then $f$ and $g$ are invariants, $g\notin P$ because $\Bs_0$ is factorial, and $f\in P$.
Hence the generic fibre of $\phi$ is the open subscheme $X_0\cap\Spec\mathsf K\Bs_0$ of
$\Spec\mathsf K\Bs_0$. It contains the generic point of $L^*$. Its base change $\mathcal O$ to
$\bar{\mathsf K}$ is therefore a dense open subscheme of $X$, and its $\bar{\mathsf K}$-points are
the $\bar{\mathsf K}$-points of $X_0$ which $\phi$ sends to the point of $Z$ given by the inclusion
$\mathsf K\subseteq\bar{\mathsf K}$. By the theorem, applied with $K'=\bar{\mathsf K}$, the scheme
$\mathcal O$ is a single orbit.

The complement of $X_0$ in $L^*$ is closed and $G$-stable, and the connected group $G$ preserves
each of its irreducible components. A component of codimension one is the zero set of an
irreducible element $f$ of $\Bs_0$. Then $g\cdot f\in\Om f$ for all $g\in G$, so that $f$ is an
invariant, and the component contains no point of $\Spec\mathsf K\Bs_0$. Hence the complement of the
generic fibre of $\phi$ in $\Spec\mathsf K\Bs_0$ has codimension at least two. The complement of
$\mathcal O$ in $X$ is obtained from it by the base change to $\bar{\mathsf K}$, which preserves
dimensions, so that it has codimension at least two in $X$.

The invariants are Poisson central, so that the bracket of $\Bs_0$ is bilinear over $\Bs_0^G$ and
extends to $\bar{\mathsf K}[X]$. As $X$ is smooth, this bracket is given by a bivector $\varpi$ on
$X$. The differentials of the coordinates $x\in L$ span the cotangent space at each point of $X$,
so that the image of $\varpi$ at a point is spanned by the vectors $H_x$, which means that it is
the tangent space to the orbit of that point. Hence $\varpi$ is nondegenerate on $\mathcal O$, the
dimension $2d$ of $X$ is even, and $\varpi$ is degenerate at the points outside $\mathcal O$, whose
orbits have smaller dimension than $X$. Thus the section $\varpi^d$ of the line bundle of
polyvectors of top degree vanishes exactly on $X\setminus\mathcal O$. The zero locus of a nonzero
section of a line bundle on an integral noetherian scheme is empty or of pure codimension one.
Therefore $X=\mathcal O$.
\end{proof}

Fix $\lambda\in X(\bar{\mathsf K})$, which we also regard as a $\bar{\mathsf K}$-point of $L^*$, and
let $G_\lambda\subseteq G_{\bar{\mathsf K}}$ be its stabiliser. From now on the scalars are extended
to $\bar{\mathsf K}$ where necessary. Algebraic groups in characteristic zero are
smooth~\cite[Theorem~3.23]{Milne}. As $X$ is the orbit of $\lambda$, the Lie algebra
$\Lie G_\lambda=\h_\lambda$ has dimension $\dim L-\dim X$. Let $f_1,\dots,f_m$ be a transcendence
basis of $\mathsf K$ over $\Om$ contained in $\Bs_0^G$. Then $\dim X=\dim L-m$, so that
$\dim\h_\lambda=m$.

For $f\in\Bs_0^G$ the differential $df(\lambda)$ is an element of $L$, and
$\{x,f\}(\lambda)=\lambda([x,df(\lambda)])$ for $x\in L$. Since $\{x,f\}=0$ we obtain
$df(\lambda)\in\h_\lambda$. Moreover $f$ is invariant under $G_\lambda$, which fixes $\lambda$, so
that $df(\lambda)$ is fixed by $\Ad G_\lambda$. The differentials $df_1,\dots,df_m$ are linearly
independent at the generic point of $L^*$, because the $f_i$ are algebraically independent and the
characteristic is zero. The set of the points of $X$ where they are linearly dependent is closed and
$G$-stable, and it is defined by the vanishing of minors which are not all zero in
$\Bs_0\subseteq\bar{\mathsf K}[X]$. As $X$ is a single orbit, this set is empty. Therefore
$df_1(\lambda),\dots,df_m(\lambda)$ form a basis of $\h_\lambda$, and $G_\lambda$ acts trivially on
$\h_\lambda=\Lie G_\lambda$. In particular $\h_\lambda$ is abelian.

The centraliser of $G_\lambda$ in its identity component $G_\lambda^\circ$ has as Lie algebra the
space of fixed points of $G_\lambda$ in $\Lie G_\lambda^\circ$~\cite[Proposition~10.34]{Milne},
which is all of $\Lie G_\lambda^\circ$. Hence this centraliser is
$G_\lambda^\circ$~\cite[Proposition~10.15]{Milne}. In other words $G_\lambda^\circ$ is central in
$G_\lambda$. Being commutative, it is a product $G_\lambda^\circ=T_\lambda\times U_\lambda$ of a
torus $T_\lambda$ and a vector group $U_\lambda$~\cite[Corollary~16.15]{Milne}.

We fix a maximal torus $T_{\max}$ of $G_{\rm red}$, defined over $\Om$. It is a maximal torus of
$G$, because $G/U=G_{\rm red}$ and $U$ is unipotent. By the conjugacy of maximal
tori~\cite[Theorem~17.10]{Milne} some conjugate of $T_\lambda$ under $G(\bar{\mathsf K})$ lies in
$T_{\max}$. Replacing $\lambda$ by a translate replaces $G_\lambda$ by a conjugate. We may thus
assume, and we do assume from now on, that $T_\lambda\subseteq T_{\max}\subseteq G_{\rm red}$. In
particular $\Lie T_\lambda\subseteq\lL$.

\begin{lemma}\label{lem:additive}
The vectors $H_x(\lambda)$ with $x\in L$ and the vectors $\delta(\lambda)$, where $\delta$ runs
over the Poisson derivations of $\Bs_0$ which vanish on $\lL$, span the annihilator of
$\Lie T_\lambda$ in $L^*$.
\end{lemma}

\begin{proof}
The vectors $H_x(\lambda)$ span the annihilator of $\h_\lambda$, which contains $\Lie T_\lambda$,
and each $\delta(\lambda)$ vanishes on $\lL$, which contains $\Lie T_\lambda$. It remains to realise
every linear form $\varphi$ on $\h_\lambda$ which vanishes on $\Lie T_\lambda$ as the restriction to
$\h_\lambda$ of a linear combination of vectors $\delta(\lambda)$.

The form $\varphi$ is the differential of a homomorphism $c_0\colon G_\lambda^\circ\to\mathbb G_a$,
namely the projection of $G_\lambda^\circ=T_\lambda\times U_\lambda$ to the vector group
$U_\lambda$ followed by a linear form. Let $n=[G_\lambda:G_\lambda^\circ]$ and let
$\mathrm{tr}\colon G_\lambda\to G_\lambda^\circ$ be the transfer, which takes its values in
$G_\lambda^\circ$ because this group is commutative. It is a homomorphism of algebraic groups, and
on the central subgroup $G_\lambda^\circ$ it is the map $h\mapsto h^n$. Hence
$c=n^{-1}\,c_0\circ\mathrm{tr}\colon G_\lambda\to\mathbb G_a$ is a homomorphism which extends $c_0$.

The orbit map $G_{\bar{\mathsf K}}\to X$, $a\mapsto a\cdot\lambda$, is surjective by
Lemma~\ref{lem:genfibre}. It is flat over a dense open subset of $X$ by generic
flatness~\cite[Th\'eor\`eme~6.9.1]{EGAIV2}, hence everywhere by homogeneity. Thus
$\bar{\mathsf K}[X]\to\bar{\mathsf K}[G]$ is faithfully flat, and its Amitsur complex
\[
    0\to\bar{\mathsf K}[X]\to\bar{\mathsf K}[G]\to\bar{\mathsf K}[G\times_XG]
    \to\bar{\mathsf K}[G\times_XG\times_XG]
\]
is exact, since it acquires a contracting homotopy after the faithfully flat base change to
$\bar{\mathsf K}[G]$. A point of $G\times_XG$ is a pair $(a,b)$ with $a^{-1}b\in G_\lambda$, and the
function $(a,b)\mapsto c(a^{-1}b)$ is a cocycle of this complex because $c$ is a homomorphism.
Hence it is a coboundary, which means that there is a function $f\in\bar{\mathsf K}[G]$ with
\begin{equation}\label{v2:torsor}
    f(ah)=f(a)+c(h)\qquad(a\in G,\ h\in G_\lambda).
\end{equation}
The reductive group $G_{\rm red}$ is linearly reductive~\cite[Corollary~22.43]{Milne}, so that its
representation on $\bar{\mathsf K}[G]$ by left translations is a direct sum of simple
representations. The projection onto the invariants along the sum of the nontrivial simple summands
commutes with the right translations and fixes the constants. Applying it to $f$
keeps~\eqref{v2:torsor}. We may thus assume that $f$ is invariant under left translations by
$G_{\rm red}$.

For $x\in L$ let $x\cdot f$ be the derivative of $f$ along $x$ for the action of $G$ on
$\bar{\mathsf K}[G]$ by left translations. By~\eqref{v2:torsor} it is invariant under right
translations by $G_\lambda$, so that it descends to a function $\delta(x)$ on $X$, with
$\delta(x)(a\cdot\lambda)=(x\cdot f)(a)$. The map $\delta$ is linear, and it vanishes on $\lL$
because $f$ is left invariant under $G_{\rm red}$. The orbit map intertwines the left translations
with the action of $G$ on $X$, whose differential lets $x$ act on functions as $H_x$. Since
$[x,y]\cdot f=x\cdot(y\cdot f)-y\cdot(x\cdot f)$, the map $\delta$ satisfies~\eqref{eq:cocycle}.
The value $\delta(x)(\lambda)=(x\cdot f)(1)$ is the opposite of the differential of $f$ at the
identity, applied to $x$, and the restriction of $f$ to $G_\lambda$ is the function $f(1)+c$, whose
differential at the identity is $\varphi$. Hence $\delta(x)(\lambda)=-\varphi(x)$ for
$x\in\h_\lambda$.

It remains to replace $\delta$ by polynomial derivations. The linear maps
$L\to\bar{\mathsf K}[X]=\mathsf K\Bs_0\otimes_{\mathsf K}\bar{\mathsf K}$ which vanish on $\lL$ and
satisfy~\eqref{eq:cocycle} are the solutions of a system of linear equations with coefficients in
$\mathsf K$, because the derivations $H_x$ are $\mathsf K$-linear. Hence $\delta$ is a linear
combination, with coefficients in $\bar{\mathsf K}$, of solutions $\eta_j$ with values in
$\mathsf K\Bs_0$. For each $j$ there is a nonzero invariant $h_j\in\Bs_0^G$ such that $h_j\eta_j$
takes its values in $\Bs_0$. As $h_j$ is Poisson central, $h_j\eta_j$ still
satisfies~\eqref{eq:cocycle}, so that it extends to a Poisson derivation of $\Bs_0$ which vanishes
on $\lL$. The function $h_j$ is a nonzero constant on $X$. Therefore $\delta(\lambda)$, whose
restriction to $\h_\lambda$ is $-\varphi$, is a linear combination of the vectors
$(h_j\eta_j)(\lambda)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:slice}]
Subtori of a split torus correspond to quotients of its character group. Hence
$T_\lambda=T_{\bar{\mathsf K}}$ for a torus $T\subseteq T_{\max}$ over $\Om$, and
$\Lie T_\lambda=\tq_0\otimes\bar{\mathsf K}$. The point $\lambda$ is fixed by $T_\lambda$, so that
$\lambda\in W(\bar{\mathsf K})$. Since $\h_\lambda$ is abelian and contains $\Lie T_\lambda$, it
centralises $\tq_0$, which gives $\h_\lambda\subseteq L_0$. This is~(1) at the point $\lambda$.

If $x\in L$ is a weight vector of $T$ of weight $\beta$, then $H_x(\lambda)$ is a weight vector of
weight $\beta$ in $L^*$, because $\lambda$ is fixed by $T$. Its projection to $W$ is therefore zero
unless $\beta=0$, and $H_x(\lambda)\in W$ for $x\in L_0$. The projection maps the annihilator of
$\tq_0$ in $L^*$ onto the annihilator of $\tq_0$ in $W$. By Lemma~\ref{lem:additive} there is
therefore a finite-dimensional space $\mathcal D$ of Poisson derivations of $\Bs_0$ which vanish on
$\lL$ such that the vectors $H_x(\lambda)$ with $x\in L_0$ and the projections of the vectors
$\delta(\lambda)$ with $\delta\in\mathcal D$ span the annihilator of $\tq_0$ in $W$. This is~(2) at
the point $\lambda$.

Now let $w$ be an arbitrary point of $W$. The alternating form $(x,y)\mapsto w([x,y])$ is invariant
under $T$, so that $L_0$ is orthogonal to the sum $L_{\ne0}$ of the weight spaces of nonzero weight,
and $\h_w$ is the sum of its intersections with $L_0$ and with $L_{\ne0}$. Hence $\h_w\subseteq L_0$
if and only if the restriction of the form to $L_{\ne0}$ is nondegenerate, that is, if and only if a
certain determinant, which is a polynomial function of $w$ with coefficients in $\Om$, does not
vanish. This polynomial is not zero at $\lambda$, and~(1) holds on a dense open subset of $W$. In
the same way, the vectors $H_x(w)$ with $x$ in a basis of $L_0$ and the projections of the vectors
$\delta(w)$ with $\delta$ in a basis of $\mathcal D$ depend polynomially on $w$. They annihilate
$\tq_0$ for every $w\in W$, because $\tq_0$ is central in $L_0$ and contained in $\lL$. They span
the annihilator of $\tq_0$ in $W$ if and only if some minor of maximal size of the matrix of their
coordinates does not vanish. One of these minors is not zero at $\lambda$, and~(2) holds on a dense
open subset of $W$.
\end{proof}

\subsection{The chart}
We fix $T$ and $\mathcal D$ as in Theorem~\ref{thm:slice}, and a cocharacter of $T$ which is
nonzero on all nonzero weights of $T$ on $L$. It defines a grading $L=L_-\oplus L_0\oplus L_+$ of
the Lie algebra $L$, where $L_-$ and $L_+$ are the sums of the components of negative and of
positive degree, and where the component of degree zero is $L_0=L^T$. The maximal torus $T_{\max}$,
which contains $T$, preserves $L_-$, $L_+$, $\lL$ and $\uu$. We choose a basis $e_1,\dots,e_r$ of
$L_-\oplus L_+$ which consists of weight vectors of $T_{\max}$, each of them lying in $\lL$ or in
$\uu$. The weight vectors of $T_{\max}$ in $\lL$ on which $T$ acts by a nonzero weight are root
vectors of $\s$, so that each $e_i$ is a root vector of $\s$ or an element of $\uu$. Each $\ad e_i$
shifts the degree by a nonzero integer, so that it is nilpotent, and $\exp(a_i\ad e_i)$ is an
automorphism of $L$ which depends polynomially on the parameter $a_i$. The \defn{chart} is the
morphism
\begin{equation}\label{eq:chart}
    \Gamma\colon\mathbb A^r\times W\to L^*,\qquad(a,w)\mapsto g(a)\cdot w,\qquad
    g(a)=\prod_{i=1}^r\exp(a_i\ad e_i),
\end{equation}
where an automorphism $g$ of $L$ acts on $L^*$ by $(g\cdot w)(x)=w(g^{-1}x)$.

\begin{corollary}\label{cor:chart}
The chart $\Gamma$ is \'etale at $(0,w)$ for general $w\in W$. In particular it is dominant, and
$\Om(\mathbb A^r\times W)$ is a finite extension of $\Om(L^*)$.
\end{corollary}

\begin{proof}
The differential of $\Gamma$ at $(0,w)$ is the map
$(\dot a,\dot w)\mapsto\sum_i\dot a_i\,e_i\cdot w+\dot w$, where $x\cdot w$ denotes the linear form
$y\mapsto-w([x,y])$. Its target splits as $W\oplus(L_-\oplus L_+)^*$. For $x\in L_-\oplus L_+$ the
form $x\cdot w$ vanishes on $L_0$, because $w$ is fixed by $T$, so that $x\mapsto x\cdot w$ maps
$L_-\oplus L_+$ into the second summand. The kernel of this map is $\h_w\cap(L_-\oplus L_+)$, which
is zero for general $w$ by Theorem~\ref{thm:slice}(1). As $L_-\oplus L_+$ and its dual have the same
dimension, the differential is bijective. The source and the target of $\Gamma$ are smooth of the
same dimension, hence $\Gamma$ is \'etale at $(0,w)$. The remaining assertions follow.
\end{proof}

\subsection{Derivations of the enveloping algebra}
We fix an integer $c$ such that $\deg\delta(x)\le c$ for all $\delta\in\mathcal D$ and all
$x\in L$, and we let $\mathcal D_c$ be the space of the Poisson derivations $\delta$ of $\Bs_0$
which vanish on $\lL$ and satisfy $\deg\delta(x)\le c$ for all $x\in L$. It is finite-dimensional,
it contains $\mathcal D$, and it is defined over the ground field, because the conditions which
define it are linear equations with coefficients there. The torus $T$ acts on $L$ by automorphisms
which preserve $\lL$, hence on $\Bs_0$ by Poisson automorphisms which preserve the degree, and
conjugation by its elements preserves $\mathcal D_c$.

Let $\delta\in\mathcal D_c$. The symmetrisation map commutes with the adjoint action of $L$, which
is given by the derivations $H_x$ on $\Sym L$. Applying it to~\eqref{eq:cocycle} gives
\[
    \sym\delta([x,y])=[x,\sym\delta(y)]-[y,\sym\delta(x)]\qquad(x,y\in L),
\]
which is the condition for the linear map $x\mapsto\sym\delta(x)$ to extend to a derivation
$\partial_\delta$ of $U(L)$. Thus $\partial_\delta(x)=\sym\delta(x)$ for $x\in L$, and
$\partial_\delta$ vanishes on $\lL$. Let $\widetilde{\mathcal D}$ be the space of derivations of
$U(L)$ spanned by the $\partial_\delta$ with $\delta\in\mathcal D_c$ and by the inner derivations
$\ad\sym f$ with $f\in\Bs_0$ of degree at most $c+1$. It is finite-dimensional and stable under
conjugation by $T$. For $e\in L$ we have $[\ad e,\partial_\delta]=-\ad\sym\delta(e)$ and
$[\ad e,\ad\sym f]=\ad\sym\{e,f\}$. Indeed, the first commutator is a derivation of $U(L)$ which
sends $x\in L$ to $[e,\partial_\delta x]-\partial_\delta[e,x]=-[\partial_\delta e,x]$, and the
second identity is the equivariance of the symmetrisation. Hence the operator $\ad(\ad e_i)$, which
sends a derivation
$\partial$ to $[\ad e_i,\partial]$, preserves $\widetilde{\mathcal D}$. It is nilpotent on
$\widetilde{\mathcal D}$, because it shifts the weights of $T$ by the nonzero weight of $e_i$.

\section{Reduction modulo \texorpdfstring{$p$}{p}}\label{sec:modp}

We pass to characteristic $p$ and introduce the $p$-centre, the Poisson bracket of the centre, and
the ring $\Bs$ of the central elements killed by the derivations of Section~\ref{sec:geom}. The
reductions defined in Subsection~\ref{ssec:reductions} are used up to Section~\ref{sec:walls}. The
following sections also use the identities~\eqref{eq:KR} and~\eqref{eq:freeze} and
Lemmas~\ref{lem:freeze},~\ref{lem:mod}, \ref{lem:nilfibre} and~\ref{lem:projection}.

\subsection{Reductions}\label{ssec:reductions}\label{sec:spread}
From now on the ground field is denoted by $k$, and no longer by $K$. It is a field of
characteristic zero over which the Lie algebras $L$ and $L'$ of Section~\ref{sec:repl}, with their
decompositions and their markings, and an augmented isomorphism $\Psi\colon U(L)\to U(L')$ with the
properties of Theorem~\ref{thm:transport} are defined. Section~\ref{sec:geom} is applied to $L$ and
to $L'$ with $\Om$ an algebraic closure of $k$.

We fix a finite extension $k_1\subseteq\Om$ of $k$ over which the finitely many auxiliary objects
of Sections~\ref{sec:repl} to~\ref{sec:geom} for $L$ and for $L'$ are defined and split: Chevalley
bases of $\s$ and of $\s'$, bases of cocharacters of the torus $D$, bases of weight vectors for the
tori which occur, the tori $T$ and $T'$ of Theorem~\ref{thm:slice}, the charts~\eqref{eq:chart},
bases of the spaces $\mathcal D_c$, and the minors which express the spanning conditions of
Theorem~\ref{thm:slice} and Corollary~\ref{cor:chart}. We also fix bases of $L$ and of $L'$ over $k$
adapted to the decompositions $L=\s\oplus\dd\oplus\uu$ and to the lower central series of $\uu$.

We choose a subring $R_k$ of $k$ which is a finitely generated $\Z$-algebra, and a primitive
element $\theta_0$ of $k_1$ over $k$ whose minimal polynomial over $k$ has its coefficients in
$R_k$, and we put $R_0=R_k[\theta_0]$. It is a free $R_k$-module with basis
$1,\theta_0,\dots,\theta_0^{n_1-1}$, where $n_1=[k_1:k]$. We take $R_k$ so large that it contains
the structure constants of $L$ and of $L'$ and the coefficients, in the bases of ordered monomials,
of the images of the basis elements under $\Psi$ and under $\Psi^{-1}$, and $R_0$ so large that it
contains the coordinates of the auxiliary objects and the finitely many elements of $k_1$ which
occur in the identities that we use. Then the $R_k$-span $L_{R_k}$ of the chosen basis of $L$ is a
Lie algebra over $R_k$, the isomorphism $\Psi$ restricts to an isomorphism of $R_k$-algebras
between $U(L_{R_k})$ and $U(L'_{R_k})$, and the auxiliary objects are defined over $R_0$. In
addition we prescribe a finite set of nonzero elements of $R_0$, such as the determinants of the
changes of bases and the minors above. We call $k_1$, $R_k$, $R_0$ and the set of prescribed
elements the \emph{finite data}.

A \defn{reduction} of these data is a ring homomorphism $R_0\to\OO$ into a discrete valuation ring
$\OO$ whose maximal ideal is generated by a prime number $p$, such that the prescribed elements
have nonzero images in the residue field of $\OO$, together with an algebraic closure $\Om_p$ of
this residue field. Given a reduction, we form the Lie algebra $L_\OO=L_{R_k}\otimes_{R_k}\OO$, the
isomorphism of $\OO$-algebras between $U(L_\OO)$ and $U(L'_\OO)$ induced by $\Psi$, and their base
changes to the residue field and to $\Om_p$. From Subsection~\ref{ssec:restricted} on, the letters
$L$, $L'$, $\Psi$ and the names of the auxiliary objects denote the objects obtained over $\Om_p$,
unless a ring of scalars is indicated.

The homomorphism $R_0\to\OO$ need not be injective. This is harmless, because every statement from
characteristic zero that we use is a finite list of polynomial identities between elements of
$R_0$ and of conditions that certain elements of $R_0$ are not zero. The identities are preserved
by every ring homomorphism, and the conditions are preserved once the elements in question are
among the prescribed ones. A statement holds \emph{for $p$ large} if, after enlarging the finite
data, it holds for all reductions of the enlarged data such that $p$ is larger than a suitable
bound. A reduction of the enlarged data restricts to a reduction of the original data. All
statements of Sections~\ref{sec:modp} to~\ref{sec:lin} are meant for $p$ large. The same
definitions and the same convention apply to any finite collection of objects defined over $k$ or
over a finite extension of $k$, which one includes in the finite data.

Reductions exist for all but finitely many $p$. Indeed, let $h$ be the product of the prescribed
elements. The ring $(R_0\otimes\Q)[1/h]$ is a nonzero finitely generated $\Q$-algebra, and by the
Nullstellensatz its residue field $\mathbb E$ at a maximal ideal is a number field. The image of
$R_0$ in $\mathbb E$ is finitely generated, so that it lies in $\OO_{\mathbb E}[1/N]$ for some
positive integer $N$, where $\OO_{\mathbb E}$ is the ring of integers of $\mathbb E$, and we may
choose $N$ such that the images of the prescribed elements are units of this ring. Let $p$ be a
prime number which does not divide $N$ and is unramified in $\mathbb E$, and let $\mathfrak p$ be a
prime of $\mathbb E$ above $p$. Then $\OO=\OO_{\mathbb E,\mathfrak p}$ is a discrete valuation ring
whose maximal ideal is generated by $p$, and the homomorphism $R_0\to\OO$, together with an
algebraic closure $\Om_p$ of the finite field $\OO_{\mathbb E}/\mathfrak p$, is a reduction. We
call it an \defn{arithmetic reduction}. Its residue field is $\Fp$ when $p$ splits completely in
$\mathbb E$, and by Chebotarev's density theorem infinitely many primes do. Hence arithmetic
reductions with residue field $\Fp$ exist for arbitrarily large $p$.

\subsection{Restricted structure and the Poisson bracket}\label{ssec:restricted}
We fix a reduction with $p$ large. The group $G$ of Section~\ref{sec:geom} is defined and split
over $k_1$, and we spread it out to a group scheme over $R_0$. Then $L=\Lie G_{\Om_p}$ is a
restricted Lie algebra, that is, it carries a $p$-map $x\mapsto x^{[p]}$ which satisfies the usual
axioms~\cite{Milne}. The $p$-map is compatible with homomorphisms of algebraic groups and with the
adjoint action of $G$. On the Lie algebra of the additive group it is zero, and on the Lie algebra
of the multiplicative group it fixes the canonical generator. For $p$ large the elements of $\uu$
and the root vectors of $\s$ are tangent to homomorphisms from the additive group to $G$, and the
differential of a cocharacter of $G$ is the image of the canonical generator. Hence the $p$-map
vanishes on $\uu$ and on root vectors, and it fixes the differentials of cocharacters. Elements
fixed by the $p$-map are called \emph{toral}.

For $x\in L$ put $\xi_x=x^p-x^{[p]}\in U(L)$. In an associative algebra of characteristic $p$ one
has $\ad(x^p)=(\ad x)^p$, and the axioms of the $p$-map give $\ad(x^{[p]})=(\ad x)^p$ on $L$. Hence
$\xi_x$ is central. By the Jacobson formulas~\cite[Proposition~10.38]{Milne} and the axioms of the
$p$-map, the map $x\mapsto\xi_x$ is additive and $p$-semilinear, which means that
$\xi_{cx}=c^p\xi_x$ for $c\in\Om_p$.

Let $x_1,\dots,x_n$ be a basis of $L$. The element $\xi_{x_i}$ has symbol $x_i^p$ in $\Sym L$. Hence
the products
\[
    \xi_{x_1}^{q_1}\cdots\xi_{x_n}^{q_n}\,x_1^{r_1}\cdots x_n^{r_n}
    \qquad(q_i\ge0,\ 0\le r_i<p)
\]
have as symbols the ordered monomials $x_1^{pq_1+r_1}\cdots x_n^{pq_n+r_n}$, each ordered monomial
exactly once, and by the Poincar\'e--Birkhoff--Witt theorem they form a basis of $U(L)$. Hence the
$\xi_{x_i}$ are algebraically independent. The subalgebra $P$ which they generate is the
\defn{$p$-centre} of $U(L)$. It contains $\xi_x$ for every $x\in L$, and $U(L)$ is a free
$P$-module with basis the restricted ordered monomials $x_1^{r_1}\cdots x_n^{r_n}$ with
$0\le r_i<p$. We write $Z$ for the centre of $U(L)$ and $F=\Frac P$.

The centre carries a Poisson bracket. Consider first the centre of the enveloping algebra over the
residue field of $\OO$. For two central elements $z$ and $w$ choose lifts $\tilde z$ and $\tilde w$
in $U(L_\OO)$ and put
\[
    \{z,w\}=p^{-1}[\tilde z,\tilde w]\bmod p.
\]
The commutator is divisible by $p$ because $z$ is central modulo $p$, and the quotient is well
defined because $U(L_\OO)$ is a free $\OO$-module. Changing $\tilde z$ by a multiple $pa$ changes
the quotient by $[a,\tilde w]$, which vanishes modulo $p$. For $y\in U(L_\OO)$ the Jacobi identity
gives
$[y,p^{-1}[\tilde z,\tilde w]]=[p^{-1}[y,\tilde z],\tilde w]+[\tilde z,p^{-1}[y,\tilde w]]$, and
both terms vanish modulo $p$. Hence $\{z,w\}$ is central. The bracket is a derivation in each
argument, and it satisfies the Jacobi identity because the commutator does. It is therefore a
Poisson bracket, which we extend bilinearly to $\Om_p$. Isomorphisms and derivations which are
defined over $\OO$ are compatible with commutators and with the division by $p$, so that they
induce Poisson isomorphisms and Poisson derivations of the centres.

The Kac--Radul identity~\cite[Lemma~1]{TikaradzeAuto}, applied to the group scheme $G$
over the finitely generated ring $R_0$, computes the brackets of the elements $\xi_x$ over
$R_0/pR_0$, where the bracket is defined by lifts to $U(L_{R_0})$. The homomorphism $R_0\to\OO$
maps such lifts to lifts in $U(L_\OO)$, and $\xi$ is additive and semilinear. Hence
\begin{equation}\label{eq:KR}
    \{\xi_x,\xi_y\}=-\xi_{[x,y]}\qquad(x,y\in L).
\end{equation}
Thus $P$ is a Poisson subalgebra of $Z$.

Finally we reduce the chart. For $p$ larger than the orders of nilpotency of the operators
$\ad e_i$ on $L$, the automorphisms $\exp(a_i\ad e_i)$ of $L[a_i]$ are truncated exponentials with
coefficients in $R_0$. They reduce modulo $p$, and their extensions to $U(L)[a]$, where
$a=(a_1,\dots,a_r)$, define the automorphisms $g(a)$ of~\eqref{eq:chart} in characteristic $p$.
Each $e_i$ is an element of $\uu$ or a root vector of $\s$, and $\exp(a_i\ad e_i)$ is the adjoint
action of the image of $a_i$ under the corresponding homomorphism from the additive group to $G$.
Hence the automorphisms $g(a)$ are compatible with the $p$-map, and $g(a)\,\xi_x=\xi_{g(a)x}$ for
$x\in L$, where $\xi$ is extended to $L[a]$ additively and semilinearly, that is,
$\xi_{cx}=c^p\xi_x$ for a polynomial $c$ in $a$.

\subsection{Central constants}
Let $(\partial_i)_i$ be the reductions of the derivations $\partial_\delta$ of
Section~\ref{sec:geom}, for $\delta$ in a basis of $\mathcal D_c$. They are defined for $p>c+1$,
when the symmetrisation maps in the degrees that occur are available. We put
\[
    \Bs=Z\cap\bigcap_i\ker\partial_i,\qquad M=\Frac\Bs.
\]
The algebra $\Bs$ only depends on the span of the $\partial_i$, hence not on the basis of
$\mathcal D_c$, since the determinant of a change of basis is among the prescribed elements. We
call the elements of $\Bs$ the \defn{central constants}. Similarly we define $\Bs'$ and $M'$ for
$L'$.

For every derivation $\partial$ of an associative algebra of characteristic $p$ and every element
$b$ of this algebra we have
\begin{equation}\label{eq:freeze}
    \partial(b^p)=\sum_{j=0}^{p-1}b^j\,\partial(b)\,b^{p-1-j}=(\ad b)^{p-1}\partial(b),
\end{equation}
where the second equality holds because the binomial coefficient $\binom{p-1}{j}$ is congruent to
$(-1)^j$ modulo $p$.

\begin{lemma}\label{lem:freeze}
The algebra $\Bs$ is a Poisson subalgebra of $Z$ which contains $P$, and it is finite over $P$.
The automorphisms $g(a)$ of~\eqref{eq:chart} and their inverses map $\Bs$ into $\Bs[a]$. For
$x\in\Lo$ the element $\Psi(\xi_x)$ lies in $\Bs'$, and symmetrically $\Psi^{-1}(\xi_{x'})$ lies in
$\Bs$ for $x'\in(L')^\circ$.
\end{lemma}

\begin{proof}
Let $b$ be an element of $U(L_{R_0})$ such that $\ad b$ is locally nilpotent in characteristic
zero, and let $\partial$ be one of the derivations $\partial_\delta$. Then $(\ad b)^j\partial(b)=0$
for some $j$, and this identity is preserved by reduction. Hence~\eqref{eq:freeze} gives
$\partial(b^p)=0$ in characteristic $p$ as soon as $p>j$.

We apply this to the elements $b=x$ of a basis of $\uu$. For these elements $\xi_x=x^p$, so that
$\partial_i(\xi_x)=0$ for all $i$. The derivations $\partial_i$ vanish on $\lL$, which is stable
under the $p$-map, so that they kill $\xi_x$ for $x\in\lL$. Since $\xi$ is additive and semilinear,
$\partial_i(\xi_x)=0$ for all $x\in L$, that is, $P\subseteq\Bs$. Derivations which are defined
over $\OO$ are Poisson derivations of $Z$. Hence the bracket of two elements of $\Bs$ is again
killed by the $\partial_i$, and $\Bs$ is a Poisson subalgebra. It is finite over $P$ because it is a
submodule of the finite module $U(L)$ over the noetherian ring $P$.

Next let $b=\Psi(x)$, where $x$ belongs to a basis of $\uu$ or is a root vector of $\s$. The
operator $\ad\Psi(x)$ is locally nilpotent in characteristic zero because $\ad x$ is and $\Psi$ is
an isomorphism. Hence the central element $\Psi(\xi_x)=\Psi(x)^p$ is killed by the derivations
which define $\Bs'$, so that it lies in $\Bs'$. For a coroot $h=[e,f]$, with root vectors $e$ and
$f$, the identity~\eqref{eq:KR} gives $\xi_h=-\{\xi_e,\xi_f\}$. As $\Psi$ is a Poisson isomorphism
of the centres and $\Bs'$ is a Poisson subalgebra, $\Psi(\xi_h)$ lies in $\Bs'$. The root vectors,
the coroots and a basis of $\uu$ span $\Lo$, and $x\mapsto\Psi(\xi_x)$ is additive and semilinear.
Therefore $\Psi(\xi_x)\in\Bs'$ for all $x\in\Lo$. The argument for $\Psi^{-1}$ is the same.

It remains to study the automorphisms $g(a)$. For one factor $g_i(a_i)=\exp(a_i\ad e_i)$ of $g(a)$
and for $\partial$ in the space $\widetilde{\mathcal D}$ of Section~\ref{sec:geom} we have, in
characteristic zero,
\[
    g_i(a_i)\,\partial\,g_i(a_i)^{-1}=\sum_{j\ge0}\frac{a_i^j}{j!}\,(\ad\ad e_i)^j\partial,
\]
where the sum is finite because $\ad(\ad e_i)$ is nilpotent on $\widetilde{\mathcal D}$. This is a
finite list of polynomial identities, so that it persists in characteristic $p$. It follows that
the conjugate of each $\partial_i$ by $g(a)$ or by $g(a)^{-1}$ is a combination, with polynomial
coefficients in $a$, of the derivations $\partial_j$ and of inner derivations. Inner derivations
kill $Z$. Hence for $z\in\Bs$ the central elements $g(a)z$ and $g(a)^{-1}z$ of $U(L)[a]$ are killed
by the $\partial_i$, and they belong to $\Bs[a]$.
\end{proof}

Let $N_L=U(L)\uu$ be the ideal generated by $\uu$, as in Section~\ref{sec:transport}, so that
$U(L)=U(\lL)\oplus N_L$ and $U(L)/N_L=U(\lL)$. The subalgebra $\lL$ is stable under the $p$-map,
and we write $P_\lL$ for the $p$-centre of $U(\lL)$, the subalgebra generated by the elements
$\xi_x$ with $x\in\lL$. The projection of $U(L)$ onto $U(\lL)$ is defined over $\OO$ and maps
central elements to central elements. Hence it respects the Poisson brackets of the centres.

\begin{lemma}\label{lem:mod}
The image of $Z$ in $U(\lL)=U(L)/N_L$ is $P_\lL$. The map $\bar\Psi\colon P_\lL\to P_{\lL'}$ induced
by $\Psi$ is a Poisson isomorphism which fixes the elements $\xi_\delta$ with $\delta\in\dd$ and
maps the ideal generated by the $\xi_x$ with $x\in\s$ onto the ideal generated by the $\xi_x$ with
$x\in\s'$.
\end{lemma}

\begin{proof}
The image of $Z$ contains $P_\lL$, because the elements $\xi_x$ with $x\in\lL$ are central in
$U(L)$. Conversely let $z\in Z$ and write $z=a+b$ with $a\in U(\lL)$ and $b\in N_L$. We show by
induction on the degree of $a$ that $a\in P_\lL$. For $v\in\uu$ we have $[a,v]=-[b,v]$. The element
$b$ is a sum of products $cu$ with $c\in U(L)$ and $u\in\uu$, and $[cu,v]=c[u,v]+[c,v]u$ lies in
$N_L^2$, because $u$, $v$ and $[c,v]$ belong to the ideal $N_L$. Hence $[a,v]\in N_L^2$. Suppose
that $a$ has degree $d>0$, and let $f\in\Sym^d\lL$ be its symbol. Let $(x_i)$ be a basis of $\lL$.
By Lemma~\ref{lem:PBW}(3), applied to the ideal $\uu$ of $L$, we have
$N_L/N_L^2=V_L\otimes U(\lL)$, and the class of $va$ is $v\otimes a$. By~\eqref{eq:diag} the class
of $[a,v]=av-va$ has degree at most $d-1$ in the second factor, and its component of degree $d-1$
is $\sum_i[x_i,v]\otimes\partial f/\partial x_i$, where $[x_i,v]$ stands for the class of this
bracket in $V_L$. This component vanishes for all $v$. By Lemma~\ref{lem:faithful}, which persists
for $p$ large, the operators induced by the $x_i$ on $V_L$ are linearly independent. Hence all
partial derivatives of $f$ vanish, and $f$ is a polynomial in the $x_i^p$. Subtracting from $z$
the same polynomial in the central elements $\xi_{x_i}$ lowers the degree of $a$, and the induction
applies.

By Theorem~\ref{thm:transport}(1) we have $\Psi(N_L)=N'_L$, so that $\Psi$ induces an isomorphism
between $U(\lL)$ and $U(\lL')$, which maps the image of $Z$ onto the image of $Z'$. This is the
isomorphism $\bar\Psi\colon P_\lL\to P_{\lL'}$. It is a Poisson isomorphism because it comes from an
isomorphism over $\OO$. By the same part of the theorem, $\bar\Psi(\delta)=\delta$ for
$\delta\in\dd$, and $\dd$ is stable under the $p$-map, so that
$\bar\Psi(\xi_\delta)=\xi_\delta$. Finally, by~\eqref{eq:KR} the ideal of $P_\lL$ generated by all
brackets $\{P_\lL,P_\lL\}$ is generated by the elements $\xi_{[x,y]}$ with $x,y\in\lL$. Since
$[\lL,\lL]=\s$ for $p$ large, this is the ideal generated by the $\xi_x$ with $x\in\s$, and a
Poisson isomorphism preserves it.
\end{proof}

By a \emph{point} $\zeta$ of $\Spec P$ we mean a homomorphism of $\Om_p$-algebras from $P$ to
$\Om_p$, and we write $f(\zeta)$ for the value of $f\in P$. The \defn{fibre} of $U(L)$ at $\zeta$ is
the algebra $U_\zeta=U(L)\otimes_P\Om_p$, of dimension $p^{\dim L}$, in which
$x^p=x^{[p]}+\xi_x(\zeta)$ for $x\in L$.

\begin{lemma}\label{lem:nilfibre}
Let $\zeta$ be a point of $\Spec P$ such that $\xi_v(\zeta)=0$ for all $v$ in an ideal
$\mathfrak i\subseteq\uu$ of $L$. Then $\mathfrak i$ generates a nilpotent ideal of the fibre
$U_\zeta$. In particular, if $\xi_v(\zeta)=0$ for all $v\in\uu$, every $z\in Z$ acts on every simple
$U_\zeta$-module by the value at $\zeta$ of its image in $P_\lL$.
\end{lemma}

\begin{proof}
For $v\in\mathfrak i$ we have $v^p=v^{[p]}+\xi_v(\zeta)=0$ in $U_\zeta$, because the $p$-map
vanishes on $\uu$. Hence the left multiplications by the elements of $\mathfrak i$ form a Lie
algebra of nilpotent operators on the finite-dimensional space $U_\zeta$. By Engel's
theorem~\cite[Chapter~II]{Jacobson} there is an integer $m$ such that every product of $m$ of these
operators is zero, so that every product of $m$ elements of $\mathfrak i$ vanishes in $U_\zeta$.
For $v\in\mathfrak i$ and $y\in L$ we have $vy=yv+[v,y]$ with $[v,y]\in\mathfrak i$. Hence
$\mathfrak iU_\zeta\subseteq U_\zeta\mathfrak i$, the left ideal $U_\zeta\mathfrak i$ is the
two-sided ideal generated by $\mathfrak i$, and its $m$th power is contained in the left ideal
generated by the products of $m$ elements of $\mathfrak i$, which is zero.

Suppose now that $\xi_v(\zeta)=0$ for all $v\in\uu$. The nilpotent ideal generated by $\uu$ acts by
zero on every simple $U_\zeta$-module, so that such a module is a module over the quotient of
$U(\lL)$ by the ideal generated by the image of the kernel of $\zeta$. The point $\zeta$ vanishes on
the kernel of the projection of $P$ onto $P_\lL$, which is generated by the $\xi_v$ with $v\in\uu$.
It therefore defines a point of $\Spec P_\lL$, and the image of $z\in Z$ in $P_\lL$, given by
Lemma~\ref{lem:mod}, acts on the module by its value at this point.
\end{proof}

\subsection{Projection to the slice}
The cocharacter of $T$ chosen in Section~\ref{sec:geom} grades $L=L_-\oplus L_0\oplus L_+$ and
$U(L)$. We take $p$ larger than the absolute values of the degrees which occur in $L$. By the
Poincar\'e--Birkhoff--Witt theorem the multiplication is a linear isomorphism from
$U(L_-)\otimes U(L_0)\otimes U(L_+)$ onto $U(L)$, and we let $\pi_0\colon U(L)\to U(L_0)$ be the
projection which is the augmentation on the two outer factors. Its kernel is
$L_-U(L)+U(L)L_+$. The subalgebra $L_0$ is stable under the $p$-map, being the Lie algebra of the
centraliser of $T$. Let $P_0$ be the $p$-centre of $U(L_0)$, and let $\tau_1,\dots,\tau_\ell$ be
the differentials of a basis of cocharacters of $T$. They form a basis of $\tq_0$, they are central
in $L_0$, and they are toral.

\begin{lemma}\label{lem:projection}
The restriction of $\pi_0$ to $Z$ is an algebra homomorphism. For $x\in L$ with component $x_0$ in
$L_0$ we have $\pi_0(\xi_x)=\xi_{x_0}$. Moreover $\pi_0(\Bs)\subseteq P_0[\tau_1,\dots,\tau_\ell]$.
\end{lemma}

\begin{proof}
Write $U=U(L)$. Since $[L_0,L_\pm]\subseteq L_\pm$, the kernel $L_-U+UL_+$ of $\pi_0$ is stable
under left and right multiplication by $U(L_0)$ and under $\ad y$ for $y\in L_0$. Hence $\pi_0$ is
a homomorphism of $U(L_0)$-bimodules which commutes with $\ad y$ for $y\in L_0$. Multiplication by
a central element $z$ preserves $L_-U$ and $UL_+$, so that
$\pi_0(zu)=\pi_0(z\,\pi_0(u))=\pi_0(z)\,\pi_0(u)$ for all $u\in U$. In particular $\pi_0$ is an
algebra homomorphism on $Z$. Let $x\in L$ be homogeneous of degree $d\ne0$. The $p$-map commutes
with the adjoint action of $T$, so that $x^{[p]}$ is an element of $L$ of degree $pd$, hence zero
by our choice of $p$. Thus $\xi_x=x^p$ lies in the kernel of $\pi_0$, and by additivity
$\pi_0(\xi_x)=\xi_{x_0}$ for all $x\in L$.

The components of a Poisson derivation which vanishes on $\lL$, for the polynomial degree and for
the weights of $T$, are again Poisson derivations which vanish on $\lL$. We may thus choose the
basis $(\delta_i)$ of $\mathcal D_c$ homogeneous for the polynomial degree and for the weights of
$T$. If $\delta_i$ has nonzero weight, the polynomials $\delta_i(x)$ with $x\in L_0$ have nonzero
weight and vanish on $W$. Hence only the $\delta_i$ of weight zero contribute in
Theorem~\ref{thm:slice}(2), which holds for $\mathcal D_c$ since $\mathcal D\subseteq\mathcal D_c$.
Let $\delta_i$ have weight zero. Then $\partial_i$ preserves the degrees of the grading of $U$. An
ordered monomial $a_-a_0a_+$ of negative degree, with $a_\pm$ in $U(L_\pm)$ and $a_0$ in $U(L_0)$,
has $a_-\ne1$. Hence the elements of negative degree lie in $L_-U$, and likewise the elements of
positive degree lie in $UL_+$. It follows that $\partial_i(L_-)\subseteq L_-U$ and
$\partial_i(L_+)\subseteq UL_+$, so that $\partial_i$ preserves the kernel of $\pi_0$. Therefore
the restriction $\bar\partial_i$ of $\pi_0\partial_i$ to $U(L_0)$ is a derivation of $U(L_0)$, and
$\pi_0\partial_i=\bar\partial_i\pi_0$. In particular $\bar\partial_i$ kills the elements
$\tau_j=\pi_0(\tau_j)$, which lie in $\lL$, and the elements $\xi_y=\pi_0(\xi_y)$ with $y\in L_0$,
which lie in $P\subseteq\Bs$ by Lemma~\ref{lem:freeze}. For $x\in L_0$ the element
$\bar\partial_i(x)=\pi_0(\sym\delta_i(x))$ has the restriction of $\delta_i(x)$ to $W$ as its
symbol in $\Sym L_0$, in the degree of $\delta_i$. Thus the symbol of $\bar\partial_i$ is the
derivation $\bar\delta_i$ of $\Sym L_0$ which sends $x\in L_0$ to $\delta_i(x)|_W$, and whose value
at a point $w\in W$ is the projection of $\delta_i(w)$ to $W$.

Let now $z\in\Bs$ and $a=\pi_0(z)$. Then $a$ commutes with $L_0$, and
$\bar\partial_i(a)=\pi_0\partial_i(z)=0$ for the $\delta_i$ of weight zero. We show that every
element $a$ of $U(L_0)$ with these two properties belongs to $P_0[\tau_1,\dots,\tau_\ell]$, by
induction on its degree. Let $f\in\Sym L_0$ be the symbol of $a$. Taking symbols in the two
properties we obtain $\{x,f\}=0$ for $x\in L_0$ and $\bar\delta_i(f)=0$. At a point $w\in W$ these
equations say that the differential $df(w)\in L_0$ is annihilated by the vectors $H_x(w)$ with
$x\in L_0$ and by the projections of the vectors $\delta_i(w)$. The spanning condition of
Theorem~\ref{thm:slice}(2) is the nonvanishing of a minor, and it persists after reduction for $p$
large. Hence for general $w$ the differential $df(w)$ is orthogonal to the annihilator of $\tq_0$
in $W$, that is, $df(w)\in\tq_0$. Complete $\tau_1,\dots,\tau_\ell$ to a basis of $L_0$ by elements
$y_j$. Then all partial derivatives $\partial f/\partial y_j$ vanish, so that $f$ is a polynomial
in the $\tau_j$ and the $y_j^p$. The same polynomial in the $\tau_j$ and the $\xi_{y_j}$ is an
element of $P_0[\tau_1,\dots,\tau_\ell]$ with symbol $f$. It is central in $U(L_0)$ and it is
killed by the $\bar\partial_i$. Subtracting it from $a$ keeps the two properties and lowers the
degree, and the induction applies.
\end{proof}

\section{Expansions along the slice}\label{sec:slice}

We fix a reduction with $p$ large and keep the notation of Section~\ref{sec:modp}. The
\emph{scaling} is the homomorphism of $\Om_p$-algebras $s_F\colon F\to F((u))$ with
$s_F(\xi_x)=u\,\xi_x$ for $x\in L$. We extend it to an embedding $\sigma\colon M\to F((u))$ of the
field of fractions of the central constants (Proposition~\ref{prop:sigma}).
Section~\ref{sec:lin} uses $\sigma$ to define the linear parts of central elements, and it uses
the homomorphism $\Theta$ of Lemma~\ref{lem:embed}.

\subsection{The Artin--Schreier cover of the chart}
Let $\Gamma_p\colon\mathbb A^r\times W\to L^*$ be the reduction of the chart~\eqref{eq:chart}. For
$y\in L[a]$ we write $y_0$ for the component of $y$ in $L_0[a]$ with respect to the grading
$L=L_-\oplus L_0\oplus L_+$. The slice $W$ consists of the linear forms which vanish on
$L_-\oplus L_+$. Hence $(g(a)\cdot w)(x)=w\big((g(a)^{-1}x)_0\big)$ for $w\in W$ and $x\in L$, and
the comorphism of $\Gamma_p$ is the homomorphism of algebras
\[
    \Gamma_p^*\colon\Sym L\to\Om_p[a]\otimes\Sym L_0,\qquad
    \Gamma_p^*(x)=(g(a)^{-1}x)_0\quad(x\in L).
\]

Let $P_0$ and $\tau_1,\dots,\tau_\ell$ be as in Lemma~\ref{lem:projection}. We put
$w_i=\xi_{\tau_i}$ for $i=1,\dots,\ell$ and $\alpha_i=a_i^p$ for $i=1,\dots,r$, we write
$\Om_p[\alpha]=\Om_p[\alpha_1,\dots,\alpha_r]$ and $W^{(1)}=\Spec P_0$, and we consider
\[
    R=P_0[\tau_1,\dots,\tau_\ell]\otimes\Om_p[\alpha],\qquad
    E=\Frac\big(P_0\otimes\Om_p[\alpha]\big),\qquad\widetilde E=\Frac R,
\]
where $P_0[\tau_1,\dots,\tau_\ell]$ is the subalgebra of $U(L_0)$ generated by $P_0$ and the
$\tau_i$. Since the $\tau_i$ are toral, $\tau_i^p-\tau_i=w_i$. Complete
$\tau_1,\dots,\tau_\ell$ to a basis of $L_0$ by elements $y_j$. Then $P_0$ is the polynomial
algebra in the $w_i$ and the $\xi_{y_j}$, and the restricted monomials in the $\tau_i$ are part of
a basis of $U(L_0)$ over $P_0$. Hence $R$ is the quotient of
$(P_0\otimes\Om_p[\alpha])[\tau_1,\dots,\tau_\ell]$ by the equations $\tau_i^p-\tau_i=w_i$, and it
is the polynomial algebra over $\Om_p$ in the $\alpha_i$, the $\tau_i$ and the $\xi_{y_j}$. So $R$
is a domain, and $\widetilde E/E$ is a Galois extension of degree $p^\ell$. Its group $\Fp^\ell$
acts by the translations $\tau_i\mapsto\tau_i+c_i$, and it preserves $R$.

Since $\Om_p$ is perfect and $x\mapsto\xi_x$ is additive and $p$-semilinear, there are isomorphisms
of rings
\[
    \varphi\colon\Sym L\to P,\qquad
    \varphi_0\colon\Om_p[a]\otimes\Sym L_0\to P_0\otimes\Om_p[\alpha]
\]
which raise the scalars to the $p$th power and map $x\in L$ to $\xi_x$, respectively $a_i$ to
$\alpha_i$ and $y\in L_0$ to $\xi_y$. As in Subsection~\ref{ssec:restricted}, the map $\xi$ is
extended to $L[a]$ additively and $p$-semilinearly, so that $\varphi_0(y)=\xi_y$ for all
$y\in L_0[a]$. Let $d_0$ be the degree of the extension $\Om(\mathbb A^r\times W)/\Om(L^*)$ of
Corollary~\ref{cor:chart}, in characteristic zero. We take $p>d_0$.

\begin{lemma}\label{lem:embed}
Extend $\pi_0$ to $U(L)[a]$ linearly over $\Om_p[a]$.
\begin{enumerate}
\item The formula $\Theta(z)=\pi_0(g(a)^{-1}z)$ defines an injective homomorphism of algebras
$\Theta\colon\Bs\to R$. For $x\in L$ we have $\Theta(\xi_x)=\xi_{(g(a)^{-1}x)_0}$, which is a linear
form in the elements $\xi_y$, $y\in L_0$, with coefficients in $\Om_p[\alpha]$.
\item Through $\Theta$, the field $F$ is a subfield of $E$ and $M$ is a subfield of
$\widetilde E$. We have $[E:F]\le d_0$. The extension $M/F$ is separable, its degree is a power of
$p$, and $E\otimes_FM$ is a field.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $z\in Z$, and write $g_i(a_i)$ for the $i$th factor of $g(a)$. The two maps
\[
    y\mapsto\frac{d}{da_i}\,g_i(a_i)y\qquad\text{and}\qquad y\mapsto[e_i,g_i(a_i)y]
\]
from $U(L)$ to $U(L)[a_i]$ are derivations along the homomorphism $g_i(a_i)$. They agree on $L$,
because the order of nilpotency of $\ad e_i$ on $L$ is smaller than $p$, so that the truncated
exponential satisfies the usual differential equation. Hence they agree on $U(L)$. Since
$g(a)^{-1}=g_r(-a_r)\cdots g_1(-a_1)$, the derivative of $g(a)^{-1}z$ with respect to $a_i$ is
$-h([e_i,h'z])$, where $h$ and $h'$ are automorphisms of $U(L)[a]$. It vanishes because $h'z$ is
central. A polynomial in $a$ all of whose partial derivatives vanish is a polynomial in the
$a_i^p$. Therefore $g(a)^{-1}z\in Z\otimes\Om_p[\alpha]$. If $z\in\Bs$, then $g(a)^{-1}z\in\Bs[a]$
by Lemma~\ref{lem:freeze}, and Lemma~\ref{lem:projection} gives $\Theta(z)\in R$. The map $\Theta$
is multiplicative, because $g(a)^{-1}$ is an automorphism and $\pi_0$ is multiplicative on $Z$,
hence on $Z[a]$, by Lemma~\ref{lem:projection}.

Let $x\in L$. The automorphisms $g(a)$ are compatible with the $p$-map, and
Lemma~\ref{lem:projection} gives
$\Theta(\xi_x)=\pi_0\big(\xi_{g(a)^{-1}x}\big)=\xi_{(g(a)^{-1}x)_0}$. This element is
$\varphi_0(\Gamma_p^*(x))$. The homomorphisms of rings $\Theta\circ\varphi$ and
$\varphi_0\circ\Gamma_p^*$ from $\Sym L$ to $P_0\otimes\Om_p[\alpha]$ agree on $L$, and both raise
the scalars to the $p$th power. Hence
\begin{equation}\label{v2:twist}
    \Theta\circ\varphi=\varphi_0\circ\Gamma_p^*.
\end{equation}
By Corollary~\ref{cor:chart} the Jacobian determinant of $\Gamma$ is not zero, and this persists.
So $\Gamma_p$ is \'etale at some point, it is dominant, and $\Gamma_p^*$ is injective.
By~\eqref{v2:twist} the map $\Theta$ is injective on $P$. Its kernel is a prime ideal of $\Bs$
which meets $P$ in zero. It is zero, because $\Bs$ is a domain which is integral over $P$. This
proves~(1), and $\Theta$ extends to embeddings of $F$ into $E$ and of $M$ into $\widetilde E$.

In characteristic zero the field $\Om(\mathbb A^r\times W)$ is generated over $\Om(L^*)$ by a
primitive element which satisfies an equation of degree $d_0$ with nonzero leading coefficient,
and each coordinate of $\mathbb A^r\times W$ is a polynomial in this element with coefficients in
$\Om(L^*)$. These finitely many identities and nonvanishing conditions persist. Hence
$\Om_p(\mathbb A^r\times W)$ has degree at most $d_0$ over $\Om_p(L^*)$, and $[E:F]\le d_0$
by~\eqref{v2:twist}.

The algebra $\Bs\otimes_PF$ is a domain which is finite over the field $F$, so that it is a
field, and it is equal to $M$. The space $U(L)\otimes_PF$ is a vector space over $M$, and its
dimension over $F$ is $p^{\dim L}$. Hence $[M:F]$ is a power of $p$. As $d_0<p$, the degrees of
$E$ and of $M$ over $F$ are coprime, and $E\otimes_FM$ is a field. It is a subfield of
$\widetilde E$, which is separable over $E$. Let $m\in M$. Its minimal polynomial over $F$ remains
irreducible over $E$, because $E\otimes_FF(m)$ is a field. So it is the minimal polynomial over $E$
of the element $\Theta(m)$ of $\widetilde E$, and it is separable. Hence $M/F$ is separable.
\end{proof}

\subsection{Extension of the scaling}
The Poisson bracket of $\Bs$ extends uniquely to its field of fractions $M$, and the bracket of
$P$ extends to $F$. We extend the latter to $F((u))$ bilinearly with respect to $u$, that is,
$\{\sum_if_iu^i,\sum_jf'_ju^j\}=\sum_{i,j}\{f_i,f'_j\}u^{i+j}$.

\begin{proposition}\label{prop:sigma}
There is an embedding of fields $\sigma\colon M\to F((u))$ which extends the scaling $s_F$. Every
such embedding satisfies $\sigma\{z,z'\}=u^{-1}\{\sigma z,\sigma z'\}$ for all $z,z'\in M$.
\end{proposition}

\begin{proof}
We use the inclusions of Lemma~\ref{lem:embed}(2). The algebra $P$ is graded by the degree in the
elements $\xi_x$, $x\in L$, the algebra $P_0\otimes\Om_p(\alpha)$ is graded by the degree in the
elements $\xi_y$, $y\in L_0$, and the first is a graded subalgebra of the second by
Lemma~\ref{lem:embed}(1). Let $F_0\subseteq E_0$ be the subfields of $F$ and of $E$ formed by the
homogeneous fractions of degree zero. Fix a nonzero $x_1\in L$ and put $t=\xi_{x_1}$. Then
$F=F_0(t)$ and $E=E_0(t)$, and $t$ is transcendental over $E_0$. As $E$ is finite over $F$, it
follows that $E_0$ is finite over $F_0$, of degree $[E:F]\le d_0$. This degree is smaller than
$p$, so that $E_0/F_0$ is separable. Let $H_0$ be a Galois closure of $E_0/F_0$, and put
$H=H_0(t)$. The extension $H/F$ is Galois. Its group $\mathcal G=\Gal(H/F)=\Gal(H_0/F_0)$ fixes
$t$, and its order divides $d_0!$, so that it is prime to $p$. The substitution
$t\mapsto ut$ defines a homomorphism $s_H\colon H\to H((u))$ which is the identity on $H_0$. It
commutes with $\mathcal G$, which acts on $H((u))$ coefficientwise. It multiplies the homogeneous
elements of degree one of $P$ and of $P_0\otimes\Om_p(\alpha)$ by $u$, because their quotients by
$t$ lie in $E_0$. Hence it extends $s_F$, and $s_H(w_i)=uw_i$.

Since $[H:F]$ is prime to $p$ and $[M:F]$ is a power of $p$, the algebra $Q=H\otimes_FM$ is a
field. For the same reason $\widetilde H=H\otimes_E\widetilde E$ is a field. It is the quotient of
$H[\tau_1,\dots,\tau_\ell]$ by the equations $\tau_i^p-\tau_i=w_i$, it is a Galois extension of
$H$ with group $\Fp^\ell$, and it contains $Q$. The series
\[
    -\sum_{j\ge0}(uw_i)^{p^j}\in H[[u]]
\]
is a solution of the equation $\tau^p-\tau=uw_i$. Sending $\tau_i$ to this series therefore
extends $s_H$ to an embedding of $\widetilde H$ into $H((u))$. So the set $\mathcal E$ of the
embeddings of $Q$ into $H((u))$ which extend $s_H$ is not empty.

The extension $Q/H$ is Galois, and its group $\Gal(Q/H)$, a quotient of $\Fp^\ell$, is a vector
space over $\Fp$. Since $Q/H$ is normal, any two elements of $\mathcal E$ have the same image, so
that $\Gal(Q/H)$ acts simply transitively on $\mathcal E$ by $\epsilon\mapsto\epsilon\gamma$. Thus
$\mathcal E$ is an affine space over $\Fp$. The group $\mathcal G$ acts on $Q$ through its action
on $H$, and it acts on $\mathcal E$ by $\epsilon\mapsto g\epsilon g^{-1}$, since $s_H$ commutes
with $\mathcal G$. As $g(\epsilon\gamma)g^{-1}=(g\epsilon g^{-1})(g\gamma g^{-1})$ for
$\gamma\in\Gal(Q/H)$, it acts by affine maps. The number of elements of an orbit divides the order
of $\mathcal G$, which is prime to $p$. Hence the barycentre of an orbit is defined, and it is a
fixed point. An element $\epsilon$ of $\mathcal E$ which is fixed by $\mathcal G$ commutes with
$\mathcal G$, so that it maps $M=Q^{\mathcal G}$ into $H((u))^{\mathcal G}=F((u))$. Its restriction
to $M$ is an embedding $\sigma$ which extends $s_F$.

Let now $\sigma\colon M\to F((u))$ be any embedding which extends $s_F$. The identity holds for
$z,z'\in F$. Indeed both sides are derivations along $s_F$ in each argument, and for $z=\xi_x$ and
$z'=\xi_y$ both sides are equal to $-u\,\xi_{[x,y]}$ by~\eqref{eq:KR}. Fix $z\in F$. Both sides
of the identity are derivations of $M$ along $\sigma$ in the argument $z'$, and they agree on
$F$. A derivation along $\sigma$ of the separable algebraic extension $M$ of $F$ is determined by
its restriction to $F$. Hence the identity holds for $z\in F$ and $z'\in M$. Fixing $z'\in M$ and
arguing in the same way in the argument $z$, we obtain it for all $z,z'\in M$.
\end{proof}

\section{The modular Lie isomorphism}\label{sec:lin}

We read off a Lie isomorphism $A\colon\Lo\to(L')^\circ$ over $\Om_p$ from the linear parts of the
images $\Psi(\xi_x)$, and we show that it is compatible with the nilpotent ideals and with the
markings. The later sections use the definition~\eqref{eq:A} of $A$,
Propositions~\ref{prop:invert} and~\ref{prop:Aprops}, the formula~\eqref{eq:gamma} for the map
induced on the Levi factor, and the fibre test of Lemma~\ref{lem:fibretest}, which describes the
map induced on the first layer.

We fix a reduction with $p$ large and keep the notation of Sections~\ref{sec:modp}
and~\ref{sec:slice}. As a vector space $L=\Lo\oplus\dd$. We write $P=\Om_p[X,Y]$, where $X$
stands for the coordinates $\xi_x$ with $x$ in a basis of $\Lo$ and $Y$ for the coordinates
$\xi_\delta$ with $\delta$ in a basis of $\dd$. In this section $Y$ has this meaning, and not that
of Section~\ref{sec:repl}. Let $I=(X)$ be the ideal of $P$ generated by the coordinates $X$, and let
$\Om_pX$ be the space of linear forms in these coordinates. Since $\Om_p$ is perfect and $\xi$ is
additive and $p$-semilinear, $x\mapsto\xi_x$ is a bijection from $\Lo$ onto $\Om_pX$. By
Lemma~\ref{lem:mod} the image $\bar z$ of a central element $z$ in $U(\lL)=U(L)/N_L$ lies in
$P_\lL$. Let $(\xi_\s)$ denote the ideal of $P_\lL$ generated by the elements $\xi_x$ with $x\in\s$,
and put
\[
    \Jid=\{z\in\Bs\mid\bar z\in(\xi_\s)\}.
\]
This is a Poisson ideal of $\Bs$, because the projection $z\mapsto\bar z$ respects the brackets
and, by~\eqref{eq:KR}, the ideal $(\xi_\s)$ is stable under the brackets with all elements of
$P_\lL$. Let $x\in\Lo$, with component $x_\s$ in $\s$. The element $\Psi(\xi_x)$ lies in $\Bs'$ by
Lemma~\ref{lem:freeze}. Since $\xi_v=v^p$ lies in $N_L$ for $v\in\uu$, the image of $\Psi(\xi_x)$
in $P_{\lL'}$ is $\bar\Psi(\xi_{x_\s})$. Hence Lemma~\ref{lem:mod} gives
\[
    \Psi(\xi_x)\in\Jid'\qquad(x\in\Lo),
\]
and symmetrically $\Psi^{-1}(\xi_{x'})\in\Jid$ for $x'\in(L')^\circ$.

For $z\in\Bs$ let
\[
    H_z(T)=T^d+\sum_{i=1}^da_iT^{d-i}\in P[T],\qquad d=p^{\dim L},
\]
be the characteristic polynomial, in an indeterminate $T$, of the multiplication by $z$ on the free
$P$-module $U(L)$. It is a power of the minimal polynomial of $z$ over $F$, because $U(L)\otimes_PF$
is a vector space over the field $F(z)$. For a point $\zeta$ of $\Spec P$ the polynomial
$H_z(T)(\zeta)$, obtained by evaluating the coefficients at $\zeta$, is the characteristic
polynomial of the multiplication by $z$ on the fibre $U_\zeta$. The coefficients $a_i$ are not the
coordinates of~\eqref{eq:chart}, which occur below only through the tuple $a$. We write $a_{i,i}$
for the component of $a_i$ of degree $i$ in $X$ and of degree $0$ in $Y$. We fix an embedding
$\sigma\colon M\to F((u))$ which extends the scaling, as provided by Proposition~\ref{prop:sigma},
and an embedding $\sigma'$ of the same kind for $L'$. For $z\in\Bs$ we let $\lc(z)\in F$ be the
coefficient of $u$ in $\sigma(z)$, and we define $\lc'$ in the same way on $\Bs'$. The maps $\lc$
and $\lc'$ are $\Om_p$-linear. On $P$ the embedding $\sigma$ is the scaling, so that $\lc(f)$ is the
homogeneous component of degree one of a polynomial $f\in P$.

\subsection{Linear parts}

\begin{proposition}\label{prop:linear}
Let $z\in\Jid$, and let $a_1,\dots,a_d$ be the coefficients of $H_z$.
\begin{enumerate}
\item We have $a_i\in I^i$ for all $i$.
\item We have $\sigma(z)\in u\,\lc(z)+u^2F[[u]]$ with $\lc(z)\in\Om_pX$, and
\begin{equation}\label{eq:tangent}
    \lc(z)^d+\sum_{i=1}^da_{i,i}\,\lc(z)^{d-i}=0.
\end{equation}
\item For $z'\in\Jid$ we have $\lc(\{z,z'\})=\{\lc(z),\lc(z')\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Gamma^{(1)}$ be the morphism from $\mathbb A^r\times W^{(1)}=\Spec(P_0\otimes\Om_p[\alpha])$
to $\Spec P$ whose comorphism is the restriction of $\Theta$ to $P$. We use the elements $\xi_x$,
with $x$ in a basis of $L$ or of $L_0$, as linear coordinates on $\Spec P$ and on $W^{(1)}$. By
Lemma~\ref{lem:embed}(1) the point $\Gamma^{(1)}(\alpha,w)$ depends linearly on $w$, and an element
of $P$ which vanishes on the image of $\Gamma^{(1)}$ is zero.

Let $w_0$ be a point of $\Spec P$ at which the coordinates $X$ vanish. It is given by
$\xi_x\mapsto\chi_0(x)^p$ for a linear form $\chi_0$ on $L$ which vanishes on $\Lo$, hence on
$[L,L]$. We extend $\chi_0$ to $L[a]$ linearly over $\Om_p[a]$. The space $L_-\oplus L_+$ is
contained in $[\tq_0,L]$, because the nonzero degrees of the grading are prime to $p$, and the
automorphisms $g(a)$ of~\eqref{eq:chart} induce the identity on $L/[L,L]$. Hence
$\chi_0\big((g(a)^{-1}x)_0\big)=\chi_0(x)$ for $x\in L$. Let $\tilde w_0$ be the point
$\xi_y\mapsto\chi_0(y)^p$ of $W^{(1)}$. For $y\in L_0[a]$ the value of $\xi_y$ at $\tilde w_0$ is
the element $\chi_0(y)^p$ of $\Om_p[\alpha]$. By the formula of Lemma~\ref{lem:embed}(1) the
element $\Theta(\xi_x)$ therefore takes the value $\chi_0(x)^p$ at $(\alpha,\tilde w_0)$, that is,
$\Gamma^{(1)}(\alpha,\tilde w_0)=w_0$ for all $\alpha\in\Om_p^r$. We have $\xi_v(w_0)=0$ for
$v\in\uu$, and the image of $z$ in $P_\lL$ vanishes at $w_0$ by the definition of $\Jid$. By
Lemma~\ref{lem:nilfibre} the element $z$ acts by zero on every simple module of the fibre at
$w_0$, so that it is nilpotent in this fibre. Therefore $H_z(T)(w_0)=T^d$.

By Lemma~\ref{lem:embed}(2) the algebra $E\otimes_FM$ is a field, so that the minimal polynomial
of $z$ over $F$ remains irreducible over $E$. One of its roots in the Galois extension
$\widetilde E$ of $E$ is $\Theta(z)$. Hence its roots are the translates of $\Theta(z)$ under the
group $\Fp^\ell$, which preserves $R$, and
\[
    \Theta(H_z)(T)=\prod_{k=1}^d(T-\rho_k),\qquad\rho_k\in R.
\]
Fix $\alpha\in\Om_p^r$ and a point $w$ of $W^{(1)}$, and put $\mu=\Gamma^{(1)}(\alpha,w)$. Since
$\Gamma^{(1)}$ is linear in the second variable, the image of the line
$u\mapsto(\alpha,\tilde w_0+u(w-\tilde w_0))$ is the line $u\mapsto w_0+u(\mu-w_0)$. The first
line is a homomorphism from $P_0\otimes\Om_p[\alpha]$ to $\Om_p[u]$. It extends to a homomorphism
from $R$ to $\Om_p[[u]]$, because for $c_0,c_1\in\Om_p$ the equation $\tau^p-\tau=c_0+c_1u$ has
the solution $c-\sum_{j\ge0}(c_1u)^{p^j}$, where $c\in\Om_p$ satisfies $c^p-c=c_0$. This
homomorphism maps $\Theta(H_z)$ to the polynomial with coefficients
$a_i(w_0+u(\mu-w_0))$, which is $T^d$ at $u=0$. So it maps each $\rho_k$ into $u\,\Om_p[[u]]$,
and the elementary symmetric functions of the $\rho_k$ show that
\[
    a_i\big(w_0+u(\mu-w_0)\big)\in u^i\,\Om_p[[u]].
\]
Suppose that $a_i\notin I^i$, and let $a_i^{(e)}$ be the nonzero component of $a_i$ of least
degree $e$ in $X$, so that $e<i$. Along the line we have $X=uX(\mu)$ and $Y\equiv Y(w_0)$ modulo
$u$. Hence the coefficient of $u^e$ in $a_i(w_0+u(\mu-w_0))$ is $a_i^{(e)}(X(\mu),Y(w_0))$, and it
vanishes. Here $Y(w_0)$ is arbitrary, and $\mu$ runs through the image of $\Gamma^{(1)}$. By the
first paragraph $a_i^{(e)}=0$, a contradiction. This proves~(1).

We apply $\sigma$ to the identity $H_z(z)=0$. By~(1) the element $\sigma(a_i)=a_i(uX,uY)$ is
divisible by $u^i$, and its coefficient of $u^i$ is $a_{i,i}$. If the order $v$ of $\sigma(z)$ in
$u$ were smaller than one, the term $\sigma(z)^d$, of order $dv$, would be the only term of least
order in the identity, because the order of $\sigma(a_i)\sigma(z)^{d-i}$ is at least
$i+(d-i)v>dv$. Hence $\sigma(z)\in u\,\lc(z)+u^2F[[u]]$, and the coefficient of $u^d$ in the
identity gives~\eqref{eq:tangent}. Thus $\lc(z)\in F$ is integral over $\Om_p[X]$. This ring is
integrally closed in $F$, the field of fractions of $\Om_p[X,Y]$, so that $\lc(z)\in\Om_p[X]$.
Suppose that the nonzero homogeneous component $f$ of highest degree of $\lc(z)$ has degree $m>1$.
The terms $a_{i,i}\,\lc(z)^{d-i}$ of~\eqref{eq:tangent} have degree at most $i+(d-i)m<dm$, so that
the component of degree $dm$ of the left side is $f^d\ne0$, which is absurd. In the same way a
nonzero constant term $c$ of $\lc(z)$ would give the constant term $c^d$ of the left side. Hence
$\lc(z)$ is a linear form. This proves~(2).

Finally let $z'\in\Jid$. Then $\{z,z'\}\in\Jid$, and by Proposition~\ref{prop:sigma} and~(2)
\[
    \sigma\{z,z'\}=u^{-1}\{\sigma z,\sigma z'\}\in u\,\{\lc(z),\lc(z')\}+u^2F[[u]].
\]
Taking the coefficient of $u$ gives~(3).
\end{proof}

We shall use~\eqref{eq:tangent} in the following form. Let $z\in\Jid$, and let $\zeta$ be a point
of $\Spec P$ at which the coordinates $Y$ vanish. For $s\in\Om_p$ we write $s\zeta$ for the point
whose coordinates are those of $\zeta$ multiplied by $s$. By
Proposition~\ref{prop:linear}(1) the polynomial $a_i(s\zeta)$ in $s$ is divisible by $s^i$, and
the value at $s=0$ of the quotient is $a_{i,i}(\zeta)$. Hence
\begin{equation}\label{v2:limit}
    H_{z,\zeta}(s,T)=s^{-d}H_z(sT)(s\zeta)=T^d+\sum_{i=1}^ds^{-i}a_i(s\zeta)\,T^{d-i}
\end{equation}
is a polynomial in $s$ and $T$, and by~\eqref{eq:tangent} the scalar $\lc(z)(\zeta)$ is a root of
$H_{z,\zeta}(0,T)$.

By Proposition~\ref{prop:linear}(2), applied to $L'$ and to the element $\Psi(\xi_x)$ of $\Jid'$,
the linear part $\lc'(\Psi(\xi_x))$ is a linear form in the coordinates $X'$ for every $x\in\Lo$.
We define a map $A\colon\Lo\to(L')^\circ$ by
\begin{equation}\label{eq:A}
    \xi_{Ax}=\lc'\big(\Psi(\xi_x)\big)\qquad(x\in\Lo).
\end{equation}
The map $x\mapsto\Psi(\xi_x)$ is additive and $p$-semilinear, and $\lc'$ is linear. Since
$y\mapsto\xi_y$ is also additive and $p$-semilinear, the map $A$ is linear. Moreover $\Psi$ is a
Poisson isomorphism of the centres. By~\eqref{eq:KR} and Proposition~\ref{prop:linear}(3) we
obtain, for $x,y\in\Lo$,
\[
    \xi_{A[x,y]}=-\lc'\big(\{\Psi(\xi_x),\Psi(\xi_y)\}\big)=-\{\xi_{Ax},\xi_{Ay}\}=\xi_{[Ax,Ay]}.
\]
Thus $A$ is a homomorphism of Lie algebras. We call it the \defn{modular Lie isomorphism}. It
depends on the reduction and on the choice of $\sigma'$. The same construction, applied to
$\Psi^{-1}$ and $\sigma$, gives a homomorphism of Lie algebras from $(L')^\circ$ to $\Lo$, which we
call the modular Lie isomorphism of $\Psi^{-1}$.

\begin{proposition}\label{prop:invert}
The map $A$ is an isomorphism.
\end{proposition}

\begin{proof}
The elements of the centre $Z'$ are integral over $P'$. We extend $\sigma'$ to an embedding of
$\Frac Z'$ into an algebraic closure of $F'((u))$, and we let $v$ be the valuation of this
algebraic closure which extends the order in $u$. Then $v\ge0$ on the image of $Z'$, because
$v\ge0$ on the image of $P'$. Let $\delta\in\dd$. By Lemma~\ref{lem:mod} the image of
$\Psi(\xi_\delta)$ in $P_{\lL'}$ is $\xi_\delta$, which vanishes at the origin of $\Spec P'$. By
Lemma~\ref{lem:nilfibre} the element $\Psi(\xi_\delta)$ is nilpotent in the fibre at the origin,
so that the lower coefficients of its characteristic polynomial vanish at the origin. Their images
under $\sigma'$ have positive order, and the equation satisfied by $\Psi(\xi_\delta)$ shows that
$v(\sigma'\Psi(\xi_\delta))>0$.

Let $(y_j)$ be a basis of $(L')^\circ$ and put $z=\Psi^{-1}(\xi_{y_j})$, an element of $\Jid$. Let
$a_i$ be the coefficients of $H_z$. Applying $\Psi$ to $H_z(z)=0$ gives
\[
    \xi_{y_j}^d+\sum_{i=1}^da_i\big(\Psi(X),\Psi(Y)\big)\,\xi_{y_j}^{d-i}=0,
\]
where $\Psi(X)$ and $\Psi(Y)$ stand for the elements $\Psi(\xi_x)$ and $\Psi(\xi_\delta)$. We apply
$\sigma'$. We have $\sigma'(\xi_{y_j})=u\,\xi_{y_j}$, the element $\sigma'\Psi(\xi_x)-u\,\xi_{Ax}$
has valuation at least two for $x\in\Lo$, and the elements $\sigma'\Psi(\xi_\delta)$ have positive
valuation. By Proposition~\ref{prop:linear}(1) every monomial of $a_i$ has degree at least $i$ in
$X$. Hence the image of $a_i(\Psi(X),\Psi(Y))$ is equal to $u^ia_{i,i}((\xi_{Ax})_x)$ up to terms
of valuation larger than $i$. Dividing the equation by $u^d$ and reducing modulo the elements of
positive valuation, we obtain
\[
    \xi_{y_j}^d+\sum_{i=1}^da_{i,i}\big((\xi_{Ax})_x\big)\,\xi_{y_j}^{d-i}=0.
\]
So each coordinate $\xi_{y_j}$ is integral over the subalgebra of $\Om_p[X']$ generated by the
linear forms $\xi_{Ax}$ with $x\in\Lo$. This subalgebra is a polynomial ring whose number of
variables is the dimension of the span of these forms. Comparing transcendence degrees, we see
that the forms $\xi_{Ax}$ span $\Om_pX'$, which means that $A$ is surjective. In particular
$\dim\Lo\ge\dim(L')^\circ$. The same argument shows that the modular Lie isomorphism of $\Psi^{-1}$
is surjective, which gives the opposite inequality. Hence $A$ is bijective.
\end{proof}

In particular $\dim L=\dim L'$, and the characteristic polynomials $H'_z$ attached to $L'$ also
have degree $d$.

\subsection{The first layer and the marking}

\begin{lemma}\label{lem:order}
Let $z\in\Jid\cap N_L$. Then $\lc(z)=\xi_v$ for some $v\in\uu$.
\end{lemma}

\begin{proof}
Let $\zeta$ be a point of $\Spec P$ with $\xi_v(\zeta)=0$ for all $v\in\uu$. By
Lemma~\ref{lem:nilfibre} the image of $N_L$ in the fibre $U_\zeta$ is a nilpotent ideal. Hence $z$
is nilpotent in $U_\zeta$, and $H_z(T)(\zeta)=T^d$. So the coefficients $a_i$ of $H_z$ vanish at
all these points, which means that they belong to the ideal $(\xi_\uu)$ of $P$ generated by the
elements $\xi_v$ with $v\in\uu$. The components $a_{i,i}$ do not depend on the bases of $\Lo$ and
of $\dd$ which give the coordinates, and we take a basis of $\Lo$ which contains a basis of $\uu$.
Then $(\xi_\uu)$ is generated by some of the coordinates. So it is prime, and with $a_i$ it
contains the component $a_{i,i}$. By~\eqref{eq:tangent} it contains $\lc(z)^d$, hence $\lc(z)$. A
linear form $\xi_x$ with $x\in\Lo$ which lies in $(\xi_\uu)$ has $x\in\uu$.
\end{proof}

Let $q$, $q'$, $\pi$, $\pi'$, $j$ and $\iota$ be as in Section~\ref{sec:repl}. The targets of the
markings $q$ and $q'$ are identified through $\iota$.

\begin{proposition}\label{prop:Aprops}
The modular Lie isomorphism $A$ has the following properties.
\begin{enumerate}
\item We have $A(\uu)=\uu'$.
\item We have $q'A=q$ on $\Lo$, or equivalently $\pi'A=\iota\pi$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $v\in\uu$. Since $\Psi(N_L)=N'_L$, the element $\Psi(\xi_v)=\Psi(v)^p$ belongs to
$\Jid'\cap N'_L$. By Lemma~\ref{lem:order}, applied to $L'$, we have $Av\in\uu'$. In the same way
the modular Lie isomorphism of $\Psi^{-1}$ maps $\uu'$ into $\uu$. Both maps are injective, by
Proposition~\ref{prop:invert} applied to $\Psi$ and to $\Psi^{-1}$. Hence $\uu$ and $\uu'$ have the
same dimension, and $A(\uu)=\uu'$.

We turn to~(2). The restriction of $q$ to $\Lo$ is the composite of $\pi$ with the injective map
$-j\oplus\id$, and the same holds for $q'$, so that the two formulations are equivalent. Both $q$
and $q'A$ are homomorphisms from $\Lo$ into an abelian Lie algebra, and they vanish on
$\s=[\s,\s]$. So it remains to prove that $q'(Av)=q(v)$ for $v\in\uu$. Put
$z=\Psi(\xi_v)=\Psi(v)^p$. Let $\chi$ be a character of $L'$ which vanishes on $\lL'$, and let
$\zeta$ be the point of $\Spec P'$ with $\xi_y(\zeta)=\chi(y)^p$ for $y\in L'$. The coordinates
$Y'$ vanish at $\zeta$. The $p$-map preserves $\lL'$, vanishes on $\uu'$ and is additive modulo
$[L',L']$, so that it takes its values in $\lL'+[L',L']$, on which $\chi$ vanishes. Hence the
automorphism of $U(L')$ which sends $y\in L'$ to $y+\chi(y)$ maps $\xi_y-\xi_y(\zeta)$ to $\xi_y$,
and it identifies the fibre at $\zeta$ with the fibre at the origin. By
Lemma~\ref{lem:nilfibre} a central element acts on the simple modules of the fibre at the origin
by the value at the origin of its image in $P_{\lL'}$, which is its augmentation. So it acts on
every simple module of the fibre at $\zeta$ by its value under the homomorphism of algebras
$\chi\colon U(L')\to\Om_p$, and
\[
    H'_z(T)(\zeta)=\big(T-\chi(z)\big)^d.
\]

Let $s\in\Om_p$. The point attached in the same way to the character $s\chi$ is $s^p\zeta$. The
homomorphism $s\chi$ factors through the image of $U(L')$ in $\Sym(L'/[L',L'])$. Let
$\eta\in L'/[L',L']$ be the component of degree one of the image of $\Psi(v)$ in this symmetric
algebra. The component of degree zero vanishes because $\Psi$ is augmented. Hence
$(s\chi)(\Psi(v))=s\,c(s)$ for a polynomial $c$ with $c(0)=\chi(\eta)$, and
$(s\chi)(z)=s^pc(s)^p$. With the notation of~\eqref{v2:limit} for $L'$ we obtain
\[
    H'_{z,\zeta}(s^p,T)=\big(T-c(s)^p\big)^d
\]
for $s\ne0$, and then for $s=0$ as well, because both sides are polynomials in $s$. The scalar
$\lc'(z)(\zeta)=\xi_{Av}(\zeta)=\chi(Av)^p$ is a root of $H'_{z,\zeta}(0,T)$. Therefore
$\chi(Av)=\chi(\eta)$. The element $\eta$ lies in the image of $\uu'$ in $L'/[L',L']$, because
$\Psi(v)\in N'_L$, and so does the class of $Av$, by~(1). The characters of $L'$ which vanish on
$\lL'$ separate the points of this image, because
$(\lL'+[L',L'])\cap\uu'=[L',\uu']=[L',L']\cap\uu'$. Hence $Av\equiv\eta$ modulo $[L',L']$. Finally
the homomorphism $U(q')$ factors through $\Sym(L'/[L',L'])$ and respects the degrees there. Taking
the components of degree one in the identity $U(q')\Psi(v)=U(q)(v)=q(v)$ of
Theorem~\ref{thm:transport}(2) gives $q'(\eta)=q(v)$, and therefore $q'(Av)=q(v)$.
\end{proof}

By Proposition~\ref{prop:Aprops}(1) the isomorphism $A$ maps $[\uu,\uu]$ onto $[\uu',\uu']$. From
now on $A_1\colon V_L\to V'_L$ denotes the isomorphism induced by $A$ on the first layers, and
$\gamma_p\colon\s\to\s'$ denotes the isomorphism of Lie algebras induced by $A$ on the quotients
$\Lo/\uu=\s$ and $(L')^\circ/\uu'=\s'$. We write $\lin(f)$ for the linear part of an element $f$
of $P_{\lL'}$, its homogeneous component of degree one in the coordinates $\xi_y$ with
$y\in\lL'$. Let $x\in\s$. By Lemma~\ref{lem:mod} the element $\bar\Psi(\xi_x)$ of
$P_{\lL'}\subseteq P'$ lies in the ideal generated by the $\xi_y$ with $y\in\s'$. So it belongs to
$\Jid'$, and its linear part is a linear form in these $\xi_y$. The elements $\Psi(\xi_x)$ and
$\bar\Psi(\xi_x)$ have the same image in $U(\lL')$. Hence their difference belongs to
$\Jid'\cap N'_L$. As $\lc'$ is the linear part on $P'$, Lemma~\ref{lem:order} gives
$\xi_{Ax}-\lin(\bar\Psi(\xi_x))=\xi_y$ for some $y\in\uu'$. In other words
\begin{equation}\label{eq:gamma}
    \xi_{\gamma_px}=\lin\big(\bar\Psi(\xi_x)\big)\qquad(x\in\s).
\end{equation}

\subsection{The fibre test}
The quotient of $L'$ by the ideal $[\uu',\uu']$ is the Lie algebra $\lL'\ltimes V'_L$, in which
$V'_L$ is an abelian ideal. It is a restricted Lie algebra, whose $p$-map is that of $\lL'$ on
$\lL'$ and vanishes on $V'_L$. Its enveloping algebra is graded by the number of letters from
$V'_L$. The component of degree zero is $U(\lL')$, and the component of degree one is
$V'_L\otimes U(\lL')=N'_L/N_L'^2$. The $p$-centre of $U(\lL'\ltimes V'_L)$ is the image of $P'$.
It is the polynomial algebra generated by the elements $\xi_y$ with $y$ in a basis of $\lL'$ and
$\xi_w=w^p$ with $w$ in a basis of $V'_L$, and the fibres at its points are defined as in
Section~\ref{sec:modp}. Let
\[
    b\colon V_L\otimes U(\lL)\to V'_L\otimes U(\lL')
\]
be the bijection induced by $\Psi$ on $N_L/N_L^2$, as in Corollary~\ref{cor:locnil}, and put
$b(v)=b(v\otimes1)$ for $v\in V_L$. Thus $b(v)$ is the class of $\Psi(\tilde v)$ modulo $N_L'^2$ for
any lift $\tilde v\in\uu$ of $v$, and we regard it as an element of degree one of
$U(\lL'\ltimes V'_L)$. The map $v\mapsto b(v)$ is linear, and it is the reduction of the
corresponding map in characteristic zero.

\begin{lemma}[Fibre test]\label{lem:fibretest}
Fix a reduction with $p$ large. Let $v\in V_L$, let $\chi$ be a linear form on $V'_L$, both over
$\Om_p$, and let $\zeta_\chi$ be the point of the spectrum of the $p$-centre of
$U(\lL'\ltimes V'_L)$ at which $\xi_w$ takes the value $\chi(w)^p$ for $w\in V'_L$ and $\xi_y$ takes
the value $0$ for $y\in\lL'$. Then $b(v)^p$ is central in $U(\lL'\ltimes V'_L)$, and
$\chi(A_1v)^p$ is one of the scalars by which $b(v)^p$ acts on the simple modules of the fibre of
$U(\lL'\ltimes V'_L)$ at $\zeta_\chi$.
\end{lemma}

\begin{proof}
Let $(v_i)$ be a basis of $V_L$ over $k$, and let $v_c=\sum_ic_iv_i$ be the generic element, with
indeterminate coefficients $c_i$. By Corollary~\ref{cor:locnil}(2), applied over the field
generated by the $c_i$, the operator $\ad b(v_c)$ is locally nilpotent on $U(\lL'\ltimes V'_L)$.
Hence there is an integer $n$ such that $(\ad b(v_c))^n$ kills the elements of a basis of
$\lL'\ltimes V'_L$. This is a finite list of polynomial identities in the $c_i$ with coefficients
in $k$, which persists after reduction and after every specialisation of the $c_i$ in $\Om_p$. So
$(\ad b(v))^n$ kills $\lL'\ltimes V'_L$ for every $v\in V_L$ over $\Om_p$. For $p\ge n$ we get
$\ad(b(v)^p)=(\ad b(v))^p=0$, and $b(v)^p$ is central.

Let $\tilde v\in\uu$ be a lift of $v$, and put $z=\Psi(\xi_{\tilde v})=\Psi(\tilde v)^p$, an
element of $\Jid'$. We extend $\chi$ to the linear form on $L'$ which vanishes on $\lL'$ and whose
restriction to $\uu'$ is the composite of $\chi$ with the projection of $\uu'$ onto $V'_L$, and we
let $\zeta$ be the point of $\Spec P'$ with $\xi_y(\zeta)=\chi(y)^p$ for $y\in L'$. The
coordinates $Y'$ vanish at $\zeta$. Since $A\tilde v$ lies in $\uu'$ and has the class $A_1v$ in
$V'_L$, we have $\lc'(z)(\zeta)=\xi_{A\tilde v}(\zeta)=\chi(A_1v)^p$. So this scalar is a root of
the polynomial $H'_{z,\zeta}(0,T)$ of~\eqref{v2:limit}.

Let $s\in\Om_p$ be nonzero. The point $s^p\zeta$ is attached in the same way to the linear form
$s\chi$, and it vanishes on the elements $\xi_y$ with $y\in[\uu',\uu']$. By
Lemma~\ref{lem:nilfibre}, applied to the ideal $[\uu',\uu']$ of $L'$, this ideal generates a
nilpotent ideal of the fibre of $U(L')$ at $s^p\zeta$. Hence every simple module of this fibre is
a module over its quotient by this ideal, which is the fibre $\bar U_s$ of $U(\lL'\ltimes V'_L)$
at $\zeta_{s\chi}$. Let $\mu_s$ be the automorphism of the Lie algebra $\lL'\ltimes V'_L$ which is
the identity on $\lL'$ and the multiplication by $s$ on $V'_L$. Its extension to the enveloping
algebra multiplies the component of degree $j$ by $s^j$. It fixes $\xi_y$ for $y\in\lL'$, and it
maps $\xi_w-s^p\chi(w)^p$ to $s^p(\xi_w-\chi(w)^p)$ for $w\in V'_L$. Therefore it induces an
isomorphism $\bar\mu_s$ from $\bar U_s$ onto the fibre $\bar U=\bar U_1$ of $U(\lL'\ltimes V'_L)$
at $\zeta_\chi$.

The image of $\Psi(\tilde v)$ in $U(\lL'\ltimes V'_L)$ has no component of degree zero, because
$\Psi(\tilde v)\in N'_L$, and its component of degree one is $b(v)$. So this image is
$b(v)+\sum_{j\ge2}r_j$ with $r_j$ of degree $j$, and $\mu_s$ maps it to
$s\big(b(v)+\sum_{j\ge2}s^{j-1}r_j\big)$. For every $s\in\Om_p$, zero included, let $Z(s)$ be the
image in $\bar U$ of
\[
    \Big(b(v)+\sum_{j\ge2}s^{j-1}r_j\Big)^p.
\]
It depends polynomially on $s$, and $Z(0)$ is the image of $b(v)^p$, which is central. For
$s\ne0$ the isomorphism $\bar\mu_s$ maps the image of $z$ in $\bar U_s$ to $s^pZ(s)$, so that
$Z(s)$ is central in $\bar U$ as well. Let $S_1,\dots,S_m$ be the simple modules of $\bar U$, up to
isomorphism. The element $Z(s)$ acts on $S_j$ by a scalar $\omega_j(s)$. This scalar is a matrix
coefficient of $Z(s)$, so that it is a polynomial in $s$, and $\omega_j(0)$ is the scalar by which
$b(v)^p$ acts on $S_j$.

Let again $s\ne0$, and choose a composition series of the fibre of $U(L')$ at $s^p\zeta$ as a
module over itself. Each of its factors is a simple module of $\bar U_s$, which corresponds through
$\bar\mu_s$ to one of the modules $S_j$, and $z$ acts on it by the scalar $s^p\omega_j(s)$. The
characteristic polynomial $H'_z(T)(s^p\zeta)$ of $z$ on this fibre is therefore a product of $d$
factors $T-s^p\omega_j(s)$. In other words $H'_{z,\zeta}(s^p,T)$ is a product of $d$ factors
$T-\omega_j(s)$, and it divides
\[
    G(s,T)=\prod_{j=1}^m\big(T-\omega_j(s)\big)^d.
\]
This holds for all $s\ne0$. The polynomial $H'_{z,\zeta}(s^p,T)$ is monic in $T$, and its
coefficients are polynomials in $s$. The remainder of the division of $G$ by it is a polynomial
in $s$ and $T$ which vanishes for all $s\ne0$, hence identically. At $s=0$ we find that
$H'_{z,\zeta}(0,T)$ divides $\prod_j(T-\omega_j(0))^d$. Its root $\chi(A_1v)^p$ is therefore equal
to $\omega_j(0)$ for some $j$, that is, to the scalar by which $b(v)^p$ acts on the simple module
$S_j$ of the fibre $\bar U$ at $\zeta_\chi$.
\end{proof}

What this section uses of $\Psi$ is symmetric: Theorem~\ref{thm:transport}(1) and~(2),
Corollary~\ref{cor:locnil} and Lemmas~\ref{lem:freeze} and~\ref{lem:mod} hold for $\Psi^{-1}$ with
the roles of $L$ and $L'$ exchanged. Hence so do all the statements of this section, for the
modular Lie isomorphism of $\Psi^{-1}$, for the maps which it induces from $\s'$ to $\s$ and from
$V'_L$ to $V_L$, and for $b^{-1}$ in place of $b$.

\section{Invariants in \texorpdfstring{$U(\s)$}{U(s)} in large characteristic}\label{sec:levi}

Let $k$ be a field of characteristic zero with its reductions, as in
Subsection~\ref{ssec:reductions}, and let $\s$ be a semisimple Lie algebra over $k$. We describe,
in the reductions with $p$ large, the elements of $U(\s)$ which are invariant under the simply
connected group. The result, Lemma~\ref{lem:Veld}, is used in
Sections~\ref{sec:scalars},~\ref{sec:verma} and~\ref{sec:paths}, where $\s$ is a Levi factor.

We take the finite extension $k_1$ of $k$ so large that $\s$ splits over $k_1$, and we include a
Chevalley basis of $\s\otimes k_1$ in the finite data. The elements of this basis which are not
root vectors are denoted by $h_1,\dots,h_r$, and $\W$ is the Weyl group. The Chevalley basis spans
a Lie algebra $\s_\Z$ over $\Z$, which is the direct sum of the spans $\nm_\Z$, $\car_\Z$ and
$\n^{+}_\Z$ of the root vectors of the negative roots, of $h_1,\dots,h_r$ and of the root vectors
of the positive roots. For a commutative ring $R$ we put $\s_R=\s_\Z\otimes R$, and similarly for
the three summands. The \emph{Harish-Chandra homomorphism} of $\s_R$ is obtained by composing the
projection of $U(\s_R)$ onto $U(\car_R)=\Sym(\car_R)$ along $\nm_RU(\s_R)+U(\s_R)\n^{+}_R$ with the
automorphism of $\Sym(\car_R)$ which sends $h\in\car_R$ to $h-\rho(h)$. Here $\rho$ is the half sum
of the positive roots, which takes the value $1$ at each $h_i$. The Harish-Chandra homomorphism is
compatible with every change of the ring $R$.

In a reduction, the Lie algebra over $\Om_p$ obtained from $\s$ is $\s_{\Om_p}$. It is the Lie
algebra of the simply connected semisimple group $S$ over $\Om_p$ with the same root system, which
acts on $U(\s_{\Om_p})$ through the adjoint action.

\begin{lemma}\label{lem:Veld}
There are central elements $z_1,\dots,z_r$ of $U(\s_\Q)$ and an integer $N\geq1$ such that
$z_i\in U(\s_{\Z[1/N]})$ for all $i$ and such that, for $p$ large, the reductions
$\bar z_1,\dots,\bar z_r$ of these elements in $U(\s_{\Om_p})$ and their Harish-Chandra images
$\bar f_1,\dots,\bar f_r$ have the following properties.
\begin{enumerate}
\item The algebra $\Sym(\car_{\Om_p})^{\W}$ is generated by $\bar f_1,\dots,\bar f_r$.
\item The algebra of invariants of $S$ in $U(\s_{\Om_p})$ is generated by
$\bar z_1,\dots,\bar z_r$, and the Harish-Chandra homomorphism restricts to an isomorphism of
algebras from it onto $\Sym(\car_{\Om_p})^{\W}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Over $\Q$ the Harish-Chandra homomorphism maps the centre of $U(\s_\Q)$ isomorphically onto the
algebra of invariants $\Sym(\car_\Q)^{\W}$, which is a polynomial algebra on $r$ homogeneous
generators $f_1,\dots,f_r$~\cite{Dixmier}. Let $z_i$ be the central element whose Harish-Chandra
image is $f_i$. The ring $\Sym(\car_\Z)^{\W}$ is finitely generated, being the ring of invariants
of a finite group which acts on a finitely generated algebra over the noetherian ring $\Z$, and
each of its generators is a polynomial in the $f_i$ with rational coefficients. Hence there is an
integer $N\geq1$ such that
\[
    z_i\in U(\s_{\Z[1/N]}),\quad f_i\in\Sym(\car_{\Z[1/N]})\quad\text{and}\quad
    \Sym(\car_\Z)^{\W}\subseteq\Z[1/N][f_1,\dots,f_r] .
\]
Let $p$ be a prime which does not divide $N|\W|$ and is larger than the Coxeter numbers of the
simple factors of $\s$. The reduction $\bar f_i$ of $f_i$ is the Harish-Chandra image of
$\bar z_i$.

Let $\bar F$ be an invariant of $\W$ in $\Sym(\car_{\Fp})$, and let $F\in\Sym(\car_\Z)$ be a lift
of $\bar F$. The element $\sum_{w\in\W}wF$ is invariant, so that it is a polynomial in the $f_i$
with coefficients in $\Z[1/N]$, and its reduction is $|\W|\bar F$. Hence $\bar F$ is a polynomial
in the $\bar f_i$ with coefficients in $\Fp$. Thus $\Sym(\car_{\Fp})^{\W}$ is generated by the
$\bar f_i$, and~(1) follows by extension of scalars.

The elements $\bar z_i$ are invariant under $S$. Indeed, the group $S$ is generated by its root
subgroups, and an element of the root subgroup of a root $\alpha$ acts on $U(\s_{\Om_p})$ by an
operator of the form $\sum_jc^jD_\alpha^{(j)}$ with $c\in\Om_p$, where the divided powers
$D_\alpha^{(j)}=(\ad e_\alpha)^j/j!$ of the root vector $e_\alpha$ of the Chevalley basis preserve
$U(\s_\Z)$. Since the $z_i$ are central in characteristic zero, we have $D_\alpha^{(j)}z_i=0$ in
$U(\s_{\Z[1/N]})$ for $j\geq1$, and this persists after reduction.
By~\cite[Proposition~2.1]{Veldkamp}, which holds for a split semisimple group when $p$ does not
divide $|\W|$ and is larger than the Coxeter numbers of the simple factors, the Harish-Chandra
homomorphism restricts to an isomorphism of algebras from the algebra of invariants of $S$ in
$U(\s_{\Om_p})$ onto $\Sym(\car_{\Om_p})^{\W}$. By~(1) the images $\bar f_i$ of the $\bar z_i$
generate the latter, so that the $\bar z_i$ generate the former. This proves~(2).
\end{proof}

\section{Descent for isomorphisms between the nilshadows}\label{sec:closed}

We prove that $\g\iso\h$ over the ground field $k$ as soon as there is, over $\kb$, an isomorphism
between the nilshadows of Section~\ref{sec:repl} whose components on the Levi factor and on the
first layer are defined over $k$. This is Proposition~\ref{prop:prescribed}, which is applied in
Section~\ref{sec:scalars}.

Throughout the section we are in the situation of Section~\ref{sec:repl}. Thus $\g$ and $\h$ are
Lie algebras without nonzero semisimple ideals over a field $k$ of characteristic zero,
$\Phi\colon U(\g)\to U(\h)$ is an augmented isomorphism, $\iota\colon\tq\to\tq'$ is the linear
isomorphism of Proposition~\ref{prop:N}, and $\Lo=\s\ltimes\uu$ and $(L')^{\circ}=\s'\ltimes\uu'$
are the nilshadows, the second one being built with the lifts $x'_{\iota t}$. They come with the
projections $\pi\colon\Lo\to\tq$ and $\pi'\colon(L')^{\circ}\to\tq'$, with the operators $S_t$ and
$S'_{t'}$, for $t\in\tq$ and $t'\in\tq'$, and with the first layers $V_L=\uu/[\uu,\uu]$ and
$V'_L=\uu'/[\uu',\uu']$. All these objects are defined over $k$. An isomorphism of Lie algebras
$A\colon\Lo\to(L')^{\circ}$ with $A(\uu)=\uu'$ induces an isomorphism from $\s=\Lo/\uu$ onto
$\s'=(L')^{\circ}/\uu'$ and a linear isomorphism from $V_L$ onto $V'_L$.

The operators $S_t$ on $\Lo$ are semisimple, they commute with each other and depend linearly on
$t$, they vanish on $\s\oplus Y$, and they preserve $\n$. They are derivations of $\Lo$, by
Lemma~\ref{lem:lifts}: they are derivations of $\n$, they commute with the operators $\nu_u$ and
with $\ad\s$, and they vanish on the elements $C_{uv}$. Hence they preserve $\uu$ and $[\uu,\uu]$,
and they act on $V_L$. The same holds for the operators $S'_{t'}$ on $(L')^{\circ}$.

\begin{lemma}[Torus conjugacy]\label{lem:torusconj}
Let $A_0\colon\Lo\to(L')^{\circ}$ be an isomorphism of Lie algebras over $\kb$ such that
$A_0(\uu)=\uu'$ and $\pi'A_0=\iota\pi$, and such that the map $A_1\colon V_L\to V'_L$ induced by
$A_0$ satisfies $A_1S_t=S'_{\iota t}A_1$ for all $t\in\tq$. Then there is an automorphism
$\kappa$ of the Lie algebra $(L')^{\circ}$ over $\kb$, with $\kappa(\uu')=\uu'$ and
$\pi'\kappa=\pi'$, which induces the identity on $(L')^{\circ}/\uu'$ and on $V'_L$, such that
$\kappa A_0S_t=S'_{\iota t}\kappa A_0$ for all $t\in\tq$.
\end{lemma}

\begin{proof}
We work over $\kb$. Since the operators $S_t$ commute, are semisimple and depend linearly on $t$,
the space $\Lo$ is the direct sum of the joint eigenspaces
\[
    \Lo_\nu=\{x\in\Lo\mid S_tx=\nu(t)x\text{ for all }t\in\tq\} ,
\]
where $\nu$ runs over the linear forms on $\tq$, and
$[\Lo_\nu,\Lo_{\nu'}]\subseteq\Lo_{\nu+\nu'}$ because the $S_t$ are derivations. In the same way
$(L')^{\circ}$ is the direct sum of the spaces $(L')^{\circ}_\nu$ on which $S'_{\iota t}$ acts by
$\nu(t)$ for all $t\in\tq$, and
$[(L')^{\circ}_\nu,(L')^{\circ}_{\nu'}]\subseteq(L')^{\circ}_{\nu+\nu'}$. Let $X$ be the group of
linear forms on $\tq$ generated by the forms $\nu$ such that $\Lo_\nu\neq0$ or
$(L')^{\circ}_\nu\neq0$. It is finitely generated and torsion-free, hence free of finite rank.
Let $\mathbb{S}$ be the torus over $\kb$ with character group $X$, and write $\nu(s)$ for the
value of the character $\nu\in X$ at $s\in\mathbb{S}$. For $s\in\mathbb{S}$ let $\rho(s)$ be the
linear automorphism of $\Lo$ which is the multiplication by $\nu(s)$ on $\Lo_\nu$, and let
$\rho'(s)$ be the linear automorphism of $(L')^{\circ}$ which is the multiplication by $\nu(s)$
on $(L')^{\circ}_\nu$. By the inclusions above, $\rho(s)$ and $\rho'(s)$ are automorphisms of Lie
algebras. Distinct elements of $X$ are distinct characters of $\mathbb{S}$. Consequently
a linear map $C\colon\Lo\to(L')^{\circ}$ satisfies $C\rho(s)=\rho'(s)C$ for all $s\in\mathbb{S}$
if and only if it maps $\Lo_\nu$ into $(L')^{\circ}_\nu$ for every $\nu$, that is, if and only if
$CS_t=S'_{\iota t}C$ for all $t\in\tq$.

Let $\mathcal{G}$ be the algebraic group of the automorphisms $g$ of the Lie algebra
$(L')^{\circ}$ such that $g(\uu')=\uu'$ and $\pi'g=\pi'$, and let $\mathcal{K}$ be the closed
normal subgroup of the elements of $\mathcal{G}$ which induce the identity on
$(L')^{\circ}/\uu'$ and on $V'_L$. The group $\mathcal{K}$ is unipotent. Indeed, consider the flag
\[
    (L')^{\circ}\supseteq\uu'=\gamma_1\uu'\supseteq\gamma_2\uu'\supseteq\dots
    \supseteq\gamma_c\uu'\supseteq\gamma_{c+1}\uu'=0
\]
given by the lower central series of $\uu'$, with the notation of Lemma~\ref{lem:PBW}, and let
$g\in\mathcal{K}$. For $i\geq2$ the space $\gamma_i\uu'/\gamma_{i+1}\uu'$ is spanned by the
classes of the iterated brackets $[v_1,[v_2,\dots,[v_{i-1},v_i]\dots]]$ with
$v_1,\dots,v_i\in\uu'$, and the class of such a bracket only depends on the classes of the $v_j$
in $V'_L=\uu'/\gamma_2\uu'$. As $g$ is an automorphism which fixes these classes, it acts
trivially on $\gamma_i\uu'/\gamma_{i+1}\uu'$. Thus $g-1$ maps each term of the flag into the next
one, and $g$ is unipotent.

For $s\in\mathbb{S}$ put $\rho''(s)=A_0\rho(s)A_0^{-1}$. We claim that $\rho'(s)$ and $\rho''(s)$
belong to $\mathcal{G}$ and that $\rho''(s)\in\rho'(s)\mathcal{K}$. The operators $S_t$ vanish on
$\s\oplus Y$ and preserve $\n$, so that $\Lo_\nu\subseteq\n$ for $\nu\neq0$. Hence $\rho(s)-1$
maps $\Lo$ into $\n$, which is contained in $\uu$ and in the kernel of $\pi$. For the same reason
$\rho'(s)-1$ maps $(L')^{\circ}$ into $\n'$, which is contained in $\uu'$ and in the kernel of
$\pi'$. Since $A_0(\uu)=\uu'$ and $\pi'A_0=\iota\pi$, the map
$\rho''(s)-1=A_0(\rho(s)-1)A_0^{-1}$ takes its values in $A_0(\n)$, which is also contained in
$\uu'$ and in the kernel of $\pi'$. Thus $\rho'(s)$ and $\rho''(s)$ belong to $\mathcal{G}$ and
induce the identity on $(L')^{\circ}/\uu'$. They induce the same map on $V'_L$. Indeed,
$\rho(s)$ induces on $V_L$ the multiplication by $\nu(s)$ on the joint eigenspace of weight $\nu$
of the operators $S_t$. By hypothesis $A_1$ maps this eigenspace onto the joint eigenspace of
weight $\nu$ of the operators $S'_{\iota t}$ in $V'_L$, on which $\rho'(s)$ induces the
multiplication by $\nu(s)$ as well. This proves the claim.

The images $T'=\rho'(\mathbb{S})$ and $T''=\rho''(\mathbb{S})$ are tori in $\mathcal{G}$. The
group $\mathcal{K}$ is connected, because it is unipotent and the characteristic is zero, and it
is normal in $\mathcal{G}$. Hence $\mathcal{H}=\mathcal{K}T'$ is a closed connected subgroup of
$\mathcal{G}$, and $\mathcal{H}=\mathcal{K}T''$ by the claim. A torus in $\mathcal{H}$ meets the
unipotent group $\mathcal{K}$ trivially. Let $T$ be a torus in $\mathcal{H}$ which contains $T'$.
Every $x\in T$ is of the form $x=gx'$ with $g\in\mathcal{K}$ and $x'\in T'$, and then
$g=xx'^{-1}$ lies in $T\cap\mathcal{K}$, so that $x=x'$. Thus $T'$ is a maximal torus of
$\mathcal{H}$, and so is $T''$ by the same argument. The maximal tori of $\mathcal{H}$ are
conjugate under $\mathcal{H}$~\cite[Theorem~17.10]{Milne}. Since $\mathcal{H}=T'\mathcal{K}$,
there is therefore an element $\kappa$ of $\mathcal{K}$ with $\kappa T''\kappa^{-1}=T'$.

Let $s\in\mathbb{S}$. The element $\kappa\rho''(s)\kappa^{-1}$ lies in $T'$, and it lies in
$\rho''(s)\mathcal{K}=\rho'(s)\mathcal{K}$ because $\mathcal{K}$ is normal in $\mathcal{G}$. As
$T'\cap\mathcal{K}=1$, it is equal to $\rho'(s)$. Hence $\kappa A_0\rho(s)=\rho'(s)\kappa A_0$
for all $s\in\mathbb{S}$, and by the first part of the proof $\kappa A_0S_t=S'_{\iota t}\kappa A_0$
for all $t\in\tq$. The other properties of $\kappa$ hold because $\kappa\in\mathcal{K}$.
\end{proof}

\begin{proposition}\label{prop:prescribed}
Let $\gamma\colon\s\to\s'$ be an isomorphism of Lie algebras and $B\colon V_L\to V'_L$ a linear
isomorphism, both defined over $k$, such that $BS_t=S'_{\iota t}B$ for all $t\in\tq$. Suppose that
over $\kb$ there is an isomorphism of Lie algebras $A_0\colon\Lo\to(L')^{\circ}$ with
$A_0(\uu)=\uu'$ and $\pi'A_0=\iota\pi$ which induces $\gamma$ on $\s=\Lo/\uu$ and $B$ on $V_L$.
Then $\g\iso\h$ over $k$.
\end{proposition}

\begin{proof}
The map induced by $A_0$ on $V_L$ is $B$, so that Lemma~\ref{lem:torusconj} applies to $A_0$. Let
$\kappa$ be the automorphism which it provides. The isomorphism $\kappa A_0$ maps $\uu$ onto
$\uu'$, it satisfies $\pi'\kappa A_0=\iota\pi$ and $\kappa A_0S_t=S'_{\iota t}\kappa A_0$ for all
$t\in\tq$, and it still induces $\gamma$ on $\s$ and $B$ on $V_L$.

Let $\mathsf{X}$ be the set of the isomorphisms of Lie algebras $A\colon\Lo\to(L')^{\circ}$ over
$\kb$ which induce $\gamma$ on $\s$ and $B$ on $V_L$ and satisfy $A(\uu)=\uu'$, $\pi'A=\iota\pi$
and $AS_t=S'_{\iota t}A$ for all $t\in\tq$. It contains $\kappa A_0$. Let $\mathsf{U}$ be the group
of the automorphisms $u$ of the Lie algebra $(L')^{\circ}$ over $\kb$ which induce the identity on
$(L')^{\circ}/\uu'$ and on $V'_L$ and satisfy $u(\uu')=\uu'$, $\pi'u=\pi'$ and
$uS'_{t'}=S'_{t'}u$ for all $t'\in\tq'$. For $u\in\mathsf{U}$ and $A,A'\in\mathsf{X}$ we have
$uA\in\mathsf{X}$ and $A'A^{-1}\in\mathsf{U}$. The first assertion is immediate. For the second
one, $A'A^{-1}$ is an automorphism of $(L')^{\circ}$ which preserves $\uu'$ and induces
$\gamma\gamma^{-1}=\id$ on $(L')^{\circ}/\uu'$ and $BB^{-1}=\id$ on $V'_L$, and
\[
    \pi'A'A^{-1}=\iota\pi A^{-1}=\pi'AA^{-1}=\pi',\qquad
    A'A^{-1}S'_{\iota t}=A'S_tA^{-1}=S'_{\iota t}A'A^{-1} ,
\]
where $\iota t$ runs through $\tq'$ because $\iota$ is surjective.

The conditions which define $\mathsf{U}$ are polynomial equations with coefficients in $k$ in the
entries of the matrix of $u$ in a basis of $(L')^{\circ}$ over $k$. Hence $\mathsf{U}$ is the group
of the $\kb$-points of a linear algebraic group over $k$. It is contained in the group
$\mathcal{K}$ of the proof of Lemma~\ref{lem:torusconj}, so that it is unipotent, and it is
connected because the characteristic is zero. Therefore $H^1(k,\mathsf{U})$ is
trivial~\cite[Chapter~III, \S2.1, Proposition~6]{Serre}.

The group $\Gk=\Gal(\kb/k)$ acts on the linear maps $M\otimes\kb\to M'\otimes\kb$, for vector
spaces $M$ and $M'$ of finite dimension over $k$, through the entries of their matrices in bases
over $k$, and such a map is defined over $k$ if and only if it is fixed by $\Gk$. As $\gamma$, $B$
and the objects attached to the nilshadows are defined over $k$, the set $\mathsf{X}$ is stable
under $\Gk$. Choose $A\in\mathsf{X}$ and put $a_\sigma=A\,\sigma(A)^{-1}$ for $\sigma\in\Gk$. This
is an element of $\mathsf{U}$, which only depends on the restriction of $\sigma$ to a finite
extension of $k$ over which $A$ is defined, and
\[
    a_{\sigma\tau}=A\,\sigma(A)^{-1}\,\sigma\bigl(A\,\tau(A)^{-1}\bigr)=a_\sigma\,\sigma(a_\tau)
    \qquad\text{for }\sigma,\tau\in\Gk .
\]
Thus $\sigma\mapsto a_\sigma$ is a continuous cocycle of $\Gk$ with values in $\mathsf{U}$. Since
$H^1(k,\mathsf{U})$ is trivial, there is an element $c$ of $\mathsf{U}$ with
$a_\sigma=c^{-1}\sigma(c)$ for all $\sigma\in\Gk$. Then $\sigma(cA)=cA$ for all $\sigma$, so that
the element $cA$ of $\mathsf{X}$ is defined over $k$.

Thus $cA$ is an isomorphism of Lie algebras $\Lo\to(L')^{\circ}$ over $k$ with $\pi'cA=\iota\pi$
and $cAS_t=S'_{\iota t}cA$ for all $t\in\tq$. By Proposition~\ref{prop:twist}, when it is read
through the linear bijections $\g\to\Lo$ and $\h\to(L')^{\circ}$ of that proposition, it is an
isomorphism of Lie algebras $\g\to\h$ over $k$.
\end{proof}

\section{The first layer of the transported isomorphism}\label{sec:layer}

This section opens the proof of Theorem~\ref{thm:reduction}, which occupies Sections~\ref{sec:layer}
to~\ref{sec:twist}. The modular Lie isomorphisms of Section~\ref{sec:lin} are defined over
algebraically closed fields of characteristic $p$, and by themselves they do not produce an
isomorphism over $k$. We compare them with data in characteristic zero, which we extract here from
the transported isomorphism $\Psi$: an isomorphism $\alpha_0$ between the enveloping algebras of the
Levi factors (Proposition~\ref{prop:tensor}), which becomes an automorphism $\alpha$ fixing the
centre once the Levi factors are identified, a bijection $b$ between the bimodules generated by the
first layers which is twisted by $\alpha$ (Lemma~\ref{lem:twisted}), and an isomorphism $B^\circ$
between the first layers which is defined over $k$ (Lemma~\ref{lem:comparison}). The main results
are Proposition~\ref{prop:mix}, by which all the diagonal blocks of $b$ of a given simple type act
by the same scalars on the Cartan components of tensor products, and Lemma~\ref{lem:row}, which
turns this into identities in the enveloping algebra which persist in the reductions. The
notation of this section is used until Section~\ref{sec:twist}.

\subsection{The standing situation}\label{ssec:standing}
Throughout Sections~\ref{sec:layer} to~\ref{sec:twist} we fix the following data. Let $k$ be a field
of characteristic zero, with algebraic closure $\kb$ and Galois group $\Gk=\Gal(\kb/k)$. Let $\g$
and $\h$ be finite-dimensional Lie algebras over $k$ without nonzero semisimple ideals, and let
$\Phi\colon U(\g)\to U(\h)$ be an augmented isomorphism of $k$-algebras. We use the objects attached
to $\g$, to $\h$ and to $\Phi$ in Sections~\ref{sec:ideals} and~\ref{sec:repl}, where the base field
is denoted by $K$, with primes for those of $\h$. Thus $\s$ is a Levi factor of $\g$, the abelian
Lie algebra $\tq$ is the quotient of the radical by the nilradical, and $\iota\colon\tq\to\tq'$ is
the linear isomorphism of Proposition~\ref{prop:N}. The nilshadow of $\g$ is $\Lo=\s\ltimes\uu$,
with its projection $\pi\colon\Lo\to\tq$ and its derivations $S_t$, for $t\in\tq$, and the nilshadow
$(L')^\circ=\s'\ltimes\uu'$ of $\h$ is built with the lifts $x'_{\iota t}$. The hull of the
nilshadow is $L=\lL\ltimes\uu$ with $\lL=\s\oplus\dd$, where $\dd$ is the Lie algebra of the torus
$D$. The torus $\Tor=D\times T_\bbb$ acts on $L$ by automorphisms, trivially on $\lL$, and the tori
$D$ and $\Tor$ are the same for $\g$ and for $\h$, so that $\lL'=\s'\oplus\dd$. We write
$N_L=U(L)\uu$ and $N'_L=U(L')\uu'$, so that $U(L)/N_L=U(\lL)$, and we abbreviate
\[
    V=V_L=\uu/[\uu,\uu],
    \qquad
    V'=V'_L=\uu'/[\uu',\uu'],
    \qquad
    U=U(\s).
\]
The \emph{first layers} $V$ and $V'$ are modules over $\lL$ and $\lL'$, and $\Tor$ acts on them. The
letter $V$, which denotes the first layer of the nilradical in Sections~\ref{sec:ideals}
to~\ref{sec:repl}, has this new meaning from now on. The centre of $U$ is denoted by $Z(U)$. For a
vector space or an algebra $E$ over $k$ we write $E_{\kb}=E\otimes_k\kb$, and similarly for other
extensions of scalars.

Finally we fix an augmented isomorphism of $k$-algebras $\Psi\colon U(L)\to U(L')$ with the
properties~(1) to~(4) of Theorem~\ref{thm:transport}, and we denote by
$\bar\Psi\colon U(\lL)\to U(\lL')$ the isomorphism which it induces modulo $N_L$ and $N'_L$. The
\defn{standing situation} consists of the field $k$, of the Lie algebras $\g$ and $\h$, of the
isomorphism $\Phi$ and of the objects just described. The results of Sections~\ref{sec:modp}
to~\ref{sec:lin} apply to $\Psi$, in the reductions of Subsection~\ref{ssec:reductions}. In those
sections the algebraic closure $\kb$ of $k$ is denoted by $\Om$. We write $\kk$ for the
algebraically closed field of characteristic $p$ of a reduction, which is denoted by $\Om_p$
there, and \emph{for $p$ large} has the meaning fixed in Subsection~\ref{ssec:reductions}.

\subsection{The map induced on the reductive quotients}
Since $\dd$ is abelian and commutes with $\s$, we have $U(\lL)=U(\s)\otimes\Sym\dd$ and
$U(\lL')=U(\s')\otimes\Sym\dd$. By the first property of Theorem~\ref{thm:transport} the isomorphism
$\bar\Psi$ fixes the elements of $\dd$.

\begin{proposition}\label{prop:tensor}
The isomorphism $\bar\Psi$ maps $U(\s)$ onto $U(\s')$, and it is the identity on $\Sym\dd$. Hence
\[
    \bar\Psi=\alpha_0\otimes\id,
    \qquad\text{where}\quad
    \alpha_0=\bar\Psi|_{U(\s)}\colon U(\s)\to U(\s')
\]
is an augmented isomorphism of $k$-algebras. Moreover, in every reduction with $p$ large, $\alpha_0$
maps the $p$-centre of $U(\s)$ onto the $p$-centre of $U(\s')$.
\end{proposition}

\begin{proof}
Let $k_1$ be the finite extension of $k$ of Subsection~\ref{ssec:reductions}, over which $\s$,
$\s'$ and the torus $D$ are split. We use the Chevalley bases of $\s_{k_1}$ and of $\s'_{k_1}$
which were fixed there, and the basis $\delta_1,\dots,\delta_n$ of $\dd_{k_1}$ which consists of
the differentials of the basis of the cocharacters of $D$ fixed there. Then
$U(\lL')_{k_1}$ is the polynomial algebra $U(\s')_{k_1}[\delta_1,\dots,\delta_n]$ in $n$ central
variables over a domain. We write $\deg_i$ for the degree in $\delta_i$, which is additive on
products of nonzero elements, and $\partial_i$ for the partial derivative with respect to
$\delta_i$, which is a derivation of this algebra.

Let $x$ be a root vector of the Chevalley basis of $\s_{k_1}$ and put $b=\bar\Psi(x)$. The operator
$\ad x$ is nilpotent on $\lL_{k_1}$, hence locally nilpotent on $U(\lL)_{k_1}$, and $\bar\Psi$ is an
isomorphism of algebras. Therefore $\ad b$ is locally nilpotent, and there is an integer $N$ with
\begin{equation}\label{eq:tensorfreeze}
    (\ad b)^N\partial_i(b)=0
    \qquad\text{for }i=1,\dots,n .
\end{equation}
We include the identities~\eqref{eq:tensorfreeze} in the finite data, and we consider a reduction
with $p>N$ and $p>\deg_ib$ for all $i$. We keep the notation $b$ and $\partial_i$ for the
reductions, which live in $U(\lL'_{\kk})=U(\s'_{\kk})[\delta_1,\dots,\delta_n]$, so that
$\deg_ib<p$. The $p$-map of $\lL'_{\kk}$ vanishes on root vectors and fixes the elements
$\delta_i$, by Subsection~\ref{ssec:restricted}. Thus $\xi_x=x^p$ and
$\xi_{\delta_i}=\delta_i^p-\delta_i$, and the $p$-centre of $U(\lL'_{\kk})$ is the polynomial
algebra
$P_{\lL'}=P_{\s'}[\xi_{\delta_1},\dots,\xi_{\delta_n}]$, where $P_{\s'}$ is the $p$-centre of
$U(\s'_{\kk})$. The elements $\xi_{\delta_i}$ are algebraically independent over $U(\s'_{\kk})$, and
consequently
\begin{equation}\label{v2:pcentre}
    P_{\lL'}\cap U(\s'_{\kk})=P_{\s'} .
\end{equation}
By Lemma~\ref{lem:mod} the isomorphism $\bar\Psi$ maps the $p$-centre $P_\lL$ of $U(\lL_{\kk})$ onto
$P_{\lL'}$. Hence $b^p=\bar\Psi(\xi_x)$ lies in $P_{\lL'}$, that is,
$b^p=F(\xi_{\delta_1},\dots,\xi_{\delta_n})$ for a unique polynomial $F$ in $n$ variables
$T_1,\dots,T_n$ with coefficients in $P_{\s'}$. On the other hand the identity~\eqref{eq:freeze},
applied to the derivation $\partial_i$, and~\eqref{eq:tensorfreeze} give
$\partial_i(b^p)=(\ad b)^{p-1}\partial_i(b)=0$, since $p-1\geq N$. Now $\partial_i$ vanishes on
$P_{\s'}$, and $\partial_i(\xi_{\delta_l})$ is equal to $-1$ if $l=i$ and to $0$ otherwise.
Therefore $\partial_i(b^p)$ is the value at the $\xi_{\delta_l}$ of the polynomial
$-\partial F/\partial T_i$. It follows that all the partial derivatives of $F$ vanish, that is, $F$
is a polynomial in $T_1^p,\dots,T_n^p$. Since $\xi_{\delta_i}$ is monic of degree $p$ in $\delta_i$,
since the elements $\xi_{\delta_l}$ with $l\neq i$ do not involve $\delta_i$, and by the algebraic
independence, the degree of $F(\xi_{\delta_1},\dots,\xi_{\delta_n})$ in $\delta_i$ is $p$ times the
degree of $F$ in $T_i$. Hence $\deg_i(b^p)$ is a multiple of $p^2$. As $\deg_i(b^p)=p\deg_ib<p^2$,
we get $\deg_ib=0$ for every $i$, that is, the reduction of $b$ lies in $U(\s'_{\kk})$.

We return to characteristic zero. If $b$ did not lie in $U(\s')_{k_1}$, one of its coefficients on a
monomial which involves some $\delta_i$ would be different from zero. Adding this coefficient to the
prescribed nonzero elements, we would obtain reductions with $p$ arbitrarily large in which the
reduction of $b$ involves $\delta_i$, in contradiction with what we have proved. Hence
$\bar\Psi(x)\in U(\s')_{k_1}$ for every root vector $x$. The root vectors generate the Lie algebra
$\s_{k_1}$, so that $\bar\Psi$ maps $U(\s)$ into $U(\s')_{k_1}\cap U(\lL')=U(\s')$. The same
argument applies to $\bar\Psi^{-1}$, which maps $P_{\lL'}$ onto $P_\lL$ in the reductions, and shows
that it maps $U(\s')$ into $U(\s)$. Therefore $\bar\Psi(U(\s))=U(\s')$. Together with
$\bar\Psi(\delta)=\delta$ for $\delta\in\dd$ this gives $\bar\Psi=\alpha_0\otimes\id$, and
$\alpha_0$ is augmented because $\Psi$ is.

Finally, consider a reduction with $p$ large. The $p$-centre $P_\s$ of $U(\s_{\kk})$ is contained in
$P_\lL$, so that Lemma~\ref{lem:mod} and~\eqref{v2:pcentre} give
$\alpha_0(P_\s)\subseteq P_{\lL'}\cap U(\s'_{\kk})=P_{\s'}$. The same argument for $\alpha_0^{-1}$
gives the opposite inclusion.
\end{proof}

\begin{definition}\label{def:comparison}
Let $\s$ and $\s'$ be semisimple Lie algebras over $k$. An isomorphism of $k$-algebras
$\varphi\colon U(\s)\to U(\s')$ is \defn{induced on the centre by a Lie isomorphism over $k$} if
there is an isomorphism of Lie algebras $\theta\colon\s\to\s'$ over $k$ such that
\[
    U(\theta)(z)=\varphi(z)
    \qquad\text{for all }z\in Z(U(\s)),
\]
where $U(\theta)\colon U(\s)\to U(\s')$ is the isomorphism of algebras which extends $\theta$.
\end{definition}

By Lemma~\ref{lem:polo} this is a condition on the field of definition of $\theta$ only. Every
isomorphism of $k$-algebras $U(\s)\to U(\s')$ satisfies it (Theorem~\ref{thm:comparison}). The proof
of this theorem, in Sections~\ref{sec:semisimple} to~\ref{sec:classical}, does not depend on
Sections~\ref{sec:layer} to~\ref{sec:twist}, in which the property is a hypothesis.

\subsection{The identification of the Levi factors}\label{ssec:identified}
From now on, and until the end of Section~\ref{sec:twist}, we assume in addition to the standing
situation that \emph{the isomorphism $\alpha_0$ of Proposition~\ref{prop:tensor} is induced on the
centre by a Lie isomorphism over $k$}, and we fix an isomorphism of Lie algebras
$\theta\colon\s\to\s'$ over $k$ with $U(\theta)=\alpha_0$ on $Z(U)$. We use $\theta$ to identify
$\s'$ with $\s$. Accordingly $\lL'$ is identified with $\lL$, the Lie algebra $\s$ acts on $\uu'$
and on $V'$ through $\theta$, and $V'$ is a module over $\lL$. Under this identification $\alpha_0$
becomes $\alpha=U(\theta)^{-1}\alpha_0$, an augmented automorphism of the $k$-algebra $U=U(\s)$
which fixes every element of the centre $Z(U)$, and $\bar\Psi$ becomes the automorphism
$\alpha\otimes\id$ of $U(\lL)=U\otimes\Sym\dd$. We write $\alpha$ also for the automorphism
$\alpha\otimes\id$ of $U(\lL)$. For $p$ large the centre of $\s_{\kk}$ is trivial, so that the
$p$-map of $\s_{\kk}$ is determined by the Lie bracket and the reduction of $\theta$ respects the
$p$-maps. Hence Proposition~\ref{prop:tensor} shows that, in every reduction with $p$ large,
$\alpha$ preserves the $p$-centre of $U(\s_{\kk})$. For a module $N$ over $U(\lL)$, or over $U$, we
denote by $N^\alpha$ the \emph{twisted module}, which is the vector space $N$ on which an element
$u$ acts as $\alpha(u)$ acts on $N$. We write $\rho_V$ and $\rho_{V'}$ for the representations of
$U(\lL)$ on $V$ and on $V'$. Both are semisimple as representations of $\s$, by Weyl's theorem, and
$\lL$ acts faithfully on $V$ and on $V'$ by Lemma~\ref{lem:faithful}.

\subsection{The twisted map between the first layers}
For every $\lL$-module $W$ the space $W\otimes U(\lL)$ is a bimodule over $U(\lL)$. The right action
is the multiplication on the second factor, and $x\in\lL$ acts on the left by the diagonal action
$x\cdot(w\otimes u)=xw\otimes u+w\otimes xu$, so that an element of $U(\lL)$ acts on the left
through its coproduct. We regard $W\otimes U(\lL)$ as a subspace of the enveloping algebra
$U(\lL\ltimes W)$ of the semidirect product in which $W$ is an abelian ideal, by sending
$w\otimes u$ to the product $wu$. By the Poincar\'e--Birkhoff--Witt theorem this map is injective,
and it is compatible with the left and right multiplications by elements of $U(\lL)$. By
Lemma~\ref{lem:PBW} and~\eqref{eq:diag} the bimodule $N_L/N_L^2$ is $V\otimes U(\lL)$. For $v\in V$
we write $b(v)=b(v\otimes1)$ when $b$ is a map defined on $V\otimes U(\lL)$.

\begin{lemma}\label{lem:twisted}
The isomorphism $\Psi$ induces a bijection
\[
    b\colon V\otimes U(\lL)\to V'\otimes U(\lL)
\]
between $N_L/N_L^2$ and $N'_L/N_L'^2$, which has the following properties.
\begin{enumerate}
\item The map $b$ is \defn{twisted} by $\alpha$, that is,
$b(x\cdot m\cdot u)=\alpha(x)\cdot b(m)\cdot\alpha(u)$ for all $x$, $u\in U(\lL)$ and all
$m\in V\otimes U(\lL)$.
\item The map $b$ commutes with the action of $\Tor$ on the first factors, and
$b(\delta v\otimes1)=(\rho_{V'}(\delta)\otimes\id)\,b(v\otimes1)$ for $\delta\in\dd$ and $v\in V$.
\item For every $v\in V$ the operator $\ad b(v)$ is locally nilpotent on $U(\lL\ltimes V')$.
\item Let $c$ be the nilpotency class of $\uu$. For $n>c$ and $v_1,\dots,v_n\in V$ we have
\[
    [b(v_1),[b(v_2),\dots,[b(v_{n-1}),b(v_n)]\dots]]=0
\]
in $U(\lL\ltimes V')$.
\end{enumerate}
The inverse map $b^{-1}$ is induced by $\Psi^{-1}$. It is twisted by $\alpha^{-1}$, and it has the
properties~(2), (3) and~(4) with the roles of $V$ and $V'$, and of $\uu$ and $\uu'$, exchanged. All
these statements remain true after extension of scalars to a field which contains $k$.
\end{lemma}

\begin{proof}
Corollary~\ref{cor:locnil} provides a bijection from $V\otimes U(\lL)$ onto $V'\otimes U(\lL')$
which is twisted by $\bar\Psi=\alpha_0\otimes\id$. The map $\id\otimes U(\theta)^{-1}\otimes\id$
identifies the bimodule $V'\otimes U(\lL')$ over $U(\lL')$ with the bimodule $V'\otimes U(\lL)$ over
$U(\lL)$, in which $\s$ acts on $V'$ through $\theta$, and it turns $\alpha_0\otimes\id$ into
$\alpha$. This gives~(1), and~(3) is the second assertion of the corollary. The torus $\Tor$ acts
trivially on $\lL$, so that it acts on $N_L/N_L^2=V\otimes U(\lL)$ through the first factor, and $b$
commutes with this action by the third property of Theorem~\ref{thm:transport}. The formula for
$\delta\in\dd$ follows from~(1). Indeed $\alpha$ fixes $\delta$, so that
\[
    b(\delta v\otimes1)=b\bigl(\delta\cdot(v\otimes1)-(v\otimes1)\cdot\delta\bigr)
    =\delta\cdot b(v)-b(v)\cdot\delta ,
\]
and for $w\otimes u\in V'\otimes U(\lL)$ the difference
$\delta\cdot(w\otimes u)-(w\otimes u)\cdot\delta$ is equal to $\delta w\otimes u$, because $\delta$
is central in $U(\lL)$.

For~(4) we use the isomorphism of graded algebras
$\gr\Psi\colon U(\lL\ltimes\gr\uu)\to U(\lL\ltimes\gr\uu')$ of the proof of
Corollary~\ref{cor:locnil}, which $\Psi$ induces on the graded algebras associated with the powers
of $N_L$ and of $N'_L$ and which is $b$ on the components of degree one, and the surjection
$U(\lL\ltimes\gr\uu')\to U(\lL\ltimes V')$, which is the identity on $V'\otimes U(\lL)$. In $\gr\uu$
the bracket $[v_1,[v_2,\dots,[v_{n-1},v_n]\dots]]$ of $n$ elements of degree one has degree $n$, and
it vanishes for $n>c$ because $\gr\uu$ has no component of degree larger than $c$. Applying
$\gr\Psi$ and then the surjection, we obtain~(4). Finally, $\Psi^{-1}$ is an isomorphism with
$\Psi^{-1}(N'_L)=N_L$ which induces $b^{-1}$, and all the arguments apply to it. They also apply to
the isomorphism obtained from $\Psi$ by extension of scalars, as Corollary~\ref{cor:locnil} does.
\end{proof}

\begin{lemma}\label{lem:components}
Let $V'=V'_1\oplus V'_2$ be a decomposition into $\lL$-submodules, over $k$ or over an extension of
$k$, and for $v\in V$ let $b_1(v)$ be the component of $b(v)$ in $V'_1\otimes U(\lL)$ along
$V'_2\otimes U(\lL)$. Then $\ad b_1(v)$ is locally nilpotent on $U(\lL\ltimes V')$, and
\[
    [b_1(v_1),[b_1(v_2),\dots,[b_1(v_{n-1}),b_1(v_n)]\dots]]=0
\]
for $n>c$ and $v_1,\dots,v_n\in V$. The image of $b_1(v)$ in $U(\lL\ltimes V'_1)$ has the same two
properties. The analogous statements hold for $b^{-1}$.
\end{lemma}

\begin{proof}
We grade the Lie algebra $\lL\ltimes V'$ by placing $\lL\oplus V'_1$ in degree zero and $V'_2$ in
degree one. This is a grading of Lie algebras, because $V'_1$ and $V'_2$ are stable under $\lL$ and
$V'$ is abelian, and it induces a grading of the enveloping algebra by nonnegative degrees. The
element $b(v)=b_1(v)+b_2(v)$ is the sum of a component of degree zero and of a component of degree
one. Let $y$ be homogeneous of degree $d$. All the terms of $(\ad b(v))^n(y)$ have degree at least
$d$, and the component of degree $d$ is $(\ad b_1(v))^n(y)$. By Lemma~\ref{lem:twisted} the former
vanishes for $n$ large. Hence so does the latter, and $\ad b_1(v)$ is locally nilpotent. In the same
way the iterated bracket of the elements $b_1(v_i)$ is the component of degree zero of the iterated
bracket of the elements $b(v_i)$, which vanishes for $n>c$. Finally $U(\lL\ltimes V'_1)$ is the
quotient of $U(\lL\ltimes V')$ by the ideal generated by $V'_2$, and both properties pass to the
image under a surjective homomorphism of algebras.
\end{proof}

\subsection{The comparison map}\label{v2:ssec:compmap}
Let $\varepsilon$ be the augmentation of $U(\lL)$. The \defn{right augmentation} of $b$ is the
linear map $B_0\colon V\to V'$ defined by $B_0(v)=(\id\otimes\varepsilon)(b(v))$. Since $\alpha$ is
augmented, the twisting property shows that $b$ maps $V\otimes\ker\varepsilon$ into
$V'\otimes\ker\varepsilon$, and the same holds for $b^{-1}$. Hence $b$ induces a bijection between
the quotients of $V\otimes U(\lL)$ and $V'\otimes U(\lL)$ by these subspaces, which are $V$ and
$V'$. This bijection is $B_0$, so that $B_0$ is a linear isomorphism, and the right augmentation of
$b^{-1}$ is $B_0^{-1}$. An element of $U(\lL)$ acts on the left on the quotient $V$ by its action on
the module $V$. Therefore the twisting property gives
\begin{equation}\label{eq:B0}
    B_0\,\rho_V(u)=\rho_{V'}(\alpha(u))\,B_0
    \qquad\text{for all }u\in U(\lL).
\end{equation}
In other words $B_0$ is an isomorphism from the $\lL$-module $V$ onto the twisted module
$V'^\alpha$. It commutes with $\dd$, on which $\alpha$ is the identity, and with $\Tor$, by the
second assertion of Lemma~\ref{lem:twisted}.

\begin{lemma}\label{lem:comparison}
Let $\mathcal E=\rho_{V'}(U)$ be the image of $U$ in $\End_k(V')$. There is an invertible element
$P$ of $\mathcal E$, defined over $k$, which is the identity on the subspace $V'^{\s}$ of
$\s$-invariants and satisfies
\begin{equation}\label{eq:P}
    \rho_{V'}(\alpha(x))\,P=P\,\rho_{V'}(x)
    \qquad\text{for all }x\in U .
\end{equation}
For every such $P$ the map
\[
    B^\circ=P^{-1}B_0\colon V\to V'
\]
is an isomorphism of $\lL$-modules over $k$, so that $B_0=PB^\circ$. It commutes with $\Tor$, and
$B^\circ S_t=S'_{\iota t}B^\circ$ on $V$ for all $t\in\tq$.
\end{lemma}

\begin{proof}
Over $\kb$ the $\s$-module $V'_{\kb}$ is a direct sum of simple modules $L_\mu$, where $\mu$ runs
through a finite set of isomorphism classes. Let $E$ be a finite-dimensional simple module of
$U_{\kb}$. The twisted module $E^\alpha$ is simple, and the centre $Z(U_{\kb})$ acts on it by the
same character as on $E$, because $\alpha$ fixes the centre. A finite-dimensional simple module is
determined up to isomorphism by its central character, by the theorem of
Harish-Chandra~\cite{Dixmier}. Hence $E^\alpha\iso E$, and the annihilators satisfy
$\alpha^{-1}(\operatorname{Ann}E)=\operatorname{Ann}E^\alpha=\operatorname{Ann}E$. The kernel of
$\rho_{V'}$ over $\kb$ is the intersection of the annihilators of the modules $L_\mu$, so that it is
stable under $\alpha$, and the same holds over $k$. Consequently there is an automorphism
$\bar\alpha$ of the $k$-algebra $\mathcal E$ with $\bar\alpha(\rho_{V'}(x))=\rho_{V'}(\alpha(x))$.
By the density theorem $\mathcal E_{\kb}$ is the product of the algebras $\End(L_\mu)$, each acting
on the isotypic component of its type. Hence $\mathcal E$ is a semisimple algebra. Since $\alpha$
preserves the annihilator of each $L_\mu$, the automorphism $\bar\alpha$ preserves each factor of
$\mathcal E_{\kb}$. Hence it fixes the units of these factors, which span the centre of
$\mathcal E_{\kb}$, and $\bar\alpha$ is the identity on the centre of $\mathcal E$. In particular it
preserves each simple factor of $\mathcal E$ and is linear over the centre of this factor. An
automorphism of a central simple algebra of finite dimension over a field is inner, by the theorem
of Skolem and Noether~\cite[Theorem~1.4]{KMRT}. Applied to each simple factor of $\mathcal E$ over
its centre, this shows that $\bar\alpha$ is the conjugation by an invertible element $P$ of
$\mathcal E$, which is~\eqref{eq:P}.

We normalise $P$ on the invariants. The projection $e_0$ of $V'$ onto $V'^{\s}$ along $\s V'$ is
defined over $k$, and over $\kb$ it is zero or the unit of the factor of $\mathcal E_{\kb}$ attached
to the trivial module. Hence it is a central idempotent of $\mathcal E$. Since $\rho_{V'}(x)$ acts
on $V'^{\s}$ by the scalar $\varepsilon(x)$, we have $Pe_0=ce_0$ with $c\in k^\times$ if $e_0\neq0$,
and $P(1-e_0)+e_0$ is the product of $P$ and of an invertible central element of $\mathcal E$. It is
an invertible solution of~\eqref{eq:P} which is the identity on $V'^{\s}$.

Let now $P$ be as in the statement and $B^\circ=P^{-1}B_0$. For $x\in U$ the relations~\eqref{eq:B0}
and~\eqref{eq:P} give
\[
    B^\circ\rho_V(x)=P^{-1}\rho_{V'}(\alpha(x))B_0=\rho_{V'}(x)P^{-1}B_0=\rho_{V'}(x)B^\circ ,
\]
so that $B^\circ$ is an isomorphism of $\s$-modules, defined over $k$. The torus $\Tor$ acts on $L'$
by automorphisms which fix $\lL$ pointwise. Hence its action on $V'$ commutes with the action of
$\lL$, and in particular with $P$. The same is true for $\dd$, which is central in $\lL$. As $B_0$
commutes with $\Tor$ and with $\dd$, so does $B^\circ$. Finally, by the construction of $\Tor$ in
Section~\ref{sec:repl}, over $\kb$ the operator $S_t$ on $V$ and the operator $S'_{\iota t}$ on $V'$
act by the same scalar on the weight spaces of each character of $\Tor$. Since $B^\circ$ commutes
with $\Tor$, we get $B^\circ S_t=S'_{\iota t}B^\circ$.
\end{proof}

We fix once and for all an element $P$ as in Lemma~\ref{lem:comparison}, and we call
$B^\circ=P^{-1}B_0$ the \defn{comparison map}. The situation is symmetric in $\Psi$ and $\Psi^{-1}$.
Indeed, exchange $\g$ and $\h$ and replace $\Phi$, $\iota$, $\Psi$ and $\theta$ by their inverses.
The four properties of Theorem~\ref{thm:transport} for $\Psi$ give those for $\Psi^{-1}$, and
$U(\theta^{-1})=\alpha_0^{-1}$ on $Z(U(\s'))$. Thus we are again in the standing situation, with the
hypothesis of Subsection~\ref{ssec:identified} and the same identification of $\s'$ with $\s$, and
$\alpha$, $b$ and $B_0$ are replaced by $\alpha^{-1}$, $b^{-1}$ and $B_0^{-1}$. The element
$P^-=(B^\circ)^{-1}P^{-1}B^\circ$ lies in $\rho_V(U)$, it is the identity on $V^{\s}$, it
satisfies~\eqref{eq:P} for $\alpha^{-1}$ and $V$, and $B_0^{-1}=P^-(B^\circ)^{-1}$. With this
choice, $(B^\circ)^{-1}$ is the comparison map of $\Psi^{-1}$.

\subsection{Blocks and their Cartan coefficients}\label{ssec:blocks}
In the rest of this section we work over $\kb$, and we omit the index $\kb$ from the notation. Thus
$\s$, $\lL$, $U$, $V$ and $V'$ denote the objects obtained by extension of scalars. We fix a Cartan
subalgebra $\car$ of $\s$, with root system $\Sigma$, and a system of positive roots $\Sigma^+$.
Both choices are arbitrary, and we use this freedom in Lemma~\ref{lem:row}. Let $\n^+$ and
$\nm$ be the subalgebras spanned by the root vectors of the positive and of the negative roots, and
$\bbb=\car\oplus\n^+$. The letters $\car$ and $\bbb$ no longer have the meaning which they had in
Section~\ref{sec:repl}. A \emph{dominant weight} is a dominant integral weight $\lambda\in\car^*$,
and $L_\lambda$ is the simple $\s$-module of highest weight $\lambda$, in which we fix a highest
weight vector $m_\lambda$. For $z\in\dd^*$ we denote by $L_{\lambda,z}$ the $\lL$-module $L_\lambda$
on which $\dd$ acts through the linear form $z$. We call the pairs $(\lambda,z)$ \emph{labels}.
Since $\dd$ is the Lie algebra of a torus which acts on $V$ and on $V'$ and commutes with $\s$, the
$\lL$-modules $V$ and $V'$ are direct sums of modules of the form $L_{\mu,\delta}$ with
$\delta\in\dd^*$.

We have seen in the proof of Lemma~\ref{lem:comparison} that $L_\lambda^\alpha\iso L_\lambda$ for
every dominant weight $\lambda$. We choose an isomorphism, that is, an invertible endomorphism
$P_\lambda$ of $L_\lambda$ with $\rho_\lambda(\alpha(x))\,P_\lambda=P_\lambda\,\rho_\lambda(x)$ for
all $x\in U$, where $\rho_\lambda$ is the representation on $L_\lambda$. By Schur's lemma
$P_\lambda$ is unique up to a scalar. We normalise $P_0=1$ on the trivial module, and when $L_\mu$
occurs in $V'$ we take for $P_\mu$ the map induced by the element $P$ of Lemma~\ref{lem:comparison},
which is characterised by $P\phi=\phi P_\mu$ for every homomorphism of $\s$-modules
$\phi\colon L_\mu\to V'$. The two normalisations agree because $P$ is the identity on $V'^{\s}$. For
a finite-dimensional $\s$-module $E$ we denote by $P[E]$ the linear automorphism of $E$ such that
$P[E]\phi=\phi P_\nu$ for every dominant weight $\nu$ and every homomorphism
$\phi\colon L_\nu\to E$. It preserves the isotypic components of $E$, it is an isomorphism from $E$
onto $E^\alpha$, and $P[V']=P$.

Let $W$ be a finite-dimensional vector space with a basis $(v_i)$, and let
$a\colon W\to W\otimes U(\lL)$ be a linear map, with $a(v)=\sum_iv_i\otimes a_i(v)$. For a module
$N$ over $U(\lL)$ the \defn{evaluation} of $a$ on $N$ is the linear map
\[
    a[N]\colon W\otimes N\to W\otimes N,
    \qquad
    a[N](v\otimes n)=\sum_iv_i\otimes a_i(v)\,n .
\]
It is natural in $N$: if $f\colon N\to N_1$ is a homomorphism of modules, then
$(1\otimes f)\,a[N]=a[N_1]\,(1\otimes f)$. We extend $a$ to a map from $W\otimes U(\lL)$ to itself
by the rule $a(v\otimes u)=a(v)\cdot\alpha(u)$, and we denote the extension by the same letter. Let
$a'\colon W\to W\otimes U(\lL)$ be a second linear map, with $a'(v)=\sum_iv_i\otimes a'_i(v)$, and
let $e=a\circ a'$ be the composite of $a'$ with the extension of $a$. Then
$e(v)=\sum_ia(v_i)\cdot\alpha(a'_i(v))$, and therefore
\begin{equation}\label{eq:evcomp}
    e[N]=a[N]\circ a'[N^\alpha] .
\end{equation}
Suppose now that $W$ is an $\lL$-module. We say that $a$ is \defn{twisted by $\alpha$} if
\begin{equation}\label{eq:cov}
    a(xv)=\alpha(x)\cdot a(v)-a(v)\cdot\alpha(x)
    \qquad\text{for all }x\in\lL,\ v\in W .
\end{equation}
This means that the extension of $a$ satisfies
$a(x\cdot m\cdot u)=\alpha(x)\cdot a(m)\cdot\alpha(u)$. Evaluating~\eqref{eq:cov} on a module $N$,
and using that the left action on $W\otimes U(\lL)$ is the diagonal one, we find that
\begin{equation}\label{eq:evhom}
    a[N]\colon W\otimes N^\alpha\to(W\otimes N)^\alpha
\end{equation}
is a homomorphism of $\lL$-modules.

Let $(\mu,\delta)$ be a label such that $L_{\mu,\delta}$ occurs in $V$, equivalently in $V'$.
Consider the spaces of homomorphisms of $\lL$-modules
\[
    M=\Hom_{\lL}(L_{\mu,\delta},V)
    \qquad\text{and}\qquad
    M'^\vee=\Hom_{\lL}(V',L_{\mu,\delta}).
\]
For $\jmath\in M$ and $\varpi\in M'^\vee$ the \defn{block} of $b$ from $\jmath$ to $\varpi$ is the
linear map
\[
    a_{\jmath,\varpi}\colon L_\mu\to L_\mu\otimes U(\lL),
    \qquad
    a_{\jmath,\varpi}(v)=(\varpi\otimes\id)\bigl(b(\jmath(v)\otimes1)\bigr).
\]
We say that it has \emph{type} $\mu$ and \emph{weight} $\delta$. Since $\jmath\otimes\id$ and
$\varpi\otimes\id$ are homomorphisms of bimodules, Lemma~\ref{lem:twisted} shows that the block is
twisted by $\alpha$, for the structure of $\lL$-module $L_{\mu,\delta}$ on $L_\mu$. By the second
assertion of that lemma, $b$ respects the weights of $\dd$ on the first factors, so that the
analogous map built with a homomorphism $\varpi$ from $V'$ to a module $L_{\mu,\delta'}$ with
$\delta'\neq\delta$ is zero. By Schur's lemma there is a scalar $\langle\jmath,\varpi\rangle$ with
$\varpi\,B^\circ\jmath=\langle\jmath,\varpi\rangle\,\id_{L_\mu}$, and since $B^\circ$ is an
isomorphism of $\lL$-modules, this is a perfect pairing between $M$ and $M'^\vee$. We call the block
\defn{diagonal} if $\langle\jmath,\varpi\rangle=1$. As $\varpi P=P_\mu\varpi$ and $B_0=PB^\circ$,
the right augmentation of a block is
\begin{equation}\label{eq:blockaug}
    (\id\otimes\varepsilon)\circ a_{\jmath,\varpi}=\varpi B_0\jmath
    =\langle\jmath,\varpi\rangle\,P_\mu .
\end{equation}
The \defn{reverse blocks} are defined in the same way from $b^{-1}$: for
$\jmath'\in\Hom_{\lL}(L_{\mu,\delta},V')$ and $\varpi'\in\Hom_{\lL}(V,L_{\mu,\delta})$ we put
$a'_{\jmath',\varpi'}(v)=(\varpi'\otimes\id)(b^{-1}(\jmath'(v)\otimes1))$. A reverse block is
twisted by $\alpha^{-1}$, its right augmentation is $\langle\jmath',\varpi'\rangle P_\mu^{-1}$,
where $\varpi'(B^\circ)^{-1}\jmath'=\langle\jmath',\varpi'\rangle\id$, and it is diagonal if this
scalar is $1$.

Let $a$ be a block of type $\mu$ and $\lambda$ a dominant weight. The simple module
$L_{\lambda+\mu}$ occurs with multiplicity one in $L_\mu\otimes L_\lambda$. Its isotypic component
is the \emph{Cartan component}, and we let $j\colon L_{\lambda+\mu}\to L_\mu\otimes L_\lambda$ be
the homomorphism of $\s$-modules with $j(m_{\lambda+\mu})=m_\mu\otimes m_\lambda$. Let $z\in\dd^*$.
By~\eqref{eq:evhom} and by the definition of $P_\lambda$, the map
$a[L_{\lambda,z}](1\otimes P_\lambda)$ is a homomorphism of $\s$-modules from
$E=L_\mu\otimes L_\lambda$ to the twisted module $E^\alpha$. Composing it with $P[E]^{-1}$ we obtain
an endomorphism of the $\s$-module $E$, which acts on the Cartan component by a scalar. Hence there
is a unique scalar $c_a(\lambda,z)$, the \defn{Cartan coefficient} of $a$ at the label
$(\lambda,z)$, such that
\begin{equation}\label{eq:cartan}
    a[L_{\lambda,z}]\,(1\otimes P_\lambda)\,j=c_a(\lambda,z)\,j\,P_{\lambda+\mu} .
\end{equation}
At $m_{\lambda+\mu}$ the left-hand side is $\sum_iv_i\otimes a_i(m_\mu)P_\lambda m_\lambda$, where
the elements $a_i(m_\mu)$ of $U(\lL)=U\otimes\Sym\dd$ act on $L_{\lambda,z}$ by operators which
depend polynomially on $z$, and the vector $j(P_{\lambda+\mu}m_{\lambda+\mu})$ does not depend on
$z$. Hence \emph{$c_a(\lambda,z)$ is a polynomial function of $z$}. The Cartan coefficient
$c_{a'}(\lambda,z)$ of a reverse block is defined by the same formula with $P_\lambda^{-1}$ and
$P_{\lambda+\mu}^{-1}$ in place of $P_\lambda$ and $P_{\lambda+\mu}$. The Cartan coefficients depend
on the choice of the scalars in the maps $P_\lambda$. For $\lambda=0$ and $z=0$ the module $L_{0,0}$
is the trivial one, the evaluation is the right augmentation, and~\eqref{eq:blockaug} gives
\begin{equation}\label{eq:cartanzero}
    c_{a_{\jmath,\varpi}}(0,0)=\langle\jmath,\varpi\rangle ,
\end{equation}
and likewise for reverse blocks.

The arguments of the rest of this section use only the following properties of the triple $(V,V',b)$
and of the maps $P$ and $B^\circ$. We apply them once more in the proof of
Lemma~\ref{lem:trivialtype}, to a slightly larger triple.
\begin{enumerate}
\item The modules $V$ and $V'$ are finite-dimensional direct sums of modules $L_{\mu,\delta}$, and
$\lL$ acts faithfully on $V$.
\item The map $b\colon V\otimes U(\lL)\to V'\otimes U(\lL)$ is a bijection twisted by $\alpha$.
\item For $v\in V$ the operator $\ad b(v)$ is locally nilpotent on $U(\lL\ltimes V')$, and for
$v'\in V'$ the operator $\ad b^{-1}(v')$ is locally nilpotent on $U(\lL\ltimes V)$.
\item The right augmentation of $b$ is $B_0=PB^\circ$, where $B^\circ\colon V\to V'$ is an
isomorphism of $\lL$-modules and $P=P[V']$.
\end{enumerate}
Indeed, the formula of the second assertion of Lemma~\ref{lem:twisted} was deduced from the second
property, because $\alpha$ fixes $\dd$, and the first assertion of Lemma~\ref{lem:components}, which
is the only one used in the rest of this section, was deduced from the third.

\begin{lemma}\label{lem:prod}
Let $a$ be a block and $a'$ a reverse block of the same type $\mu$, of arbitrary weights. There is a
polynomial function $r$ on $\car^*\times\dd^*$ such that
$c_a(\lambda,z)\,c_{a'}(\lambda,z)=r(\lambda,z)$ for all labels $(\lambda,z)$.
\end{lemma}

\begin{proof}
Let $e=a\circ a'$ be the composite of $a'$ with the extension of $a$, let $(\lambda,z)$ be a label
and put $N=L_{\lambda,z}$. Since $P_\lambda\colon N\to N^\alpha$ is an isomorphism of modules, the
naturality of the evaluation gives
$a'[N^\alpha]=(1\otimes P_\lambda)\,a'[N]\,(1\otimes P_\lambda^{-1})$. By~\eqref{eq:evcomp} and by
the definitions of the two Cartan coefficients we get
\begin{align*}
    e[N]\,j&=a[N]\,(1\otimes P_\lambda)\,a'[N]\,(1\otimes P_\lambda^{-1})\,j \\
    &=c_{a'}(\lambda,z)\,a[N]\,(1\otimes P_\lambda)\,j\,P_{\lambda+\mu}^{-1}
    =c_a(\lambda,z)\,c_{a'}(\lambda,z)\,j .
\end{align*}
Complete $v_1=m_\mu$ to a basis $(v_i)$ of $L_\mu$ consisting of weight vectors, and write
$e(m_\mu)=\sum_iv_i\otimes e_i$ with $e_i\in U(\lL)$. Applying the last identity to
$m_{\lambda+\mu}$ and comparing the coefficients of $v_1$, we find
$e_1m_\lambda=c_a(\lambda,z)\,c_{a'}(\lambda,z)\,m_\lambda$. By the Poincar\'e--Birkhoff--Witt
theorem, $U(\lL)=\Sym(\car\oplus\dd)\oplus(\nm U(\lL)+U(\lL)\n^+)$, and we let
$r\in\Sym(\car\oplus\dd)$ be the component of $e_1$ in the first summand. It does not depend on the
label. The elements of $U(\lL)\n^+$ kill $m_\lambda$, the elements of $\nm U(\lL)$ map it into the
sum of the weight spaces of weights different from $\lambda$, and an element of
$\Sym(\car\oplus\dd)$ acts on $m_\lambda\in L_{\lambda,z}$ by its value at $(\lambda,z)$, as a
polynomial function on $\car^*\times\dd^*$. Hence $c_a(\lambda,z)\,c_{a'}(\lambda,z)=r(\lambda,z)$.
\end{proof}

\subsection{Propagation along induced modules}
We place the blocks inside the enveloping algebra $\mathcal A=U(\lL\ltimes V')$. Let
$a=a_{\jmath,\varpi}$ be a block of type $\mu$ and weight $\delta$ with $\varpi\neq0$. A
\emph{section} of $\varpi$ is a homomorphism of $\lL$-modules $s\colon L_{\mu,\delta}\to V'$ with
$\varpi s=\id$. Given a section, we put
\[
    \hat a(v)=(s\otimes\id)\bigl(a(v)\bigr)\in V'\otimes U(\lL)\subseteq\mathcal A
    \qquad(v\in L_\mu).
\]
This is the component of $b(\jmath(v))$ in $s(L_\mu)\otimes U(\lL)$ with respect to the
decomposition $V'=s(L_\mu)\oplus\ker\varpi$. Hence, by Lemma~\ref{lem:components},
\emph{$\ad\hat a(v)$ is locally nilpotent on $\mathcal A$}. We call $w=s(m_\mu)\in V'$ the
\emph{highest letter} of the block. The relation~\eqref{eq:cov} becomes
\begin{equation}\label{eq:covA}
    \alpha(x)\,\hat a(v)-\hat a(v)\,\alpha(x)=\hat a(xv)
    \qquad(x\in\lL,\ v\in L_\mu)
\end{equation}
in $\mathcal A$. For a reverse block we use in the same way a section with values in $V$ and the
algebra $U(\lL\ltimes V)$.

Let $N$ be an $\lL$-module. The induced module
$\mathcal M(N)=\mathcal A\otimes_{U(\lL)}N=\Sym(V')\otimes N$ is graded by the degree in $\Sym(V')$.
The elements of $V'$ act by multiplication on the first factor, and $\lL$ acts diagonally, so that
each component $\Sym^d(V')\otimes N$ is an $\lL$-submodule. The module $\mathcal M(N)$ is free over
the polynomial algebra $\Sym(V')$. In particular the multiplication by a nonzero element of $V'$ is
injective on it.

\begin{lemma}\label{lem:chain}
Let $a$ be a block of type $\mu$ and weight $\delta$, with a section $s$ and highest letter $w$. Let
$\mathcal M$ be a module over $\mathcal A$ and let $\phi\colon L_{\nu,y}\to\mathcal M$ be a
homomorphism of $\lL$-modules, for some label $(\nu,y)$. Then there is a unique homomorphism of
$\lL$-modules $\phi^+\colon L_{\nu+\mu,y+\delta}\to\mathcal M$ with
$\phi^+(m_{\nu+\mu})=w\,\phi(m_\nu)$, and
\[
    \hat a(m_\mu)\,\phi(P_\nu m_\nu)=c_a(\nu,y)\,\phi^+(P_{\nu+\mu}m_{\nu+\mu}) .
\]
If $\mathcal M=\mathcal M(N)$ is an induced module and $\phi\neq0$, then $\phi^+$ is injective.
\end{lemma}

\begin{proof}
The multiplication map $V'\otimes\mathcal M\to\mathcal M$ is a homomorphism of $\lL$-modules,
because $x(w'm)=[x,w']m+w'(xm)$ for $x\in\lL$, $w'\in V'$ and $m\in\mathcal M$. We let $\phi^+$ be
the composite of the inclusion $j\colon L_{\nu+\mu}\to L_\mu\otimes L_\nu$ of the Cartan component,
of $s\otimes\phi$ and of the multiplication map. It is a homomorphism of $\lL$-modules from
$L_{\nu+\mu,y+\delta}$, and it sends $m_{\nu+\mu}$ to $s(m_\mu)\phi(m_\nu)=w\phi(m_\nu)$. It is
unique because the highest weight vector generates $L_{\nu+\mu}$.

Write $a(v)=\sum_iv_i\otimes a_i(v)$, so that $\hat a(v)=\sum_is(v_i)\,a_i(v)$. For $n\in L_\nu$ we
get $\hat a(v)\,\phi(n)=\sum_is(v_i)\,\phi(a_i(v)n)$, which is the image of
$a[L_{\nu,y}](v\otimes n)$ under $s\otimes\phi$ followed by the multiplication. For $v=m_\mu$ and
$n=P_\nu m_\nu$ the formula~\eqref{eq:cartan} shows that
$a[L_{\nu,y}](m_\mu\otimes P_\nu m_\nu)=c_a(\nu,y)\,j(P_{\nu+\mu}m_{\nu+\mu})$, and the stated
identity follows. If $\mathcal M$ is induced and $\phi\neq0$, then $\phi(m_\nu)\neq0$ and
$w\phi(m_\nu)\neq0$, so that the homomorphism $\phi^+$, whose source is simple, is injective.
\end{proof}

For reverse blocks the same statement holds with $P_\nu^{-1}$ and $P_{\nu+\mu}^{-1}$ in place of
$P_\nu$ and $P_{\nu+\mu}$, for modules over $U(\lL\ltimes V)$.

We say that a label $(\nu,y)$ is \emph{reachable} from a label $(\lambda,z)$ if $L_{\nu,y}$ is a
constituent of $V^{\otimes n}\otimes L_{\lambda,z}$ for some $n\geq0$, and \emph{reachable in one
step} if this holds for $n=1$. Since $V'\iso V$ as $\lL$-modules, we may replace $V$ by $V'$ in this
definition. Reachability is transitive, and a reachable label is obtained by finitely many single
steps.

\begin{lemma}\label{lem:dense}
For every label $(\lambda,z)$, the set of the labels which are reachable from $(\lambda,z)$ is dense
in $\car^*\times\dd^*$ for the Zariski topology. In particular the set of the dominant weights $\nu$
such that $L_\nu$ occurs in a tensor power of $V$ is Zariski dense in $\car^*$.
\end{lemma}

\begin{proof}
Let $\mathcal N$ be the set of the labels $(\nu,y)$ such that $L_{\nu,y}$ occurs in a tensor power
of $V$. If $L_{\nu,y}$ occurs in $V^{\otimes n}$, then $V^{\otimes n}\otimes L_{\lambda,z}$ contains
the Cartan component of $L_\nu\otimes L_\lambda$, which is isomorphic to $L_{\lambda+\nu,z+y}$.
Hence the labels of $(\lambda,z)+\mathcal N$ are reachable from $(\lambda,z)$, and $\mathcal N$ is
stable under addition. We show below that $\mathcal N$ spans the vector space $\car^*\times\dd^*$.
Let then $\pi_1,\dots,\pi_r$ be a basis of this space which consists of elements of $\mathcal N$.
The labels $(\lambda,z)+\sum_il_i\pi_i$, where the $l_i$ are nonnegative integers, are reachable
from $(\lambda,z)$, and a polynomial function which vanishes at all these points is zero. This
proves the first assertion, and the second one is the case of the label $(0,0)$, projected to
$\car^*$.

Put $d=\dim V$. The module $\Lambda^dV$ is of the form $L_{0,\delta_0}$, and it is a submodule of
$V^{\otimes d}$. Since $\s$ acts faithfully on $V$ and commutes with $\dd$, the adjoint module $\s$,
with the trivial action of $\dd$, is a submodule of $V\otimes V^*$, and
$V^*\otimes\Lambda^dV\iso\Lambda^{d-1}V$ is a submodule of $V^{\otimes(d-1)}$. Hence
$\s\otimes L_{0,\delta_0}$ is a submodule of $V^{\otimes d}$, and
$\Lambda^n\s\otimes L_{0,n\delta_0}$ is a submodule of $V^{\otimes nd}$ for every $n\geq0$. Let
$\Theta$ be a set of $n$ positive roots such that $\gamma+\beta\in\Theta$ whenever
$\gamma\in\Theta$, $\beta\in\Sigma^+$ and $\gamma+\beta$ is a root. The exterior product of the root
vectors of the roots of $\Theta$ is a nonzero vector of $\Lambda^n\s$ which is killed by $\n^+$, and
its weight is the sum $\sigma_\Theta$ of these roots. Thus $(\sigma_\Theta,n\delta_0)$ and
$(0,\delta_0)$ belong to $\mathcal N$, and $(\sigma_\Theta,0)$ lies in the span of $\mathcal N$. For
a positive root $\beta$ we may take for $\Theta$ the set of the positive roots $\gamma$ such that
$\gamma-\beta$ is zero or a sum of positive roots, and also this set without $\beta$. Hence
$(\beta,0)$ lies in the span of $\mathcal N$. Let now $L_{\mu,\delta}$ be a constituent of $V$. Then
$(\mu,\delta)\in\mathcal N$, and every weight of $\car\oplus\dd$ on $L_{\mu,\delta}$ is the
difference of $(\mu,\delta)$ and of a sum of elements $(\beta,0)$. Therefore the span of
$\mathcal N$ contains the weights of $\car\oplus\dd$ on $V$. These span $\car^*\times\dd^*$, because
the abelian Lie algebra $\car\oplus\dd$ acts on $V$ diagonalisably and faithfully.
\end{proof}

\begin{lemma}\label{lem:prop}
Let $(\mu,\delta)$ be a label such that $L_{\mu,\delta}$ occurs in $V$.
\begin{enumerate}
\item For every block $a$ of type $\mu$ and weight $\delta$, either $c_a(\lambda,z)=0$ for all
labels $(\lambda,z)$, or $c_a(\lambda,z)\neq0$ for all labels $(\lambda,z)$. In the second case
$c_a(\lambda,z)$ does not depend on $z$. The same holds for reverse blocks.
\item There is a function $\kappa_{\mu,\delta}$ on the set of dominant weights, with values in
$\kb^\times$ and with $\kappa_{\mu,\delta}(0)=1$, such that
\[
    c_{a_{\jmath,\varpi}}(\lambda,z)=\kappa_{\mu,\delta}(\lambda)\,\langle\jmath,\varpi\rangle
\]
for all $\jmath\in M$, all $\varpi\in M'^\vee$ and all labels $(\lambda,z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $a$ be a block and $a'$ a reverse block of type $\mu$ and weight $\delta$, and let $r$ be the
polynomial function of Lemma~\ref{lem:prod}. We claim that \emph{if $r(\lambda,z)=0$ for some label
$(\lambda,z)$, then $r(\nu,y)=0$ for every label $(\nu,y)$ which is reachable in one step from
$(\lambda,z)$}.

Suppose first that $c_a(\lambda,z)=0$. We may assume that $a\neq0$, and we choose a section, with
highest letter $w$. In this proof and in the proof of Proposition~\ref{prop:mix} the letter $D$,
with or without an index, denotes an element of $\mathcal A$ and not the torus of
Subsection~\ref{ssec:standing}. Put $D=\hat a(m_\mu)$ and consider the induced module
$\mathcal M=\mathcal M(L_{\lambda,z})$ and the vector $m=1\otimes P_\lambda m_\lambda$ of its
component of degree zero. By Lemma~\ref{lem:chain}, applied to the identity of $L_{\lambda,z}$, we
have $Dm=0$. The vector $m$ generates the $\mathcal A$-module $\mathcal M$, because $L_\lambda$ is a
simple $\s$-module. For $Y\in\mathcal A$ the Leibniz formula gives
\begin{equation}\label{v2:leibniz}
    D^n\,Ym=\sum_{i=0}^n\binom ni\bigl((\ad D)^iY\bigr)\,D^{n-i}m .
\end{equation}
Since $Dm=0$, only the term with $i=n$ remains, and it vanishes for $n$ large because $\ad D$ is
locally nilpotent. Hence $D$ acts locally nilpotently on $\mathcal M$. Let now $(\nu,y)$ be
reachable in one step from $(\lambda,z)$. The component of degree one of $\mathcal M$ is
$V'\otimes L_{\lambda,z}$, so that there is an injective homomorphism
$\phi_0\colon L_{\nu,y}\to\mathcal M$. Applying Lemma~\ref{lem:chain} repeatedly we obtain injective
homomorphisms $\phi_i\colon L_{\nu+i\mu,y+i\delta}\to\mathcal M$ with $\phi_{i+1}=\phi_i^+$, and
\[
    D^n\,\phi_i(P_{\nu+i\mu}m_{\nu+i\mu})
    =\prod_{l=i}^{i+n-1}c_a(\nu+l\mu,y+l\delta)\cdot
    \phi_{i+n}(P_{\nu+(i+n)\mu}m_{\nu+(i+n)\mu})
\]
for all $i$, $n\geq0$. The vector on the right is not zero. As $D$ is locally nilpotent, for each
$i$ one of the scalars $c_a(\nu+l\mu,y+l\delta)$ with $l\geq i$ must vanish. Therefore the
polynomial function $l\mapsto r(\nu+l\mu,y+l\delta)$ of one variable vanishes for infinitely many
integers $l\geq0$ if $(\mu,\delta)\neq(0,0)$, and it is constant otherwise. In both cases it
vanishes at $l=0$, that is, $r(\nu,y)=0$. If $c_{a'}(\lambda,z)=0$ instead, we argue in the same way
with the reverse block, with the algebra $U(\lL\ltimes V)$, and with the module induced from
$L_{\lambda,z}$, whose component of degree one $V\otimes L_{\lambda,z}$ has the same constituents.
This proves the claim.

By the claim and by induction, if $r$ vanishes at one label then it vanishes at all the labels which
are reachable from it, and then $r=0$ by Lemma~\ref{lem:dense}. Thus $r$ either vanishes at all
labels or at none. Choose $\jmath_0\in M$ and $\varpi_0\in M'^\vee$ with
$\langle\jmath_0,\varpi_0\rangle=1$, and similarly a diagonal reverse block. Let $a_0$ and $a'_0$ be
the corresponding blocks. By~\eqref{eq:cartanzero} their Cartan coefficients are equal to $1$ at the
label $(0,0)$. Hence the product $c_{a_0}c_{a'_0}$ vanishes at no label, and neither do $c_{a_0}$
and $c_{a'_0}$. For an arbitrary block $a$ the product $c_ac_{a'_0}$ vanishes at all labels or at
none, and so does $c_a$. The same argument with $a_0$ applies to reverse blocks. If $c_a$ vanishes
at no label, then for each dominant weight $\lambda$ the polynomial function
$z\mapsto c_a(\lambda,z)$ on $\dd^*$ has no zero. Since $\kb$ is algebraically closed, it is
constant. This proves~(1).

For~(2) fix a label $(\lambda,z)$. The map $(\jmath,\varpi)\mapsto c_{a_{\jmath,\varpi}}(\lambda,z)$
is a bilinear form $C$ on $M\times M'^\vee$, because the block depends bilinearly on
$(\jmath,\varpi)$. By~(1) and~\eqref{eq:cartanzero} it vanishes exactly on the pairs on which the
perfect pairing $\langle\,\cdot\,,\cdot\,\rangle$ vanishes. Hence, for each nonzero $\varpi$, the
linear forms $C(\,\cdot\,,\varpi)$ and $\langle\,\cdot\,,\varpi\rangle$ on $M$ have the same kernel,
and $C(\,\cdot\,,\varpi)=\kappa(\varpi)\langle\,\cdot\,,\varpi\rangle$ for a nonzero scalar
$\kappa(\varpi)$. The endomorphism of $M'^\vee$ which corresponds to $C$ under the perfect pairing
therefore maps every vector to a multiple of itself. Such an endomorphism is a scalar, so that
$\kappa(\varpi)=\kappa$ does not depend on $\varpi$. The scalar $\kappa$ is not zero, it does not
depend on $z$ by~(1), and it is equal to $1$ for $\lambda=0$ by~\eqref{eq:cartanzero}. We denote it
by $\kappa_{\mu,\delta}(\lambda)$.
\end{proof}

\subsection{Comparison of different weights of the torus}
\begin{proposition}\label{prop:mix}
Let $\mu$ be a dominant weight such that $L_\mu$ occurs in $V$. The function $\kappa_{\mu,\delta}$
of Lemma~\ref{lem:prop} does not depend on the weight $\delta$. Consequently there is a function
$\kappa_\mu$ on the set of dominant weights, with values in $\kb^\times$ and with $\kappa_\mu(0)=1$,
which depends only on the type $\mu$, such that
\[
    c_{a_{\jmath,\varpi}}(\lambda,z)=\kappa_\mu(\lambda)\,\langle\jmath,\varpi\rangle
\]
for every block $a_{\jmath,\varpi}$ of type $\mu$, of any weight, and for every label $(\lambda,z)$.
\end{proposition}

\begin{proof}
Let $\delta_1\neq\delta_2$ be two weights of $\dd$ such that $L_{\mu,\delta_1}$ and
$L_{\mu,\delta_2}$ occur in $V$. We choose a diagonal block of each weight, and we show in three
steps that the ratio $q$ of their Cartan coefficients is constant along the steps by $\mu$, that it
is the same at two labels one of which is reachable from the other, and that it is equal to $1$.

For $i=1,2$ let $a_i=a_{\jmath_i,\varpi_i}$ be a diagonal block of weight $\delta_i$. The map
$s_i=B^\circ\jmath_i$ is a section of $\varpi_i$. Put $V'_i=s_i(L_\mu)$, let $w_i=s_i(m_\mu)$ be the
highest letters, and let $D_i=\hat a_i(m_\mu)\in\mathcal A$. The homomorphism $\varpi_1$ vanishes on
the weight spaces of $\dd$ of weight different from $\delta_1$, in particular on $V'_2$, and
similarly $\varpi_2$ vanishes on $V'_1$. Hence $V'=V'_1\oplus V'_2\oplus V'_3$, where
$V'_3=\ker\varpi_1\cap\ker\varpi_2$. The component of $b(\jmath_1(m_\mu))$ in $V'_2\otimes U(\lL)$
vanishes, because $b$ respects the weights of $\dd$ on the first factors, and similarly with the
indices exchanged. Hence, for scalars $t_1$ and $t_2$, the component of
$b(t_1\jmath_1(m_\mu)+t_2\jmath_2(m_\mu))$ in $(V'_1\oplus V'_2)\otimes U(\lL)$ along
$V'_3\otimes U(\lL)$ is $t_1D_1+t_2D_2$. By Lemma~\ref{lem:components}, \emph{the adjoint action of
every linear combination of $D_1$ and $D_2$ on $\mathcal A$ is locally nilpotent}. By
Lemma~\ref{lem:prop} the Cartan coefficients
$c_i(\lambda)=c_{a_i}(\lambda,z)=\kappa_{\mu,\delta_i}(\lambda)$ do not depend on $z$ and do not
vanish, and we put $q(\lambda)=c_2(\lambda)/c_1(\lambda)$.

Let $\mathcal M$ be an induced module and $\phi\colon L_{\nu,y}\to\mathcal M$ an injective
homomorphism of $\lL$-modules. For integers $n_1$, $n_2\geq0$ with sum $n$, let
$\phi_{n_1,n_2}\colon L_{\nu+n\mu}\to\mathcal M$ be the homomorphism of $\s$-modules which sends the
highest weight vector to $w_1^{n_1}w_2^{n_2}\phi(m_\nu)$. It exists and is injective by
Lemma~\ref{lem:chain}, applied $n$ times, and it does not depend on the order in which the two
blocks are used, because the letters $w_1$ and $w_2$ commute and a homomorphism from a simple module
is determined by the image of the highest weight vector. Lemma~\ref{lem:chain} then gives, for every
sequence of indices $i_1,\dots,i_n$ in which $1$ occurs $n_1$ times and $2$ occurs $n_2$ times,
\begin{equation}\label{eq:word}
    D_{i_n}\cdots D_{i_1}\,\phi(P_\nu m_\nu)
    =\prod_{l=1}^nc_{i_l}\bigl(\nu+(l-1)\mu\bigr)\cdot\phi_{n_1,n_2}(P_{\nu+n\mu}m_{\nu+n\mu}) ,
\end{equation}
and the vector on the right is not zero.

We prove that $q(\nu+l\mu)=q(\nu)$ for every dominant weight $\nu$ and every $l\geq0$. Take for
$\mathcal M$ the module induced from $L_{\nu,0}$ and for $\phi$ the identity onto its component of
degree zero. There is an integer $N$ with $(\ad D_1)^N(D_2)=0$. Expanding
$(\ad D_1)^N(D_2)=\sum_{i=0}^N(-1)^i\binom Ni\,D_1^{N-i}D_2D_1^i$ and applying this element to
$D_1^l\phi(P_\nu m_\nu)$, we find by~\eqref{eq:word} that all the terms are multiples of the same
nonzero vector, the coefficient of the $i$th term being
\[
    (-1)^i\binom Ni\,q\bigl(\nu+(l+i)\mu\bigr)\prod_{t=0}^{N+l}c_1(\nu+t\mu) .
\]
Since the product of the $c_1$ is not zero, we get $\sum_{i=0}^N(-1)^i\binom Ni\,q(\nu+(l+i)\mu)=0$
for all $l\geq0$. Thus the $N$th finite difference of the sequence $l\mapsto q(\nu+l\mu)$ vanishes,
and this sequence is given by a polynomial in $l$. Exchanging the roles of the two blocks, we see
that the sequence of the inverses is also given by a polynomial. The product of the two polynomials
is equal to $1$ at all integers $l\geq0$, so that both are constant. This proves the first step.

For the second step let $(\lambda,z)$ be a label, let $(\nu,y)$ be a label which is reachable in one
step from it, and put $q_0=q(\lambda)$ and $q'=q(\nu)$. We must show that $q'=q_0$. Consider the
element $D=D_2-q_0D_1$, the induced module $\mathcal M=\mathcal M(L_{\lambda,z})$ and the vector
$m=1\otimes P_\lambda m_\lambda$, which generates it. Let $V'_\Delta\subseteq V'$ be the subspace of
the vectors $s_1(u)-s_2(u)$ with $u\in L_\mu$, and let $\mathcal I$ be the ideal of $\Sym(V')$ which
it generates. The subspace $V'_\Delta$ is stable under $\s$, but not under $\dd$. By the first step
we have $c_2(\lambda+l\mu)=q_0\,c_1(\lambda+l\mu)$ for all $l\geq0$. Expanding $D^n$ into words and
using~\eqref{eq:word} with $\phi$ the identity of $L_{\lambda,z}$, we find
\[
    D^nm=q_0^n\prod_{l=0}^{n-1}c_1(\lambda+l\mu)\cdot
    \sum_{n_2=0}^n\binom n{n_2}(-1)^{n-n_2}\,\phi_{n-n_2,n_2}(P_{\lambda+n\mu}m_{\lambda+n\mu}) .
\]
The sum of homomorphisms which appears here is the homomorphism of $\s$-modules
$L_{\lambda+n\mu}\to\mathcal M$ which sends the highest weight vector to
$(w_2-w_1)^n\otimes m_\lambda$. This vector lies in $\mathcal I^n\otimes L_\lambda$, which is an
$\s$-submodule of $\mathcal M$. Therefore
\begin{equation}\label{eq:highorder}
    D^nm\in \mathcal I^n\otimes L_\lambda
    \qquad\text{for all }n\geq0 .
\end{equation}
Next, every element $Y$ of $\mathcal A$ lowers the order with respect to $\mathcal I$ by a bounded
amount: there is an integer $d$ such that
$Y(\mathcal I^n\otimes L_\lambda)\subseteq\mathcal I^{n-d}\otimes L_\lambda$ for all $n$, where
$\mathcal I^l=\Sym(V')$ for $l\leq0$. Indeed, the elements of $V'$ and of $\s$ preserve
$\mathcal I^n\otimes L_\lambda$, and an element of $\dd$ acts on $\Sym(V')\otimes L_{\lambda,z}$ as
the sum of a scalar and of a derivation of $\Sym(V')$, which maps $\mathcal I^n$ into
$\mathcal I^{n-1}$. The formula~\eqref{v2:leibniz} holds for the present $D$, $Y$ and $m$. Since
$\ad D$ is locally nilpotent, there is an integer $i_0$, which depends on $Y$ only, such that only
the terms with $i\leq i_0$ occur, and each of the elements $(\ad D)^iY$ with $i\leq i_0$ lowers the
order by a bounded amount. Together with~\eqref{eq:highorder} this shows that, for every vector
$\xi$ of $\mathcal M$,
\begin{equation}\label{eq:eventually}
    D^n\xi\in \mathcal I\otimes L_\lambda
    \qquad\text{for all sufficiently large }n .
\end{equation}

Let $\phi\colon L_{\nu,y}\to V'\otimes L_{\lambda,z}$ be an injective homomorphism of $\lL$-modules
into the component of degree one of $\mathcal M$. By the first step, applied to $\nu$, we have
$c_2(\nu+l\mu)=q'c_1(\nu+l\mu)$ for all $l\geq0$, and the same expansion as above gives
\[
    D^n\phi(P_\nu m_\nu)=\prod_{l=0}^{n-1}c_1(\nu+l\mu)\cdot\Phi_n(P_{\nu+n\mu}m_{\nu+n\mu}) ,
\]
where $\Phi_n\colon L_{\nu+n\mu}\to\mathcal M$ is the homomorphism of $\s$-modules which sends the
highest weight vector to $(q'w_2-q_0w_1)^n\,\phi(m_\nu)$. By~\eqref{eq:eventually} the left-hand
side lies in the $\s$-submodule $\mathcal I\otimes L_\lambda$ for $n$ large. Since the source of
$\Phi_n$ is simple, its image is then contained in $\mathcal I\otimes L_\lambda$, and so
$(q'w_2-q_0w_1)^n\,\phi(m_\nu)\in\mathcal I\otimes L_\lambda$. We read this relation modulo
$\mathcal I$, in the module $\Sym(V'/V'_\Delta)\otimes L_\lambda$, which is free over the domain
$\Sym(V'/V'_\Delta)$. The letters $w_1$ and $w_2$ have the same image $\bar w$ in $V'/V'_\Delta$,
and $\bar w\neq0$ because $V'_1\cap V'_\Delta=0$. The vector $\phi(m_\nu)$ lies in
$V'_{y-z}\otimes L_\lambda$, where $V'_{y-z}$ is the weight space of weight $y-z$ of $\dd$ on $V'$.
A nonzero vector $s_1(u)-s_2(u)$ of $V'_\Delta$ has nonzero components in two different weight
spaces of $\dd$, so that $V'_{y-z}\cap V'_\Delta=0$ and the image of $\phi(m_\nu)$ modulo
$\mathcal I$ is not zero. We obtain $(q'-q_0)^n\,\bar w^n=0$, hence $q'=q_0$. This proves the second
step.

By~\eqref{eq:cartanzero} we have $q(0)=1$. By the second step and by induction, $q(\nu)=1$ for every
dominant weight $\nu$ such that $L_\nu$ occurs in a tensor power of $V$, and these weights are
Zariski dense in $\car^*$ by Lemma~\ref{lem:dense}. To pass to all dominant weights, let $a'$ be a
diagonal reverse block of type $\mu$. By Lemma~\ref{lem:prop} its Cartan coefficient
$c_{a'}(\lambda)$ does not depend on $z$ and does not vanish. By Lemma~\ref{lem:prod} there are
polynomial functions $r_1$ and $r_2$ on $\car^*$ with $c_i(\lambda)\,c_{a'}(\lambda)=r_i(\lambda)$
for all dominant weights $\lambda$, namely the restrictions to $\car^*\times\{0\}$ of the functions
of that lemma. They agree on a Zariski dense set, so that $r_1=r_2$, and dividing by
$c_{a'}(\lambda)$ we get $c_1(\lambda)=c_2(\lambda)$ for all dominant weights. Thus
$\kappa_{\mu,\delta_1}=\kappa_{\mu,\delta_2}$, and the remaining assertions are a restatement of
Lemma~\ref{lem:prop}.
\end{proof}

\subsection{The highest rows}\label{ssec:rows}
The Cartan coefficients involve all the simple modules of $\s$, so that
Proposition~\ref{prop:mix} cannot be reduced modulo $p$ as it stands. Let $a$ be a block of type
$\mu$. Complete $v_1=m_\mu$ to a basis $(v_i)$ of $L_\mu$ which consists of weight vectors, and
write $a(u)=\sum_iv_i\otimes a_i(u)$. By the Poincar\'e--Birkhoff--Witt theorem
\[
    U(\lL)=\nm U(\lL)\oplus U(\bbb\oplus\dd),
    \qquad
    U(\bbb\oplus\dd)=\Sym(\dd)\otimes U(\bbb) .
\]
The \defn{highest row} of $a$ is the linear map which sends $u\in L_\mu$ to the class of $a_1(u)$
modulo the right ideal $\nm U(\lL)$. We denote by $R_a(u)\in U(\bbb\oplus\dd)$ the representative of
this class. Thus $R_a(u)$ is the component in $U(\bbb\oplus\dd)$ of the coefficient of the highest
weight vector in $a(u)$. It depends on $\car$ and on $\Sigma^+$.

For the second assertion of the next lemma, let $W$ be an $\lL$-module which is the direct sum of
the images of finitely many injective homomorphisms of $\lL$-modules
$s_i\colon L_{\mu,\delta_i}\to W$, and let $\mathcal A_W=U(\lL\ltimes W)$. We call $w_i=s_i(v_1)$
the \emph{highest letters} and the $s_i(v_l)$ with $l\geq2$ the \emph{lower letters}. Let
$\mathfrak m\subseteq\lL\ltimes W$ be the span of $\nm$ and of the lower letters, and let
$\mathcal K=\mathfrak m\,\mathcal A_W$ be the right ideal of $\mathcal A_W$ generated by
$\mathfrak m$. For a block $a$ of type $\mu$ and weight $\delta_i$ we put
$\hat a(u)=(s_i\otimes\id)(a(u))\in\mathcal A_W$, as before. These elements satisfy~\eqref{eq:covA}
in $\mathcal A_W$.

\begin{lemma}\label{lem:row}
Let $\mu$ be a dominant weight such that $L_\mu$ occurs in $V$.
\begin{enumerate}
\item There is a linear map $R_\mu\colon L_\mu\to U(\bbb)$ such that
\[
    R_{a_{\jmath,\varpi}}(u)=\langle\jmath,\varpi\rangle\,R_\mu(u)
    \qquad(u\in L_\mu)
\]
for every block $a_{\jmath,\varpi}$ of type $\mu$, of any weight. In particular all the diagonal
blocks of type $\mu$ have the same highest row, this row takes its values in $U$, so that it does
not involve $\dd$, and the highest row of a block with $\langle\jmath,\varpi\rangle=0$ vanishes.
\item There are multilinear maps $R^{(n)}_\mu\colon L_\mu^n\to U(\bbb)$, for $n\geq1$, with
$R^{(1)}_\mu=R_\mu$, which are determined by $R_\mu$, by $\alpha$ and by the $\s$-module $L_\mu$,
such that, in the situation described above,
\[
    \hat a(u_1)\cdots\hat a(u_n)\equiv
    \langle\jmath,\varpi\rangle^n\,w_i^n\,R^{(n)}_\mu(u_1,\dots,u_n)
    \pmod{\mathcal K}
\]
for every block $a=a_{\jmath,\varpi}$ of type $\mu$ and weight $\delta_i$ and all
$u_1,\dots,u_n\in L_\mu$.
\item Both assertions hold for every Cartan subalgebra $\car$ and every system of positive roots
$\Sigma^+$. In other words, for every Weyl chamber, the coefficient of the corresponding extremal
weight vector of $L_\mu$ in $a(u)$, taken modulo the right ideal generated by the root vectors which
are negative for this chamber, is the same for all the diagonal blocks of type $\mu$ and lies in the
image of $U$.
\item In every reduction with $p$ large, for finitely many blocks included in the finite data, the
reductions of the identities of~(1) hold, and~(2) holds for all $n\geq1$, in particular for $n=p$,
with the maps $R^{(n)}_\mu$ defined over $\kk$ by the same recursion.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $m_\lambda^*$ be the linear form on $L_\lambda$ which is equal to $1$ on $m_\lambda$ and
vanishes on the weight spaces of weight different from $\lambda$, and let
$\epsilon_\lambda=m_\mu^*\otimes m_\lambda^*$, a linear form on $E=L_\mu\otimes L_\lambda$. The
weight $\lambda+\mu$ occurs in $E$ with multiplicity one, in the Cartan component. Hence
$\epsilon_\lambda$ vanishes on all the other isotypic components of $E$. Let $a=a_{\jmath,\varpi}$
be a block of type $\mu$ and $(\lambda,z)$ a label. We have seen that
$a[L_{\lambda,z}](1\otimes P_\lambda)$ is the composite of an endomorphism of the $\s$-module $E$
with $P[E]$. Both preserve the isotypic components, and on the Cartan component the composite is
$c_a(\lambda,z)P[E]$ by~\eqref{eq:cartan}. Therefore
\[
    \epsilon_\lambda\circ a[L_{\lambda,z}]
    =c_a(\lambda,z)\,\epsilon_\lambda\circ P[E]\circ(1\otimes P_\lambda^{-1}) .
\]
On the other hand $\epsilon_\lambda(a[L_{\lambda,z}](u\otimes n))=m_\lambda^*(a_1(u)\,n)$ for
$u\in L_\mu$ and $n\in L_\lambda$, and $m_\lambda^*$ vanishes on $\nm L_\lambda$, so that $a_1(u)$
may be replaced by $R_a(u)$. With Proposition~\ref{prop:mix} we obtain
\begin{equation}\label{eq:rowtest}
    m_\lambda^*\bigl(R_a(u)\,n\bigr)
    =\langle\jmath,\varpi\rangle\,\kappa_\mu(\lambda)\,
    \epsilon_\lambda\bigl(P[E](u\otimes P_\lambda^{-1}n)\bigr)
\end{equation}
for all labels $(\lambda,z)$, all $u\in L_\mu$ and all $n\in L_{\lambda,z}$. Apart from the factor
$\langle\jmath,\varpi\rangle$, the right-hand side depends neither on the block nor on $z$.

An element $Y$ of $U(\bbb\oplus\dd)$ is determined by the linear forms
$n\mapsto m_\lambda^*(Yn)$ on the modules $L_{\lambda,z}$. Indeed, write
$Y=\sum_{\eta,t}f_{\eta,t}\, y_{\eta,t}$, where $\eta$ runs through finitely many sums of positive
roots, the $y_{\eta,t}$ form a basis of the component of weight $\eta$ of $U(\n^+)$, and
$f_{\eta,t}\in\Sym(\car\oplus\dd)$. Since an element $f$ of $\Sym(\car\oplus\dd)$ acts on the weight
space of weight $\lambda$ of $L_{\lambda,z}$ by its value $f(\lambda,z)$, we have
$m_\lambda^*(Yn)=\sum_{\eta,t}f_{\eta,t}(\lambda,z)\,m_\lambda^*(y_{\eta,t}\,n)$. Consider the dual
module $L_\lambda^*$. The linear form $m_\lambda^*$ has weight $-\lambda$ and is killed by $\nm$, so
that $L_\lambda^*$ is the simple module of lowest weight $-\lambda$, generated by $m_\lambda^*$
under $U(\n^+)$. By the presentation of the finite-dimensional simple modules as quotients of Verma
modules~\cite{HumphreysO}, applied to the opposite system of positive roots, the kernel of the map
$y\mapsto y\cdot m_\lambda^*$ from $U(\n^+)$ to $L_\lambda^*$ is the left ideal generated by the
elements $e_\beta^{\langle\lambda,\beta^\vee\rangle+1}$, where $\beta$ runs through the simple roots
and $e_\beta$ is a root vector. This map is therefore injective on the component of weight $\eta$ as
soon as $\langle\lambda,\beta^\vee\rangle$ is at least the number of simple roots in $\eta$, for
every $\beta$. The linear form $n\mapsto m_\lambda^*(yn)$ is the image of $m_\lambda^*$ under the
transpose of $y$, which is the action on $L_\lambda^*$ of the image of $y$ under the principal
antiautomorphism of $U$, and this antiautomorphism preserves each weight component of $U(\n^+)$. We
conclude that, for all dominant weights $\lambda$ which are sufficiently far from the walls, in a
sense which depends on $Y$ only, the linear forms $n\mapsto m_\lambda^*(y_{\eta,t}\,n)$ are linearly
independent, and the linear form $n\mapsto m_\lambda^*(Yn)$ on $L_{\lambda,z}$ determines the
scalars $f_{\eta,t}(\lambda,z)$. These weights $\lambda$ are Zariski dense in $\car^*$.

Fix a diagonal block $a_0$ of type $\mu$ and put $R_\mu(u)=R_{a_0}(u)$. Let $a=a_{\jmath,\varpi}$ be
a block of type $\mu$. By~\eqref{eq:rowtest} the element
$Y=R_a(u)-\langle\jmath,\varpi\rangle R_\mu(u)$ satisfies $m_\lambda^*(Yn)=0$ for all labels and all
$n$. Hence its coefficients $f_{\eta,t}$ vanish at $(\lambda,z)$ for a Zariski dense set of
$\lambda$ and for all $z$, and $Y=0$. Similarly, for $Y=R_\mu(u)$ the forms $m_\lambda^*(Yn)$ do not
depend on $z$, so that $f_{\eta,t}(\lambda,z)=f_{\eta,t}(\lambda,0)$ on a Zariski dense set. Thus
the $f_{\eta,t}$ lie in $\Sym\car$ and $R_\mu(u)\in U(\bbb)$. This proves~(1).

We prove~(2). The span $\mathfrak m$ of $\nm$ and of the lower letters is a Lie subalgebra of
$\lL\ltimes W$, because $\nm$ maps the weight spaces of $L_\mu$ into weight spaces of lower weights.
We use two properties of $\mathcal K$. It is a right ideal, and $w_i\mathcal K\subseteq\mathcal K$
for every highest letter $w_i$, because $w_ix=xw_i+[w_i,x]$ for $x\in\mathfrak m$ and
$[w_i,\mathfrak m]=[w_i,\nm]$ consists of lower letters. In particular
$w_i^n\,\nm U(\lL)\subseteq\mathcal K$. Let $a=a_{\jmath,\varpi}$ be a block of type $\mu$ and
weight $\delta_i$, and put $c=\langle\jmath,\varpi\rangle$. Since the lower letters lie in
$\mathfrak m$, assertion~(1) gives
\begin{equation}\label{eq:rowone}
    \hat a(u)\equiv w_i\,a_1(u)\equiv c\,w_i\,R_\mu(u)\pmod{\mathcal K} .
\end{equation}

For $n\geq1$ consider the linear map
\[
    \beta_n\colon L_\mu^{\otimes n}\otimes U(\lL)\to\mathcal A_W,
    \qquad
    \beta_n(u_1\otimes\dots\otimes u_n\otimes y)=\hat a(u_1)\cdots\hat a(u_n)\,\alpha(y) .
\]
Its source is a bimodule over $U(\lL)$, for the diagonal action on the left, in which $L_\mu$
carries the structure $L_{\mu,\delta_i}$, and for the multiplication of the last factor on the
right. For $x\in\lL$ we move $\alpha(x)$ from the left to the right through the factors
$\hat a(u_l)$ by means of~\eqref{eq:covA}, and we get $\alpha(x)\beta_n(m)=\beta_n(x\cdot m)$. As
$\lL$ generates $U(\lL)$, this holds for all $x\in U(\lL)$. We define the maps
$R^{(n)}_\mu\colon L_\mu^{\otimes n}\to U(\bbb)$ by induction, starting with $R^{(1)}_\mu=R_\mu$.
For $u_1\in L_\mu$ and $m'\in L_\mu^{\otimes(n-1)}$ put $x=\alpha^{-1}(R_\mu(u_1))$, an element of
$U$, write $x\cdot(m'\otimes1)=\sum_tm'_t\otimes y_t$ with $m'_t\in L_\mu^{\otimes(n-1)}$ and
$y_t\in U$, and let $R^{(n)}_\mu(u_1\otimes m')$ be the component in $U(\bbb)$ of the element
$\sum_tR^{(n-1)}_\mu(m'_t)\,\alpha(y_t)$ of $U=\nm U\oplus U(\bbb)$. This definition only involves
$R_\mu$, $\alpha$ and the action of $\s$ on $L_\mu$. We prove by induction on $n$ that
$\beta_n(m\otimes1)\equiv c^n\,w_i^n\,R^{(n)}_\mu(m)$ modulo $\mathcal K$. For $n=1$ this
is~\eqref{eq:rowone}. For $n\geq2$ we have, with the notation just introduced,
\begin{align*}
    \beta_n(u_1\otimes m'\otimes1)
    &=\hat a(u_1)\,\beta_{n-1}(m'\otimes1) \\
    &\equiv c\,w_i\,\alpha(x)\,\beta_{n-1}(m'\otimes1) \\
    &=c\,w_i\sum_t\beta_{n-1}(m'_t\otimes1)\,\alpha(y_t)
\end{align*}
modulo $\mathcal K$, by~\eqref{eq:rowone}, because $\mathcal K$ is a right ideal, and by the
relation $\alpha(x)\beta_{n-1}(m)=\beta_{n-1}(x\cdot m)$. By the induction hypothesis and the two
properties of $\mathcal K$, the last expression is congruent to
$c^n\,w_i^n\sum_tR^{(n-1)}_\mu(m'_t)\alpha(y_t)$, hence to $c^n\,w_i^n\,R^{(n)}_\mu(u_1\otimes m')$,
modulo $\mathcal K$. This proves~(2).

Assertion~(3) holds because the Cartan subalgebra and the system of positive roots were arbitrary.
Finally, the identities of~(1) for finitely many blocks are identities between elements of $U(\lL)$
over a finite extension of $k$, and they persist in the reductions. The proof of~(2) uses only these
identities, the relations~\eqref{eq:covA} for $x$ in a basis of $\lL$ and $v$ in a basis of $L_\mu$,
which are again finitely many identities, the fact that $\alpha$ is an automorphism, and the
Poincar\'e--Birkhoff--Witt theorem. It is therefore valid over the field $\kk$ of a reduction with
$p$ large, for every $n$. This proves~(4).
\end{proof}

\section{Scalars in the modular isomorphism}\label{sec:scalars}

We keep the standing situation of Subsection~\ref{ssec:standing} and the identification of the
Levi factors of Subsection~\ref{ssec:identified}. In a reduction with $p$ large, the modular Lie
isomorphism $A\colon\Lo_{\kk}\to(L')^\circ_{\kk}$ of~\eqref{eq:A} is an isomorphism of Lie
algebras with $A(\uu)=\uu'$ and $\pi'A=\iota\pi$, by Propositions~\ref{prop:invert}
and~\ref{prop:Aprops}. It induces an isomorphism $\gamma_p$ from $\s=\Lo/\uu$ onto
$\s'=(L')^\circ/\uu'$, which we regard as an automorphism of $\s_{\kk}$ through $\theta$, and a
linear isomorphism $A_1\colon V_{\kk}\to V'_{\kk}$. We show that $\gamma_p$ is the adjoint action
of an element $g$ of the simply connected group (Lemma~\ref{lem:inner}), and that
$A_1=\rho_{V'}(g)\,r_p\,B^\circ$, where $r_p$ multiplies each nontrivial simple type of $V'$ by a
scalar (Proposition~\ref{prop:scalar}). In characteristic zero, the tuples of scalars for which a
Lie isomorphism of this shape exists over $\kb$ form a coset $\cR$ whose equations are satisfied
by the $r_p$ (Lemma~\ref{lem:coset}), and $\g\iso\h$ over $k$ as soon as an element of $\cR$ can
be made rational by an element of the group (Proposition~\ref{prop:lifting}).

\subsection{The modular isomorphism on the Levi factor}
Let $S$ be the simply connected semisimple algebraic group over $k$ with Lie algebra $\s$. Over
$\kb$ it is the group of Section~\ref{sec:geom}, which descends to $k$ together with its Lie
algebra, because a simply connected group and its Lie algebra have the same automorphisms. The group
$S$ is split over the extension $k_1$ of the finite data, and in a reduction it gives the simply
connected group over $\kk$ with Lie algebra $\s_{\kk}$, which acts on $\s_{\kk}$ by the adjoint
representation $\Ad$.

\begin{lemma}\label{lem:inner}
In every reduction with $p$ large there is an element $g\in S(\kk)$ with $\gamma_p=\Ad(g)$.
\end{lemma}

\begin{proof}
Let $P_\s$ be the $p$-centre of $U(\s_{\kk})$, the polynomial algebra in the elements $\xi_y$,
where $y$ runs through a basis of $\s_{\kk}$. By Proposition~\ref{prop:tensor} and
Subsection~\ref{ssec:identified} the automorphism $\alpha$ preserves $P_\s$. For $x\in\s_{\kk}$
the element $\alpha(\xi_x)$ has no constant term, because $\alpha$ is augmented, and its
homogeneous component of degree one is $\xi_{\gamma_px}$, by~\eqref{eq:gamma}. Thus
\begin{equation}\label{eq:alphalin}
    \alpha(\xi_x)\equiv\xi_{\gamma_px}
    \quad\text{modulo terms of degree at least two.}
\end{equation}
Next, $\alpha$ fixes every element of $U(\s_{\kk})$ which is invariant under the adjoint action
of $S(\kk)$. Indeed, by Lemma~\ref{lem:Veld}(2) the algebra of these invariants is generated by
the reductions of central elements $z_1,\dots,z_r$ of $U(\s)_{k_1}$. In characteristic zero
$\alpha$ fixes the centre, and the identities $\alpha(z_i)=z_i$ persist in the reduction.

Since $\kk$ is perfect and $x\mapsto\xi_x$ is additive and $p$-semilinear, there is an
isomorphism of rings $\tau\colon\Sym(\s_{\kk})\to P_\s$ which raises the scalars to the $p$th
power and maps $x$ to $\xi_x$ for all $x\in\s_{\kk}$. The automorphisms $\Ad(h)$ with
$h\in S(\kk)$ respect the $p$-map, so that $\Ad(h)\xi_x=\xi_{\Ad(h)x}$, and $\tau$ commutes with
the action of $S(\kk)$. Let $F\in\Sym(\s_{\kk})$ be an invariant which is homogeneous of degree
$d$. Then $\tau(F)$ is invariant, so that $\alpha(\tau(F))=\tau(F)$, and by~\eqref{eq:alphalin}
the homogeneous component of degree $d$ of $\alpha(\tau(F))$ is $\tau(\Sym(\gamma_p)F)$.
Therefore $\Sym(\gamma_p)$ fixes every element of $\Sym(\s_{\kk})^{S(\kk)}$. For $p$ large the
Killing form of $\s_{\kk}$ is nondegenerate. It is invariant under $S(\kk)$ and under every
automorphism of the Lie algebra, and it identifies $\Sym(\s_{\kk})$ with the algebra of
polynomial functions on $\s_{\kk}$, compatibly with these actions. Consequently
$f\circ\gamma_p=f$ for every polynomial function $f$ on $\s_{\kk}$ which is invariant under
$S(\kk)$, in particular for the functions
\[
    f_{i,m}(x)=\tr\bigl(\rho_i(x)^m\bigr),
\]
where $\rho_1,\dots,\rho_l$ are the reductions of the fundamental representations of $S_{k_1}$
and $1\leq m\leq\dim\rho_i$. These functions are invariant because $\rho_i(\Ad(h)x)$ is conjugate
to $\rho_i(x)$ for $h\in S(\kk)$.

It remains to prove the following assertion. \emph{Let $\Om$ be an algebraically closed field of
characteristic zero or of characteristic $p$ large, let $\s_\Om$ and $S_\Om$ be the split Lie
algebra and the split simply connected group of the type of $\s_{k_1}$ over $\Om$, and let
$\gamma$ be an automorphism of the Lie algebra $\s_\Om$ with $f_{i,m}\circ\gamma=f_{i,m}$ for all
$i$ and $m$. Then $\gamma=\Ad(h)$ for some $h\in S(\Om)$.}

Suppose first that $\Om$ has characteristic zero. Fix a split Cartan subalgebra $\car$, a system
of simple roots and root vectors for the simple roots. Every automorphism of $\s_\Om$ is the
product of an inner automorphism $\Ad(h)$ and of a diagram automorphism $\vartheta$, which
preserves $\car$ and permutes the chosen root vectors according to an automorphism of the Dynkin
diagram~\cite{Jacobson}. Since the functions $f_{i,m}$ are invariant under inner automorphisms,
we may assume that $\gamma=\vartheta$. The representation $\rho_i\circ\vartheta$ is again
fundamental, say equivalent to $\rho_{i'}$, and the hypothesis gives
$\tr(\rho_{i'}(x)^m)=\tr(\rho_i(x)^m)$ for all $x$ and for $1\leq m\leq\dim\rho_i$. In
characteristic zero these power sums determine the characteristic polynomial of $\rho_i(x)$.
Hence, for $x\in\car$, the products of the factors $T-\omega(x)$, where $\omega$ runs through the
weights of $\rho_i$, respectively of $\rho_{i'}$, counted with multiplicities, are equal. These
are polynomials in $T$ whose coefficients are polynomial functions of $x$, and by unique
factorisation $\rho_i$ and $\rho_{i'}$ have the same weights with the same multiplicities. Thus
$i'=i$ for all $i$, the automorphism of the Dynkin diagram is trivial, and $\vartheta$ is the
identity.

The case of large characteristic follows by constructibility. The split group, its adjoint
representation and the fundamental representations are defined over the ring $\Z[1/N]$ for a
suitable integer $N$, compatibly with the Chevalley basis. Let $\mathcal Y$ be the scheme of
finite type over $\Z[1/N]$ whose points are the automorphisms $\gamma$ of the Lie algebra with
$f_{i,m}\circ\gamma=f_{i,m}$ for all $i$ and $m$, so that $\Ad$ is a morphism from $S$ to
$\mathcal Y$. By Chevalley's theorem~\cite[Theorem~1.8.4]{EGAIV1} its image is constructible, and
so are the complement of the image in $\mathcal Y$ and the image of this complement in the
spectrum of $\Z[1/N]$. The latter does not contain the generic point: otherwise the complement
would have a point with values in an algebraically closed field of characteristic zero, against
the first case. Hence it is a finite set of primes. For every other prime $p$ and every
algebraically closed field $\Om$ of characteristic $p$, each point of $\mathcal Y$ with values in
$\Om$ lies in the image of $\Ad$, and it is the image of a point of $S$ with values in $\Om$,
because its fibre is a nonempty scheme of finite type over $\Om$.
\end{proof}

\subsection{The groups which act on the first layer}\label{ssec:groups}
All the groups of this subsection are defined over $k$. The Lie algebra $\s$ acts on $\uu'$ and on
$V'$ through $\theta$ (Subsection~\ref{ssec:identified}). By Section~\ref{sec:geom} the action on
$\uu'$ is the differential of a representation of $S$ by automorphisms of the Lie algebra $\uu'$,
and a homomorphism of $\s$-modules between representations of $S$ commutes with $S$. This
representation, which is
obtained there over $\kb$, is defined over $k$: a homomorphism from a connected algebraic group
in characteristic zero is determined by its differential, so that it is invariant under $\Gk$
like its differential. For $h\in S$ let $\phi_h$ be the linear automorphism of
$(L')^\circ=\s\ltimes\uu'$ which is $\Ad(h)$ on $\s$ and the action of $h$ on $\uu'$. The map
$\s\otimes\uu'\to\uu'$ given by the action is a homomorphism of $\s$-modules, so that
$[\Ad(h)x,hy]=h[x,y]$ for $x\in\s$ and $y\in\uu'$, and $\phi_h$ is an automorphism of the Lie
algebra $(L')^\circ$. It preserves $\uu'$, it induces $\Ad(h)$ on $(L')^\circ/\uu'=\s$ and the
action $\rho_{V'}(h)$ of $h$ on $V'$, and $\pi'\phi_h=\pi'$. Indeed $\pi'$ vanishes on $\s$, and
its restriction to $\uu'$ is a homomorphism of $\s$-modules to the trivial module $\tq'$,
because $\pi'$ is a homomorphism of Lie algebras with abelian target. These properties are
identities between morphisms of schemes. Hence, for $p$ large, they hold in every reduction for
the points of $S$ with values in $\kk$.

We write $\rho_{V'}\colon S\to\GL(V')$ for the representation of $S$ on the first layer and
$\Sb=\rho_{V'}(S)$ for its image. Since $\s$ acts faithfully on $V'$, the kernel of $\rho_{V'}$ is
a finite central subgroup of $S$, and $\Sb$ is a semisimple group over $k$ with Lie algebra $\s$.
Its centre $\cZ=Z(\Sb)$ is the image of the centre of $S$, and it is a finite group over $k$. As
the centre of $S$ acts trivially on $\s$, the adjoint action of $S$ on $\s$ factors through $\Sb$,
and we write $\Ad(a)$ for the automorphism of $\s_{\kb}$ defined by $a\in\Sb(\kb)$.

Let $\Bl_0$ be the set of the \emph{nontrivial simple types} of $V'$, that is, of the isomorphism
classes of nontrivial simple $\s_{\kb}$-modules which occur in $V'_{\kb}$. They are also the
nontrivial simple types of $V$, since $B^\circ$ is an isomorphism of $\s$-modules. We denote the
elements of $\Bl_0$ by the letter $b$. This letter keeps its meaning as the map $b$ of
Lemma~\ref{lem:twisted} as well, and the context shows which of the two is meant. For $b\in\Bl_0$
let $V'_{(b)}$ be the isotypic component of type $b$ of $V'_{\kb}$, so that
\[
    V'_{\kb}=V'^{\s}_{\kb}\oplus\bigoplus_{b\in\Bl_0}V'_{(b)} .
\]
The action of $\Gk$ on $V'_{\kb}$ is compatible with the action of $\s$. Hence $\Gk$ acts on the
finite set $\Bl_0$ in such a way that $\sigma(V'_{(b)})=V'_{(\sigma b)}$. Let
$\cT\subseteq\GL(V')$ be the algebraic group whose points with values in $\kb$ are the
automorphisms of $V'_{\kb}$ which act on each $V'_{(b)}$ by a scalar $r_b\in\kb^\times$ and on
$V'^{\s}_{\kb}$ by the identity. We write such an automorphism as $r=(r_b)_{b\in\Bl_0}$. The
conjugate of $r$ by $\sigma\in\Gk$ is ${}^\sigma r=(\sigma(r_{\sigma^{-1}b}))_b$. Thus $\cT$ is a
torus over $k$, the \defn{torus of scalars}, which over $\kb$ is split with one coordinate for
each element of $\Bl_0$. Its elements commute with the action of $\s$ on $V'$, and with $\Sb$. An
element $z$ of $\cZ(\kb)$ acts on every simple submodule of type $b$ of $V'_{\kb}$ by the value
$\omega_b(z)$ of the central character $\omega_b$ of the type $b$, and trivially on the
invariants. Hence $\cZ\subseteq\cT$, the coordinate of $z\in\cZ(\kb)$ on $b\in\Bl_0$ being
$\omega_b(z)$.

In a reduction with $p$ large we use the same notation. We take the extension $k_1$ of the finite
data so large that the isotypic components are defined over it, and we include bases of the
components in the finite data. Then $V'_{\kk}$ is the direct sum of the reductions of $V'^{\s}$ and
of the $V'_{(b)}$, which are stable under $\s_{\kk}$ and under $S(\kk)$, and $\cT(\kk)$ is the group
of the automorphisms of $V'_{\kk}$ which act on the reduction of each $V'_{(b)}$ by a scalar and on
the reduction of $V'^{\s}$ by the identity.

\subsection{The trivial type}

\begin{lemma}\label{lem:trivialtype}
For every $v\in V^{\s}$ the component of $b(v)$ in $V'^{\s}\otimes U(\lL)$ along
$\s V'\otimes U(\lL)$ is $B^\circ(v)\otimes1$.
\end{lemma}

\begin{proof}
We work over $\kb$, with the notation of Subsection~\ref{ssec:blocks}. Let $v\in V^{\s}$ be a
weight vector of $\dd$, of weight $\delta$, and let $\varpi$ be a linear form on $V'$ which
vanishes on $\s V'$ and on the weight spaces of $\dd$ of weight different from $\delta'$, for
some weight $\delta'$. These vectors span $V^{\s}$ and these linear forms span the space of the
linear forms which vanish on $\s V'$, so that we must show that
$(\varpi\otimes\id)(b(v))=\varpi(B^\circ v)$. If $\delta'\neq\delta$, both sides vanish, by the
second assertion of Lemma~\ref{lem:twisted} and because $B^\circ$ commutes with $\dd$. Let
$\delta'=\delta$. Then the map $\jmath\colon1\mapsto v$ belongs to $\Hom_{\lL}(L_{0,\delta},V)$ and
$\varpi$ belongs to $\Hom_{\lL}(V',L_{0,\delta})$, the element $y=(\varpi\otimes\id)(b(v))$ of
$U(\lL)$ is the value at $1$ of the block $a=a_{\jmath,\varpi}$, and
$\varpi(B^\circ v)=\langle\jmath,\varpi\rangle$.

For $x\in\s$ the relation~\eqref{eq:cov} reads $0=\alpha(x)y-y\alpha(x)$, because $x$ kills
$L_0$. Hence $y$ commutes with $\alpha(U)=U$, and it lies in the centre $Z(U)\otimes\Sym\dd$ of
$U(\lL)$. By the definition~\eqref{eq:cartan} of the Cartan coefficient, in which $j$ is now the
identity of $L_\lambda$, it acts on each module $L_{\lambda,z}$ by the scalar $c_a(\lambda,z)$.

Consider the modules $\tilde V=V\oplus\kb t$ and $\tilde V'=V'\oplus\kb t'$, where $\lL$ acts by
zero on $t$ and on $t'$, and the map $\tilde b$ from $\tilde V\otimes U(\lL)$ to
$\tilde V'\otimes U(\lL)$ which is $b$ on $V\otimes U(\lL)$ and sends $t\otimes u$ to
$t'\otimes\alpha(u)$. The triple $(\tilde V,\tilde V',\tilde b)$ has the four properties of
$(V,V',b)$ listed in Subsection~\ref{ssec:blocks}. First, $\tilde V$ and $\tilde V'$ are direct
sums of modules $L_{\mu,\delta}$, and $\lL$ acts faithfully on $\tilde V$. Second, $\tilde b$ is
a bijection twisted by $\alpha$, since on the new summand, which is the bimodule $U(\lL)$, it is
the automorphism $\alpha$. Third, $U(\lL\ltimes\tilde V')$ is the polynomial algebra in the
central variable $t'$ over $U(\lL\ltimes V')$, and for $v\in V$ and a scalar $c$ the operator
$\ad\tilde b(v+ct)=\ad(b(v)+ct')$ is the extension of $\ad b(v)$ which is linear over the
polynomials in $t'$. It is locally nilpotent, and the same holds for the inverse. Fourth, the
right augmentation of $\tilde b$ is $\tilde P\tilde B^\circ$, where the isomorphism of
$\lL$-modules $\tilde B^\circ$ extends $B^\circ$ by $t\mapsto t'$ and $\tilde P$ extends $P$ by
the identity, so that $\tilde P=P[\tilde V']$ because $P_0=1$.

Therefore Proposition~\ref{prop:mix} applies to the blocks of $\tilde b$. The block from the
vector $t$ to the coordinate of $t'$ is the map $1\mapsto1$. It is diagonal, of the trivial type,
and all its Cartan coefficients are equal to $1$. Hence the function $\kappa_0$ of
Proposition~\ref{prop:mix} for $\tilde b$ is identically $1$. Now $a$ is also a block of
$\tilde b$, with the same scalar $\langle\jmath,\varpi\rangle$, once $\varpi$ is extended by zero
on $t'$. We conclude that $c_a(\lambda,z)=\langle\jmath,\varpi\rangle$ for all labels
$(\lambda,z)$. Thus the central element $y-\langle\jmath,\varpi\rangle$ of $U(\lL)$ acts by zero
on all the modules $L_{\lambda,z}$, which are all the finite-dimensional simple modules of $\lL$
over $\kb$. By Proposition~\ref{prop:J}, applied to the reductive Lie algebra $\lL$, the
intersection of the annihilators of these modules is zero. Hence
$y=\langle\jmath,\varpi\rangle$.
\end{proof}

\subsection{The scalars}
Fix a reduction with $p$ large. Let $V'_{\kk}=W\oplus W''$ be a decomposition into submodules
over $\lL_{\kk}$, and let $\chi$ be a linear form on $V'_{\kk}$ which vanishes on $W''$. The Lie
algebra $\lL\ltimes W$ over $\kk$ is restricted, and its $p$-map vanishes on $W$. We denote by
$\zeta_\chi$ the point of the spectrum of the $p$-centre of $U(\lL\ltimes W)$ with coordinates
$\chi(w)^p$ on $w\in W$ and $0$ on $\lL$. For $W=V'_{\kk}$ this is the point of
Lemma~\ref{lem:fibretest}.

\begin{lemma}\label{lem:fibrequot}
With this notation, let $v\in V_{\kk}$, and let
$b_W(v)\in W\otimes U(\lL)\subseteq U(\lL\ltimes W)$ be the component of $b(v)$ along
$W''\otimes U(\lL)$. Then $b_W(v)^p$ is central in $U(\lL\ltimes W)$, and it acts by the scalar
$\chi(A_1v)^p$ on some simple module of the fibre of $U(\lL\ltimes W)$ at $\zeta_\chi$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fibretest} the element $b(v)^p$ is central in $U(\lL\ltimes V')$, and it acts by
the scalar $\chi(A_1v)^p$ on a simple module $E$ of the fibre $\mathcal F'$ of
$U(\lL\ltimes V')$ at $\zeta_\chi$. Since $W''$ is an abelian ideal of $\lL\ltimes V'$, the ideal
of $\mathcal F'$ generated by $W''$ is $W''\mathcal F'$, and its $n$th power is spanned by the
products of $n$ elements of a basis of $W''$ and of an element of $\mathcal F'$. These basis
elements commute, and $w^p=\chi(w)^p=0$ in $\mathcal F'$ for $w\in W''$. Hence the ideal is
nilpotent, and it annihilates $E$.
The quotient of $U(\lL\ltimes V')$ by the ideal generated by $W''$ is $U(\lL\ltimes W)$. The
quotient map sends $b(v)$ to $b_W(v)$, and it maps $\mathcal F'$ onto the fibre of
$U(\lL\ltimes W)$ at $\zeta_\chi$. Thus $b_W(v)^p$ is central, being the image of a central element
under a surjective homomorphism, $E$ is a simple module over this fibre, and $b(v)^p$ acts on it
through its image $b_W(v)^p$.
\end{proof}

\begin{proposition}\label{prop:scalar}
Fix a reduction with $p$ large, and let $g\in S(\kk)$ be such that $\gamma_p=\Ad(g)$. Then there
is a unique element $r_p=(r_{b,p})_{b\in\Bl_0}$ of $\cT(\kk)$ such that
\[
    A_1=\rho_{V'}(g)\,r_p\,B^\circ .
\]
\end{proposition}

\begin{proof}
Put $C=\rho_{V'}(g)^{-1}A_1(B^\circ)^{-1}$. Since $A$ is a homomorphism of Lie algebras which maps
$\uu$ into $\uu'$ and induces $\gamma_p$ on $\s$, we have $A_1(xv)=\gamma_p(x)A_1(v)$ for
$x\in\s_{\kk}$ and $v\in V_{\kk}$. As $\gamma_p=\Ad(g)$ and
$\rho_{V'}(\Ad(g)x)=\rho_{V'}(g)\rho_{V'}(x)\rho_{V'}(g)^{-1}$, the map $\rho_{V'}(g)^{-1}A_1$ is a
homomorphism of $\s_{\kk}$-modules, and $C$ is an automorphism of the $\s_{\kk}$-module
$V'_{\kk}$.

We describe the endomorphisms of this module. In characteristic zero we choose, over the
extension $k_1$ of the finite data, a split Cartan subalgebra, a system of positive roots, and for
each simple type $\mu$ of $V'$, the trivial one included, a basis $(\jmath'_i)_{i\in I_\mu}$ of
$\Hom_{\s}(L_\mu,V')$ such that each $\jmath'_i$ is a homomorphism of $\lL$-modules from
$L_{\mu,\delta_i}$, for some weight $\delta_i$ of $\dd$. Let $(\varpi_i)$ be the dual basis of
$\Hom_{\s}(V',L_\mu)$, so that $\varpi_i\jmath'_l$ is the identity if $i=l$ and zero otherwise,
and put $\jmath_i=(B^\circ)^{-1}\jmath'_i$. Thus $V'$ is the direct sum of the copies
$V'_i=\jmath'_i(L_\mu)$, of all types, each $\varpi_i$ is a homomorphism of $\lL$-modules onto
$L_{\mu,\delta_i}$, and with the notation of Subsection~\ref{ssec:blocks} we have
$\langle\jmath_l,\varpi_i\rangle=1$ if $i=l$, and $\langle\jmath_l,\varpi_i\rangle=0$ if
$i\neq l$ and $\delta_i=\delta_l$. The endomorphisms of the $\s$-module $V'$ are the maps which
send $\jmath'_l(u)$ to $\sum_iC_{il}\jmath'_i(u)$ for $u\in L_\mu$, with arbitrary matrices
$(C_{il})$ indexed by $I_\mu$. They are the solutions $T$ of the linear equations
$T\rho_{V'}(x)=\rho_{V'}(x)T$, where $x$ runs through a basis of $\s$. We add to the finite data
the modules $L_\mu$ with bases of weight vectors, the maps $\jmath_i$, $\jmath'_i$ and
$\varpi_i$, the blocks $a_{\jmath_l,\varpi_i}$ with $\delta_i=\delta_l$, and a nonzero minor of
maximal size of this linear system. Then, in the reduction, the space of solutions has the same
dimension as in characteristic zero and contains the maps just described, so that it consists of
these maps. Hence there are matrices $(C_{il})$ with entries in $\kk$ such that
\begin{equation}\label{eq:Cmatrix}
    A_1\jmath_l(u)=\rho_{V'}(g)\,C\,\jmath'_l(u)=\sum_{i\in I_\mu}C_{il}\,\jmath'_i(gu)
    \qquad(u\in L_\mu),
\end{equation}
for every type $\mu$ and every $l\in I_\mu$. Here we used that the maps $\jmath'_i$, being
homomorphisms of $\s$-modules in characteristic zero, commute with $S$. We must show that, for
each type $\mu$, the matrix $(C_{il})$ is a scalar matrix, and that it is the identity for the
trivial type. The scalars are not zero because $A_1$ is invertible, and $r_p$ is unique because
it is determined by $C$.

We begin with the trivial type. Here $L_0=\kk$, the vectors $v_l=\jmath_l(1)$ form a basis of
$V^{\s}$, the vectors $v'_l=\jmath'_l(1)=B^\circ v_l$ form a basis of $V'^{\s}$, and $g$ acts
trivially, so that~\eqref{eq:Cmatrix} reads $A_1v_l=\sum_iC_{il}v'_i$. We apply
Lemma~\ref{lem:fibrequot} to the decomposition $V'=V'^{\s}\oplus\s V'$, to the vector $v_l$ and
to the linear form $\chi_i$ which is the coordinate of $v'_i$ on $V'^{\s}$ and vanishes on
$\s V'$. By Lemma~\ref{lem:trivialtype}, whose identities we include in the finite data, the
component of $b(v_l)$ is $v'_l$, and in the fibre at $\zeta_{\chi_i}$ the element $v_l'^p$ is the
scalar $\chi_i(v'_l)^p$. Hence $C_{il}^p=\chi_i(A_1v_l)^p$ is equal to $1$ if $i=l$ and to $0$
otherwise, and the matrix of the trivial type is the identity.

Let now $\mu$ be a nontrivial type. We write $v_1=m_\mu,v_2,\dots$ for the basis of weight
vectors of $L_\mu$ and $m_\mu^*$ for the coordinate of $v_1$. Let $I'\subseteq I_\mu$ be a set
with one or two elements, let $W$ be the sum of the copies $V'_i$ with $i\in I'$, and let $W''$
be the sum of all the other copies, of all types. For $i\in I'$ put $w_i=\jmath'_i(v_1)$. Let
$\chi$ be the linear form on $V'$ which is equal to $1$ on the $w_i$ with $i\in I'$ and vanishes
on the vectors $\jmath'_i(v_t)$ with $i\in I'$ and $t\geq2$, and on $W''$. Thus
$\chi\jmath'_i=m_\mu^*$ for $i\in I'$. We consider the fibre $\mathcal F$ of $U(\lL\ltimes W)$ at
$\zeta_\chi$. We are in the situation of Subsection~\ref{ssec:rows}, with the sections
$\jmath'_i$ for $i\in I'$: the $w_i$ are the highest letters, the $\jmath'_i(v_t)$ with $t\geq2$
are the lower letters, $\mathfrak m$ is the span of $\nm$ and of the lower letters, and
$\mathcal K=\mathfrak m\,U(\lL\ltimes W)$. Since the $p$-map vanishes on $W$ and on the root
vectors, in $\mathcal F$ we have $w_i^p=\chi(w_i)^p=1$, and the lower letters and the root vectors
of $\nm$ have $p$th power zero.

We claim that \emph{every nonzero module $E$ of finite dimension over $\mathcal F$ carries a
nonzero linear form $\ell$ which vanishes on $\mathfrak mE$, and hence on $\mathcal KE$}. Give
the root vector of a negative root $-\beta$ the height of $\beta$ as its degree, and a lower
letter of weight $\mu-\eta$ the height of $\eta$. This is a grading of the Lie algebra
$\mathfrak m$ by positive degrees. Hence a product of $n$ of these basis elements of
$\mathfrak m$ is, in $U(\mathfrak m)$, a combination of ordered monomials of degree at least $n$.
If $n$ exceeds $p-1$ times the sum of the degrees of the basis elements, each of these monomials
contains the $p$th power of a basis element, and its image in $\mathcal F$ vanishes. Thus
$\mathfrak m^nE=0$ for $n$ large, so that $\mathfrak mE\neq E$. This proves the claim.

Suppose first that $I'=\{i\}$, and let $l\in I_\mu$ be different from $i$. We take
$v=\jmath_l(u)$, where $u$ is one of the basis vectors of $L_\mu$. By~\eqref{eq:Cmatrix} we have
$\chi(A_1v)=C_{il}\,m_\mu^*(gu)$. The component $b_W(v)$ is
$(\jmath'_i\varpi_i\otimes\id)(b(v))$. If $\delta_i\neq\delta_l$ it vanishes, by the second
assertion of Lemma~\ref{lem:twisted}. If $\delta_i=\delta_l$ it is the element $\hat a(u)$
attached to the block $a=a_{\jmath_l,\varpi_i}$, for which
$\langle\jmath_l,\varpi_i\rangle=0$, and Lemma~\ref{lem:row}, in the form valid in the reduction
and with $n=p$, gives $b_W(v)^p\in\mathcal K$. Let $E$ be the simple module of $\mathcal F$
provided by Lemma~\ref{lem:fibrequot}, on which the central element $b_W(v)^p$ acts by the scalar
$\chi(A_1v)^p$, let $\ell$ be as in the claim, and choose $e\in E$ with $\ell(e)\neq0$. Then
\[
    \chi(A_1v)^p\,\ell(e)=\ell\bigl(b_W(v)^pe\bigr)=0 ,
\]
so that $C_{il}\,m_\mu^*(gu)=0$ for every basis vector $u$. Since $g$ acts on $L_\mu$ by an
invertible map, the linear form $m_\mu^*\circ g$ does not vanish on all basis vectors, and
$C_{il}=0$. Hence the matrix $(C_{il})$ is diagonal. The basis $(\jmath'_i)$ was arbitrary. We
apply the result also to the basis in which, for each weight $\delta$ of $\dd$, one of the
$\jmath'_i$ with $\delta_i=\delta$ is replaced by the sum of all of them, and we include this
basis and its blocks in the finite data. It shows that $C$ maps this sum to a multiple of itself.
Therefore $C_{ii}=C_{ll}$ whenever $\delta_i=\delta_l$.

It remains to compare two indices $i$ and $l$ of $I_\mu$ with $\delta_i\neq\delta_l$. We take
$I'=\{i,l\}$ and $v=\jmath_i(u)-\jmath_l(u)$, for a basis vector $u$ of $L_\mu$.
By~\eqref{eq:Cmatrix} and the previous step, $\chi(A_1v)=(C_{ii}-C_{ll})\,m_\mu^*(gu)$. The
components of $b(\jmath_i(u))$ in $V'_l\otimes U(\lL)$ and of $b(\jmath_l(u))$ in
$V'_i\otimes U(\lL)$ vanish, because the two weights are different. Hence
$b_W(\jmath_i(u))=\hat a_i(u)$ and $b_W(\jmath_l(u))=\hat a_l(u)$, where $a_i$ and $a_l$ are the
diagonal blocks $a_{\jmath_i,\varpi_i}$ and $a_{\jmath_l,\varpi_l}$, and
$b_W(v)=\hat a_i(u)-\hat a_l(u)$. We claim that
\begin{equation}\label{eq:additive}
    b_W(v)^p=\hat a_i(u)^p-\hat a_l(u)^p .
\end{equation}
Let $c$ be the nilpotency class of $\uu$. By Lemma~\ref{lem:components}, the iterated brackets
$[X_1,[X_2,\dots,[X_c,X_{c+1}]\dots]]$ vanish in characteristic zero when each $X_t$ is one of
the elements $\hat a_i(u)$ and $\hat a_l(u)$ of $U(\lL\ltimes W)$. These are finitely many
identities, which persist in the reduction. By the formula of Jacobson for $p$th
powers~\cite{Jacobson}, in an associative algebra of characteristic $p$ the element
$(X+Y)^p-X^p-Y^p$ is a linear combination of iterated brackets
$[X_1,[X_2,\dots,[X_{p-1},X_p]\dots]]$ in which each $X_t$ is equal to $X$ or to $Y$. For $p>c$
each of these brackets contains a bracket of the previous kind, of length $c+1$, and therefore
vanishes for $X=\hat a_i(u)$ and $Y=-\hat a_l(u)$. This gives~\eqref{eq:additive}, since $p$ is
odd.

By Lemma~\ref{lem:row}, applied in the reduction with $n=p$ to the two diagonal blocks, there is
an element $R=R^{(p)}_\mu(u,\dots,u)$ of $U(\bbb)$ over $\kk$, the same for both blocks, with
\[
    \hat a_i(u)^p\equiv w_i^p\,R
    \qquad\text{and}\qquad
    \hat a_l(u)^p\equiv w_l^p\,R
    \pmod{\mathcal K} .
\]
Let $E$ be the simple module of $\mathcal F$ given by Lemma~\ref{lem:fibrequot} for $v$ and
$\chi$, and let $\ell$ be a linear form as in the claim. The elements $w_i^p$ and $w_l^p$ are
equal to $1$ in $\mathcal F$. Hence, for $e\in E$,
\[
    \chi(A_1v)^p\,\ell(e)=\ell\bigl(\hat a_i(u)^pe\bigr)-\ell\bigl(\hat a_l(u)^pe\bigr)
    =\ell(Re)-\ell(Re)=0 .
\]
As before we conclude that $(C_{ii}-C_{ll})\,m_\mu^*(gu)=0$ for every basis vector $u$, and then
that $C_{ii}=C_{ll}$. Thus the matrix of the type $\mu$ is a scalar matrix.
\end{proof}

\subsection{Admissible scalars and the lifting criterion}
We return to characteristic zero. Let $\cR\subseteq\cT(\kb)$ be the set of the elements $r$ for
which there is an isomorphism of Lie algebras $A\colon\Lo_{\kb}\to(L')^\circ_{\kb}$ such that
\begin{equation}\label{eq:R}
\begin{gathered}
    A(\uu)=\uu',
    \qquad
    \pi'A=\iota\pi, \\
    \text{$A$ induces the identity on $\s$ and the map $rB^\circ$ on $V$.}
\end{gathered}
\end{equation}
Here $(L')^\circ/\uu'$ is identified with $\s$ through $\theta$. We call the elements of $\cR$ the
\defn{admissible scalars}. To speak of the reduction of $\cR$ we describe it by equations. The
isotypic components $V'_{(b)}$ are defined over the extension $k_1$ of the finite data.
Consider the system of polynomial equations, in the unknown entries of the matrices of two linear
maps $A\colon\Lo\to(L')^\circ$ and $A^-\colon(L')^\circ\to\Lo$ in bases over $k$ and in unknowns
$r_b$ and $r'_b$ for $b\in\Bl_0$, which expresses that $A^-$ is inverse to $A$, that $A$ is a
homomorphism of Lie algebras, that $A(\uu)\subseteq\uu'$, that $\pi'A=\iota\pi$, that
$A(x)-\theta(x)\in\uu'$ for $x\in\s$, that $r_br'_b=1$, and that the map induced by $A$ from $V$
to $V'$ is $rB^\circ$, where $r$ acts by $r_b$ on $V'_{(b)}$ and by the identity on $V'^{\s}$.
Its coefficients lie in $k_1$. For a solution over $\kb$ the isomorphism $A$ induces a bijection
from $\Lo/\uu$ onto $(L')^\circ/\uu'$, so that $A(\uu)=\uu'$. Thus $\cR$ is the set of the
tuples $r$ which occur in the solutions of the system over $\kb$. The same system makes sense in
every reduction.

\begin{lemma}\label{lem:coset}
The set $\cR$ has the following properties.
\begin{enumerate}
\item It is not empty.
\item There is an algebraic subgroup $\mathcal H$ of $\cT$, defined over $k$ and containing
$\cZ$, such that $\cR=r\,\mathcal H(\kb)$ for every $r\in\cR$. In particular $\cR$ is the set of
zeros in $\cT(\kb)$ of finitely many polynomials in the coordinates $r_b$ and their inverses.
\item It is stable under the Galois group $\Gk$.
\item Let $f$ be a polynomial in the $r_b$ and their inverses, with coefficients in $\kb$, which
vanishes on $\cR$. Then, for $p$ large, the reduction of $f$ vanishes at the element $r_p$ of
Proposition~\ref{prop:scalar}, for every choice of $g$. We express this by saying that $r_p$
lies in the reduction of $\cR$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a reduction with $p$ large, let $A$ be the modular Lie isomorphism, and let $g$ and $r_p$ be
as in Lemma~\ref{lem:inner} and Proposition~\ref{prop:scalar}. The map
$A'=\phi_g^{-1}\circ A\colon\Lo_{\kk}\to(L')^\circ_{\kk}$ is an isomorphism of Lie algebras. By
the properties of $\phi_g$ established in Subsection~\ref{ssec:groups} we have $A'(\uu)=\uu'$ and
$\pi'A'=\pi'A=\iota\pi$, the map induced by $A'$ on $\s$ is $\Ad(g)^{-1}\gamma_p$, which is the
identity, and the map induced on $V$ is $\rho_{V'}(g)^{-1}A_1=r_pB^\circ$. Hence $A'$ and its
inverse, together with $r_p$ and its inverse, form a solution over $\kk$ of the reduction of the
system which defines $\cR$.

Let $f$ be as in~(4). Writing $r'_b$ for $r_b^{-1}$, we regard it as a polynomial in the unknowns
of the system. It vanishes at all the solutions over $\kb$. By the Nullstellensatz a power of $f$
is a combination of the equations of the system, with coefficients which are polynomials over a
finite extension of $k$. We add $f$ and these coefficients to the finite data. The identity
persists in every reduction, and it shows that the reduction of $f$ vanishes at every solution of
the reduced system over $\kk$, in particular at $r_p$. This proves~(4). If $\cR$ were empty we
could take $f=1$, and the reduced system would have no solution. This contradicts the first part
of the proof, since reductions with $p$ large exist (Subsection~\ref{ssec:reductions}), and it
proves~(1).

For~(2) let $\mathcal G$ be the algebraic group of the automorphisms $\phi$ of the Lie algebra
$(L')^\circ$ with $\phi(\uu')=\uu'$ and $\pi'\phi=\pi'$ which induce the identity on
$(L')^\circ/\uu'$ and an element of $\cT$ on $V'$. It is defined over $k$, and so is the
homomorphism from $\mathcal G$ to $\cT$ which sends $\phi$ to the map induced on $V'$. The image
$\mathcal H$ of this homomorphism is a closed subgroup of $\cT$ defined over $k$, and
$\mathcal H(\kb)$ is the image of $\mathcal G(\kb)$~\cite{Milne}. Let $r\in\cR$, with a
corresponding isomorphism $A$. If $\tilde r\in\cR$ corresponds to $\tilde A$, then
$\tilde AA^{-1}$ belongs to $\mathcal G(\kb)$ and induces
$\tilde rB^\circ(rB^\circ)^{-1}=\tilde rr^{-1}$ on $V'$, so that
$\tilde r\in r\,\mathcal H(\kb)$. Conversely, if $\phi\in\mathcal G(\kb)$ induces $h$ on $V'$,
then $\phi A$ satisfies~\eqref{eq:R} for the tuple $hr$. Thus $\cR=r\,\mathcal H(\kb)$. A closed
subset of the torus $\cT$ over $\kb$ is the set of zeros of finitely many polynomials in the
coordinates and their inverses. Finally let $z\in\cZ(\kb)$, and let $\tilde z$ be an element of
the centre of $S(\kb)$ which maps to $z$. The automorphism $\phi_{\tilde z}$ of
Subsection~\ref{ssec:groups} preserves $\uu'$ and $\pi'$, it induces $\Ad(\tilde z)=\id$ on $\s$,
and it induces $\rho_{V'}(\tilde z)=z$ on $V'$. Hence $\phi_{\tilde z}\in\mathcal G(\kb)$ and
$z\in\mathcal H(\kb)$.

For~(3) let $r\in\cR$, with an isomorphism $A$, and let $\sigma\in\Gk$. The conjugate
${}^\sigma\!A=\sigma A\sigma^{-1}$ is an isomorphism of Lie algebras from $\Lo_{\kb}$ onto
$(L')^\circ_{\kb}$. Since $\uu$, $\uu'$, $\pi$, $\pi'$, $\iota$, $\theta$ and $B^\circ$ are defined
over $k$, it satisfies~\eqref{eq:R} for the tuple ${}^\sigma r=\sigma r\sigma^{-1}$ of
$\cT(\kb)$. Hence ${}^\sigma r\in\cR$.
\end{proof}

\begin{proposition}\label{prop:lifting}
Suppose that there are $r\in\cR$ and $a\in\Sb(\kb)$ such that the pair
\[
    \bigl(\Ad(a),\ \rho_{V'}(a)\,r\,B^\circ\bigr) ,
\]
which consists of an automorphism of $\s_{\kb}$ and of a linear map from $V_{\kb}$ to $V'_{\kb}$,
is fixed by $\Gk$. Then $\g$ and $\h$ are isomorphic as Lie algebras over $k$.
\end{proposition}

Here $\rho_{V'}(a)$ denotes the action of $a\in\Sb(\kb)\subseteq\GL(V'_{\kb})$, and $\sigma\in\Gk$
acts on a linear map between two vector spaces defined over $k$ by conjugation.

\begin{proof}
Let $\tilde a\in S(\kb)$ be an element which maps to $a$, and let
$A\colon\Lo_{\kb}\to(L')^\circ_{\kb}$ be an isomorphism of Lie algebras which
satisfies~\eqref{eq:R}. By the properties of $\phi_{\tilde a}$ established in
Subsection~\ref{ssec:groups}, the map $A_0=\phi_{\tilde a}\circ A$ is an isomorphism of Lie
algebras over $\kb$ with $A_0(\uu)=\uu'$ and $\pi'A_0=\pi'A=\iota\pi$. It induces on $\s$ the
automorphism $\Ad(a)$, that is, the isomorphism $\gamma=\theta\circ\Ad(a)$ from $\s_{\kb}$ onto
$\s'_{\kb}$ when the identification of $\s'$ with $\s$ is made explicit, and it induces on $V$
the map $B=\rho_{V'}(a)\,r\,B^\circ$. By hypothesis $\Ad(a)$ and $B$ are fixed by $\Gk$. Hence
they are defined over $k$, and so is $\gamma$, because $\theta$ is defined over $k$.

We check that $BS_t=S'_{\iota t}B$ for all $t\in\tq$. By Lemma~\ref{lem:comparison} we have
$B^\circ S_t=S'_{\iota t}B^\circ$. The operator induced by $S'_{\iota t}$ on $V'$ commutes with
the action of $\s$, by Lemma~\ref{lem:lifts}. Hence it preserves the isotypic components and
commutes with $r$, and it commutes with the action of $S$, that is, with $\rho_{V'}(a)$. The
hypotheses of Proposition~\ref{prop:prescribed} are therefore satisfied by $\gamma$, $B$ and
$A_0$, and the proposition gives $\g\iso\h$ over $k$.
\end{proof}

\section{Baby Verma modules and the coefficient of a step}\label{sec:verma}

We keep the standing situation of Subsection~\ref{ssec:standing} and the hypothesis of
Subsection~\ref{ssec:identified}, and we assume $\s\neq0$ throughout this section and the next
one. Proposition~\ref{prop:scalar} attaches to every reduction with $p$ large, and to an element
$g$ with $\gamma_p=\Ad(g)$, a scalar $r_{b,p}$ for each nontrivial simple type $b$ of $V$. Here we
work in one reduction: the blocks of the map of Lemma~\ref{lem:twisted} act on baby Verma modules
whose $p$-character is a formal point of a Cartan subalgebra, and every step by an extremal weight
receives a \emph{coefficient}.
Lemma~\ref{lem:cycle} shows that the product of the coefficients along $p$ equal steps is a unit
with constant term $r_{b,p}^{\,p}$, and Proposition~\ref{prop:integral} that the intertwiners which
enter the coefficients can be chosen integral.

\subsection{The setting}\label{ssec:modsetting}
Since the letter $b$ will denote labels, we call the map $b$ of Lemma~\ref{lem:twisted} the
\emph{first-layer map}, and $B^\circ\colon V\to V'$ is the comparison map of
Lemma~\ref{lem:comparison}. In characteristic zero we work over $\kb$, and
$U_{\kb}=U\otimes_k\kb$.

Let $\car$ be a Cartan subalgebra of $\s_{\kb}$, with root system $\Sigma\subseteq\car^*$, Weyl
group $\W$ and root lattice $Q$. For $\beta\in\Sigma$ we choose root vectors $e_\beta$ and
$f_\beta=e_{-\beta}$ in a Chevalley basis, and we write $h_\beta=[e_\beta,f_\beta]$ for the coroot
and $\langle Y,\beta^\vee\rangle=Y(h_\beta)$ for $Y\in\car^*$. A \defn{chamber} $C$ is a system of
positive roots $\Sigma^+_C$. It determines the subalgebras
\[
    \n_C=\bigoplus_{\beta\in\Sigma^+_C}\kb e_\beta,
    \qquad
    \n^-_C=\bigoplus_{\beta\in\Sigma^+_C}\kb f_\beta,
    \qquad
    \bbb_C=\car\oplus\n_C,
\]
and the half sum $\rho_C$ of the roots of $\Sigma^+_C$. The group $\W$ permutes the chambers simply
transitively, and $w\rho_C=\rho_{wC}$. Let $S$ be the simply connected group of
Section~\ref{sec:scalars} and $T_\car\subseteq S_{\kb}$ its maximal torus with Lie algebra $\car$.
We denote by $X\subseteq\car^*$ the character lattice of the image of $T_\car$ in $\Sb$. It is
generated by the weights of $V_{\kb}$, because the weights of a faithful module of a torus generate
its character lattice. For $Y\in\car^*$, a vector of an $\s_{\kb}$-module has \emph{highest weight}
$Y-\rho_C$ \emph{with respect to} $C$ if it is annihilated by $\n_C$ and $\car$ acts on it through
$Y-\rho_C$. Every $z\in Z(U_{\kb})$ acts on such a vector by a scalar $\ev_Y(z)$, the
\emph{Harish-Chandra value} of $z$ at $Y$. It is a $\W$-invariant polynomial function of $Y$ which
does not depend on $C$, by the Harish-Chandra isomorphism
$Z(U_{\kb})\iso\kb[\car^*]^{\W}$~\cite{Dixmier}.

Let $\Bl_0$ be the set of the nontrivial simple types of the $\s_{\kb}$-module $V_{\kb}$, as in
Subsection~\ref{ssec:groups}. From now on we call its elements \emph{labels}, and no longer the
pairs $(\lambda,z)$ of Subsection~\ref{ssec:blocks}. Further labels are added in
Section~\ref{sec:paths}. For a label $b$ we
write $W_b$ for a simple module of this type and $\mu_b$ for its highest weight with respect to a
reference chamber $C_0$, which we fix once and for all. An \defn{extremal weight} of a simple
module is an element $\chi$ of the orbit under $\W$ of its highest weight, which for $W_b$ is the
orbit $\W\mu_b$. It has multiplicity one, and it is the highest weight of the module with respect
to every chamber $C$ for which $\chi$ is dominant. We then say that $C$ \emph{makes $\chi$
highest}, and we write $v_\chi$ for a vector of weight $\chi$. A \defn{step}
is a pair $e=(b,\chi)$ of a label $b$ and an extremal weight $\chi$ of $W_b$. We say that $e$ is a
step \emph{on} the label $b$.

The algebra $\dd$ and the torus $\Tor$ commute with $\s$ and act semisimply on $V_{\kb}$, so that
$V_{\kb}$ is a direct sum of simple $\s_{\kb}$-submodules each of which is contained in a weight
space of $\Tor$ and of $\dd$. For $b\in\Bl_0$ we choose one of them, say $V_b$, of type $b$, a
complement $V''_b$ of $V'_b=B^\circ(V_b)$ in $V'_{\kb}$ and a complement of $V_b$ in $V_{\kb}$,
both stable under $\lL$, and an isomorphism of $\s_{\kb}$-modules $\iota_b\colon W_b\to V_b$. Let
$\delta_b\in\dd^*$ be the weight of $\dd$ on $V_b$, which is also its weight on $V'_b$ because
$B^\circ$ commutes with $\lL$. We let $\dd$ act on $W_b$ through $\delta_b$, and for $v\in W_b$ we
write $v'=B^\circ\iota_b(v)$. The \emph{diagonal block} of type $b$ is the linear map
\[
    a_b\colon W_b\to W_b\otimes U(\lL)_{\kb}
\]
obtained by applying the first-layer map to $\iota_b(v)\otimes1$, projecting
$V'_{\kb}\otimes U(\lL)$ onto $V'_b\otimes U(\lL)$ along $V''_b\otimes U(\lL)$, and identifying
$V'_b$ with $W_b$ through $B^\circ\iota_b$. The \emph{reverse block}
$a'_b\colon W_b\to W_b\otimes U(\lL)_{\kb}$ is obtained in the same way from the inverse of the
first-layer map: we apply it to $v'\otimes1$, project onto $V_b\otimes U(\lL)$ along the
complement of $V_b$, and identify $V_b$ with $W_b$ through $\iota_b$. The blocks do not depend on
$\iota_b$, by Schur's lemma, but they depend on the submodule and on the complements. Every map
obtained from such a choice is a diagonal block of type $b$ in the sense of
Subsection~\ref{ssec:blocks}.

The space $W_b\otimes U(\lL)_{\kb}$ is a bimodule over $U(\lL)_{\kb}$ for the diagonal action on
the left and the multiplication of the second factor on the right, as in~\eqref{eq:diag}. We
extend $a_b$ to it by the rule $a_b(v\otimes a)=a_b(v)\cdot(\alpha\otimes\id)(a)$. As in
Subsection~\ref{ssec:blocks}, the extension is \emph{twisted} by $\alpha$, that is,
\[
    a_b(a_1\cdot m\cdot a_2)=(\alpha\otimes\id)(a_1)\cdot a_b(m)\cdot(\alpha\otimes\id)(a_2)
\]
for all $a_1$, $a_2\in U(\lL)_{\kb}$ and $m\in W_b\otimes U(\lL)_{\kb}$. In the same way $a'_b$ is
twisted by $\alpha^{-1}$. For $\vartheta\in\dd^*$ let $a_b^\vartheta$ and $a_b'^{\,\vartheta}$ be
the maps $W_b\to W_b\otimes U_{\kb}$ obtained from $a_b$ and $a'_b$ by evaluating the second factor
of $U(\lL)=U\otimes\Sym\dd$ at $\vartheta$. This evaluation is a homomorphism of $U$-bimodules
which commutes with $\alpha$, so that these maps are again twisted, as maps of bimodules over
$U_{\kb}$.

As in Subsection~\ref{ssec:blocks}, for a finite-dimensional vector space $W$ with a basis
$(v_i)$, a linear map $a\colon W\to W\otimes U_{\kb}$ with $a(v)=\sum_iv_i\otimes a_i(v)$ and a
$U_{\kb}$-module $N$, the \emph{evaluation} of $a$ on $N$ is the map
$a[N]\colon W\otimes N\to W\otimes N$ which sends $v\otimes m$ to $\sum_iv_i\otimes a_i(v)m$. If
$\varphi\colon N\to N_1$ is a homomorphism of modules, then
$(1\otimes\varphi)\,a[N]=a[N_1]\,(1\otimes\varphi)$.

Two facts from Section~\ref{sec:layer} are used repeatedly. Let $\chi$ be an extremal weight of
$W_b$ and $C$ a chamber which makes $\chi$ highest, and complete $v_\chi$ to a basis of weight
vectors of $W_b$. For a diagonal block $a$ of type $b$, the \emph{highest row} of $a$ in the
chamber $C$ is the linear map which sends $v\in W_b$ to the class of the coefficient of $v_\chi$
in $a(v)$ modulo the right ideal $\n^-_CU(\lL)_{\kb}$. By Lemma~\ref{lem:row} this map is the same
for all diagonal blocks of type $b$, and it takes its values in the image of $U_{\kb}$, so that it
does not involve $\dd$. Since the Cartan subalgebra and the positive roots of
Subsection~\ref{ssec:blocks} are arbitrary, this holds for every Cartan subalgebra of $\s_{\kb}$
and every chamber. The second fact is Lemma~\ref{lem:components}. Regard $a_b(v)$ as an element
of the enveloping algebra $U(\lL\ltimes V')_{\kb}$, in which $V'$ is an abelian ideal, through the
inclusions $V'_b\otimes U(\lL)\subseteq V'\otimes U(\lL)\subseteq U(\lL\ltimes V')$. Then
$\ad a_b(v)$ is locally nilpotent on $U(\lL\ltimes V')_{\kb}$. The same holds for $a'_b(v)$ in
$U(\lL\ltimes V)_{\kb}$, and for vectors $v$ with coefficients in an extension field of $\kb$.

We pass to characteristic $p$, by the reductions of Subsection~\ref{ssec:reductions}. We
include in the finite data the Chevalley basis, the modules $W_b$ with bases of weight vectors, the
blocks, the map $B^\circ$, the central elements of Lemma~\ref{lem:Veld} formed with this Chevalley
basis, and the finitely many identities and nonzero elements which appear below, and we denote the
reductions of these objects by the same letters. Thus $\s_{\kk}$ is the Lie algebra of the simply
connected group $S_{\kk}$, it is a restricted Lie algebra with $e_\beta^{[p]}=0$ and
$h_\beta^{[p]}=h_\beta$, and $W_b$, $V$ and $V'$ are modules for $S_{\kk}$. By \emph{the
reductions of the elements of $Z(U)$} we mean the elements of the subalgebra of $U(\s_{\kk})$
generated by the reductions of these central elements. By Lemma~\ref{lem:Veld}, for $p$ large this
subalgebra is the algebra of invariants of $S_{\kk}$ in $U(\s_{\kk})$, and the reductions of the
polynomials $Y\mapsto\ev_Y(z)$, where $z$ runs through these central elements, generate the
algebra of the $\W$-invariant polynomial functions on $\car^*$ over $\kk$. The elements of the
subalgebra are fixed by $\alpha$, because $\alpha$ fixes the centre in characteristic zero. For
$p$ large the index of $Q$ in the weight lattice is prime to $p$, so that $X/pX$ is identified
with the set of $\Fp$-points of $\car^*$, that is, with the linear forms on the $\Fp$-span
$\car_{\Fp}$ of the coroots, and finitely many given weights are distinct modulo $p$ when they are
distinct.

The following test brings a condition from characteristic zero to a point of $X/pX$. Let $Y_0$ be a
point of $\car^*$, or of any affine space, with coordinates in $\kb$, those of a point of $\car^*$
being taken in a basis of $X$, and include these coordinates in the finite data. By
Subsection~\ref{ssec:reductions} the enlarged data have arithmetic reductions with residue field
$\Fp$ and $p$ arbitrarily large. Hence \emph{there are reductions with $p$ arbitrarily large in
which $Y_0$ reduces to a point $u$ of $X/pX$, and in which finitely many prescribed polynomial
identities and nonvanishing conditions satisfied by $Y_0$ are satisfied by $u$}. We call a
reduction of this kind \emph{completely split}. We also apply the test to points of $\dd^*$, with
coordinates in a basis of the character group of the torus $D$, and we write $\dd^*(\Fp)$ for the
set of linear forms on $\dd_{\kk}$ with coordinates in $\Fp$. It contains the reductions of the
weights of the torus $D$, in particular of the weights $\delta_b$.

Finally we normalise the modular data. The modular Lie isomorphism of Section~\ref{sec:lin}
induces $\gamma_p$ on $\s_{\kk}$ and $A_1\colon V_{\kk}\to V'_{\kk}$. By Lemma~\ref{lem:inner} and
Proposition~\ref{prop:scalar} there are $g\in S(\kk)$, which we fix, and
$r_p=(r_{b,p})_{b\in\Bl_0}\in\cT(\kk)$ with
\[
    \gamma_p=\Ad(g),
    \qquad
    A_1=\rho_{V'}(g)\,r_p\,B^\circ .
\]
For a point $s$ of $S$ with values in a commutative $\kk$-algebra, we write $\Ad(s)$ for the
automorphism of $U(\lL\ltimes V')$ induced by the action of $s$ on $\lL\ltimes V'$, which is the
adjoint action on $\s$, the trivial action on $\dd$ and the given action on $V'$. On the subspace
$W_b\otimes U(\lL)$ it is the map $\rho_{W_b}(s)\otimes\Ad(s)$. We use the same notation for $V$ in
place of $V'$, and for the automorphism of $U$ induced by the adjoint action. We replace
\[
    \alpha\ \text{ by }\ \alpha\Ad(g)^{-1},
    \qquad
    a_b\ \text{ by }\ a_b\Ad(g)^{-1},
    \qquad
    a'_b\ \text{ by }\ \Ad(g)\,a'_b .
\]
The new blocks are twisted by the new $\alpha$ and by its inverse, and the composite $a_ba'_b$ of
the two extensions is not affected. These are the \defn{normalised data}, and from now on, in a
reduction, $\alpha$, $a_b$ and $a'_b$ denote the normalised data. The normalised block takes at
$v$ the value of the original block at $g^{-1}v$.

The normalisation has two consequences. First, by~\eqref{eq:gamma} the linear part of the original
$\alpha$ on the $p$-centre of $U(\s_{\kk})$ is $\xi_z\mapsto\xi_{\gamma_pz}$, so that the linear
part of the normalised $\alpha$ is the identity. Second, let $\ell$ be a linear form on $V'_{\kk}$
and $\zeta_\ell$ the point of the spectrum of the $p$-centre of $U(\lL\ltimes V')$ whose coordinate
on a vector $w$ of $V'$ is $\ell(w)^p$ and whose coordinates on $\lL$ are zero. Let $v\in W_b$. By
Lemma~\ref{lem:fibretest}, applied to the vector $\iota_b(g^{-1}v)$, the $p$th power of the image
of $\iota_b(g^{-1}v)\otimes1$ under the first-layer map is central, and it acts on some simple
module of the fibre of $U(\lL\ltimes V')$ at $\zeta_\ell$ by the scalar
\begin{equation}\label{eq:fibrenorm}
    \ell\big(A_1\iota_b(g^{-1}v)\big)^p=r_{b,p}^{\,p}\,\ell(v')^p ,
\end{equation}
where we used that $B^\circ\iota_b$ commutes with the action of $S$.

By the symmetry established at the end of Subsection~\ref{v2:ssec:compmap}, the standing situation
and the hypothesis of Subsection~\ref{ssec:identified} hold for $\Psi^{-1}$ as well, with $V$ and
$V'$ exchanged and with $\alpha^{-1}$, the inverse of the first-layer map and
$(B^\circ)^{-1}$ in place of $\alpha$, the first-layer map and $B^\circ$. Thus the results of
Sections~\ref{sec:layer} and~\ref{sec:scalars} apply to $\Psi^{-1}$, and by the end of
Section~\ref{sec:lin} so does the fibre test. By~\eqref{eq:gamma} the modular Lie isomorphism of
$\Psi^{-1}$ induces $\gamma_p^{-1}$ on $\s_{\kk}$, because the linear parts of two inverse
automorphisms of the $p$-centre are inverse to each other. Hence Proposition~\ref{prop:scalar},
applied to $\Psi^{-1}$ and to the element $g^{-1}$, shows that the modular Lie isomorphism of
$\Psi^{-1}$ induces on the first layers the map $\rho_V(g)^{-1}r^-_p(B^\circ)^{-1}$, where $r^-_p$
multiplies the isotypic component of each type $b\in\Bl_0$ of $V_{\kk}$ by a nonzero scalar
$r^-_{b,p}$.

\subsection{Alignment of the \texorpdfstring{$p$}{p}-characters}\label{ssec:align}
Fix a reduction with $p$ large. As in Section~\ref{sec:modp}, the $p$-centre $P_\s$ of
$U(\s_{\kk})$ is the polynomial algebra generated by the elements $\xi_z=z^p-z^{[p]}$, where $z$
runs through a basis $z_1$, \dots, $z_m$ of $\s_{\kk}$, and it is a Poisson algebra for the
bracket~\eqref{eq:KR}. Let $R$ be a commutative $\kk$-algebra and $c$ a linear form on $\s$ with
values in $R$. A module over $U(\s)\otimes R$ has \emph{$p$-character} $c$ if every $\xi_z$ acts on
it by $c(z)^p$. By Proposition~\ref{prop:tensor} and Subsection~\ref{ssec:identified} the original
$\alpha$ maps $P_\s$ onto itself, and so does the normalised one, because
$\Ad(g)\xi_z=\xi_{\Ad(g)z}$.

Write $\alpha(\xi_z)=G_z(\xi_{z_1},\dots,\xi_{z_m})$ with a polynomial $G_z$ over $\kk$, and let
$G_z^{(1/p)}$ be the polynomial whose coefficients are the $p$th roots of those of $G_z$. The
formula
\[
    \phi(c)(z)=G_z^{(1/p)}\big(c(z_1),\dots,c(z_m)\big)
\]
defines a polynomial map $\phi$ from the affine space $\s^*$ to itself, over $\kk$, such that for
every $q\in P_\s$ the value of $\alpha(q)$ at the point of $\Spec P_\s$ given by $c$ is the value
of $q$ at the point given by $\phi(c)$. Thus, if $N$ has $p$-character $c$, the twisted module
$N^\alpha$ has $p$-character $\phi(c)$. The map $\phi$ is an automorphism of the variety $\s^*$,
its inverse being defined by $\alpha^{-1}$. For $p$ large the Killing form of $\s_{\kk}$ is
nondegenerate, and we use it to identify $\s^*$ with $\s$ compatibly with the action of $S$.

\begin{lemma}\label{v2:phi}
The map $\phi$ has the following properties.
\begin{enumerate}
\item We have $\phi(0)=0$, and the differential of $\phi$ at $0$ is the identity.
\item We have $f\circ\phi=f$ for every polynomial function $f$ on $\s$ which is invariant under
$S$.
\item For every field $F$ containing $\kk$ and every $c\in\s\otimes F$, the linear maps
$\ad\phi(c)$ and $\ad c$ have the same rank.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\alpha$ is augmented, it preserves the augmentation ideal of $P_\s$, and we have seen that
$\alpha(\xi_z)\equiv\xi_z$ modulo the square of this ideal. Taking $p$th roots of the coefficients
gives~(1).

For~(2), let $f^\xi\in P_\s$ be the element obtained from $f$, written as a polynomial in the
$z_i$, by raising its coefficients to the $p$th power and replacing each $z_i$ by $\xi_{z_i}$. Its
value at the point given by $c$ is $f(c)^p$. Since $z\mapsto\xi_z$ is semilinear and commutes with
the action of $S$, the element $f^\xi$ is invariant under $S$. It is therefore one of the
reductions of the elements of $Z(U)$, which are fixed by the original $\alpha$ and by $\Ad(g)$.
Hence $\alpha(f^\xi)=f^\xi$, and evaluating at $c$ we obtain $f(\phi(c))^p=f(c)^p$.

For~(3), recall from Section~\ref{sec:modp} that the reduction of an automorphism defined over
the discrete valuation ring is compatible with the Poisson bracket. So is $\Ad(g)$, which acts on
$P_\s$ by $\xi_z\mapsto\xi_{\Ad(g)z}$. Hence $\alpha$ restricts to an automorphism of the Poisson
algebra $P_\s$. Let $\Pi$ be the matrix with entries $\{\xi_{z_i},\xi_{z_j}\}=-\xi_{[z_i,z_j]}$
and $J$ the Jacobian matrix of the polynomials $\alpha(\xi_{z_i})$. Applying $\alpha$ to the
entries of $\Pi$ gives $J\Pi J^{\mathrm t}$, and $J$ is invertible at every point because $\alpha$
is an automorphism of the polynomial algebra $P_\s$. Evaluating at the point given by $c$, we see
that $\Pi$ has the same rank at the points given by $\phi(c)$ and by $c$. At the point given by
$c$ its entries are the $p$th powers of those of the matrix $\big(-c([z_i,z_j])\big)$, and raising
the entries of a matrix to the $p$th power does not change its rank, since it raises every minor
to the $p$th power. Finally, under the identification of $\s^*$ with $\s$ the matrix
$\big(c([z_i,z_j])\big)$ is the matrix of the bilinear form which sends $(z,z')$ to the Killing
form of $[c,z]$ and $z'$, and its rank is the rank of $\ad c$.
\end{proof}

We shall also need the normalised data conjugated by a point $n$ of $S$ with values in a
commutative $\kk$-algebra:
\begin{equation}\label{eq:conjdata}
    \alpha_n=\Ad(n)^{-1}\alpha\Ad(n),
    \qquad
    a_{b,n}=\Ad(n)^{-1}a_b\Ad(n),
    \qquad
    a'_{b,n}=\Ad(n)^{-1}a'_b\Ad(n).
\end{equation}
The blocks $a_{b,n}$ and $a'_{b,n}$ are twisted by $\alpha_n$ and $\alpha_n^{-1}$. The polynomial
map attached to $\alpha_n$ is $\phi_n=\Ad(n)^{-1}\phi\Ad(n)$, and it has the three properties of
Lemma~\ref{v2:phi}, because $\Ad(n)$ is linear and preserves the invariant functions and the rank
of $\ad c$.

Let $h_1$, \dots, $h_l$ be the simple coroots of the reference chamber $C_0$, and put
\[
    \Ox=\kk[[x_1,\dots,x_l]],
    \qquad
    \Kx=\Frac\Ox .
\]
We denote by $x$ the linear form on $\s$ with values in $\Ox$ such that $x(h_i)=x_i$ and which
vanishes on the root vectors. For $\beta\in\Sigma$ we put $x_\beta=x(h_\beta)$, a linear form in
$x_1$, \dots, $x_l$ with integer coefficients. For $p$ large it is nonzero modulo $p$, and
$x_\beta$ and $x_\gamma$ are proportional only if $\gamma=\pm\beta$. Under the identification of
$\s^*$ with $\s$ the point $x$ becomes an element of $\car\otimes\Ox$, and
$[x,e_\beta]=\beta(x)e_\beta$, where $\beta(x)$ is the product of $x_\beta$ and a nonzero element
of $\Fp$. Every $w\in\W$ defines an automorphism of the $\kk$-algebra $\Ox$, namely the one which
maps the linear form $x$ to $wx=x\circ w^{-1}$.

\begin{lemma}[Formal alignment]\label{lem:align}
Let $A=\kk[S]$ be the coordinate ring of $S$ and $n\in S(A)$ the tautological point. There is
$h\in S(A[[x]])$, which we write $h(n,x)$, such that
\[
    h(n,0)=1
    \qquad\text{and}\qquad
    \phi_n(x)=\Ad\big(h(n,x)\big)x .
\]
In particular $h(x)=h(1,x)\in S(\Ox)$ satisfies $h(0)=1$ and $\phi(x)=\Ad(h(x))x$. Moreover, if
two elements $h'$ and $h''$ of $S(\Ox)$ satisfy $h'(0)=h''(0)=1$ and $\Ad(h')x=\Ad(h'')x$, then
$(h')^{-1}h''\in T_\car(\Ox)$.
\end{lemma}

\begin{proof}
We construct $h$ as a convergent product, removing one degree at a time the terms of
$\Ad(h)^{-1}\phi_n(x)-x$. Suppose that for some $d\geq2$ we have $h^{(d)}\in S(A[x])$ with
$h^{(d)}(n,0)=1$ and
\[
    \Ad(h^{(d)})^{-1}\phi_n(x)=x+z(x)+O(x^{d+1}),
\]
where $z(x)\in\s\otimes A[x]$ is homogeneous of degree $d$ in $x$ and $O(x^{d+1})$ denotes terms of
degree at least $d+1$. By Lemma~\ref{v2:phi}(1) we may start with $h^{(2)}=1$. Write
$z=z_\car+\sum_{\beta\in\Sigma}z_\beta e_\beta$ with $z_\car\in\car\otimes A[x]$ and
$z_\beta\in A[x]$. We claim that $z_\car=0$ and that $x_\beta$ divides $z_\beta$ in $A[x]$ for
every root $\beta$. One of the coefficients of the linear form $x_\beta$, say that of $x_i$, is a
unit of $\Fp$, so that $x_\beta$ divides $z_\beta$ if and only if $z_\beta$ vanishes after the
substitution which solves $x_\beta=0$ for $x_i$. Since $A$ is a reduced algebra of finite type over
the algebraically closed field $\kk$, an element of $A[x]$ vanishes as soon as its specialisations
at all points of $S(\kk)$ vanish. Hence both claims may be proved after specialising $n$ to a point
of $S(\kk)$, which we do, keeping the notation.

Let $f_1$, \dots, $f_l$ be the reductions of homogeneous generators of the invariant polynomial
functions on $\s_{\kb}$, of degrees $d_1$, \dots, $d_l$. By Lemma~\ref{v2:phi}(2) and the
invariance of $f_i$ under $\Ad(h^{(d)})$ we have $f_i\big(x+z(x)+O(x^{d+1})\big)=f_i(x)$. The
component of degree $d_i+d-1$ of the left-hand side is the value at $z(x)$ of the differential of
$f_i$ at $x$, because the terms of higher order in $z$ and the terms which involve $O(x^{d+1})$
have degree at least $d_i+d$. Hence this value is zero. Now $f_i$ is invariant under the torus
$T_\car$, so that $f_i(x+\lambda e_\beta)$ does not depend on the scalar $\lambda$, and the
differential of $f_i$ at a point of $\car$ vanishes on the root vectors. Thus the differentials at
$x$ of the restrictions $f_i|_{\car}$ vanish on $z_\car(x)$. In characteristic zero the Jacobian
determinant of the restrictions to $\car$ of the basic invariants is a nonzero multiple of the
product of the positive roots, and it remains nonzero in the reduction for $p$ large. Therefore
these $l$ differentials are linearly independent over $\kk(x)$, and $z_\car=0$.

For the divisibility we use the following remark on matrices, in which $\tau$ is an
indeterminate. \emph{Let $F$ be a field, $r\geq1$, and let
$M(\tau)=M_0+\tau^rM_1+O(\tau^{r+1})$ be a matrix with entries in $F[[\tau]]$ whose rank over
$F((\tau))$ is the rank of $M_0$. Then $M_1$ maps the kernel of $M_0$ into the image of $M_0$.}
Indeed, decompose the source as $E_1\oplus\ker M_0$ and the target as
$\operatorname{im}M_0\oplus E_2$, and let $\mathsf a$, $\mathsf b$, $\mathsf c$, $\mathsf d$ be the
corresponding blocks of $M(\tau)$, with $\mathsf a\colon E_1\to\operatorname{im}M_0$ and
$\mathsf d\colon\ker M_0\to E_2$. The block $\mathsf a$ is invertible over $F[[\tau]]$, since its
constant term is the isomorphism induced by $M_0$, the blocks $\mathsf b$ and $\mathsf c$ are
divisible by $\tau^r$, and $\mathsf d=\tau^rM_{1,22}+O(\tau^{r+1})$, where $M_{1,22}$ is the
component $\ker M_0\to E_2$ of $M_1$. The rank of $M(\tau)$ is the rank of $\mathsf a$ plus the
rank of $\mathsf d-\mathsf c\mathsf a^{-1}\mathsf b$. Hence the latter matrix vanishes, and since
$\mathsf c\mathsf a^{-1}\mathsf b$ is divisible by $\tau^{2r}$ we get $M_{1,22}=0$.

Fix a root $\beta$, let $F$ be the field of rational functions on the hyperplane $x_\beta=0$ of
$\car$ and $c\in\car\otimes F$ its generic point. Substituting $x=\tau c$ in the identity which
defines $z$ gives the element $\tau c+\tau^dz(c)+O(\tau^{d+1})$ of $\s\otimes F[[\tau]]$, which is
the image of $\phi_n(\tau c)$ under the adjoint action of a point of $S$ with values in $F[\tau]$.
By Lemma~\ref{v2:phi}(3), applied to $\phi_n$ over the field $F((\tau))$, the rank of its adjoint
action is the rank of $\ad(\tau c)$, that is, of $\ad c$. Dividing by $\tau$, we may apply the
remark to
\[
    M(\tau)=\ad c+\tau^{d-1}\ad z(c)+O(\tau^d).
\]
For $p$ large the roots other than $\pm\beta$ do not vanish at $c$. Hence the kernel of $\ad c$
contains $\car$, and its image is spanned by the $e_\gamma$ with $\gamma\neq\pm\beta$. The
component of $[z(c),h_\beta]$ along $e_\beta$ is $-2z_\beta(c)$, and it must vanish. Thus $z_\beta$
vanishes at the generic point of the hyperplane $x_\beta=0$, that is, $x_\beta$ divides $z_\beta$.

We return to coefficients in $A$. By the claim there are $q_\beta\in A[x]$, homogeneous of degree
$d-1$, with $-\beta(x)q_\beta=z_\beta$. Put $q=\sum_\beta q_\beta e_\beta$, so that $[q,x]=z$, and
let $k^{(d)}$ be the product, in a fixed order, of the elements $\exp(q_\beta e_\beta)$ of the root
subgroups. For $p$ large $\Ad\exp(q_\beta e_\beta)$ is the truncated exponential of
$q_\beta\ad e_\beta$, and therefore $\Ad(k^{(d)})^{-1}$ is congruent to $1-\ad q$ modulo terms of
degree at least $2d-2$ in $x$. Since $2d-1\geq d+1$, we obtain
\[
    \Ad(h^{(d)}k^{(d)})^{-1}\phi_n(x)=x+z(x)-[q,x]+O(x^{d+1})=x+O(x^{d+1}).
\]
Put $h^{(d+1)}=h^{(d)}k^{(d)}$. As $k^{(d)}$ is congruent to $1$ modulo $(x)^{d-1}$, the sequence
of the $h^{(d)}$ converges in $S(A[[x]])$, which is the set of homomorphisms from $\kk[S]$ to the
complete ring $A[[x]]$, and its limit $h$ has the required properties.

For the last assertion put $s=(h')^{-1}h''$, so that $s(0)=1$ and $\Ad(s)x=x$. Over $\Kx$ the
element $x$ is regular, in the sense that no $\beta(x)$ vanishes, and its centraliser in $\s$ is
$\car$. Hence $\Ad(s)$ preserves $\car$, and $s$ is a point with values in $\Ox$ of the normaliser
of $\car$ in $S$. For $p$ large this normaliser is the normaliser of $T_\car$, whose connected
components are the cosets of $T_\car$. Since the spectrum of $\Ox$ is connected and $s(0)=1$, the
point $s$ lies in $T_\car(\Ox)$.
\end{proof}

We modify the normalised data once more. Put $g_x=h(x)$ and replace
\[
    \alpha\ \text{ by }\ \alpha\Ad(g_x),
    \qquad
    a_b\ \text{ by }\ a_b\Ad(g_x),
    \qquad
    a'_b\ \text{ by }\ \Ad(g_x)^{-1}a'_b .
\]
These are the \defn{aligned data}. They are defined over $\Ox$, they specialise at $x=0$ to the
normalised data because $h(0)=1$, the new blocks are twisted by the new $\alpha$ and by its
inverse, and the composites $a_ba'_b$ are again unchanged. From now on, and until the end of this
section, $\alpha$, $a_b$ and $a'_b$ denote the aligned data. Their main property is that
\emph{$\alpha$ preserves the $p$-character $x$}. Indeed, if $N$ has $p$-character $c$, letting
each $a\in U$ act as $\Ad(g_x)a$ gives a module with $p$-character $\Ad(g_x)^{-1}c$. Hence letting
$a$ act as $\alpha(\Ad(g_x)a)$ on a module with $p$-character $x$ gives a module with
$p$-character $\Ad(g_x)^{-1}\phi(x)=x$. Consequently $\alpha$ preserves the ideal of
$P_\s\otimes\Ox$ generated by the elements $\xi_z-x(z)^p$, and it induces an automorphism of the
\defn{reduced enveloping algebra}
\[
    U_x(\s)=\big(U(\s_{\kk})\otimes\Ox\big)\big/\big(\xi_z-x(z)^p\ \colon\ z\in\s\big),
\]
which is a free $\Ox$-module of rank $p^{\dim\s}$ by the Poincar\'e--Birkhoff--Witt theorem for
the $p$-centre of Section~\ref{sec:modp}.

\subsection{Baby Verma modules}\label{ssec:babyverma}
Background on reduced enveloping algebras and baby Verma modules is in Jantzen's
survey~\cite{Jantzen}. We prove the facts we need, since we work over the ring $\Ox$ and over
several fields.

The elements of $\car_{\Fp}$ satisfy $h^{[p]}=h$, so that $\xi_h=h^p-h$. Let $t$ be the linear
form on $\car$ with values in $\Ox$ which is given on $\car_{\Fp}$ by
\[
    t(h)=-\sum_{i\geq1}x(h)^{p^i} .
\]
It is the unique linear form with values in the maximal ideal of $\Ox$ such that
$t(h)^p-t(h)=x(h)^p$ for $h\in\car_{\Fp}$. Its coordinates $t_i=t(h_i)$ are nonconstant power
series in the single variable $x_i$, so that they are algebraically independent over $\kk$.
Suppose that a nonzero vector of a torsion-free module with $p$-character $x$, over a domain
containing $\Ox$, is an eigenvector of $\car$ with weight $\lambda$. Then $\xi_h$ acts on it by
$\lambda(h)^p-\lambda(h)$ and by $x(h)^p$, so that $\lambda(h)-t(h)$ is a root of $T^p-T$ for
every $h\in\car_{\Fp}$. Hence, for every chamber $C$, we have $\lambda=y-\rho_C$ with
\[
    y=t+u,
    \qquad
    u\in X/pX .
\]
Throughout, $y$ denotes a parameter of this form, and $y+\chi$ stands for $t+u+\chi$ when
$\chi\in X$.

The \defn{baby Verma module} of the chamber $C$ and of the parameter $y$ is
\[
    Z_C(y)=U_x(\s)\otimes_{U_x(\bbb_C)}\Ox\langle y-\rho_C\rangle,
\]
where $U_x(\bbb_C)$ is the image of $U(\bbb_C)\otimes\Ox$ in $U_x(\s)$ and
$\Ox\langle y-\rho_C\rangle$ is the free $\Ox$-module of rank one on which $\n_C$ acts by zero and
$\car$ through $y-\rho_C$. We write $m$ for the generator $1\otimes1$ of $Z_C(y)$. Order
$\Sigma^+_C$ in some way. By the Poincar\'e--Birkhoff--Witt theorem $Z_C(y)$ is a free
$\Ox$-module with basis the monomials
\[
    f^{\underline a}m=\prod_{\beta\in\Sigma^+_C}f_\beta^{a_\beta}m,
    \qquad
    0\leq a_\beta<p ,
\]
so that it is free of rank one over the subalgebra $u(\n^-_C)$ of $U_x(\s)$ generated by $\n^-_C$,
in which $f_\beta^p=0$. It has the following universal property: a vector of a module with
$p$-character $x$ which is annihilated by $\n_C$ and has weight $y-\rho_C$ is the image of $m$
under a unique homomorphism from $Z_C(y)$. For a homomorphism $\Ox\to F$ we write
$Z_C(y)_F=Z_C(y)\otimes_{\Ox}F$. The reduction of an element $z$ of $Z(U_{\kb})$ which belongs to
the finite data acts on $Z_C(y)$ by the scalar $\ev_y(z)$, the value at $y$ of the reduction of
the polynomial $Y\mapsto\ev_Y(z)$. Indeed $z$ is congruent to an element of $U(\car)$ modulo the
left ideal generated by $\n_C$, this congruence holds over the ring of definition, and $z$ is
central. For a root $\beta$ we put
\[
    \varpi_\beta(y)=\prod_{i=1}^{p-1}\big(\langle y,\beta^\vee\rangle-i\big)\in\Ox .
\]
If $\langle u,\beta^\vee\rangle=0$ in $\Fp$, every factor has a nonzero constant term and
$\varpi_\beta(y)$ is a unit. Otherwise exactly one factor is equal to $t(h_\beta)$, which is the
product of $x_\beta^p$ and a unit, and the other factors are units. Moreover
$\varpi_{-\beta}(y)=\varpi_\beta(y)$.

\begin{lemma}\label{lem:babyverma}
Let $p$ be large, let $C$ be a chamber and $y=t+u$.
\begin{enumerate}
\item Let $\beta$ be a simple root of $C$ and $C'=s_\beta C$ the adjacent chamber. There are
homomorphisms $Z_{C'}(y)\to Z_C(y)$ and $Z_C(y)\to Z_{C'}(y)$ which send the generators to
$f_\beta^{p-1}m$ and to $e_\beta^{p-1}m$ respectively. Their composites are the multiplication by
$-\varpi_\beta(y)$.
\item Let $\Ox\to F$ be a homomorphism to a field such that the image of $\varpi_\beta(y)$ is
nonzero for every root $\beta$. Then $Z_C(y)_F$ is absolutely simple, and it is isomorphic to
$Z_{C'}(y)_F$ for every chamber $C'$.
\item Let $\Ox\to F$ be an injective homomorphism of $\kk$-algebras to a field, for instance the
inclusion into $\Kx$. Then the modules $Z_C(t+u)_F$, for $u\in X/pX$, are absolutely simple and
pairwise non-isomorphic, they are separated by the reductions of the elements of $Z(U)$, and every
simple module over $U_x(\s)\otimes_{\Ox}F$ is isomorphic to one of them. If $\alpha_F$ is an
automorphism of the $F$-algebra $U_x(\s)\otimes_{\Ox}F$ which fixes the reductions of the elements
of $Z(U)$, there is an invertible $F$-linear endomorphism $P$ of $Z_C(y)_F$, unique up to a
nonzero scalar, with
\[
    P\rho(a)=\rho(\alpha_F(a))P
\]
for all $a$, where $\rho$ denotes the action.
\item Let $W$ be the reduction of a finite-dimensional $\s_{\kb}$-module, and let $v_1$, \dots,
$v_r$ be a basis of weight vectors of $W$, of weights $\chi_1$, \dots, $\chi_r$, such that $\n_C$
maps each $v_i$ into the span of $v_1$, \dots, $v_{i-1}$. Let $N_i$ be the submodule of
$W\otimes Z_C(y)$ generated by the vectors $v_{i'}\otimes m$ with $i'\leq i$. Then $N_i$ is a
direct summand of the $\Ox$-module $W\otimes Z_C(y)$, and there is an isomorphism
$Z_C(y+\chi_i)\to N_i/N_{i-1}$ which sends $m$ to the class of $v_i\otimes m$. In particular, if
$v_\chi\in W$ is a nonzero vector of weight $\chi$ annihilated by $\n_C$, the homomorphism
\[
    j\colon Z_C(y+\chi)\to W\otimes Z_C(y),
    \qquad
    m\mapsto v_\chi\otimes m ,
\]
has a retraction as a map of $\Ox$-modules. Over a field $F$ as in~\emph{(3)}, the module
$W\otimes Z_C(y)_F$ is the direct sum of its generalised eigenspaces for the reductions of the
elements of $Z(U)$. For every weight $\chi$ of $W$ one of these summands has all its composition
factors isomorphic to $Z_C(y+\chi)_F$, their number is the multiplicity of $\chi$, and no other
summand has such a composition factor. In particular $W\otimes Z_C(y)_F$ contains a submodule
isomorphic to $Z_C(y+\chi)_F$. If $\chi$ is an extremal weight of a simple module $W$, the summand
attached to $\chi$ is isomorphic to $Z_C(y+\chi)_F$, and the homomorphisms from $Z_C(y+\chi)_F$ to
$W\otimes Z_C(y)_F$ form a line.
\end{enumerate}
\end{lemma}

A basis as in~(4) exists, and a given nonzero weight vector annihilated by $\n_C$ may be taken as
$v_1$: complete it to a basis of weight vectors, and order the other vectors so that $v_{i'}$
precedes $v_i$ whenever $\chi_{i'}-\chi_i$ is a nonzero sum of roots of $\Sigma^+_C$.

\begin{proof}
For~(1), we have $\rho_{C'}=\rho_C-\beta$, and $p\beta$ acts as zero, so that
$f_\beta^{p-1}m$ has weight $y-\rho_C-(p-1)\beta=y-\rho_{C'}$. It is annihilated by $f_\beta$,
because $f_\beta^p=0$ in $U_x(\s)$. Let $\gamma\in\Sigma^+_C$ with $\gamma\neq\beta$. Then
$e_\gamma f_\beta^{p-1}$ is a combination of the elements
$f_\beta^{p-1-i}(\ad f_\beta)^i(e_\gamma)$, and $(\ad f_\beta)^i(e_\gamma)$ lies in the root space
of $\gamma-i\beta$, which is zero or contained in $\n_C$ because $\beta$ is simple. Hence
$e_\gamma f_\beta^{p-1}m=0$. Since $\Sigma^+_{C'}$ consists of $-\beta$ and of the roots
$\gamma\in\Sigma^+_C$ other than $\beta$, the universal property gives the first homomorphism, and
the second one is obtained by exchanging $C$ and $C'$. The composite $Z_C(y)\to Z_C(y)$ maps $m$
to $e_\beta^{p-1}f_\beta^{p-1}m$. With $\lambda=\langle y,\beta^\vee\rangle-1$, the weight of $m$
on $h_\beta$, the relation $e_\beta f_\beta^im=i(\lambda-i+1)f_\beta^{i-1}m$ gives
\[
    e_\beta^{p-1}f_\beta^{p-1}m=(p-1)!\prod_{i=1}^{p-1}\big(\langle y,\beta^\vee\rangle-i\big)\,m
    =-\varpi_\beta(y)\,m .
\]
The other composite is the multiplication by $-\varpi_{-\beta}(y)=-\varpi_\beta(y)$.

For~(2), give $f_\beta$ the degree equal to the height of $\beta$ with respect to $C$. This grades
the algebra $u(\n^-_C)\otimes F$ by nonnegative degrees, so that its ideal generated by $\n^-_C$ is
nilpotent, and every nonzero submodule of $Z_C(y)_F$ contains a nonzero vector annihilated by
$\n^-_C$. We claim that the vectors of $Z_C(y)_F$ annihilated by $\n^-_C$ form a subspace of
dimension at most one. Since $Z_C(y)_F$ is free of rank one over $u(\n^-_C)\otimes F$, we have to
consider the elements of this algebra which are annihilated by the left multiplication by every
$f_\beta$. Filter the algebra by the number of letters. The associated graded algebra is the
truncated polynomial algebra $F[f_\beta]/(f_\beta^p)$, in which the elements annihilated by all the
variables are the multiples of the monomial $\prod_\beta f_\beta^{p-1}$, of the largest degree. If
a nonzero element is annihilated by every $f_\beta$, so is its leading term, which is therefore a
nonzero multiple of this monomial. Hence a suitable combination of two such elements has a smaller
degree, and it vanishes, being annihilated by every $f_\beta$. This proves the claim. By~(1) and
the hypothesis, the homomorphisms between the modules of adjacent chambers are isomorphisms over
$F$, and composing them along a sequence of adjacent chambers gives an isomorphism $Z_{C'}(y)_F\iso
Z_C(y)_F$ for every chamber $C'$. For the chamber $C'$ opposite to $C$ we have $\n_{C'}=\n^-_C$, so
that the image of the generator of $Z_{C'}(y)_F$ spans the subspace of the claim, and it generates
$Z_C(y)_F$. Thus every nonzero submodule is the whole module. The module $Z_C(y)_F$ is absolutely
simple because the hypothesis is stable under field extensions.

For~(3), no $x_\beta$ vanishes in $F$, so that~(2) applies to every $u$. Let $u$, $u'\in X/pX$ be
such that the reductions of the elements of $Z(U)$ act by the same scalars on $Z_C(t+u)_F$ and
on $Z_C(t+u')_F$. Then every $\W$-invariant polynomial function on $\car^*$ takes the same value
at $t+u$ and at $t+u'$, and since the invariants of a finite group separate its orbits,
$t+u'=w(t+u)$ for some $w\in\W$. Thus the values of $wt-t$ on $\car_{\Fp}$ lie in $\Fp$. They are
linear combinations with coefficients in $\Fp$ of the $t_i$, which are algebraically independent
over $\kk$ in $F$. Hence $w$ fixes $\car_{\Fp}$ pointwise, so that $w=1$, because $\W$ acts
faithfully on $\car_{\Fp}$ for $p$ large, and $u=u'$. Thus the modules are separated by the
reductions of the elements of $Z(U)$, and they are pairwise non-isomorphic. Let now $N$ be a
simple module over $U_x(\s)\otimes_{\Ox}F$. It has finite dimension, and $\n_C$ acts on it through
a nilpotent ideal, as we have seen for the opposite chamber, so that the subspace of the vectors
annihilated by $\n_C$ is nonzero. It is stable under $\car$, and each $h\in\car_{\Fp}$ is
annihilated on $N$ by the polynomial $\prod_{c\in\Fp}(T-t(h)-c)$, which has distinct roots in $F$.
Hence this subspace contains an eigenvector of $\car$. Its weight is $t+u-\rho_C$ for some $u$,
and the universal property gives a nonzero homomorphism from the simple module $Z_C(t+u)_F$ to
$N$, which is an isomorphism. Finally, let $\alpha_F$ be as in the statement. Letting $a$ act as
$\alpha_F(a)$ on $Z_C(y)_F$ gives a simple module on which the reductions of the elements of
$Z(U)$ act by the same scalars. By what we have proved it is isomorphic to $Z_C(y)_F$. An
isomorphism is a map $P$ as required, and it is unique up to a scalar by absolute simplicity.

For~(4), for $p$ large the reduction of $W$ has $p$-character zero: the root vectors act
nilpotently of order less than $p$, and the elements of $\car_{\Fp}$ act diagonally with
eigenvalues in $\Fp$. Since $\xi_z$ acts on a tensor product by $\xi_z\otimes1+1\otimes\xi_z$, the
module $W\otimes Z_C(y)$ has $p$-character $x$. The span of the vectors $v_{i'}\otimes m$ with
$i'\leq i$ is stable under $\bbb_C$, so that $N_i$ is spanned over $\Ox$ by the vectors
$f^{\underline a}(v_{i'}\otimes m)$ with $i'\leq i$. Now $f^{\underline a}(v_i\otimes m)$ is the
sum of $v_i\otimes f^{\underline a}m$ and of a combination of vectors
$v_{i'}\otimes f^{\underline a'}m$ in which the monomial $f^{\underline a'}$ has fewer letters than
$f^{\underline a}$. Hence the vectors $f^{\underline a}(v_i\otimes m)$, for all $i$ and
$\underline a$, are related to the basis $v_i\otimes f^{\underline a}m$ of $W\otimes Z_C(y)$ by a
triangular matrix with diagonal entries one, and they form a basis as well. It follows that $N_i$
is a direct summand of the $\Ox$-module $W\otimes Z_C(y)$, and that $N_i/N_{i-1}$ is free on the
classes of the vectors $f^{\underline a}(v_i\otimes m)$. The class of $v_i\otimes m$ is annihilated
by $\n_C$ and has weight $y+\chi_i-\rho_C$, and the resulting homomorphism
$Z_C(y+\chi_i)\to N_i/N_{i-1}$ maps a basis to a basis. For the retraction we take $v_1=v_\chi$,
so that $j$ is an isomorphism onto the direct summand $N_1$.

Over a field $F$ as in~(3), the quotients $N_i/N_{i-1}$ are simple modules, and two of them are
isomorphic if and only if the reductions of the elements of $Z(U)$ act on them by the same
scalars, that is, if and only if the corresponding weights of $W$ are congruent modulo $pX$. For
$p$ large distinct weights of $W$ are not congruent. Hence $W\otimes Z_C(y)_F$ is the direct sum
of its generalised eigenspaces for the commuting operators given by the reductions of the elements
of $Z(U)$, and the eigenspace attached to a weight $\chi$ has a filtration whose quotients are as
many copies of $Z_C(y+\chi)_F$ as the multiplicity of $\chi$. For an extremal weight of a simple
module the multiplicity is one, and a homomorphism from $Z_C(y+\chi)_F$ to $W\otimes Z_C(y)_F$
takes its values in the summand attached to $\chi$, so that it is given by an endomorphism of the
absolutely simple module $Z_C(y+\chi)_F$.
\end{proof}

By the alignment, $\alpha$ induces an automorphism of $U_x(\s)$. It fixes the reductions of the
elements of $Z(U)$, because the original $\alpha$ fixes them and they are invariant under $S$. By
Lemma~\ref{lem:babyverma}(3) there are, for every $u\in X/pX$, invertible endomorphisms $P_y$ of
$Z_{C_0}(y)_{\Kx}$, unique up to scalars, such that
\begin{equation}\label{eq:Py}
    P_y\,\rho(a)=\rho(\alpha(a))\,P_y
    \qquad(a\in U).
\end{equation}
We fix such a family in the reference chamber $C_0$. For another chamber $C$ we choose an
isomorphism $\varphi\colon Z_{C_0}(y)_{\Kx}\to Z_C(y)_{\Kx}$, which exists and is unique up to a
scalar by Lemma~\ref{lem:babyverma}(2), and we transport $P_y$ to $\varphi P_y\varphi^{-1}$, which
does not depend on $\varphi$ and satisfies~\eqref{eq:Py} on $Z_C(y)_{\Kx}$. We denote it again by
$P_y$. Since $y+\chi$ only depends on the class of $\chi$ modulo $pX$, we have $P_{y+p\chi}=P_y$
for $\chi\in X$. A family $(P_y)$ is determined up to the replacement of each $P_y$ by
$\lambda_yP_y$, where $\lambda$ is a function on $X/pX$ with values in $\Kx^\times$.

\subsection{The coefficient of a step}\label{ssec:step}
We state the definitions of this subsection in the generality needed in
Section~\ref{sec:paths}. Let $W$ be a simple $\s_{\kb}$-module whose weights lie in $X$. A
\defn{twisted block} on $W$ is a linear map $a\colon W\to W\otimes U_{\kb}$ whose extension
$v\otimes u\mapsto a(v)\alpha(u)$ is twisted by $\alpha$, and a \defn{reverse partner} of $a$ is a
map $a'\colon W\to W\otimes U_{\kb}$ whose extension is twisted by $\alpha^{-1}$. In a reduction
we normalise and align them as we did for the diagonal blocks, replacing $a$ by
$a\Ad(g)^{-1}\Ad(g_x)$ and $a'$ by $\Ad(g_x)^{-1}\Ad(g)\,a'$. For $b\in\Bl_0$ and
$\vartheta\in\dd^*$ the maps $a_b^\vartheta$ and $a_b'^{\,\vartheta}$ are a twisted block on $W_b$
and a reverse partner.

Let $a$ be an aligned twisted block on $W$ and $N$ a module with $p$-character $x$ over an
$\Ox$-algebra. The twisting identity for $a$ gives
$a(zv)=\alpha(z)\cdot a(v)-a(v)\cdot\alpha(z)$ for $z\in\s$ and $v\in W$, and evaluating on $N$ we
obtain
\begin{equation}\label{eq:evtwist}
    a[N]\,\big(\rho_W(z)\otimes1+1\otimes\rho_N(\alpha(z))\big)
    =\rho_{W\otimes N}(\alpha(z))\,a[N]
    \qquad(z\in\s),
\end{equation}
where $\rho_{W\otimes N}$ is the diagonal action. Let now $\chi$ be an extremal weight of $W$, let
$C$ be a chamber and $y=t+u$. By Lemma~\ref{lem:babyverma}(4) there is a nonzero homomorphism
\[
    j\colon Z_C(y+\chi)_{\Kx}\to W\otimes Z_C(y)_{\Kx},
\]
unique up to a scalar. By~\eqref{eq:evtwist} and by~\eqref{eq:Py} for $P_y$ and for $P_{y+\chi}$,
the map $a[Z_C(y)]\,(1\otimes P_y)\,j\,P_{y+\chi}^{-1}$ commutes with the action of $\alpha(z)$ for
every $z\in\s$. These elements generate the algebra $U_x(\s)\otimes_{\Ox}\Kx$, so that this map is
a homomorphism of modules, hence a multiple of $j$. Thus there is a unique $c(y)\in\Kx$ with
\begin{equation}\label{eq:edge}
    a[Z_C(y)]\,(1\otimes P_y)\,j=c(y)\,j\,P_{y+\chi} .
\end{equation}
We call $c(y)$ the \defn{coefficient} of the step given by $a$ and $\chi$ at $y$. For a diagonal
block $a_b^\vartheta$ and the step $e=(b,\chi)$ we write $c_e(y)$. The coefficient does not depend
on the choice of $j$. It does not depend on the chamber either. Indeed, let
$\varphi_y\colon Z_{C_0}(y)_{\Kx}\to Z_C(y)_{\Kx}$ be isomorphisms. If $j_0$ is a homomorphism as
above for the chamber $C_0$, then $j=(1\otimes\varphi_y)j_0\varphi_{y+\chi}^{-1}$ is one for $C$,
the intertwiners for $C$ are $\varphi_yP_y\varphi_y^{-1}$, and evaluation commutes with
homomorphisms of modules, so that~\eqref{eq:edge} for $C_0$ implies~\eqref{eq:edge} for $C$ with
the same scalar. In particular \emph{the coefficient may be computed in a chamber which makes
$\chi$ highest, with $j(m)=v_\chi\otimes m$}. Finally, if the family $(P_y)$ is replaced by
$(\lambda_yP_y)$, then $c(y)$ is multiplied by $\lambda_y\lambda_{y+\chi}^{-1}$.

For the diagonal blocks the coefficient depends neither on $\vartheta$ nor on the choice of the
diagonal block of type $b$. To see this, take a chamber $C$ which makes $\chi$ highest and let
$\epsilon$ be the linear form on $W_b\otimes Z_C(y)$ which takes the coefficient of
$v_\chi\otimes m$ in the basis of the vectors $v_i\otimes f^{\underline a}m$. It vanishes on
$v_\chi\otimes\n^-_CZ_C(y)$. Hence $\epsilon\,a[Z_C(y)]$ only depends on the classes modulo
$\n^-_CU(\lL)$ of the coefficients of $v_\chi$ in the elements $a(v)$, that is, on the highest row
of $a$ in the chamber $C$. The aligned block takes at $v$ the value of the original block at
$g^{-1}g_xv$, so that its highest row is obtained from that of the original block by composing
with the action of $g^{-1}g_x$ on $W_b$. By Lemma~\ref{lem:row} it is the same for all diagonal
blocks of type $b$ and it does not involve $\dd$. Applying $\epsilon$ to~\eqref{eq:edge}, with
$j(m)=v_\chi\otimes m$, we see that $c(y)\,\epsilon jP_{y+\chi}$ is determined by the highest row.
Since $\epsilon j$ is the nonzero linear form which takes the coefficient of $m$, and $P_{y+\chi}$
is invertible, the linear form $\epsilon jP_{y+\chi}$ is nonzero, and $c(y)$ is determined by the
highest row.

Let now $a'$ be a reverse partner of $a$. Since $P_y^{-1}$ satisfies~\eqref{eq:Py} for
$\alpha^{-1}$, the same argument defines the \defn{reverse coefficient} $c'(y)\in\Kx$ by
\begin{equation}\label{eq:edgerev}
    a'[Z_C(y)]\,(1\otimes P_y^{-1})\,j=c'(y)\,j\,P_{y+\chi}^{-1} ,
\end{equation}
and it does not depend on $j$ and on the chamber. For the diagonal blocks we write
$c'_e(y,\vartheta)$, since we do not know yet that it is independent of $\vartheta$. The composite
$aa'$ of the two extensions is a homomorphism of bimodules in the ordinary sense, without any
twist, and it is not affected by the normalisation and by the alignment. In characteristic zero it
gives rise to a polynomial as follows. For $Y\in\car^*$ and a chamber $C$ let $M_C(Y)$ be the
Verma module generated by a vector $m$ of highest weight $Y-\rho_C$ with respect to $C$. If $C$
makes $\chi$ highest, the weight space of weight $Y+\chi-\rho_C$ of $W\otimes M_C(Y)$ is spanned by
$v_\chi\otimes m$, and the endomorphism $(aa')[M_C(Y)]$ of the module $W\otimes M_C(Y)$ multiplies
this vector by a scalar $D(Y)$. If $d\in U_{\kb}$ denotes the coefficient of $v_\chi$ in
$(aa')(v_\chi)$, then $D(Y)$ is the scalar by which $d$ acts on $m$. It is a polynomial function of
$Y$, with coefficients in the field of definition of the blocks. We call it the \defn{pairing
polynomial}, and for the step $e=(b,\chi)$ we write $D_e(Y)$, or $D_e(Y,\vartheta)$ for the
diagonal blocks evaluated at $\vartheta$, in which case it is a polynomial on $\car^*\times\dd^*$.
In the rest of this section the letter $D$ with an argument or an index denotes pairing
polynomials, and the torus of Subsection~\ref{ssec:standing} is called the torus $D$.

In a reduction with $p$ large the pairing polynomial computes the product of the two coefficients:
\begin{equation}\label{eq:paired}
    c(y)\,c'(y)=D(y) ,
\end{equation}
where the right-hand side is the reduction of $D$ evaluated at $y$. To prove it, write
$a(v)=\sum_iv_i\otimes a_i(v)$ and $a'(v)=\sum_iv_i\otimes a'_i(v)$. Then
$(aa')(v)=\sum_{i,k}v_k\otimes a_k(v_i)\alpha(a'_i(v))$, and by~\eqref{eq:Py}
\[
    (aa')[Z_C(y)]=a[Z_C(y)]\,(1\otimes P_y)\,a'[Z_C(y)]\,(1\otimes P_y^{-1}).
\]
Composing with $j$ and using~\eqref{eq:edgerev} and then~\eqref{eq:edge}, we find that
$(aa')[Z_C(y)]\,j=c(y)c'(y)\,j$. In a chamber which makes $\chi$ highest, we apply this to $m$ and
take the coefficient of $v_\chi\otimes m$. It is the scalar by which $d$ acts on the generator of
$Z_C(y)$, and this scalar is $D(y)$, because the congruence of the element $d$, which has weight
zero, to an element of $U(\car)$ modulo the left ideal generated by $\n_C$ holds over the ring of
definition.

The pairing polynomial has two further properties. First, \emph{it does not depend on the chamber
$C$ which makes $\chi$ highest}. Suppose that two such chambers give different polynomials $D$ and
$D_1$, and add a nonzero coefficient of $D-D_1$ to the prescribed nonzero elements of the finite
data. Consider a reduction of the enlarged data with $p$ large. Since the left-hand side
of~\eqref{eq:paired} does not depend on the chamber, the reductions of $D$ and $D_1$ take the same
value at $y=t+u$, and in the case of the diagonal blocks this holds for every linear form
$\vartheta$ on $\dd_{\kk}$. The $t_i$ are algebraically independent over $\kk$, and $\kk$ is
infinite. Hence the two reductions are equal as polynomials, which contradicts the choice of the
prescribed elements. Second, \emph{for every $w\in\W$ and every step $e$ we have}
\begin{equation}\label{eq:Dweyl}
    D_{we}(wY)=D_e(Y),
    \qquad
    we=(b,w\chi).
\end{equation}
Indeed, let $n_w\in S(\kb)$ be an element of the normaliser of $T_\car$ which represents $w$.
Transport of structure by $n_w$ maps $v_\chi$ to a multiple of $v_{w\chi}$, the chamber $C$ to
$wC$ and the Verma module $M_C(Y)$ to $M_{wC}(wY)$, whereas it fixes $aa'$, because an ordinary
homomorphism of bimodules is invariant under the simultaneous action of $S$ on $W$ and on $U$.

\subsection{The product along \texorpdfstring{$p$}{p} equal steps}\label{ssec:cycle}
After $p$ steps of weight $\chi$ the parameter $y$ returns to itself. The next lemma computes the
product of the coefficients along such a cycle for the diagonal blocks. It uses that, for $p$
large, the $p$th powers of the values of the diagonal blocks are central. Indeed, let $a_b$ denote
for a moment the original diagonal block. For the vector $v=\sum_is_iv_i$ with indeterminate
coordinates and for each element $q$ of a basis of $\lL\ltimes V'$, the local nilpotence of
Subsection~\ref{ssec:modsetting} gives an integer $n_0$ with $(\ad a_b(v))^{n_0}q=0$. These
finitely many polynomial identities belong to the finite data. In characteristic $p\geq n_0$ we
have $\ad(a_b(v)^p)=(\ad a_b(v))^p$, so that \emph{$a_b(v)^p$ is central in
$U(\lL\ltimes V')\otimes R$ for every commutative $\kk$-algebra $R$ and every
$v\in W_b\otimes R$}. This applies to the aligned block, whose value at $v$ is the value of the
original block at $g^{-1}g_xv$. In the same way the $p$th powers of the values of the original
reverse block are central in $U(\lL\ltimes V)\otimes R$, and so are those of the aligned reverse
block, which are their images under the automorphism $\Ad(g_x^{-1}g)$.

\begin{lemma}\label{lem:cycle}
Let $p$ be large, let $b\in\Bl_0$ and let $e=(b,\chi)$ be a step. For $y=t+u$ and
$\vartheta\in\dd^*(\Fp)$ put
\[
    K_e=\prod_{i=0}^{p-1}c_e(y+i\chi),
    \qquad
    K'_e(\vartheta)=\prod_{i=0}^{p-1}c'_e(y+i\chi,\vartheta+i\delta_b).
\]
\begin{enumerate}
\item The element $K_e$ does not depend on the choice of the family $(P_y)$, and it is a unit of
$\Ox$.
\item The element $K_e$ does not depend on $u$.
\item The constant term of $K_e$ is $K_e(0)=r_{b,p}^{\,p}$.
\item The element $K'_e(\vartheta)$ is a unit of $\Ox$ for every $u\in X/pX$ and every
$\vartheta\in\dd^*(\Fp)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We let $a_b(v_\chi)$ act on a module induced from $Z_C(y)$ to $\lL\ltimes V'$, on which its
successive powers follow the steps of weight $\chi$. Fix a chamber $C$ which makes $\chi$ highest,
write $v=v_\chi$, and complete $v$ to a basis $(v_i)$ of weight vectors of $W_b$, with
corresponding vectors $v'=v'_\chi$ and $v'_i$ of $V'_b$. For $\tilde v\in W_b$ let
$a_b(\tilde v)=\sum_kv'_k\,a_k(\tilde v)$, with $a_k(\tilde v)\in U(\lL)\otimes\Ox$, be the value
of the aligned block, regarded as an element of $U(\lL\ltimes V')\otimes\Ox$. Let $\vartheta$ be a
linear form on $\dd_{\kk}$ and $Z_C(y)^\vartheta$ the module $Z_C(y)$ on which $\dd$ acts through
$\vartheta$, and consider the induced module
\[
    \mathcal M=U(\lL\ltimes V')\otimes_{U(\lL)}Z_C(y)^\vartheta=\Sym(V')\otimes Z_C(y).
\]
The elements of $V'$ act on it by multiplication on the first factor, and those of $\lL$ by the
diagonal action. As an $\s$-module $\Sym(V')$ has $p$-character zero, because the $p$th power of a
derivation is a derivation, so that $\mathcal M$ has $p$-character $x$. On
$\Sym^i(V'_b)\otimes Z_C(y)$ the algebra $\dd$ acts through $\vartheta+i\delta_b$. The
multiplication $V'\otimes\mathcal M\to\mathcal M$ is a homomorphism of $\lL$-modules for the
diagonal action on the source.

For $i\geq0$ the vector $(v')^i\otimes m$ is annihilated by $\n_C$ and has weight
$y+i\chi-\rho_C$. Let
\[
    j_i\colon Z_C(y+i\chi)\to\mathcal M,
    \qquad
    j_i(m)=(v')^i\otimes m ,
\]
be the corresponding homomorphism of $\s$-modules, and let
$\theta_i\colon W_b\otimes Z_C(y+i\chi)\to\mathcal M$ be the homomorphism which sends
$\tilde v\otimes\tilde m$ to $\tilde v'\cdot j_i(\tilde m)$. Then $\theta_ij=j_{i+1}$, where
$j\colon Z_C(y+(i+1)\chi)\to W_b\otimes Z_C(y+i\chi)$ is the homomorphism with $j(m)=v\otimes m$,
because both sides are homomorphisms which send $m$ to $(v')^{i+1}\otimes m$. We claim that for
$\tilde v\in W_b$ and $\tilde m\in Z_C(y+i\chi)$
\begin{equation}\label{eq:blockact}
    a_b(\tilde v)\cdot j_i(\tilde m)
    =\theta_i\Big(a_b^{\vartheta+i\delta_b}[Z_C(y+i\chi)](\tilde v\otimes\tilde m)\Big).
\end{equation}
Indeed $j_i$ is a homomorphism of $\s$-modules with values in $\Sym^i(V'_b)\otimes Z_C(y)$, on
which $\dd$ acts through $\vartheta+i\delta_b$. Hence the coefficient
$a_k(\tilde v)\in U(\lL)\otimes\Ox$ maps $j_i(\tilde m)$ to $j_i$ of the image of $\tilde m$ under
the evaluation of $a_k(\tilde v)$ at $\vartheta+i\delta_b$, and multiplying by $v'_k$ and summing
over $k$ gives~\eqref{eq:blockact}. Take $\tilde v=v$ and $\tilde m=P_{y+i\chi}m$, so that
$\tilde v\otimes\tilde m=(1\otimes P_{y+i\chi})j(m)$. Since the coefficient $c_e$ does not depend
on the evaluation of the $\dd$-variables,~\eqref{eq:edge} and~\eqref{eq:blockact} give
\[
    a_b(v)\cdot j_i(P_{y+i\chi}m)=c_e(y+i\chi)\,\theta_ij(P_{y+(i+1)\chi}m)
    =c_e(y+i\chi)\,j_{i+1}(P_{y+(i+1)\chi}m)
\]
in $\mathcal M\otimes\Kx$. By induction $a_b(v)^p\cdot j_0(P_ym)=K_e\,j_p(P_ym)$. Now $(v')^p$ is
annihilated by $\s$, so that $\tilde m\mapsto(v')^p\otimes\tilde m$ is a homomorphism of
$\s$-modules which agrees with $j_p$ on $m$. Hence $j_p(\tilde m)=(v')^p\cdot j_0(\tilde m)$, and
$a_b(v)^p$ and $K_e(v')^p$ agree on the vector $1\otimes P_ym$. Both elements are central in
$U(\lL\ltimes V')\otimes\Kx$, the first by the remark before the lemma and the second because $V'$
is abelian and $(v')^p$ commutes with $\lL$. The vector $1\otimes P_ym$ generates
$\mathcal M\otimes\Kx$, because $P_ym$ generates the simple module $Z_C(y)_{\Kx}$. Therefore
\begin{equation}\label{eq:power}
    a_b(v_\chi)^p=K_e\,(v'_\chi)^p
    \qquad\text{as operators on }\Sym(V')\otimes Z_C(y)^\vartheta .
\end{equation}

Assertion~(1) follows. If each $P_y$ is replaced by $\lambda_yP_y$, the coefficient
$c_e(y+i\chi)$ is multiplied by $\lambda_{y+i\chi}\lambda_{y+(i+1)\chi}^{-1}$, and these factors
cancel in the product because $y+p\chi=y$. Applying~\eqref{eq:power} to $1\otimes m$, the left
hand side lies in $\mathcal M$, and $(v')^p\otimes m$ is an element of an $\Ox$-basis of
$\mathcal M$, so that $K_e\in\Ox$. That $K_e$ is a unit will follow from~(3).

For~(2), write $K_e(u)$ to indicate the dependence on $u$, and let $\nu$ be a weight of $V'$.
Choose a weight space $V'_1$ of $\dd$ in $V'$, of weight $\delta_1$, in which $\nu$ occurs as a
weight of $\car$. By Lemma~\ref{lem:babyverma}(4) the module $V'_1\otimes Z_C(y)_{\Kx}$ contains a
submodule isomorphic to $Z_C(y+\nu)_{\Kx}$. This gives an injective homomorphism of $\lL$-modules
from $Z_C(y+\nu)^{\vartheta+\delta_1}_{\Kx}$ to $\mathcal M\otimes\Kx$, which extends to a
homomorphism of modules over $U(\lL\ltimes V')$ from
$\Sym(V')\otimes Z_C(y+\nu)^{\vartheta+\delta_1}$ to $\mathcal M\otimes\Kx$.
Applying~\eqref{eq:power} for the parameter $y+\nu$ in the source and for $y$ in the target, we
find that $K_e(u+\nu)(v')^p$ and $K_e(u)(v')^p$ agree on a nonzero vector of
$\mathcal M\otimes\Kx$. The multiplication by $(v')^p$ is injective on this free module over
$\Sym(V')$, hence $K_e(u+\nu)=K_e(u)$. The weights of $V'$ generate the lattice $X$, and therefore
$K_e$ does not depend on $u\in X/pX$.

For~(3), we specialise~\eqref{eq:power} at $x=0$. The aligned block specialises to the normalised
block, which we denote by $\bar a_b$, and $Z_C(y)$ to the baby Verma module $\bar Z_C(u)$ of
$p$-character zero and highest weight $u-\rho_C$ over $\kk$. By~(2) we obtain
\[
    \bar a_b(v)^p=K_e(0)\,(v')^p
    \qquad\text{on }\Sym(V'_{\kk})\otimes\bar Z_C(u)^\vartheta
\]
for all $u\in X/pX$ and all linear forms $\vartheta$ on $\dd_{\kk}$. Let $\ell$ be the linear form
on $V'_{\kk}$ which is $1$ on $v'$ and vanishes on the other vectors $v'_i$ and on the complement
$V''_b$, and let $N$ be a simple module of the fibre of $U(\lL\ltimes V')$ at the point
$\zeta_\ell$ of Subsection~\ref{ssec:modsetting}. The elements of $V''_b$ commute, their $p$th
powers vanish in this fibre, and $V''_b$ is an ideal of $\lL\ltimes V'$. Hence they generate a
nilpotent ideal of the fibre, which acts by zero on $N$. As an $\s$-module $N$ has $p$-character
zero, and $\dd$ acts on it diagonally with weights in $\dd^*(\Fp)$, because $\dd$ is the Lie
algebra of a torus and has a basis of elements $\delta$ with $\delta^{[p]}=\delta$. As in the
proof of Lemma~\ref{lem:babyverma}(3) there is a nonzero vector of $N$ which is annihilated by
$\n_C$ and is an eigenvector of $\car$ and of $\dd$, with weights $u-\rho_C$ and $\vartheta$ for
some $u\in X/pX$ and $\vartheta\in\dd^*(\Fp)$. It defines a homomorphism of $\lL$-modules
$\bar Z_C(u)^\vartheta\to N$, hence a homomorphism of modules over $U(\lL\ltimes V')$ from
$\Sym(V'_{\kk})\otimes\bar Z_C(u)^\vartheta$ onto $N$. Since $(v')^p$ acts on $N$ by
$\ell(v')^p=1$, the displayed identity shows that \emph{$\bar a_b(v)^p$ acts on every simple
module of the fibre at $\zeta_\ell$ by the scalar $K_e(0)$}. On the other hand the image of
$\iota_b(g^{-1}v)\otimes1$ under the first-layer map is the sum of $\bar a_b(v)$ and of an element
of $V''_bU(\lL)$, which acts by zero on $N$. By~\eqref{eq:fibrenorm} there is a simple module of
the fibre on which $\bar a_b(v)^p$ acts by $r_{b,p}^{\,p}\ell(v')^p=r_{b,p}^{\,p}$. Hence
$K_e(0)=r_{b,p}^{\,p}$. This scalar is nonzero, and $K_e$ is a unit of $\Ox$.

For~(4) we apply the same argument to the inverse map. The induced module is now
$\Sym(V)\otimes Z_C(y)^\vartheta$ over $U(\lL\ltimes V)$, the vector $v'$ is replaced by
$\iota_b(v)$, the intertwiners $P_y$ by their inverses, and~\eqref{eq:edgerev} takes the place
of~\eqref{eq:edge}. The highest rows are of no help here, because the reverse block has been
normalised and aligned on the side of its values, which mixes the rows. The reverse coefficient
may therefore depend on the evaluation of the $\dd$-variables, the product which appears is
$K'_e(\vartheta)$, and we obtain $a'_b(v)^p=K'_e(\vartheta)\,\iota_b(v)^p$ on the induced module,
for every linear form $\vartheta$ on $\dd_{\kk}$, with $K'_e(\vartheta)\in\Ox$.

Write $K'_e(u,\vartheta)$ to indicate the dependence on the parameters. Let $V_1$ be a weight
space of $\dd$ in $V$, of weight $\delta_1$, and $\nu$ a weight of $\car$ in $V_1$. The argument
of~(2), applied to $V_1\otimes Z_C(y)_{\Kx}$ and to the parameters $(u+\nu,\vartheta+\delta_1)$ in
the source and $(u,\vartheta)$ in the target, gives
$K'_e(u+\nu,\vartheta+\delta_1)=K'_e(u,\vartheta)$. By Lemma~\ref{lem:faithful} the algebra $\lL$
acts faithfully on $V$, so that the pairs $(\nu,\delta_1)$ generate a subgroup of finite index in
the product of $X$ and of the character group of the torus $D$. For $p$ large their reductions
generate $X/pX\times\dd^*(\Fp)$. Hence $K'_e(u,\vartheta)$ does not depend on $u\in X/pX$ and
$\vartheta\in\dd^*(\Fp)$, and we write $K'_e$ for it.

At $x=0$ the aligned reverse block specialises to $\Ad(g)\,\bar a'_b$, where $\bar a'_b$ denotes
the reduction of the original reverse block. Let $\ell$ be the linear form on $V_{\kk}$ which is
$1$ on $\iota_b(v)$ and vanishes on the other weight vectors of $V_b$ and on the chosen
complement. The scalars by which $\Ad(g)(\bar a'_b(v)^p)$ acts on the simple modules of the fibre
at $\zeta_\ell$ are those by which $\bar a'_b(v)^p$ acts on the simple modules of the fibre at
$\zeta_{\ell\circ\rho_V(g)}$. The form $\ell\circ\rho_V(g)$ vanishes on the chosen complement as
well, because the complement is stable under $S$. As in~(3), the elements of the complement act by
zero on these modules, so that $\bar a'_b(v)$ acts on them in the same way as the image of
$v'\otimes1$ under the inverse of the first-layer map. The fibre test for $\Psi^{-1}$, applied to
the form $\ell\circ\rho_V(g)$ and to the vector $v'$, therefore shows that one of the scalars is
the $p$th power of the value of $\ell\circ\rho_V(g)$ on
$\rho_V(g)^{-1}r^-_p(B^\circ)^{-1}v'=\rho_V(g)^{-1}r^-_{b,p}\,\iota_b(v)$, that is,
$(r^-_{b,p})^p$. On the other hand every simple module of the fibre at $\zeta_\ell$ is, again as
in~(3), a quotient of an induced module with parameters $u\in X/pX$ and $\vartheta\in\dd^*(\Fp)$.
Since $\iota_b(v)^p$ acts on it by $\ell(\iota_b(v))^p=1$, the element in question acts on it by
the constant term of $K'_e$. Hence this constant term is $(r^-_{b,p})^p\neq0$.
\end{proof}

\begin{corollary}\label{cor:Dconst}
For every $b\in\Bl_0$ and every step $e$ on $b$ the pairing polynomial $D_e(Y,\vartheta)$ is a
nonzero constant. Consequently, in every reduction with $p$ large, the reverse coefficient
$c'_e(y,\vartheta)=D_e\,c_e(y)^{-1}$ does not depend on $\vartheta$.
\end{corollary}

\begin{proof}
Multiplying~\eqref{eq:paired} over the parameters $y+i\chi$ and $\vartheta+i\delta_b$ with
$0\leq i<p$ gives
\[
    K_e\,K'_e(\vartheta)=\prod_{i=0}^{p-1}D_e(t+u+i\chi,\vartheta+i\delta_b)
\]
in every reduction with $p$ large, for all $u\in X/pX$ and $\vartheta\in\dd^*(\Fp)$. By
Lemma~\ref{lem:cycle} the left-hand side is a unit of $\Ox$. Hence the factor with $i=0$ is a
unit, and its constant term $D_e(u,\vartheta)$ is nonzero. Suppose that $D_e$ is not constant.
Then it has a zero $(Y_0,\vartheta_0)$ with coordinates in $\kb$. By the test of
Subsection~\ref{ssec:modsetting} there is a completely split reduction with $p$ large in which
this zero reduces to a point $(u,\vartheta)$ of $X/pX\times\dd^*(\Fp)$, and then
$D_e(u,\vartheta)=0$, a contradiction. Hence $D_e$ is constant, and it is not zero. The last
assertion follows from~\eqref{eq:paired}.
\end{proof}

From now on we write $c'_e(y)$ for the reverse coefficient of a diagonal block, and we evaluate
the diagonal blocks at $\vartheta=0$. We keep the notation $a_b$ and $a'_b$ for the resulting
twisted block on $W_b$ and its reverse partner.

\subsection{Integral intertwiners}\label{ssec:integral}
An \emph{intertwiner} over an $\Ox$-algebra $R$ is an $R$-linear endomorphism of
$Z_C(y)\otimes R$ which satisfies~\eqref{eq:Py}. The ring $\Ox$ is regular and local, hence a
unique factorisation domain, its localisation $\OO_\pp$ at a prime $\pp$ of height one is a
discrete valuation ring, and $\Ox$ is the intersection of these localisations. An intertwiner over
$\OO_\pp$ is \emph{primitive} if it is nonzero modulo $\pp$.

\begin{proposition}\label{prop:integral}
Let $p$ be large. The family $(P_y)$ in the reference chamber can be chosen so that $P_y$ is an
automorphism of the $\Ox$-module $Z_{C_0}(y)$ for every $u\in X/pX$. For such a family the
transported intertwiners are automorphisms of the $\Ox$-modules $Z_C(y)$ for every chamber $C$,
and the coefficients $c_e(y)$ and $c'_e(y)$ are units of $\Ox$ for every step $e$ on a label of
$\Bl_0$.
\end{proposition}

\begin{proof}
We first prove a local statement: \emph{for every prime $\pp$ of height one, every chamber $C$
and every $u$, a primitive intertwiner over $\OO_\pp$ is invertible over $\OO_\pp$.} Let $P$ be a
primitive intertwiner on $Z_C(y)\otimes\OO_\pp$ and $F$ the residue field of $\OO_\pp$. The map
induced by $P$ modulo $\pp$ is a nonzero homomorphism from $Z_C(y)_F$ to the module obtained from
it by twisting with the automorphism of $U_x(\s)\otimes_{\Ox}F$ induced by $\alpha$. If $Z_C(y)_F$
is simple, this homomorphism is bijective, and $P$ is invertible over $\OO_\pp$. By
Lemma~\ref{lem:babyverma}(2) this is the case when no $\varpi_\gamma(y)$ lies in $\pp$. Now
$\varpi_\gamma(y)$ is a unit if $\langle u,\gamma^\vee\rangle=0$, and the product of a unit and
$x_\gamma^p$ otherwise. Hence the
local statement holds if $\pp$ contains no $x_\gamma$. Suppose that $\pp$ is generated by
$x_\beta$. For $p$ large the forms $x_\gamma$ with $\gamma\neq\pm\beta$ are not proportional to
$x_\beta$ and do not lie in $\pp$. Hence the local statement also holds for the parameters with
$\langle u,\beta^\vee\rangle=0$, and it remains to treat the other parameters at this prime.

We say that a chamber $C$ lies on the positive side if $\beta\in\Sigma^+_C$ and on the negative
side otherwise. Two chambers on the same side are joined by a sequence of adjacent chambers on
that side, as one sees by joining generic points of the two chambers by a segment, which does not
meet the hyperplane orthogonal to $\beta^\vee$. Each homomorphism of Lemma~\ref{lem:babyverma}(1)
along this sequence crosses a wall attached to a root $\gamma\neq\pm\beta$, and it is an
isomorphism over $\OO_\pp$ because $\varpi_\gamma(y)$ is a unit there. Conjugating by these
isomorphisms preserves primitive intertwiners and their invertibility. It is therefore enough to
prove the local statement for one chamber on each side.

Since $\s$ acts faithfully on $V$ by Lemma~\ref{lem:faithful}, every simple ideal of $\s_{\kb}$
acts nontrivially on some $W_b$ with $b\in\Bl_0$. The span of the extremal weights of these
modules is stable under $\W$ and has a nonzero component in the dual of the Cartan subalgebra of
each simple ideal, so that it is all of $\car^*$. Hence there are $b\in\Bl_0$ and an extremal
weight $\chi$ of $W_b$ with $\langle\chi,\beta^\vee\rangle\neq0$, and for $p$ large this integer
is nonzero modulo $p$. Replacing $\chi$ by $s_\beta\chi$ changes its sign. If
$\langle\chi,\beta^\vee\rangle>0$, a chamber which makes $\chi$ highest lies on the positive side,
and its image under $s_\beta$ makes $s_\beta\chi$ highest and lies on the negative side. Thus on
each side there are a chamber $C$ and a step $e=(b,\chi)$ with $b\in\Bl_0$ such that $C$ makes
$\chi$ highest and $\langle\chi,\beta^\vee\rangle$ is nonzero modulo $p$.

Fix such $C$ and $e$, and choose for every $u$ a primitive intertwiner $P_y$ on
$Z_C(y)\otimes\OO_\pp$, by scaling an intertwiner over $\Kx$. We compute the coefficients with
this family. Let $j\colon Z_C(y+\chi)\to W_b\otimes Z_C(y)$ be the homomorphism with
$j(m)=v_\chi\otimes m$ and $q$ a retraction of $j$ over $\Ox$, which exists by
Lemma~\ref{lem:babyverma}(4). Applying $q$ to~\eqref{eq:edge} and to~\eqref{eq:edgerev} gives
\begin{equation}\label{eq:retract}
    c_e(y)\,P_{y+\chi}=q\,a_b[Z_C(y)]\,(1\otimes P_y)\,j,
    \qquad
    c'_e(y)\,P_{y+\chi}^{-1}=q\,a'_b[Z_C(y)]\,(1\otimes P_y^{-1})\,j .
\end{equation}
The right-hand side of the first identity has entries in $\OO_\pp$ and $P_{y+\chi}$ is primitive,
hence $c_e(y)\in\OO_\pp$. By Lemma~\ref{lem:cycle} the product of the $c_e(y+i\chi)$ over
$0\leq i<p$ is a unit, so that each $c_e(y)$ is a unit of $\OO_\pp$, and so is
$c'_e(y)=D_e\,c_e(y)^{-1}$ by Corollary~\ref{cor:Dconst}. The second identity now shows that if
$P_y^{-1}$ has entries in $\OO_\pp$ then so does $P_{y+\chi}^{-1}$. We have seen that $P_y$ is
invertible over $\OO_\pp$ when $\langle u,\beta^\vee\rangle=0$. Every $u\in X/pX$ is of the form
$u_0+i\chi$ with $\langle u_0,\beta^\vee\rangle=0$ and $0\leq i<p$, because
$\langle\chi,\beta^\vee\rangle$ is invertible modulo $p$. Hence $P_y$ is invertible over $\OO_\pp$
for every $u$. Any other primitive intertwiner is the product of $P_y$ and a unit, and the local
statement is proved.

It remains to prove the global statement. In the reference chamber, start with intertwiners over
$\Kx$, multiply them by a common denominator and divide the resulting matrices by the greatest
common divisor of their entries. We obtain intertwiners $P_y$ over $\Ox$ which are primitive at
every prime of height one. By the local statement their determinants are units at every such prime,
hence units of $\Ox$, and the $P_y$ are automorphisms of $Z_{C_0}(y)$. Let $C$ be another chamber
and $P^C_y$ the transported intertwiner over $\Kx$. Its determinant is that of $P_y$. At a prime
$\pp$ of height one, $P^C_y$ is the product of a scalar $\lambda\in\Kx^\times$ and a primitive
intertwiner, which is invertible over $\OO_\pp$. Comparing determinants shows that a power of
$\lambda$ is a unit of $\OO_\pp$, hence so is $\lambda$. Thus $P^C_y$ and its inverse have entries
in every $\OO_\pp$, hence in $\Ox$. Finally, for a step $e$ on a label of $\Bl_0$ and a chamber
which makes its weight highest, the first identity of~\eqref{eq:retract} shows that $c_e(y)\in\Ox$,
the product of Lemma~\ref{lem:cycle} shows that $c_e(y)$ is a unit, and $c'_e(y)=D_e\,c_e(y)^{-1}$
is a unit as well.
\end{proof}

A family $(P_y)$ as in Proposition~\ref{prop:integral} is called \defn{integral}. It is unique up
to the replacement of $P_y$ by $\lambda_yP_y$ with $\lambda_y\in\Ox^\times$. From now on the
coefficients are computed with an integral family.

\subsection{Conjugated data}\label{rem:family}
We need the results of this section also for the conjugated data~\eqref{eq:conjdata}, and for
the conjugates, by the same formulas, of the normalised twisted blocks $a\Ad(g)^{-1}$ and reverse
partners $\Ad(g)\,a'$ of Subsection~\ref{ssec:step}. For a point $n\in S(\kk)$ we align them by
means of the element $h(n,x)\in S(\Ox)$ of Lemma~\ref{lem:align}, which takes the place of $g_x$.
Since $\phi_n(x)=\Ad(h(n,x))x$, the aligned automorphism $\alpha_n\Ad(h(n,x))$ preserves the
$p$-character $x$. It fixes the reductions of the elements of $Z(U)$, which are invariant under
$S$, the aligned conjugated blocks are twisted by it and by its inverse, and the values of
$a_{b,n}\Ad(h(n,x))$ and of $\Ad(h(n,x))^{-1}a'_{b,n}$ are images, under automorphisms of the form
$\Ad(s)$, of values of the original block and of the original reverse block, so that their $p$th
powers are central. Three further properties of the normalised data were used in this section,
and we verify them for the conjugated data.

The first one is that the composite $aa'$ is not affected. In characteristic zero
$\Ad(n)^{-1}aa'\Ad(n)=aa'$ for $n\in S(\kb)$, because an ordinary homomorphism of bimodules is
invariant under $S$. The second one is the statement on the highest rows. The coefficient of
$v_\chi$ in $a_{b,n}(v)$, taken modulo $\n^-_CU(\lL)$, is the image under $\Ad(n)^{-1}$ of the
coefficient of $nv_\chi$ in $a_b(nv)$ modulo the right ideal generated by $\Ad(n)\n^-_C$, that is,
of a highest row of $a_b$ for the Cartan subalgebra $\Ad(n)\car$ and the chamber transported by
$n$. In characteristic zero Lemma~\ref{lem:row} applies to all these Cartan subalgebras and
chambers, as we observed in Subsection~\ref{ssec:modsetting}. The resulting identities between the
rows of the conjugates of the diagonal blocks, and the invariance of $aa'$, are polynomial in $n$.
They hold at all points of $S(\kb)$, hence for the tautological point of $S$ over the ring of
definition, and they persist in the reduction for all points of $S$ with values in a
$\kk$-algebra. Hence the pairing polynomials of the conjugated data are those of the original
data, and the coefficients of the conjugated diagonal blocks depend neither on the evaluation of
the $\dd$-variables nor on the diagonal block.

The third one is the constant term of the product $K_{e,n}$ of Lemma~\ref{lem:cycle} for the
conjugated data, which is again $r_{b,p}^{\,p}$. Indeed, at $x=0$ the value of the conjugated
block at $v$ is the image under $\Ad(n)^{-1}$ of the value of the normalised block at $nv$, so
that the scalars of its $p$th power on the fibre at $\zeta_\ell$ are those of the $p$th power of
the latter on the fibre at $\zeta_{\ell'}$, where $\ell'=\ell\circ\rho_{V'}(n)^{-1}$. The form
$\ell'$ vanishes on $V''_b$, which is stable under $S$, and~\eqref{eq:fibrenorm} for $\ell'$ and
the vector $nv$ gives $r_{b,p}^{\,p}\,\ell'(nv')^p=r_{b,p}^{\,p}\,\ell(v')^p$ again. In the same
way the constant term of the product of the reverse coefficients is $(r^-_{b,p})^p$. With these
properties the proofs of Lemma~\ref{lem:cycle}, of Corollary~\ref{cor:Dconst} and of
Proposition~\ref{prop:integral} apply to the data conjugated by any $n\in S(\kk)$.

The constructions also make sense for the tautological point $n$ of $S$, over the ring
$B=A[[x]]$ with $A=\kk[S]$, the conjugated data being aligned by $h(n,x)\in S(B)$. This ring is a
regular domain, hence it is normal, and $\Ox\to\Frac B$ is injective.
Lemma~\ref{lem:babyverma}(3) applies to $F=\Frac B$. For every chamber the intertwiners over
$\Frac B$ form a line spanned by an invertible one, since a nonzero intertwiner is a homomorphism
between simple modules, and they are transported into each other by the isomorphisms of
Lemma~\ref{lem:babyverma}(2). By Lemma~\ref{lem:babyverma}(4) they define coefficients with
values in $\Frac B$ by~\eqref{eq:edge} and~\eqref{eq:edgerev}, and the identities~\eqref{eq:paired}
and~\eqref{eq:power} hold, with the same proofs. For a step $e$ on a label of $\Bl_0$ the
identity~\eqref{eq:power}, applied to $1\otimes m$, shows that the product $K_{e,B}$ of the
coefficients lies in $B$ and that its image under the specialisation $B\to\Ox$ at a point
$n\in S(\kk)$ is $K_{e,n}$. Its constant term is therefore an element of $A$ which takes the value
$r_{b,p}^{\,p}$ at every point of $S(\kk)$. Since $A$ is reduced, this constant term is
$r_{b,p}^{\,p}$, and $K_{e,B}$ is a unit of $B$.

\section{Closed paths}\label{sec:paths}

We continue with the notation of Section~\ref{sec:verma}. A closed path is a sequence of steps
whose weights add up to zero; the product of the coefficients along it does not depend on the
intertwiners, and Lemma~\ref{lem:loop} shows that it is the value at $y$ of a rational function
$F_\pth$ defined in characteristic zero. To have steps in the direction of every root we add to
the diagonal blocks one block for each Weyl orbit of roots, whose coefficients
Lemma~\ref{lem:normalise} divides by polynomials $f_e$. In Subsection~\ref{ssec:normalised} the
intertwiners are normalised to determinant one and specialised at $x=0$, which attaches to every
step $e$ scalars $q_e(u)$ that are used again in Section~\ref{sec:walls}. The outcome is
Theorem~\ref{thm:paths}, a set of monomial relations between constants of characteristic zero and
the entries of a modular tuple $d_p$, which extends the tuple $r_p$ of the scalars $r_{b,p}$ to
the added labels. Sections~\ref{sec:walls} and~\ref{sec:twist} rest on this theorem.

\subsection{Labels, blocks and the Galois action}\label{ssec:added}
We work over $\kb$. The definition of a twisted block in Subsection~\ref{ssec:step} makes sense for
every finite-dimensional $\s_{\kb}$-module $W$, and we then speak of a \emph{twisted map} on $W$:
a linear map $a\colon W\to W\otimes U_{\kb}$ whose extension $v\otimes u\mapsto a(v)\alpha(u)$ is
twisted by $\alpha$. Its \emph{augmentation} is the linear map
$\bar a=(\id\otimes\varepsilon)a\colon W\to W$, where $\varepsilon$ is the augmentation of
$U_{\kb}$. Since $\varepsilon\alpha=\varepsilon$, the twisting identity
$a(zv)=\alpha(z)\cdot a(v)-a(v)\cdot\alpha(z)$ gives $\bar a\rho_W(z)=\rho_W(\alpha(z))\bar a$ for
$z\in\s_{\kb}$. If the extension of $a'$ is twisted by $\alpha^{-1}$, the composite $aa'$ of the
extensions is an ordinary homomorphism of bimodules, and its augmentation is $\bar a\,\bar a'$.

Twisted maps can be multiplied. Let $a$ and $\tilde a$ be twisted maps on $W$ and $\tilde W$. The
tensor product of the bimodules $W\otimes U_{\kb}$ and $\tilde W\otimes U_{\kb}$ over $U_{\kb}$ is
identified with $W\otimes\tilde W\otimes U_{\kb}$ by sending
$(v\otimes c)\otimes(\tilde v\otimes\tilde c)$ to $v\otimes c\cdot(\tilde v\otimes\tilde c)$,
where the dot is the diagonal left action. Since the two extensions are twisted by the same
automorphism, their tensor product over $U_{\kb}$ is well defined. It is twisted by $\alpha$, and
it corresponds to the twisted map $a\boxtimes\tilde a$ on $W\otimes\tilde W$ given by
\[
    (a\boxtimes\tilde a)(v\otimes\tilde v)=\sum_iv_i\otimes a_i(v)\cdot\tilde a(\tilde v),
    \qquad
    a(v)=\sum_iv_i\otimes a_i(v).
\]
This product is associative, and if the extensions of $a$ and $\tilde a$ are bijective, then so is
that of $a\boxtimes\tilde a$, with inverse the product of the inverses, which is twisted by
$\alpha^{-1}$. For a $U_{\kb}$-module $N$ the definitions give
\begin{equation}\label{eq:tensoreval}
    (a\boxtimes\tilde a)[N]=a[\tilde W\otimes N]\,\big(1\otimes\tilde a[N]\big),
\end{equation}
where $\tilde W\otimes N$ carries the diagonal action.

The extremal weights of the modules $W_b$ with $b\in\Bl_0$ span $\car^*$, as we saw in the proof of
Proposition~\ref{prop:integral}, so that they generate a subgroup $X_0$ of finite index in $X$. In
general $X_0$ does not contain the roots, and we introduce a second set of labels. Let $\Bl_1$ be
the set of orbits of $\W$ in $\Sigma$. For $b\in\Bl_1$ let $\mu_b$ be the root of the orbit which
is dominant for the reference chamber $C_0$, and $W_b$ a simple module of highest weight $\mu_b$.
Its extremal weights are the roots of the orbit. We put $\Bl=\Bl_0\sqcup\Bl_1$, and we call the
labels of $\Bl_0$ \emph{original} and those of $\Bl_1$ \emph{added}. A label of $\Bl_1$ is kept
even if its module is isomorphic to the module of a label of $\Bl_0$. The roots are characters of
the image of $T_\car$ in $\Sb$, and every weight of $V_{\kb}$ is congruent modulo $Q$ to some
$\mu_b$ with $b\in\Bl_0$ or to zero. Hence $X=Q+\sum_{b\in\Bl_0}\Z\mu_b$.

The Galois group $\Gk$ acts on $\s_{\kb}=\s\otimes_k\kb$ and on $U_{\kb}$ through the second
factor, and $\alpha$ commutes with this action. The Cartan subalgebra $\car$ need not be stable.
For $\sigma\in\Gk$ choose $g_\sigma\in S(\kb)$ such that the semilinear automorphism
$\tilde\sigma=\Ad(g_\sigma)\circ\sigma$ of $\s_{\kb}$ preserves $\car$ and the Borel subalgebra
$\bbb_{C_0}$, and for $Y\in\car^*$ put $(\sigma Y)(h)=\sigma\big(Y(\tilde\sigma^{-1}h)\big)$. This
does not depend on $g_\sigma$, which is unique up to an element of $T_\car$, and it defines a
semilinear action of $\Gk$ on $\car^*=X\otimes\kb$ which preserves $X$, $Q$, $\Sigma$ and
$\Sigma^+_{C_0}$, hence also the set of the weights which are dominant for $C_0$. On $X$ it is the
action of $\Gk$ by automorphisms of the Dynkin diagram, and on $\car^*$ it is the tensor product
of this action with the action on $\kb$. Let $k'\subseteq\kb$ be a finite extension of $k$ over
which $\car$ and $\bbb_{C_0}$ are defined and $\car$ is split. For an element $\sigma$ which fixes
$k'$ we may take $g_\sigma=1$, and then $\sigma$ fixes the roots, because their values on the
points of $\car$ over $k'$ lie in $k'$. Since the roots span $X\otimes\Q$, such an element acts
trivially on $X$. Thus $\Gk$ acts on $X$ through a finite quotient. The action normalises $\W$, so
that $\Gk$ acts on the set of chambers, and $\sigma\rho_C=\rho_{\sigma C}$. If $N$ is a simple
module of highest weight $\mu$, transport of structure by $\sigma$ gives a simple module of
highest weight $\sigma\mu$. Since $V$ is defined over $k$, the group $\Gk$ permutes the simple
types of $V_{\kb}$. Thus $\Gk$ acts on $\Bl_0$ and on $\Bl_1$, with $\mu_{\sigma b}=\sigma\mu_b$,
and the stabiliser of a label is an open subgroup.

Let $b\in\Bl$. A linear map $W_b\to W_b\otimes U_{\kb}$ is the same thing as an element of
$\End(W_b)\otimes U_{\kb}$, and $\End(W_b)$ is canonically the quotient $\mathcal Q_b$ of $U_{\kb}$
by the annihilator of $W_b$. The action of $\sigma$ on $U_{\kb}$ maps the annihilator of $W_b$
onto that of $W_{\sigma b}$. It therefore induces a semilinear isomorphism of rings
$\mathcal Q_b\otimes U_{\kb}\to\mathcal Q_{\sigma b}\otimes U_{\kb}$, which we also denote by
$\sigma$. Let $\mathcal H_b\subseteq\mathcal Q_b\otimes U_{\kb}$ be the subspace of twisted blocks
on $W_b$ and $\mathcal H'_b$ the subspace of the maps twisted by $\alpha^{-1}$. They are defined by
linear equations whose coefficients are expressed through $\alpha$ and the coproduct, and
therefore $\sigma(\mathcal H_b)=\mathcal H_{\sigma b}$ and
$\sigma(\mathcal H'_b)=\mathcal H'_{\sigma b}$. For $b\in\Bl_0$ the element $\sigma(a_b)$ is again
obtained from a diagonal block of type $\sigma b$ by evaluation at zero in the variables of $\dd$,
namely from the one attached to the conjugates of the submodule and of the complements chosen for
$b$, because the first-layer map and the comparison map $B^\circ$ are defined over $k$. It need
not be the block $a_{\sigma b}$ which we chose.

For a pair $(a,a')\in\mathcal H_b\times\mathcal H'_b$ and a step $e=(b,\chi)$ let $D_e$ be the
pairing polynomial of Subsection~\ref{ssec:step}. Transport of structure by $\tilde\sigma$ maps
$W_b$ to a module of type $\sigma b$, a vector of weight $\chi$ to a vector of weight
$\sigma\chi$, a chamber $C$ to $\sigma C$ and the Verma module $M_C(Y)$ to
$M_{\sigma C}(\sigma Y)$. It maps $aa'$ to the conjugate of $\sigma(a)\sigma(a')$ by
$\Ad(g_\sigma)$, which is $\sigma(a)\sigma(a')$ itself, because ordinary homomorphisms of
bimodules are invariant under $S$. Consequently the pairing polynomial of the pair
$(\sigma(a),\sigma(a'))$ and of the step $\sigma e=(\sigma b,\sigma\chi)$ is given by
\begin{equation}\label{eq:Dgalois}
    D_{\sigma e}(\sigma Y)=\sigma\big(D_e(Y)\big)
    \qquad(Y\in\car^*).
\end{equation}

\begin{lemma}\label{lem:added}
Let $n_0\geq0$ and, for $b\in\Bl_1$, let $\mathcal P_b$ be the space of the pairs
$(a,a')\in\mathcal H_b\times\mathcal H'_b$ whose components lie in
$\mathcal Q_b\otimes U_{\kb}^{\leq n_0}$, where $U_{\kb}^{\leq n_0}$ is the space of the elements
of degree at most $n_0$ for the standard filtration of $U_{\kb}$. It is a vector space of finite
dimension over $\kb$, and $\sigma(\mathcal P_b)=\mathcal P_{\sigma b}$.
\begin{enumerate}
\item The set $\Omega_b$ of the pairs $(a,a')\in\mathcal P_b$ such that $D_e\neq0$ for every step
$e$ on $b$ is Zariski open in $\mathcal P_b$, it is nonempty if $n_0$ is large, and
$\sigma(\Omega_b)=\Omega_{\sigma b}$ for all $\sigma\in\Gk$.
\item Let $\Omega'_b\subseteq\Omega_b$, for $b\in\Bl_1$, be nonempty Zariski open subsets with
$\sigma(\Omega'_b)=\Omega'_{\sigma b}$ for all $\sigma\in\Gk$. Then there are pairs
$(a_b,a'_b)\in\Omega'_b$ such that $\sigma(a_b)=a_{\sigma b}$ and $\sigma(a'_b)=a'_{\sigma b}$
for all $\sigma\in\Gk$ and all $b\in\Bl_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The polynomial $D_e$ depends linearly on the element $aa'$, hence bilinearly on $(a,a')$, so that
the condition $D_e\neq0$ is open. By~\eqref{eq:Dweyl} it holds for all steps on $b$ as soon as it
holds for one of them, and~\eqref{eq:Dgalois} shows that $\sigma(\Omega_b)=\Omega_{\sigma b}$. It
remains to find one pair with $D_e\neq0$. The group $\Sb$ acts faithfully on $V$, and $W_b$ is a
module for $\Sb$, because its weights lie in $Q$ and the kernel of $S\to\Sb$ is central. By the
theorem on faithful representations~\cite[Theorem~4.14]{Milne} the module $W_b$ is a subquotient of
a direct sum of tensor products of copies of $V_{\kb}$ and of its dual. The semisimple group $\Sb$
acts on $V$ with determinant one, so that the dual of $V$ is isomorphic to an exterior power of
$V$, which is a direct summand of a tensor power. By complete reducibility the simple module $W_b$
is a direct summand of a tensor power $T$ of $V_{\kb}$.

Evaluate the first-layer map of Lemma~\ref{lem:twisted} at zero in the variables of $\dd$. Since
this map is bijective and commutes with the right multiplication by $\Sym\dd$, we obtain a
bijection $V\otimes U\to V'\otimes U$ which is twisted by $\alpha$. Composing it with
$(B^\circ)^{-1}\otimes\id$ gives a twisted map $\tilde b$ on $V_{\kb}$ with bijective extension. Let
$\tilde b_T$ be the power of $\tilde b$ for the product $\boxtimes$ which is a twisted map on $T$.
Its extension is bijective, and the inverse $\tilde b_T^{-1}$ is twisted by $\alpha^{-1}$. Their
augmentations $B_T$ and $B'_T$ are inverse to each other, and $B_T$ is an isomorphism from $T$ to
the twisted module $T^\alpha$. Because $\alpha$ fixes $Z(U)$, twisting preserves the isomorphism
class of every finite-dimensional simple module, and therefore $B_T$ maps the isotypic component
$T_b$ of type $W_b$ onto itself. Choose an injective homomorphism $\iota\colon W_b\to T$. Then
$B_T\iota(W_b)$ is a nonzero subspace of $T_b$, and there is a homomorphism $\pi\colon T\to W_b$
which does not vanish on it. The map $a=(\pi\otimes\id)\,\tilde b_T\,\iota$ is a twisted block on
$W_b$ whose augmentation $\pi B_T\iota$ is nonzero. This augmentation intertwines $W_b$ with its
twist, hence it is bijective. In the same way we choose $\iota'$ and $\pi'$ such that
$a'=(\pi'\otimes\id)\,\tilde b_T^{-1}\,\iota'$ has a bijective augmentation. Then $aa'$ is an
ordinary homomorphism of bimodules whose augmentation is a bijective endomorphism of the module
$W_b$, that is, a nonzero scalar $\kappa$.

Let $e=(b,\chi)$ be a step, $C$ a chamber which makes $\chi$ highest, and $d$ the coefficient of
$v_\chi$ in $(aa')(v_\chi)$, as in Subsection~\ref{ssec:step}. The Verma module $M_C(\rho_C)$ has
highest weight zero, so that the trivial module is a quotient of it. The element $d$ multiplies
the generator by $D_e(\rho_C)$, and it acts on the trivial module by $\varepsilon(d)$. Hence
$D_e(\rho_C)=\varepsilon(d)$ is the coefficient of $v_\chi$ in the image of $v_\chi$ under the
augmentation of $aa'$, that is, $D_e(\rho_C)=\kappa\neq0$. The pair $(a,a')$ lies in
$\mathcal P_b$ as soon as $n_0$ is large, which proves~(1).

For~(2), choose a representative $b$ in each orbit of $\Gk$ on $\Bl_1$ and let $\Gamma_b$ be its
stabiliser, an open subgroup with fixed field $k_b$. The group $\Gamma_b$ acts semilinearly on
$\mathcal Q_b\otimes U_{\kb}$ and on $\mathcal P_b$, and every element is fixed by an open
subgroup, since $\mathcal Q_b\otimes U_{\kb}$ is a quotient of $(U\otimes U)\otimes_k\kb$. By
Galois descent the fixed points $\mathcal P_b^{\Gamma_b}$ form a vector space over $k_b$ with
$\mathcal P_b=\mathcal P_b^{\Gamma_b}\otimes_{k_b}\kb$. As $k_b$ is infinite, this subset is
Zariski dense in $\mathcal P_b$, and it contains a point $(a_b,a'_b)$ of $\Omega'_b$. For a
conjugate label $\sigma b$ we put $(a_{\sigma b},a'_{\sigma b})=(\sigma(a_b),\sigma(a'_b))$. This
is well defined because the pair is fixed by $\Gamma_b$, it lies in
$\sigma(\Omega'_b)=\Omega'_{\sigma b}$, and the family obtained in this way has the required
property.
\end{proof}

From now on we fix pairs $(a_b,a'_b)$, $b\in\Bl_1$, as in Lemma~\ref{lem:added}(2), for some
$n_0$ and some choice of the open subsets $\Omega'_b$. We call them the \defn{added blocks} and
their reverse partners.
The results of this section hold for every such choice. In Section~\ref{sec:walls} the subsets
$\Omega'_b$ will be made smaller for some labels.

\subsection{Steps and paths}\label{ssec:pathsdef}
From now on a \emph{step} is a pair $e=(b,\chi)$ which consists of a label $b\in\Bl$ and of an
extremal weight $\chi$ of $W_b$. We write $b(e)=b$, and we call the step original or added
according to its label. There are finitely many steps, and the groups $\W$ and $\Gk$ act on them
by $we=(b,w\chi)$ and $\sigma e=(\sigma b,\sigma\chi)$. A \defn{path} is a finite sequence of steps
$\pth=(e_1,\dots,e_l)$ with $e_j=(b_j,\chi_j)$. Its partial sums are
$\eta_j=\chi_1+\dots+\chi_j$ for $0\leq j\leq l$, its \emph{weight} is $|\pth|=\eta_l$, and it is
\defn{closed} if $|\pth|=0$. The groups $\W$ and $\Gk$ act on paths step by step, paths can be
concatenated, and $\pth^n$ denotes the path $\pth$ repeated $n$ times. A path is \emph{original}
if all its steps are.

The sum of the weights in the orbit $\W\chi$ is invariant under $\W$, hence it is zero. Thus
$-\chi$ is the weight of a path of steps on the same label as $\chi$, and the weights of the paths
form a subgroup of $X$. It contains the roots and the weights $\mu_b$, so that every element
of $X$ is the weight of a path. In the same way the weights of the original paths are the
elements of $X_0$.

We include the modules $W_b$ with $b\in\Bl_1$, the added blocks and their reverse partners in the
finite data, and we fix a reduction with $p$ large. We normalise and align the added blocks and
their reverse partners as in Subsection~\ref{ssec:step}, we fix an integral family $(P_y)$ of
intertwiners, and we write $c_e(y)$ and $c'_e(y)$ for the coefficient and the reverse coefficient
of a step $e$. The two identities~\eqref{eq:retract} hold for every step, in a chamber which makes
its weight highest, with the same proof. Their right-hand sides have entries in $\Ox$, because the
aligned blocks are defined over $\Ox$, and the intertwiners of an integral family are
automorphisms of the $\Ox$-modules $Z_C(y)$. Together with~\eqref{eq:paired} this gives
\begin{equation}\label{eq:bounds}
    c_e(y)\in\Ox,
    \qquad
    c'_e(y)\in\Ox,
    \qquad
    c_e(y)\,c'_e(y)=D_e(y)
\end{equation}
for every step $e$ and every $y=t+u$. For original steps both coefficients are units by
Proposition~\ref{prop:integral}. For a path $\pth$ we put
$c_\pth(y)=\prod_{j=1}^{l}c_{e_j}(y+\eta_{j-1})$. If the integral family is replaced by
$(\lambda_yP_y)$, this product is multiplied by $\lambda_y\lambda_{y+|\pth|}^{-1}$. Hence for a
closed path it does not depend on the family.

In characteristic zero we attach to a path the module and the twisted map
\[
    W_\pth=W_{b_l}\otimes\dots\otimes W_{b_1},
    \qquad
    a_\pth=a_{b_l}\boxtimes\dots\boxtimes a_{b_1},
\]
with the first step on the right, and with $W_\pth=\kb$ and $a_\pth(1)=1\otimes1$ for the empty
path. By~\eqref{eq:tensoreval}, if $\pth'=(e_1,\dots,e_{l-1})$, then
$a_\pth[N]=a_{b_l}[W_{\pth'}\otimes N]\,(1\otimes a_{\pth'}[N])$ for every module $N$. In the
reduction, the product of the aligned blocks is $a_\pth\Ad(g)^{-1}\Ad(g_x)$, because the action of
the group on a tensor product of bimodules is the tensor product of the actions. Let $C$ be a
chamber. By Lemma~\ref{lem:babyverma}(4) there are nonzero homomorphisms
$j_n\colon Z_C(y+\eta_n)_{\Kx}\to W_{b_n}\otimes Z_C(y+\eta_{n-1})_{\Kx}$, unique up to scalars,
and we define $J_\pth\colon Z_C(y+|\pth|)_{\Kx}\to W_\pth\otimes Z_C(y)_{\Kx}$ by induction as
$J_\pth=(1\otimes J_{\pth'})\,j_l$, starting from the identity for the empty path. Its image is
the \defn{path copy} of $\pth$. The aligned map satisfies
\begin{equation}\label{eq:pathmatrix}
    a_\pth[Z_C(y)]\,(1\otimes P_y)\,J_\pth=c_\pth(y)\,J_\pth\,P_{y+|\pth|} .
\end{equation}
Indeed, by induction the left-hand side is
$c_{\pth'}(y)\,a_{b_l}[W_{\pth'}\otimes Z_C(y)]\,(1\otimes J_{\pth'}P_{y+\eta_{l-1}})\,j_l$. Since
$J_{\pth'}$ is a homomorphism of modules and evaluation commutes with homomorphisms, this is
$c_{\pth'}(y)\,(1\otimes J_{\pth'})\,a_{b_l}[Z_C(y+\eta_{l-1})]\,(1\otimes P_{y+\eta_{l-1}})\,j_l$,
and~\eqref{eq:edge} for the step $e_l$ gives the claim.

\subsection{The rational function of a closed path}\label{ssec:loop}
Let $\pth=(e_1,\dots,e_l)$ be a path. For $z\in Z(U_{\kb})$ and $1\leq j\leq l$ let
$z^{(j)}\in\End(W_\pth)\otimes U_{\kb}$ be the element whose evaluation on a module $N$ is the
action of $z$ on the factor $W_{b_j}\otimes\dots\otimes W_{b_1}\otimes N$ of $W_\pth\otimes N$. It
is the image of an iterated coproduct of $z$, and it is invariant under $\s_{\kb}$, which acts on
$\End(W_\pth)$ and, by the adjoint action, on $U_{\kb}$. The evaluations of these elements are
endomorphisms of the module $W_\pth\otimes N$, and they commute with each other, since each of
them is given by a central element acting on a tensor factor which is a module. Let
$\Theta_j\subseteq X$ be the set of weights of $W_{b_j}\otimes\dots\otimes W_{b_1}$, with
$\Theta_0=\{0\}$, and for $\nu\in X$ and $z_0\in Z(U_{\kb})$ let $q_\nu$ be the polynomial function
$Y\mapsto\ev_{Y+\nu}(z_0)$. We choose $z_0$ such that $q_\nu\neq q_{\nu'}$ for all pairs of
distinct elements $\nu$, $\nu'$ of the union of the sets $\Theta_j$. This is possible. Indeed, if
$\ev_{Y+\nu}(z)=\ev_{Y+\nu'}(z)$ for all $z$ and all $Y$, then $Y+\nu'=w(Y+\nu)$ for all $Y$ and a
fixed $w\in\W$, whence $w=1$ and $\nu=\nu'$. Thus each pair excludes a proper subspace of
$Z(U_{\kb})$. Let $N_0\geq\dim W_\pth$ be an integer and put
\begin{equation}\label{eq:projector}
    E_\pth(Y)=E_l(Y)\cdots E_1(Y),
    \qquad
    E_j(Y)=\prod_{\nu\in\Theta_j,\ \nu\neq\eta_j}
    \left(\frac{z_0^{(j)}-q_\nu(Y)}{q_{\eta_j}(Y)-q_\nu(Y)}\right)^{N_0} .
\end{equation}
This is an invariant element of $\End(W_\pth)\otimes U_{\kb}$ with coefficients in the field
$\kb(\car^*)$ of rational functions on $\car^*$. We call it a \defn{spectral projector} of the
path.

We include $z_0$ in the finite data. In a reduction with $p$ large, the polynomials $q_\nu$ remain
distinct, and their values at $y=t+u$ are distinct elements of $\Ox$, because the $t_i$ are
algebraically independent. We claim that \emph{the evaluation of $E_\pth(y)$ on $Z_C(y)_{\Kx}$
is a projector of
$W_\pth\otimes Z_C(y)_{\Kx}$ onto the path copy, and an endomorphism of this module}. For $l=0$
there is nothing to prove. Let $l\geq1$. The product $E_{l-1}(y)\cdots E_1(y)$ is the identity of
$W_{b_l}$ tensored with a spectral projector of $\pth'$, formed with the same $z_0$ and $N_0$. By
induction it evaluates to a projector onto
$W_{b_l}\otimes J_{\pth'}(Z_C(y+\eta_{l-1})_{\Kx})$, a module isomorphic to
$W_{b_l}\otimes Z_C(y+\eta_{l-1})_{\Kx}$. By Lemma~\ref{lem:babyverma}(4) this module is the direct
sum of its generalised eigenspaces for the reductions of the elements of $Z(U)$, which are stable
under the endomorphism given by $z_0$. The eigenspace attached to a weight $\nu$ of
$W_{b_l}$ has at most $N_0$ composition factors, and $z_0$ acts on each of them by
$q_{\eta_{l-1}+\nu}(y)$. Hence the factor of $E_l(y)$ with index $\eta_{l-1}+\nu$ annihilates this
eigenspace if $\nu\neq\chi_l$. The eigenspace attached to the extremal weight $\chi_l$ is the image
of $(1\otimes J_{\pth'})j_l$, on which $z_0$ acts by the scalar $q_{\eta_l}(y)$, so that every
factor of $E_l(y)$ is the identity there. This proves the claim.

In characteristic zero the same argument applies to finite-dimensional modules. For
$\lambda\in X$ dominant let $L_\lambda$ be the simple module of highest weight $\lambda$ with
respect to $C_0$, and write $\rho=\rho_{C_0}$. Call $\lambda$ \emph{admissible} for $\pth$ if
$\lambda+\nu$ is dominant for all $\nu$ in the sets $\Theta_j$ and the values $q_\nu(\lambda+\rho)$
are distinct for distinct $\nu$. Admissible weights exist, and they are Zariski dense in $\car^*$.
For such $\lambda$ and $\nu\in\Theta_{j-1}$, Weyl's character formula shows that
$W_{b_j}\otimes L_{\lambda+\nu}$ is the direct sum of the modules $L_{\lambda+\nu+\nu'}$, where
$\nu'$ runs through the weights of $W_{b_j}$ with multiplicity, and $z_0$ acts on
$L_{\lambda+\nu}$ by $q_\nu(\lambda+\rho)$. Replacing Lemma~\ref{lem:babyverma}(4) by this
decomposition, we see that \emph{$E_\pth(\lambda+\rho)$ evaluates on $L_\lambda$ to a projector of
$W_\pth\otimes L_\lambda$ onto a submodule isomorphic to $L_{\lambda+|\pth|}$}, which we again call
the path copy.

An \defn{invariant column} is an element $I=\sum_iw_i\otimes I_i$ of $W_\pth\otimes U_{\kb}$ which
is invariant under $\s_{\kb}$. An \defn{invariant row} is an invariant element
$\Lambda=\sum_k\lambda_k\otimes\Lambda_k$ of $W_\pth^*\otimes U_{\kb}$. For every module $N$ the
evaluations $I[N]\colon N\to W_\pth\otimes N$ and $\Lambda[N]\colon W_\pth\otimes N\to N$, which
send $m$ to $\sum_iw_i\otimes I_im$ and $w\otimes m$ to $\sum_k\lambda_k(w)\Lambda_km$, are
homomorphisms of modules. The contraction $\Lambda I=\sum_{i,k}\lambda_k(w_i)\Lambda_kI_i$ is
invariant under the adjoint action, hence it lies in $Z(U_{\kb})$, and it acts on $N$ by
$\Lambda[N]I[N]$. If $E$ is an invariant element of $\End(W_\pth)\otimes U_{\kb}$, such as
$E_\pth(Y)$, then $EI$ is again an invariant column. Finally, a twisted map $a$ on $W_\pth$ maps
invariant columns to invariant columns. Indeed, the invariance of $I$ means that
$c\cdot I=I\cdot c$ for $c\in U_{\kb}$, and the image $a(I)=\sum_ia(w_i)\,\alpha(I_i)$ of $I$
under the extension of $a$ then satisfies $\alpha(c)\cdot a(I)=a(I)\cdot\alpha(c)$. If $N$ is a
module and $P$ an invertible endomorphism of the vector space $N$ with
$P\rho(c)=\rho(\alpha(c))P$ for all $c\in U_{\kb}$, then
\begin{equation}\label{eq:columneval}
    a(I)[N]=a[N]\,(1\otimes P)\,I[N]\,P^{-1},
\end{equation}
because $\alpha(I_i)$ acts on $N$ as $PI_iP^{-1}$. All this holds with coefficients in
$\kb(\car^*)$. For an element $z=\sum_sz_s\otimes q_s$ of $Z(U_{\kb})\otimes\kb(\car^*)$ we write
$\ev_Y(z)=\sum_s\ev_Y(z_s)q_s(Y)$, a rational function of $Y$.

\begin{lemma}\label{lem:loop}
Let $\pth$ be a closed path and let $E_\pth(Y)$ be a spectral projector as
in~\eqref{eq:projector}.
\begin{enumerate}
\item There are an invariant column $I$ and an invariant row $\Lambda$ for $W_\pth$ such that
$\ev_Y(\Lambda E_\pth(Y)I)$ is not the zero function. For such a choice put $I_Y=E_\pth(Y)I$ and
\begin{equation}\label{eq:Fdef}
    F_\pth(Y)=\frac{\ev_Y\big(\Lambda\,a_\pth(I_Y)\big)}{\ev_Y\big(\Lambda\,I_Y\big)} ,
\end{equation}
a rational function on $\car^*$ with coefficients in $\kb$.
\item In every reduction with $p$ large and for every $u\in X/pX$ the function $F_\pth$ is defined
at $y=t+u$, and $c_\pth(y)=F_\pth(y)$. Consequently $F_\pth$ is not zero, and it depends neither
on the choices of $z_0$, $N_0$, $I$ and $\Lambda$ nor on the choice of the diagonal blocks of the
original labels.
\item The function $F_\pth$ does not change if $\alpha$ and all the blocks $a_b$ are replaced by
their conjugates $\Ad(g)^{-1}\alpha\Ad(g)$ and $\Ad(g)^{-1}a_b\Ad(g)$ by an element
$g\in S(\kb)$.
\item For $w\in\W$ we have $F_{w\pth}(wY)=F_\pth(Y)$.
\item For $\sigma\in\Gk$ we have $F_{\sigma\pth}(\sigma Y)=\sigma\big(F_\pth(Y)\big)$ for all
$Y\in\car^*$ at which $F_\pth$ is defined.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), let $\lambda$ be admissible. Since the path is closed, the path copy in
$W_\pth\otimes L_\lambda$ is isomorphic to $L_\lambda$. Let $\iota\colon L_\lambda\to
W_\pth\otimes L_\lambda$ be an isomorphism onto it and $\pi$ a homomorphism with $\pi\iota=\id$.
The homomorphisms $L_\lambda\to W_\pth\otimes L_\lambda$ are the invariants of $\s_{\kb}$ in
$W_\pth\otimes\End(L_\lambda)$. The map $U_{\kb}\to\End(L_\lambda)$ is surjective and commutes with
the adjoint action, and $U_{\kb}$ is a sum of finite-dimensional modules for this action. By
complete reducibility $\iota$ is the evaluation of an invariant column $I$, and in the same way
$\pi$ is the evaluation of an invariant row $\Lambda$. The denominators in~\eqref{eq:projector} do
not vanish at $\lambda+\rho$, and $E_\pth(\lambda+\rho)$ evaluates to the identity on the path
copy. Hence $\Lambda E_\pth(\lambda+\rho)I$ acts on $L_\lambda$ by $\pi\iota=\id$, that is,
$\ev_Y(\Lambda E_\pth(Y)I)$ takes the value $1$ at $Y=\lambda+\rho$. The numerator
of~\eqref{eq:Fdef} makes sense because $a_\pth(I_Y)$ is an invariant column.

For~(2), fix a reduction with $p$ large, in which the finitely many elements and identities above
are retained. The denominators which occur are nonzero polynomials, and they do not vanish at
$y=t+u$ since the $t_i$ are algebraically independent. Write $Z=Z_C(y)_{\Kx}$. An invariant
element of $W_\pth\otimes U_{\kb}$ or of $\End(W_\pth)\otimes U_{\kb}$ is annihilated by the
divided powers of the operators by which the root vectors act, and this holds over the ring of
definition. As in the proof of Lemma~\ref{lem:Veld}, its reduction is therefore invariant under
the group $S$ over $\kk$, hence under the points of $S$ with values in any $\kk$-algebra. This
applies to $I$ and to $E_\pth(y)$, hence to $I_y$. Consequently the image of $I_y$ under the
extension of the aligned map $a_\pth\Ad(g)^{-1}\Ad(g_x)$ is the reduction of $a_\pth(I_Y)$ at
$Y=y$. By~\eqref{eq:columneval}, applied to the aligned data and to $P_y$, its
evaluation on $Z$ is the product of the evaluation of the aligned map, of $1\otimes P_y$, of
$I_y[Z]$ and of $P_y^{-1}$. Now $I_y[Z]=E_\pth(y)[Z]\,I[Z]$ is a homomorphism from $Z$ to
$W_\pth\otimes Z$ with values in the path copy, which is the image of
$J_\pth\colon Z\to W_\pth\otimes Z$ because the path is closed. Since $Z$ is absolutely simple,
$I_y[Z]=\kappa J_\pth$ for some $\kappa\in\Kx$. Using~\eqref{eq:pathmatrix} we obtain
\[
    \Lambda[Z]\,a_\pth(I_y)[Z]=\kappa\,c_\pth(y)\,\Lambda[Z]\,J_\pth
    =c_\pth(y)\,\Lambda[Z]\,I_y[Z] .
\]
The central elements $\Lambda a_\pth(I_y)$ and $\Lambda I_y$ act on $Z$ by their Harish-Chandra
values at $y$. Therefore $\ev_y(\Lambda a_\pth(I_y))=c_\pth(y)\,\ev_y(\Lambda I_y)$, and the second
factor is not zero, which gives $c_\pth(y)=F_\pth(y)$. By~\eqref{eq:bounds} the coefficients of the
steps are not zero, because the polynomials $D_e$ are not zero. Hence $F_\pth\neq0$. Two distinct
rational functions over $\kb$ have distinct values at $t+u$ in the reductions with $p$ large,
again because the $t_i$ are algebraically independent. This gives the independence of the
choices, since $c_\pth(y)$ involves none of them, and the coefficients of the original steps do
not depend on the diagonal blocks, as we saw in Subsection~\ref{ssec:step}.

For~(3), the conjugated map of the path is $\Ad(g)^{-1}a_\pth\Ad(g)$. Since $I_Y$ is invariant
under $S$, the image of $I_Y$ under its extension is $\Ad(g)^{-1}a_\pth(I_Y)$, and since $\Lambda$
is invariant, contracting with $\Lambda$ gives the image of the central element
$\Lambda a_\pth(I_Y)$ under $\Ad(g)^{-1}$, which is this element itself.

For~(4), we have $W_{w\pth}=W_\pth$ and $a_{w\pth}=a_\pth$, and the partial sums of $w\pth$ are the
$w\eta_j$. The sets $\Theta_j$ are stable under $\W$ and $q_{w\nu}(wY)=q_\nu(Y)$ by the invariance
of the Harish-Chandra values. Reindexing the product in~\eqref{eq:projector} shows that the
projector of $w\pth$ at $wY$, formed with the same $z_0$, is $E_\pth(Y)$. With the same column and
row, the two central elements in~\eqref{eq:Fdef} for $w\pth$ at $wY$ are those for $\pth$ at $Y$,
and their Harish-Chandra values at $wY$ and at $Y$ agree.

For~(5), we transport all the structures by the semilinear automorphism
$\tilde\sigma=\Ad(g_\sigma)\sigma$ of Subsection~\ref{ssec:added}. It commutes with $\alpha$ up to
conjugation by $g_\sigma$, it maps a module of type $b$ to a module of type $\sigma b$, the block
$a_b$ to the conjugate of $\sigma(a_b)$ by $g_\sigma$, invariant columns and rows for $\pth$ to
invariant columns and rows for $\sigma\pth$, the projector of $\pth$ formed with $z_0$ at $Y$ to
that of $\sigma\pth$ formed with $\tilde\sigma(z_0)$ at $\sigma Y$, and it satisfies
$\ev_{\sigma Y}(\tilde\sigma z)=\sigma(\ev_Y(z))$. Hence $\sigma(F_\pth(Y))$ is the value at
$\sigma Y$ of the function of the path $\sigma\pth$ computed with the conjugates by $g_\sigma$ of
$\alpha$ and of the blocks $\sigma(a_b)$. By~(3) we may remove the conjugation. For an added
label, $\sigma(a_b)=a_{\sigma b}$ by Lemma~\ref{lem:added}. For an original label, $\sigma(a_b)$
is obtained from a diagonal block of type $\sigma b$, as we saw in Subsection~\ref{ssec:added},
and by~(2) the function does not depend on which diagonal block is used. Hence the value is
$F_{\sigma\pth}(\sigma Y)$.
\end{proof}

\subsection{Normalisation of the added steps}\label{ssec:normalise}
By a \emph{divisor} we mean a divisor on the affine space $\car^*$ over $\kb$, that is, a
combination with integer coefficients of irreducible hypersurfaces. We write $\divi a$ for the
divisor of a nonzero rational function $a$ and $\ord_H$ for the multiplicity along $H$. In a
reduction, the value
$\theta(t+u)$ of a polynomial $\theta$ on $\car^*$ over $\kk$ is an element of $\Ox$ with constant
term $\theta(u)$, and it is not zero if $\theta\neq0$, because the $t_i$ are algebraically
independent over $\kk$. Hence a nonzero rational function $F$ on $\car^*$ over $\kb$ has a value
$F(t+u)\in\Kx^\times$ for every $u\in X/pX$, in every reduction with $p$ large.

\begin{lemma}\label{v2:const}
Let $F$ be a nonzero rational function on $\car^*$ over $\kb$ such that, in every reduction with
$p$ large, $F(t+u)$ lies in $\Ox$ for every $u\in X/pX$. Then $F$ is a polynomial. If moreover
these elements $F(t+u)$ are units of $\Ox$, then $F$ is constant.
\end{lemma}

\begin{proof}
Write $F$ as a quotient of two coprime polynomials $F_1$ and $F_2$ over $\kb$, and suppose that
$F_2$ is not constant. Then there is a point $Y_0$ with coordinates in $\kb$ at which $F_2$
vanishes and $F_1$ does not. By the test of Subsection~\ref{ssec:modsetting} there is a completely
split reduction with $p$ large in which $Y_0$ reduces to a point $u\in X/pX$ with $F_2(u)=0$ and
$F_1(u)\neq0$. Then $F_1(t+u)$ is a unit of $\Ox$ and $F_2(t+u)$ is not, so that $F(t+u)$ does not
lie in $\Ox$, a contradiction. The second assertion follows from the first one, applied to $F$
and to $F^{-1}$.
\end{proof}

\begin{lemma}\label{lem:normalise}
Let $e=(b,\beta)$ be an added step.
\begin{enumerate}
\item There is a nonzero polynomial function $f_e$ on $\car^*$ over $\kb$, unique up to a nonzero
constant factor, such that in every reduction with $p$ large the quotient
$\widehat c_e(y)=c_e(y)/f_e(y)$ is a unit of $\Ox$ for every $u\in X/pX$.
\item The polynomial $f_e$ divides the pairing polynomial $D_e$.
\item For $w\in\W$ and $\sigma\in\Gk$ the polynomial functions $Y\mapsto f_e(w^{-1}Y)$ and
$Y\mapsto\sigma\big(f_e(\sigma^{-1}Y)\big)$ have the property of~\emph{(1)} for the steps $we$ and
$\sigma e$ respectively.
\end{enumerate}
\end{lemma}

\begin{proof}
We close a multiple of the step by an original path, and we show that the function of the
resulting closed path is, up to a constant, a product of translates of one polynomial, which is
$f_e$. Let $N_1\geq1$ be an integer with $N_1\beta\in X_0$, let $\pth_0$ be an original path of
weight $-N_1\beta$, and let $\pth$ be the closed path which consists of $N_1$ copies of $e$
followed by $\pth_0$. Put $F=F_\pth$, and let the translation $\tau_\beta$ act on functions by
$(\tau_\beta a)(Y)=a(Y+\beta)$ and on divisors accordingly, so that
$\tau_\beta\divi a=\divi\tau_\beta a$. In a reduction with $p$ large the coefficients of the steps
of $\pth_0$ are units. Hence Lemma~\ref{lem:loop}(2) gives, for every $u\in X/pX$,
\begin{equation}\label{eq:divconstraints}
    F(t+u)=\upsilon_u\prod_{i=0}^{N_1-1}c_e(t+u+i\beta)
\end{equation}
with a unit $\upsilon_u$ of $\Ox$. By~\eqref{eq:bounds} the right-hand side lies in $\Ox$, so that
$F$ is a polynomial by Lemma~\ref{v2:const}.

We first prove a criterion: \emph{every nonzero polynomial $f$ such that the product of the
$\tau_\beta^if$ with $0\leq i<N_1$ is a constant multiple of $F$ has the property
of~\emph{(1)}}. In a reduction with $p$ large this relation is retained and $p>N_1$. Let $\pp$ be
a prime of height one of $\Ox$ and
$u\in X/pX$, and let $\omega(n)$ be the difference of the multiplicities of $\pp$ in
$c_e(t+u+n\beta)$ and in $f(t+u+n\beta)$. It only depends on $n$ modulo $p$.
By~\eqref{eq:divconstraints}, applied to the parameters $u+n\beta$, the sum of $N_1$ consecutive
values of $\omega$ is zero. Subtracting two consecutive sums gives $\omega(n+N_1)=\omega(n)$.
Since $N_1$ is prime to $p$, the function $\omega$ is constant, and then it is zero. Hence
$c_e(y)$ and $f(y)$ have the same divisor in the factorial ring $\Ox$, and their quotient is a
unit.

It remains to find such a polynomial, that is, \emph{an effective divisor $G$ such that}
\begin{equation}\label{eq:divisor}
    G+\tau_\beta G+\dots+\tau_\beta^{N_1-1}G=\divi F .
\end{equation}
Let $H$ be an irreducible hypersurface with equation $h$. If $\tau_\beta^nH=H$ for some
$n\neq0$, then $h(Y+n\beta)$ is a constant multiple of $h(Y)$, the constant is $1$ by comparing
the terms of highest degree, and the polynomial $s\mapsto h(Y+s\beta)-h(Y)$ vanishes at all
multiples of $n$, hence identically. Thus either the hypersurfaces $\tau_\beta^nH$, $n\in\Z$, are
pairwise distinct, or $\tau_\beta H=H$. A divisor $G$ is given by the functions
$g(n)=\ord_H(\tau_\beta^nG)$, for one hypersurface $H$ in each orbit of $\tau_\beta$. With
$\varphi(n)=\ord_H(\tau_\beta^nF)$ the condition~\eqref{eq:divisor} reads
\begin{equation}\label{eq:recurrence}
    g(n)+g(n+1)+\dots+g(n+N_1-1)=\varphi(n)
    \qquad(n\in\Z).
\end{equation}
For each orbit we must find a solution $g$ with values in the nonnegative integers, of finite
support if the orbit is infinite and constant if $\tau_\beta H=H$. On the orbits which do not meet
the support of $\divi F$ we take $g=0$.

In a reduction, the definition of $t$ gives $t_i=-s_i^p$ with $s_i=\sum_{k\geq0}x_i^{p^k}$, and
the $s_i$ form a system of parameters of $\Ox$. Since $\kk$ is perfect, there is an isomorphism of
rings
$\Phi\colon\kk[[T_1,\dots,T_l]]\to\Ox$ which sends
$\sum_{\underline a}k_{\underline a}T^{\underline a}$ to
$\sum_{\underline a}k_{\underline a}^{1/p}(-s)^{\underline a}$. Since $p$ is odd, every polynomial
$\theta$ on $\car^*$ over $\kk$ satisfies, in the coordinates given by the simple coroots $h_i$,
\begin{equation}\label{eq:pthpower}
    \theta(t+u)=\Phi\big(\theta(u+T)\big)^p .
\end{equation}
If $u$ is a smooth point of the hypersurface $\theta=0$, the series $\theta(u+T)$ has no constant
term and a nonzero linear part, so that $\Phi(\theta(u+T))$ is a prime element of $\Ox$.

Suppose first that the hypersurfaces $\tau_\beta^nH$ are pairwise distinct. Then $\varphi$
vanishes outside an interval $[n_1,n_2]$. For $n_1-N_1\leq n\leq n_2+1$ write
$\tau_\beta^nF=h^{\varphi(n)}R_n$ with a polynomial $R_n$ which $h$ does not divide, and let $Y_0$
be a smooth point of $H$ at which none of these $R_n$ vanishes. Take a completely split reduction
with $p$ large in which these
identities are retained and $Y_0$ reduces to a point $u$ with the same properties, and put
$\varpi=\Phi(h(u+T))$. By~\eqref{eq:pthpower} the element $F(t+u+n\beta)$ is the product of
$\varpi^{p\varphi(n)}$ and of the unit $R_n(t+u)$. Let $o(n)\geq0$ be the multiplicity of the
prime element $\varpi$ in $c_e(t+u+n\beta)$. By~\eqref{eq:divconstraints}, applied to the
parameters $u+n\beta$, we have
\[
    o(n)+o(n+1)+\dots+o(n+N_1-1)=p\,\varphi(n)
    \qquad(n_1-N_1\leq n\leq n_2+1).
\]
For $n=n_1-N_1$ and for $n=n_2+1$ the right-hand side is zero, so that $o$ vanishes at the $N_1$
integers on either side of $[n_1,n_2]$. Hence the function $g$ which is $o/p$ on $[n_1,n_2]$ and
zero elsewhere satisfies~\eqref{eq:recurrence} for all $n$. Its values are integers,
because~\eqref{eq:recurrence} expresses $g(n)$ through $\varphi(n)$ and the values of $g$ at
larger arguments, and $g$ vanishes beyond $n_2$.

Suppose now that $\tau_\beta H=H$, so that $h(Y+\beta)=h(Y)$ and $\varphi$ is constant. We must
show that $N_1$ divides $\varphi$, and then $g=\varphi/N_1$ is a solution. Write $F=h^\varphi R$
with a polynomial $R$ which $h$ does not divide, and let $Y_0$ be a smooth point of $H$ with
$R(Y_0)\neq0$. For positive integers $d_1$ and $d_2$ whose sum is the degree of $h$, the equation
$h=h_1h_2$ for polynomials $h_1$ and $h_2$ of degrees at most $d_1$ and $d_2$ is a system of
polynomial equations in the coefficients of $h_1$ and $h_2$. Since $h$ is irreducible, this system
has no solution in $\kb$, and by the Nullstellensatz the constant $1$ is a combination, with
polynomial coefficients, of the polynomials which define the system. We include these identities,
for all pairs $(d_1,d_2)$, and a nonzero coefficient of $h$ of highest degree in the finite data.
Take a
completely split reduction with $p$ large in which the identities above are retained and $Y_0$
reduces to a smooth point $u$ of the reduction of $H$ with $R(u)\neq0$. The reduction of $h$,
which we denote again by $h$, has the same degree, and the reduced systems have no solution in
$\kk$. Hence $h$ is irreducible over $\kk$. Put $\varpi=\Phi(h(u+T))$, so that
$h(t+u+n\beta)=h(t+u)=\varpi^p$ for all $n$.

We claim that \emph{the prime element $\varpi$ does not divide $R(t+u+n\beta)$}. Suppose that it
does, and put $\theta(Y)=R(Y+n\beta)$. By~\eqref{eq:pthpower} the element $\varpi$ divides
$\Phi(\theta(u+T))$, so that $h(u+T)$ divides $\theta(u+T)$ in $\kk[[T]]$. The completion of the
local ring of $u$ is faithfully flat over it, so that $h$ divides $\theta$ in this local ring, and
then in the polynomial ring, because $h$ is irreducible and vanishes at $u$. Hence
$h(Y)=h(Y-n\beta)$ divides $R$, which contradicts $R(u)\neq0$. By the claim the multiplicity of
$\varpi$ in $F(t+u+n\beta)$ is $p\,\varphi$ for every $n$. Let $o(n)$ be the multiplicity of
$\varpi$ in $c_e(t+u+n\beta)$. It only depends on $n$ modulo $p$, and
by~\eqref{eq:divconstraints} the sum of $N_1$ consecutive values of $o$ is $p\,\varphi$. As above
$o$ is constant. Thus $N_1o=p\,\varphi$, and $N_1$ divides $\varphi$.

A polynomial $f_e$ whose divisor is the divisor $G$ obtained in this way satisfies the hypothesis
of the criterion by~\eqref{eq:divisor}, which gives the existence in~(1). If $f_1$ and $f_2$ both
have the property of~(1), then $f_1(t+u)/f_2(t+u)$ is a unit of $\Ox$ for all $u$ in all
reductions with $p$ large, and $f_1/f_2$ is constant by Lemma~\ref{v2:const}. In particular every
polynomial with the property of~(1) satisfies the hypothesis of the criterion. For~(2), the
polynomial $D_e$ is not zero by the choice of the added blocks, and by~\eqref{eq:bounds} the value
$D_e(y)/f_e(y)=c'_e(y)\,\widehat c_e(y)$ lies in $\Ox$, so that $D_e/f_e$ is a polynomial by the
same lemma. For~(3), the path $w\pth$ consists of $N_1$ copies of
$we$ followed by the original path $w\pth_0$, and by Lemma~\ref{lem:loop}(4) the product of the
translates of $f(Y)=f_e(w^{-1}Y)$ by the multiples $iw\beta$ with $0\leq i<N_1$ is a constant
multiple of $F_\pth(w^{-1}Y)=F_{w\pth}(Y)$. Hence the criterion, for the step $we$ and the closed
path $w\pth$, applies to $f$. For $\sigma$ the argument is the same, with
Lemma~\ref{lem:loop}(5).
\end{proof}

For an original step $e$ we put $f_e=1$. Thus every step has a \defn{normalising polynomial}
$f_e$, which for an added step is determined up to a constant factor, and a \defn{normalised
coefficient} $\widehat c_e(y)=c_e(y)/f_e(y)$, which is a unit of $\Ox$. For a path $\pth$ we put
$\widehat c_\pth(y)=\prod_j\widehat c_{e_j}(y+\eta_{j-1})$, and for a step $e=(b,\chi)$
\[
    \widehat K_e=\prod_{i=0}^{p-1}\widehat c_e(y+i\chi)\in\Ox^\times ,
\]
which for an original step is the element $K_e$ of Lemma~\ref{lem:cycle}. Like $K_e$, the product
$\widehat K_e$ does not depend on the integral family. For a closed path $\pth$ the rational
function
\begin{equation}\label{eq:Fhat}
    \widehat F_\pth=F_\pth(Y)\prod_{j=1}^{l}f_{e_j}(Y+\eta_{j-1})^{-1}
\end{equation}
takes the value $\widehat c_\pth(t+u)$ at $t+u$, by Lemma~\ref{lem:loop}(2), in every reduction
with $p$ large and for every $u$. This value is a unit of $\Ox$, so that $\widehat F_\pth$ is a
nonzero constant by Lemma~\ref{v2:const}. It depends on the choice of the normalising polynomials
through a constant factor.

\subsection{Commutation of the steps}\label{ssec:swap}

\begin{lemma}\label{lem:swap}
Fix a reduction with $p$ large.
\begin{enumerate}
\item For all steps $e=(b,\chi)$ and $e'=(b',\chi')$ and all $y=t+u$ we have
\[
    \widehat c_e(y)\,\widehat c_{e'}(y+\chi)=\widehat c_{e'}(y)\,\widehat c_e(y+\chi').
\]
\item For every step $e$ the unit $\widehat K_e$ does not depend on $u$.
\item For every closed path $\pth=(e_1,\dots,e_l)$ which belongs to the finite data we have
\begin{equation}\label{eq:relation}
    \prod_{j=1}^{l}\widehat K_{e_j}=\widehat F_\pth^{\,p} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $e$ and $e'$ be two steps and $\pth_1$ a path of weight $-\chi-\chi'$, which we include in the
finite data. The paths $(e,e',\pth_1)$ and $(e',e,\pth_1)$ are closed, and their normalised
products differ only in the first two factors. Hence
\begin{equation}\label{eq:swapratio}
    \frac{\widehat c_e(y)\,\widehat c_{e'}(y+\chi)}{\widehat c_{e'}(y)\,\widehat c_e(y+\chi')}
    =\kappa_{e,e'},
    \qquad
    \kappa_{e,e'}=\frac{\widehat F_{(e,e',\pth_1)}}{\widehat F_{(e',e,\pth_1)}} ,
\end{equation}
where $\kappa_{e,e'}$ is the reduction of a nonzero constant of $\kb$, independent of $u$, and
$\kappa_{e',e}=\kappa_{e,e'}^{-1}$. Write $\widehat K_e^{(u)}$ to indicate the dependence on $u$.
Multiplying~\eqref{eq:swapratio} over the parameters $y+i\chi$ with $0\leq i<p$, the factors which
involve $e'$ cancel, because the parameters $y+i\chi$ and $y+(i+1)\chi$ run through the same set,
and we obtain
\begin{equation}\label{eq:swappower}
    \kappa_{e,e'}^{\,p}=\frac{\widehat K_e^{(u)}}{\widehat K_e^{(u+\chi')}} .
\end{equation}
If $e$ is original, the right-hand side is $1$ by Lemma~\ref{lem:cycle}(2), hence
$\kappa_{e,e'}=1$ in $\kk$, and also $\kappa_{e',e}=1$. Then~\eqref{eq:swappower} for the pair
$(e',e)$ shows that $\widehat K_{e'}^{(u+\chi)}=\widehat K_{e'}^{(u)}$ for every step $e'$ and
every extremal weight $\chi$ of an original label. These weights generate $X_0$, which maps onto
$X/pX$ as soon as $p$ does not divide the index of $X_0$ in $X$. This proves~(2).
Now~\eqref{eq:swappower} gives $\kappa_{e,e'}=1$ for all pairs of steps, which is~(1).

For~(3), by~(1) the product $\widehat c_\pth(y)$ of a path does not change when two consecutive
steps are exchanged, hence when the steps are permuted. Let $\pth$ be closed. The path $\pth^p$
returns to $y$ after each copy of $\pth$, so that $\widehat c_{\pth^p}(y)=\widehat c_\pth(y)^p$,
and this is the reduction of $\widehat F_\pth^{\,p}$. Permuting the steps of $\pth^p$ we obtain
the path which consists of $p$ copies of $e_1$, followed by $p$ copies of $e_2$, and so on. Each
group of $p$ equal steps starts at a parameter congruent to $y$ modulo $pX$, and contributes
$\widehat K_{e_j}$.
\end{proof}

\subsection{Normalised intertwiners at the origin}\label{ssec:normalised}
The units $\widehat K_e$ of the steps on one added label are compared in
Subsection~\ref{ssec:root} by means of representatives in $S(\kk)$ of the elements of $\W$. For
this purpose we consider the data conjugated by the points of $S(\kk)$, we normalise their
intertwiners to determinant one, and we specialise them at $x=0$.

We fix a reduction with $p$ large. In this subsection $\alpha$, $a_b$ and $a'_b$ denote the
normalised data of Subsections~\ref{ssec:modsetting} and~\ref{ssec:step}, for all labels
$b\in\Bl$, and $e=(b,\chi)$ is an arbitrary step. For $n\in S(\kk)$ we use the conjugated data
$\alpha_n$, $a_{b,n}$ and $a'_{b,n}$ of~\eqref{eq:conjdata}, aligned by means of the element
$h(n,x)$ of Lemma~\ref{lem:align}, so that the aligned automorphism is $\alpha_n\Ad(h(n,x))$. By
Subsection~\ref{rem:family} and Proposition~\ref{prop:integral} there is, for every $n$, an
integral family of intertwiners $P_y(n)$ for this automorphism on the modules $Z_C(y)$, for all
chambers $C$ and all $y=t+u$, and it is unique up to units of $\Ox$. We write $c_e(y;n)$ for the
coefficients of the aligned conjugated blocks defined by~\eqref{eq:edge} with this family. For
$n=1$ these are the aligned data and the coefficients $c_e(y)$ considered so far.

By Subsection~\ref{rem:family} the results of Section~\ref{sec:verma} hold for the conjugated
data, and the pairing polynomials are the same, so that~\eqref{eq:bounds} holds for them. The
proof of Lemma~\ref{lem:loop}(2) also applies to the conjugated data: since columns and rows are
invariant under the points of $S$, the central elements which occur in it are those
of~\eqref{eq:Fdef}, so that the products of the coefficients $c_e(y;n)$ along a closed path
$\pth$ are again the values of $F_\pth$. Hence~\eqref{eq:divconstraints} holds for the conjugated
data, and the criterion in the proof of Lemma~\ref{lem:normalise}, whose hypothesis only concerns
$f$ and $F_\pth$, shows that the polynomials $f_e$ normalise the coefficients of the conjugated
data as well. Thus the quotient $c_e(y;n)/f_e(y)$ is a unit of $\Ox$ for every added step $e$.
For the original steps, where $f_e=1$, this is part of Proposition~\ref{prop:integral} for the
conjugated data.

The scalars at our disposal in the family $P_y(n)$ are removed as follows. Let
$\delta=p^{|\Sigma^+_{C_0}|}$ be the rank of the $\Ox$-modules $Z_C(y)$, and let $\Ox^\flat$ be
the union of the rings $\kk[[x_1^{1/p^i},\dots,x_l^{1/p^i}]]$ for $i\geq0$, which is the perfect
closure of $\Ox$. Every unit of $\Ox$ has a unique $\delta$th root in $\Ox^\flat$, the evaluation
at $x=0$ extends to $\Ox^\flat$, and so do the automorphisms of $\Ox$ defined by the elements of
$\W$. We put
\[
    \tilde P_y(n)=\big(\det P_y(n)\big)^{-1/\delta}\,P_y(n),
    \qquad
    \tilde c_e(y;n)=c_e(y;n)\,\Big(\frac{\det P_{y+\chi}(n)}{\det P_y(n)}\Big)^{1/\delta} .
\]
The matrix $\tilde P_y(n)$ has determinant one. Since the intertwiners form a line and $\delta$ is
a power of $p$, it is the only intertwiner of determinant one with entries in the perfect closure
of $\Kx$. In particular it does not depend on the choice of the integral family. Since transport to
another chamber is a conjugation, the matrices $\tilde P_y(n)$ of the different chambers are
transported into each other, and $\tilde c_e(y;n)$ is the coefficient of~\eqref{eq:edge} computed
with them.

We write $\bar Z_C(u)=Z_C(y)\otimes_{\Ox}\kk$ for the baby Verma module of $p$-character zero and
highest weight $u-\rho_C$ over $\kk$, with the same generator $m$ and the same basis of monomials.
It is a module over the reduced enveloping algebra $U_0(\s)=U_x(\s)\otimes_{\Ox}\kk$. We define
\[
    P_{C,u}(n)=\tilde P_y(n)\big|_{x=0},
    \qquad
    q_e(u;n)=\frac{\tilde c_e(y;n)}{f_e(y)}\Big|_{x=0}\in\kk^\times,
\]
and we write $P_{C,u}=P_{C,u}(1)$ and $q_e(u)=q_e(u;1)$. Thus $P_{C,u}(n)$ is an automorphism of
determinant one of the vector space $\bar Z_C(u)$, and the value of $\tilde c_e(y;n)$ at $x=0$ is
$f_e(u)\,q_e(u;n)$. The scalar $q_e(u;n)$ depends on the choice of the normalising polynomial
$f_e$ through a constant factor, and the results of this subsection hold for every choice. Since
$h(n,0)=1$, the aligned automorphism specialises to $\alpha_n$ at $x=0$, and~\eqref{eq:Py} gives
\begin{equation}\label{eq:wallPn}
    P_{C,u}(n)\,\rho(a)=\rho(\alpha_n(a))\,P_{C,u}(n)
    \qquad(a\in U(\s_{\kk})).
\end{equation}
Let $\pth=(e_1,\dots,e_l)$ be a closed path which belongs to the finite data. The determinants
cancel in the product of the $\tilde c_e$ along $\pth$ and along $p$ equal steps. By
Lemma~\ref{lem:loop}(2) and by~\eqref{eq:Fhat} the first product is
$\widehat F_\pth\prod_jf_{e_j}(y+\eta_{j-1})$, and the second one is the product of $\widehat K_e$
and of the $f_e(y+i\chi)$. Dividing by the polynomials and setting $x=0$ we get, for $n=1$,
\begin{equation}\label{eq:wallproducts}
    \prod_{j=1}^{l}q_{e_j}(u+\eta_{j-1})=\widehat F_\pth,
    \qquad
    \prod_{i=0}^{p-1}q_e(u+i\chi)=\widehat K_e(0),
\end{equation}
where $\widehat F_\pth$ stands for its reduction.

For a simple root $\gamma$ of a chamber $C$ and $C'=s_\gamma C$, we denote by
$\vartheta\colon\bar Z_{C'}(u)\to\bar Z_C(u)$ and $\vartheta'\colon\bar Z_C(u)\to\bar Z_{C'}(u)$
the specialisations at $x=0$ of the homomorphisms of Lemma~\ref{lem:babyverma}(1), which send the
generators to $f_\gamma^{p-1}m$ and to $e_\gamma^{p-1}m$. For $w\in\W$ we fix a representative
$\dot w\in S(\kk)$ in the normaliser of $T_\car$. The automorphism $\Ad(\dot w)$ maps $\bbb_C$ onto
$\bbb_{wC}$ and the character $u-\rho_C$ to $wu-\rho_{wC}$, and it preserves the $p$-character
zero. Hence there is a $\kk$-linear bijection
\[
    \tau\colon\bar Z_C(u)\to\bar Z_{wC}(wu),
    \qquad
    \tau(am)=\Ad(\dot w)(a)\,m\quad(a\in U(\s_{\kk})),
\]
which satisfies $\tau\rho(a)=\rho(\Ad(\dot w)a)\tau$. The choice of the representatives is
arbitrary, and the statements below which involve them hold for every choice.

\begin{lemma}\label{lem:transport}
Let $p$ be large, $n\in S(\kk)$, $C$ a chamber, $u\in X/pX$ and $e=(b,\chi)$ a step.
\begin{enumerate}
\item Let $h'\in S(\Ox)$ be such that $h'(0)=1$ and $\phi_n(x)=\Ad(h')x$. If the conjugated data are
aligned by $h'$ in place of $h(n,x)$, the matrix $\tilde P_y(n)$ is multiplied on the right by an
automorphism of $Z_C(y)\otimes\Ox^\flat$ which is the identity at $x=0$, and $\tilde c_e(y;n)$ is
multiplied by a unit of $\Ox^\flat$ with value $1$ at $x=0$. In particular $P_{C,u}(n)$ and
$q_e(u;n)$ do not change.
\item With the notation above,
$P_{C,u}(n)\,\vartheta=\vartheta\,P_{C',u}(n)$ and $P_{C',u}(n)\,\vartheta'=\vartheta'\,P_{C,u}(n)$.
\item For $w\in\W$ we have $\tau\,P_{C,u}(\dot w)=P_{wC,wu}(1)\,\tau$. Moreover
$\tilde c_e(t+u;\dot w)$ is the product of the image under $w$ of $\tilde c_{we}(t+wu;1)$ and of a
unit of $\Ox^\flat$ with value $1$ at $x=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1) put $s=h(n,x)^{-1}h'$. By Lemma~\ref{lem:align} it is a point of $T_\car(\Ox)$ with
$s(0)=1$. The automorphism $\Ad(s)$ fixes $\car$ and multiplies each root vector by the value of
the root at $s$, so that it preserves the $p$-character $x$, the subalgebra $\bbb_C$ and its
character $y-\rho_C$. Hence $am\mapsto\Ad(s)(a)m$ is a well-defined automorphism $\Upsilon_s$ of
the $\Ox$-module $Z_C(y)$ with $\Upsilon_s\rho(a)=\rho(\Ad(s)a)\Upsilon_s$. It is diagonal in the
basis of monomials, with diagonal entries products of values of roots at $s^{-1}$, which are units
with value $1$ at $x=0$. The new aligned automorphism is $\alpha_n\Ad(h(n,x))\Ad(s)$, and
$P_y(n)\Upsilon_s$ is an integral intertwiner for it. Hence the new matrix of determinant one is
$\tilde P_y(n)\,\Upsilon_s\,(\det\Upsilon_s)^{-1/\delta}$. For the coefficient we may assume that
$C$ makes $\chi$ highest and that $j(m)=v_\chi\otimes m$. The new aligned block is the old one
composed with $\Ad(s)$, and its evaluation on $Z_C(y)$ is the old evaluation composed with
$\rho_{W_b}(s)\otimes1$. Moreover
$(\rho_{W_b}(s)\otimes\Upsilon_s)\,j=\chi(s)\,j\,\Upsilon_s$, because both sides are semilinear for
$\Ad(s)$ and they agree on $m$. Inserting this into~\eqref{eq:edge} shows that the coefficient
computed with the family $P_y(n)\Upsilon_s$ is $\chi(s)\,c_e(y;n)$. Hence $\tilde c_e(y;n)$ is
multiplied by $\chi(s)$ and by a $\delta$th root of a quotient of determinants of operators
$\Upsilon_s$, and all these factors are units with value $1$ at $x=0$.

For~(2) let $\vartheta_x\colon Z_{C'}(y)\to Z_C(y)$ be the homomorphism of
Lemma~\ref{lem:babyverma}(1) which specialises to $\vartheta$. Over $\Kx$ it is an isomorphism,
and the intertwiner of the chamber $C'$ is the transport $\vartheta_x^{-1}P_y(n)\vartheta_x$ of
that of $C$. Hence $P_y(n)\vartheta_x=\vartheta_xP_y(n)$, where the two intertwiners are those of
$C$ and of $C'$. They are integral and have the same determinant, so that the same identity holds
for the matrices of determinant one, and we specialise it at $x=0$. The argument for $\vartheta'$
is the same.

For~(3) we start from the data with $n=1$ and apply to them the automorphism of $\Ox$ defined by
$w$, and then transport of structure by $\Ad(\dot w)$. This automorphism, which we denote by the
same letter $w$, maps $x$ to $wx$, hence $t$ to $wt$. Let $h^w\in S(\Ox)$ be the image of $h(x)$
under $w$, so that $\phi(wx)=\Ad(h^w)(wx)$, and let $Z^w$ be the module obtained from
$Z_{wC}(t+wu)$ by the base change $w\colon\Ox\to\Ox$. It has $p$-character $wx$, and its generator
$m$ is annihilated by $\n_{wC}$ and has weight $wt+wu-\rho_{wC}=w(t+u-\rho_C)$. If we let
$a\in U(\s_{\kk})$ act on $Z^w$ as $\Ad(\dot w)a$, we obtain a module with $p$-character $x$ in
which $m$ is annihilated by $\n_C$ and has weight $t+u-\rho_C$. By the universal property of
$Z_C(t+u)$ there is an $\Ox$-linear map
\[
    \tau_x\colon Z_C(t+u)\to Z^w,
    \qquad
    \tau_x(am)=\Ad(\dot w)(a)\,m ,
\]
which is bijective because it maps the basis of monomials to a basis, and which specialises to
$\tau$ at $x=0$. Let $P^w$ be the image under $w$ of the integral intertwiner $P_{t+wu}(1)$ of the
chamber $wC$. It is an automorphism of $Z^w$ with $P^w\rho(a)=\rho(\alpha\Ad(h^w)a)P^w$, and
therefore
\begin{align*}
    \tau_x^{-1}P^w\tau_x\,\rho(a)
    &=\rho\big(\Ad(\dot w)^{-1}\alpha\Ad(h^w)\Ad(\dot w)a\big)\,\tau_x^{-1}P^w\tau_x\\
    &=\rho\big(\alpha_{\dot w}\Ad(h')a\big)\,\tau_x^{-1}P^w\tau_x ,
\end{align*}
where $h'=\dot w^{-1}h^w\dot w$. This element satisfies $h'(0)=1$ and
\[
    \Ad(h')x=\Ad(\dot w)^{-1}\Ad(h^w)(wx)=\Ad(\dot w)^{-1}\phi(wx)=\phi_{\dot w}(x).
\]
Thus $\tau_x^{-1}P^w\tau_x$ is an integral intertwiner on $Z_C(t+u)$ for the data conjugated by
$\dot w$ and aligned by $h'$, and its determinant is the image under $w$ of $\det P_{t+wu}(1)$.
By~(1) its normalisation to determinant one specialises at $x=0$ to $P_{C,u}(\dot w)$. On the other
hand it specialises to $\tau^{-1}P_{wC,wu}(1)\tau$, because the action of $w$ on $\Ox^\flat$ does
not change the value at $x=0$. This is the first formula of~(3).

For the coefficients we transport the identity~\eqref{eq:edge} for $n=1$, the chamber $wC$, the
step $we$ and the parameter $t+wu$ in the same way. Let $j$ be a homomorphism as
in~\eqref{eq:edge} for these data and $j^w$ its image under $w$. Then
$(\rho_{W_b}(\dot w)^{-1}\otimes\tau_x^{-1})\,j^w\,\tau_x$ is a nonzero homomorphism from
$Z_C(t+u+\chi)_{\Kx}$ to $W_b\otimes Z_C(t+u)_{\Kx}$. The block conjugated by $\dot w$ and aligned
by $h'$ is $\Ad(\dot w)^{-1}a_b\Ad(h^w)\Ad(\dot w)$, and its evaluation on $Z_C(t+u)$ is the
conjugate by $\rho_{W_b}(\dot w)^{-1}\otimes\tau_x^{-1}$ of the evaluation on $Z^w$ of the image
under $w$ of the aligned block for $n=1$. Conjugating the image under $w$ of~\eqref{eq:edge} we
conclude that the coefficient of the step $e$ at $t+u$, for the data conjugated by $\dot w$ and
aligned by $h'$, and for the intertwiners $\tau_x^{-1}P^w\tau_x$, is the image under $w$ of
$c_{we}(t+wu;1)$. The determinants of these intertwiners are the images under $w$ of the
determinants for $n=1$, so that the same relation holds between the coefficients normalised by the
determinants. By~(1), replacing $h'$ by $h(\dot w,x)$ multiplies the left-hand coefficient by a
unit with value $1$ at $x=0$.
\end{proof}

\begin{lemma}\label{lem:family}
Let $p$ be large, let $C$ be a chamber, $u\in X/pX$ and $e$ a step.
\begin{enumerate}
\item The $\delta$th powers of the entries of the matrix of $P_{C,u}(n)$ in the basis of
monomials of $\bar Z_C(u)$ are regular functions of $n\in S(\kk)$.
\item The scalar $q_e(u;n)$ does not depend on $n\in S(\kk)$.
\item Let $w\in\W$. There is a nonzero constant $\kappa_w\in\kb$, which depends only on $e$, on $w$
and on the choice of the normalising polynomials, such that $f_e(Y)=\kappa_w\,f_{we}(wY)$, and
$q_{we}(wu)=\kappa_w\,q_e(u)$, where $\kappa_w$ stands for its reduction. In particular, if
$f_{we}(wY)=f_e(Y)$, then
\begin{equation}\label{eq:wallreflection}
    q_{we}(wu)=q_e(u).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
We repeat the proof of Proposition~\ref{prop:integral} over a ring which contains the coordinates
of $n$. Let $A=\kk[S]$ and $B=A[[x]]$, as in Subsection~\ref{rem:family}, and let $n$ denote the
tautological point of $S$. By an \emph{intertwiner} over a $B$-algebra $R$ we mean an $R$-linear
endomorphism of $Z_C(y)\otimes_{\Ox}R$ which satisfies~\eqref{eq:Py} for the automorphism
$\alpha_n\Ad(h(n,x))$. By Subsection~\ref{rem:family} the intertwiners over $\Frac B$ form a line
spanned by an invertible one, they are transported into each other by the isomorphisms between the
modules of different chambers, and the coefficients which they define by~\eqref{eq:edge}
and~\eqref{eq:edgerev} lie in $\Frac B$ and satisfy~\eqref{eq:paired}. For a nonzero intertwiner $P$
over $\Frac B$ we put
\[
    \Pi_{C,y}=\frac{P^{\otimes\delta}}{\det P},
    \qquad
    \Pi^-_{C,y}=\det P\cdot(P^{-1})^{\otimes\delta}.
\]
These endomorphisms of $Z_C(y)^{\otimes\delta}\otimes\Frac B$ are inverse to each other, and they
do not depend on $P$, because replacing $P$ by $\lambda P$ multiplies both $P^{\otimes\delta}$ and
$\det P$ by $\lambda^\delta$.

We claim that $\Pi_{C,y}$ and $\Pi^-_{C,y}$ have entries in $B$. The ring $B$ is a regular domain.
Hence it is normal, its localisation $B_\pp$ at a prime $\pp$ of height one is a discrete valuation
ring, and $B$ is the intersection of these localisations. As in Subsection~\ref{ssec:integral}, an
intertwiner over $B_\pp$ is primitive if it is nonzero modulo $\pp$. It is enough to show that a
primitive intertwiner $P$ over $B_\pp$ is invertible over $B_\pp$, for every $\pp$, every $C$ and
every $u$. Let $F_\pp$ be the residue field of $B_\pp$. The image of $P$ modulo $\pp$ is a nonzero
homomorphism from $Z_C(y)_{F_\pp}$ to its twist. If this module is simple, the homomorphism is
bijective and $P$ is invertible over $B_\pp$. By Lemma~\ref{lem:babyverma}(2) this happens when
no $\varpi_\gamma(y)$ lies in $\pp$, and $\varpi_\gamma(y)$ is a unit of $\Ox$ if
$\langle u,\gamma^\vee\rangle=0$ and the product of a unit and $x_\gamma^p$ otherwise. This
settles the primes which contain no $x_\gamma$.

Suppose now that $\pp$ contains $x_\gamma$ for some root $\gamma$. One of the coefficients of the
linear form $x_\gamma$ is a unit, so that $B/x_\gamma B$ is a ring of power series in $l-1$
variables over $A$. It is a domain. Hence $x_\gamma B$ is a prime of height one, and
$\pp=x_\gamma B$. For $p$ large the forms $x_{\gamma'}$ with $\gamma'\neq\pm\gamma$ do not lie in
$\pp$, and $P$ is invertible for the parameters with $\langle u,\gamma^\vee\rangle=0$. For the
other parameters we argue as in the proof of Proposition~\ref{prop:integral}. The homomorphisms of
Lemma~\ref{lem:babyverma}(1) between adjacent chambers on the same side of the wall of $\gamma$
are isomorphisms over $B_\pp$, and conjugation by them preserves primitive intertwiners and their
invertibility. On each side there are a chamber $C$ and a step $e=(b,\chi)$ with $b\in\Bl_0$ such
that $C$ makes $\chi$ highest and $\langle\chi,\gamma^\vee\rangle$ is nonzero modulo $p$. Fix them,
choose primitive intertwiners $P_y$ over $B_\pp$ for all $u$, let
$j\colon Z_C(y+\chi)\to W_b\otimes Z_C(y)$ be the homomorphism with $j(m)=v_\chi\otimes m$ and
$\varrho$ a retraction of $j$ over $\Ox$. Applying $\varrho$ to~\eqref{eq:edge}
and~\eqref{eq:edgerev} for the aligned conjugated diagonal blocks, which are defined over $B$, we
get
\[
    c_e(y)\,P_{y+\chi}=\varrho\,a_{b,n}[Z_C(y)]\,(1\otimes P_y)\,j,
    \qquad
    c'_e(y)\,P_{y+\chi}^{-1}=\varrho\,a'_{b,n}[Z_C(y)]\,(1\otimes P_y^{-1})\,j ,
\]
where the blocks are the aligned ones. The first identity shows that $c_e(y)\in B_\pp$, because
$P_{y+\chi}$ is primitive. The product of the $c_e(y+i\chi)$ over $0\leq i<p$ is a unit of $B$ by
Subsection~\ref{rem:family}. Hence every $c_e(y)$ is a unit of $B_\pp$, and so is
$c'_e(y)=D_e\,c_e(y)^{-1}$ by~\eqref{eq:paired} and Corollary~\ref{cor:Dconst}. The second identity
now shows that if $P_y^{-1}$ has entries in $B_\pp$ then so does $P_{y+\chi}^{-1}$. Every $u$ is of
the form $u_0+i\chi$ with $\langle u_0,\gamma^\vee\rangle=0$, and $P_y$ is invertible over $B_\pp$
for the parameter $u_0$. Hence it is invertible for every $u$, which proves the claim.

Let $n_1\in S(\kk)$ and let $\q$ be the kernel of the evaluation $B\to\Ox$ at $n_1$, so that the
residue field of $B_\q$ is $\Kx$. The intertwiners over a $B$-algebra are the solutions of a
system of homogeneous linear equations with coefficients in $B$, in the $\delta^2$ entries of the
matrix. Its solutions over $\Frac B$ form a line, and so do the solutions over
$\Kx$ of the specialised system, which are the intertwiners for the data conjugated by $n_1$ and
aligned by $h(n_1,x)$. Thus the matrix of the system has rank $\delta^2-1$ over $\Frac B$ and over
$\Kx$, and it has a minor of size $\delta^2-1$ which does not lie in $\q$. By Cramer's rule there
is a solution $P$ with entries in $B$ one of whose entries is this minor, up to sign. Its image
$P_1$ over $\Kx$ is a nonzero intertwiner, hence it is invertible, and $\det P$ does not lie in
$\q$. Consequently the image of $\Pi_{C,y}$ under $B\to\Ox$ is
$P_1^{\otimes\delta}/\det P_1=\tilde P_y(n_1)^{\otimes\delta}$, and the image of $\Pi^-_{C,y}$ is
$(\tilde P_y(n_1)^{-1})^{\otimes\delta}$. Setting $x=0$, we see that the constant terms of the
entries of $\Pi_{C,y}$ are elements of $A$ whose values at $n_1$ are the entries of
$P_{C,u}(n_1)^{\otimes\delta}$. Among the entries of the $\delta$th tensor power of a matrix are
the $\delta$th powers of its entries. This proves~(1).

For~(2) write $e=(b,\chi)$. Since the coefficients $\tilde c_e(y;n)$ do not depend on the chamber,
we may assume that $C$ makes $\chi$ highest, and we take $j$ and $\varrho$ as above. Over $\Frac B$
the identity~\eqref{eq:edge} gives
$c_e(y)\,\id=\varrho\,a_{b,n}[Z_C(y)]\,(1\otimes P_y)\,j\,P_{y+\chi}^{-1}$, again for the aligned
block. Taking the $\delta$th tensor power and multiplying by $\det P_{y+\chi}/\det P_y$ we obtain
\[
    \Gamma\cdot\id
    =\varrho^{\otimes\delta}\,\big(a_{b,n}[Z_C(y)]\big)^{\otimes\delta}\,(1\otimes\Pi_{C,y})\,
    j^{\otimes\delta}\,\Pi^-_{C,y+\chi},
    \qquad
    \Gamma=c_e(y)^\delta\,\frac{\det P_{y+\chi}}{\det P_y},
\]
where $1\otimes\Pi_{C,y}$ acts on
$(W_b\otimes Z_C(y))^{\otimes\delta}=W_b^{\otimes\delta}\otimes Z_C(y)^{\otimes\delta}$. All the
factors on the right have entries in $B$, so that $\Gamma\in B$. The same identity holds over
$\Kx$ for the data conjugated by a point $n_1\in S(\kk)$, and the factors on the right specialise
to the corresponding factors. Hence the image of $\Gamma$ in $\Ox$ is
\[
    \tilde c_e(y;n_1)^\delta=f_e(y)^\delta\,\epsilon_{n_1},
\]
where $\epsilon_{n_1}$ is a unit of $\Ox$ with constant term $q_e(u;n_1)^\delta$. The power series
$f_e(y)^\delta=f_e(t+u)^\delta$ is nonzero and does not depend on $n_1$. Let $x^\mu$ be a monomial
of the lowest degree whose coefficient $\zeta$ in $f_e(y)^\delta$ is nonzero. The coefficient of
$x^\mu$ in $f_e(y)^\delta\epsilon_{n_1}$ is $\zeta\,q_e(u;n_1)^\delta$. Therefore, if
$\Gamma_\mu\in A$ denotes the coefficient of $x^\mu$ in $\Gamma$, the function
$n_1\mapsto q_e(u;n_1)^\delta$ is the regular function $\zeta^{-1}\Gamma_\mu$ on $S$, and it has
no zeros. Such a function $\psi$ is constant. Indeed, for $n_2\in S(\kk)$ and a root $\gamma$ the
function $c\mapsto\psi(n_2\exp(ce_\gamma))$ is a regular function without zeros on the affine line,
hence a constant, and the root subgroups generate $S(\kk)$. Since $\delta$th roots are unique in
$\kk$, the scalar $q_e(u;n)$ does not depend on $n$.

For~(3), if $e$ is an added step, then $Y\mapsto f_e(w^{-1}Y)$ is a normalising polynomial of
the step $we$ by Lemma~\ref{lem:normalise}(3), hence a constant multiple of $f_{we}$ by
Lemma~\ref{lem:normalise}(1). For an original step both polynomials are $1$. This gives the
constant $\kappa_w$, which we include in the finite data. The automorphism of $\Ox$ defined by
$w$ maps $t$ to $wt$, hence $f_{we}(t+wu)$ to $f_{we}(w(t+u))=\kappa_w^{-1}f_e(t+u)$. Dividing the
relation of Lemma~\ref{lem:transport}(3) by $f_e(t+u)$ and setting $x=0$, which commutes with the
action of $w$, we find $q_e(u;\dot w)=\kappa_w^{-1}\,q_{we}(wu;1)$. By~(2) the left-hand side is
$q_e(u)$.
\end{proof}

\subsection{The cycles of the roots of an orbit}\label{ssec:root}

\begin{proposition}\label{prop:root}
Let $b\in\Bl_1$.
\begin{enumerate}
\item If $e$ is a step on $b$ and $w\in\W$ satisfies $we=e$, then $f_e(wY)=f_e(Y)$. Consequently
the normalising polynomials of the steps on $b$ can be chosen so that $f_{we}(wY)=f_e(Y)$ for all
$w\in\W$ and all steps $e$ on $b$.
\item For such a choice, and in every reduction with $p$ large, the constant term
$\widehat K_e(0)$ is the same for all steps $e$ on $b$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose normalising polynomials of the steps on $b$ in any way. Let $e=(b,\chi)$ be a step on $b$,
let $w\in\W$, and let $\kappa_w\in\kb$ be the nonzero constant with $f_e(Y)=\kappa_w\,f_{we}(wY)$
of Lemma~\ref{lem:family}(3). Fix a reduction with $p$ large and $u\in X/pX$. The second formula
of~\eqref{eq:wallproducts}, for the step $we$ at the parameter $wu$ and for the step $e$ at the
parameter $u$, and Lemma~\ref{lem:family}(3) at the parameters $u+i\chi$ give
\begin{equation}\label{eq:variation}
    \widehat K_{we}(0)=\prod_{i=0}^{p-1}q_{we}(wu+iw\chi)
    =\kappa_w^{\,p}\prod_{i=0}^{p-1}q_e(u+i\chi)=\kappa_w^{\,p}\,\widehat K_e(0),
\end{equation}
where the units $\widehat K_{we}$ and $\widehat K_e$ do not depend on the parameters by
Lemma~\ref{lem:swap}(2).

Let $we=e$. Since $\widehat K_e(0)\neq0$, the relation~\eqref{eq:variation} shows that the
reduction of $\kappa_w$ is a $p$th root of unity in a field of characteristic $p$, that is, it is
$1$, in every reduction with $p$ large. If $\kappa_w$ were different from $1$, we could add
$\kappa_w-1$ to the prescribed nonzero elements of the finite data, and its reduction would not
vanish. Hence $\kappa_w=1$, that is, $f_e(wY)=f_e(Y)$. For the second part of~(1), choose a
normalising polynomial $f_0$ for the step $(b,\mu_b)$ and put $f_e(Y)=f_0(w^{-1}Y)$ for
$e=(b,w\mu_b)$. This is well defined by what we have just proved, it is a normalising polynomial
by Lemma~\ref{lem:normalise}(3), and the relation $f_{we}(wY)=f_e(Y)$ holds by construction.

For~(2), suppose that the normalising polynomials of the steps on $b$ satisfy
$f_{we}(wY)=f_e(Y)$ for all $w\in\W$ and all steps $e$ on $b$. Then all the constants $\kappa_w$
are equal to $1$, and~\eqref{eq:variation} reads $\widehat K_{we}(0)=\widehat K_e(0)$. Since $\W$
permutes the steps on $b$ transitively, this is assertion~(2).
\end{proof}

\subsection{The path equations}\label{ssec:patheq}

\begin{theorem}\label{thm:paths}
The normalising polynomials $f_e$ of the steps, with $f_e=1$ for the original steps, can be chosen
so that the following hold.
\begin{enumerate}
\item[\emph{(a)}] For every closed path $\pth=(e_1,\dots,e_l)$ there is a nonzero constant
$\widehat F_\pth\in\kb$ such that
\[
    F_\pth(Y)=\widehat F_\pth\prod_{j=1}^{l}f_{e_j}(Y+\eta_{j-1}).
\]
For all $w\in\W$ and $\sigma\in\Gk$, all steps $e$, all closed paths $\pth$ and all $Y\in\car^*$
we have
\[
    f_{we}(wY)=f_e(Y),
    \qquad
    f_{\sigma e}(\sigma Y)=\sigma\big(f_e(Y)\big),
    \qquad
    \widehat F_{w\pth}=\widehat F_\pth,
    \qquad
    \widehat F_{\sigma\pth}=\sigma\big(\widehat F_\pth\big).
\]
\item[\emph{(b)}] In every reduction with $p$ large there is a unique tuple
$d_p=(d_{b,p})_{b\in\Bl}$ of nonzero elements of $\kk$ such that
\[
    d_{b,p}^{\,p}=\widehat K_e(0)
\]
for every step $e$ on $b$. Its part $(d_{b,p})_{b\in\Bl_0}$ is the tuple $r_p$ of
Proposition~\ref{prop:scalar} for the element $g$ fixed in Subsection~\ref{ssec:modsetting}. For
every finite set of closed paths, and in every reduction with $p$ large, the tuple $d_p$ satisfies
\[
    \prod_{j=1}^{l}d_{b(e_j),p}=\widehat F_\pth
\]
for the paths $\pth=(e_1,\dots,e_l)$ of the set, where the right-hand side denotes the reduction of
the constant of~\emph{(a)}.
\end{enumerate}
\end{theorem}

\begin{proof}
For an added label $b$ let $e_b=(b,\mu_b)$ be its dominant step. Since the action of $\Gk$ on $X$
preserves the dominant weights, $\sigma e_b=e_{\sigma b}$. For a polynomial function $f$ put
$f^\sigma(Y)=\sigma\big(f(\sigma^{-1}Y)\big)$, so that $(f^{\sigma'})^\sigma=f^{\sigma\sigma'}$ for
$\sigma,\sigma'\in\Gk$. Choose a representative $b_0$ in each orbit of $\Gk$ on $\Bl_1$, with
stabiliser $\Gamma_{b_0}$. By Lemma~\ref{lem:normalise} the normalising polynomials of $e_{b_0}$
are the nonzero elements of a line, and $f\mapsto f^\sigma$ is a semilinear action of
$\Gamma_{b_0}$ on this line, in which every element is fixed by an open subgroup, because $\Gk$
acts on $X$ through a finite quotient. By Galois descent the line contains a nonzero element $f_0$
which is fixed by $\Gamma_{b_0}$. We put $f_{e_{\sigma b_0}}=f_0^\sigma$ for $\sigma\in\Gk$, which
is well defined and is a normalising polynomial of $e_{\sigma b_0}$ by
Lemma~\ref{lem:normalise}(3). By construction $f_{e_{\sigma b}}=f_{e_b}^\sigma$ for every added
label $b$ and every $\sigma\in\Gk$. For an arbitrary step $e=(b,w\mu_b)$ on an added label we put
$f_e(Y)=f_{e_b}(w^{-1}Y)$, as in Proposition~\ref{prop:root}(1). Then $f_{we}(wY)=f_e(Y)$ for all
$w$ and $e$. Moreover, for $\sigma\in\Gk$ the element $\sigma w\sigma^{-1}$ of $\W$ maps
$\mu_{\sigma b}$ to $\sigma(w\mu_b)$, and therefore
\[
    f_{\sigma e}(\sigma Y)=f_{e_{\sigma b}}\big(\sigma(w^{-1}Y)\big)
    =\sigma\big(f_{e_b}(w^{-1}Y)\big)=\sigma\big(f_e(Y)\big).
\]
For the original steps both relations are trivial. The constant $\widehat F_\pth$ was defined
in~\eqref{eq:Fhat}. Substituting $wY$ in the formula for $F_{w\pth}$ and using
Lemma~\ref{lem:loop}(4) and the relation $f_{we}(wY)=f_e(Y)$ gives
\[
    \widehat F_{w\pth}\prod_{j=1}^{l}f_{e_j}(Y+\eta_{j-1})=F_{w\pth}(wY)=F_\pth(Y)
    =\widehat F_\pth\prod_{j=1}^{l}f_{e_j}(Y+\eta_{j-1}),
\]
whence $\widehat F_{w\pth}=\widehat F_\pth$. In the same way Lemma~\ref{lem:loop}(5) and the
relation $f_{\sigma e}(\sigma Y)=\sigma(f_e(Y))$ give
$\widehat F_{\sigma\pth}=\sigma(\widehat F_\pth)$. This proves~(a).

For~(b), fix a reduction with $p$ large. For an original label $b$ and a step $e$ on $b$ we have
$\widehat K_e(0)=K_e(0)=r_{b,p}^{\,p}$ by Lemma~\ref{lem:cycle}(3), and we put $d_{b,p}=r_{b,p}$.
For an added label $b$ the units $\widehat K_e$ have nonzero constant terms, which do not depend on
the step $e$ on $b$ by Proposition~\ref{prop:root}(2), and we let $d_{b,p}$ be the unique $p$th
root of this constant term in the perfect field $\kk$. Let $\pth$ be a closed path of the given
finite set. Taking constant terms in~\eqref{eq:relation} we obtain
\[
    \Big(\prod_{j=1}^{l}d_{b(e_j),p}\Big)^p=\prod_{j=1}^{l}\widehat K_{e_j}(0)=\widehat F_\pth^{\,p}
\]
in $\kk$, and the injectivity of the Frobenius map gives the last assertion.
\end{proof}

\section{Signs at the walls}\label{sec:walls}

By Theorem~\ref{thm:paths} the modular tuples $d_p$ solve the reductions of the \emph{path
equations}
\begin{equation}\label{eq:patheq}
    \prod_{j=1}^{l}d_{b(e_j)}=\widehat F_\pth ,
\end{equation}
one for each closed path $\pth=(e_1,\dots,e_l)$. In characteristic zero two solutions of these
equations may differ, besides the action of the centre $\cZ$, by signs on the labels of certain
simple roots, which we call exceptional. For each exceptional root we compute the corresponding
entry of $d_p$ by a calculation at a point $Y_0$ of a reflection wall. The outcome is
Theorem~\ref{thm:tuple}, the only result of this section which is used later: there is a solution
$d$ of the path equations over $\kb$, with $(d_b)_{b\in\Bl_0}$ in $\cR$, which the Galois group
$\Gk$ moves by a cocycle with values in $\cZ$.

We keep the standing situation of Subsection~\ref{ssec:standing} and the hypothesis of
Subsection~\ref{ssec:identified}, we assume $\s\neq0$, and we use the notation of
Sections~\ref{sec:verma} and~\ref{sec:paths}. We write
$\Sigma^+$, $\rho$, $\n$, $\n^-$ and $\bbb=\car\oplus\n$ for the objects attached to the reference
chamber $C_0$, $\Pi$ for the set of simple roots of $\Sigma^+$, $s_\gamma\in\W$ for the reflection
in a root $\gamma$, $X_{\mathrm{sc}}$ for the weight lattice of $\Sigma$, so that
$Q\subseteq X\subseteq X_{\mathrm{sc}}$, and $\lambda_\gamma$, for $\gamma\in\Pi$, for the
fundamental weights. For $\eta\in X$ we denote by $\omega_\eta$ the restriction to $\cZ(\kb)$ of
the character $\eta$ of the image of $T_\car$ in $\Sb$, which contains $\cZ$. It depends only on
the class of $\eta$ modulo $Q$. For $b\in\Bl$ we put $\omega_b=\omega_{\mu_b}$. This is the central
character of the type $b$ if $b\in\Bl_0$, and it is trivial if $b\in\Bl_1$. The root vector
$f_\beta$ of the exceptional root $\beta$ fixed below is written $F$, to avoid confusion with the
normalising polynomials $f_e$.

\subsection{The ambiguity of the path equations}\label{ssec:ambiguity}

\begin{definition}\label{def:exceptional}
A simple root $\beta\in\Pi$ is \defn{exceptional} if $\langle X,\beta^\vee\rangle\subseteq2\Z$.
\end{definition}

\begin{lemma}\label{lem:ambiguity}
Let $d$ and $d'$ be elements of $(\kb^\times)^{\Bl}$ which satisfy the path
equations~\eqref{eq:patheq} for every closed path, and suppose that $d'_b=d_b$ for the label
$b\in\Bl_1$ of the orbit of every exceptional simple root. Then there is a unique $z\in\cZ(\kb)$
such that $d'_b=\omega_b(z)\,d_b$ for all $b\in\Bl$. Conversely, if $d$ satisfies the path
equations and $z\in\cZ(\kb)$, then the tuple $(\omega_b(z)\,d_b)_{b\in\Bl}$ satisfies them as well.
\end{lemma}
\begin{proof}
Put $\epsilon_b=d'_b/d_b$. Dividing the two sets of path equations we find
$\prod_j\epsilon_{b(e_j)}=1$ for every closed path. Recall from Section~\ref{sec:paths} that every
element of $X$ is the weight of a path. Let $\pth$ and $\pth'$ be two paths with the same weight
$\eta\in X$, and let $\pth''$ be a path of weight $-\eta$. The concatenations of $\pth$ and of
$\pth'$ with $\pth''$ are closed, so that the products of the $\epsilon_b$ along $\pth$ and along
$\pth'$ coincide. We denote their common value by $\psi(\eta)$. Concatenation of paths shows that
$\psi$ is a character of $X$, and $\psi(\chi)=\epsilon_b$ for every step $(b,\chi)$. If $w\in\W$
and $\eta$ is the weight of a path with steps $(b_j,\chi_j)$, the steps $(b_j,w\chi_j)$ form a
path of weight $w\eta$ with the same labels, whence $\psi(w\eta)=\psi(\eta)$.

Let $\beta\in\Pi$. For $\eta\in X$ we have $s_\beta\eta-\eta=-\langle\eta,\beta^\vee\rangle\beta$,
so that $\psi(\beta)^{\langle\eta,\beta^\vee\rangle}=1$. For $\eta=\beta$ this gives
$\psi(\beta)^2=1$. If $\beta$ is not exceptional, there is $\eta\in X$ with
$\langle\eta,\beta^\vee\rangle$ odd, and $\psi(\beta)=1$. If $\beta$ is exceptional and $b$ is the
label of its orbit, then $(b,\beta)$ is a step and $\psi(\beta)=\epsilon_b=1$ by hypothesis. Thus
$\psi$ is trivial on $Q$. Now $\cZ_{\kb}$ is the centre of the semisimple group $\Sb_{\kb}$, that
is, the intersection of the kernels of the roots in the maximal torus with character lattice $X$,
see~\cite{Milne}. Its points are therefore the characters of $X/Q$, the point $z$ corresponding to
$\eta\mapsto\omega_\eta(z)$. Hence there is a unique $z\in\cZ(\kb)$ with
$\psi(\eta)=\omega_\eta(z)$ for all $\eta\in X$, and it satisfies
$d'_b=\psi(\mu_b)\,d_b=\omega_b(z)\,d_b$ for all $b\in\Bl$. If $z'\in\cZ(\kb)$ has the same
property, the character $\eta\mapsto\omega_\eta(z')$ coincides with $\psi$ on $Q$ and on the
weights $\mu_b$, which together generate $X$, so that $z'=z$. Finally, along a closed path with
steps $(b_j,\chi_j)$ the product of the factors $\omega_{b_j}(z)=\omega_{\chi_j}(z)$ is
$\omega_{|\pth|}(z)=1$, which proves the converse.
\end{proof}

\begin{lemma}\label{lem:exceptional}
Let $\beta$ be an exceptional simple root, let $\Sigma_1$ be the irreducible component of $\Sigma$
which contains $\beta$, and let $b\in\Bl_1$ be the label of the orbit $\W\beta$. Then $\Sigma_1$
has type $A_1$, or it has type $B_n$ with $n\geq2$ and $\beta$ is its short simple root. In
particular $\beta$ is the only exceptional root in $\Sigma_1$, so that it is determined by $b$.
Moreover the weights $0$ and $\beta$ of $W_b$ have multiplicity one.
\end{lemma}
\begin{proof}
Since $Q\subseteq X$, the integer $\langle\gamma,\beta^\vee\rangle$ is even for every simple root
$\gamma$. For $\gamma\neq\beta$ it lies in $\{0,-1,-2,-3\}$, so that it is $0$ or $-2$. Let
$\gamma$ be a simple root joined to $\beta$ in the Dynkin diagram. Then
$\langle\gamma,\beta^\vee\rangle=-2$, and since
$\langle\gamma,\beta^\vee\rangle\langle\beta,\gamma^\vee\rangle\leq3$ we get
$\langle\beta,\gamma^\vee\rangle=-1$. Thus $\gamma$ and $\beta$ are joined by a double bond,
$\gamma$ is long and $\beta$ is short. A connected Dynkin diagram contains at most one multiple
bond, so that $\beta$ has at most one neighbour. If it has none, then $\Sigma_1$ has type $A_1$.
Otherwise $\beta$ is an end of the diagram and the short end of a double bond. The connected
diagrams with a double bond are $B_n$ for $n\geq2$, $C_n$ for $n\geq3$ and $F_4$. In $F_4$ neither
end of the double bond is an end of the diagram, and in $C_n$ with $n\geq3$ the end of the diagram
on the double bond is long. Hence $\Sigma_1$ has type $B_n$ and $\beta$ is its short simple root.

In type $A_1$ the module $W_b$ is the adjoint module of the corresponding simple ideal, with
weights $\beta$, $0$ and $-\beta$. In type $B_n$ the orbit of $\beta$ consists of the short roots.
In the usual coordinates these are the vectors $\pm\varepsilon_i$ with $1\leq i\leq n$, and the
dominant one is $\varepsilon_1$. The simple module with this highest weight is the vector module of
$\mathfrak{so}_{2n+1}$, whose weights are the $\pm\varepsilon_i$ and $0$, each with multiplicity
one.
\end{proof}

\subsection{The wall of an exceptional root}\label{ssec:wall}
From now on, and until the end of Subsection~\ref{ssec:wallvalue}, $\beta$ is an exceptional
simple root, $b\in\Bl_1$ is the label of its orbit, and $W=W_b$. In a finite-dimensional module of
the Lie algebra spanned by $e_\beta$, $h_\beta$ and $F$, the operator $e_\beta$ maps the eigenspace
of $h_\beta$ for the eigenvalue $0$ onto the eigenspace for the eigenvalue $2$. Since $e_\beta$
raises the weights by $\beta$, it maps $T_0$ onto $T_\beta$ for every finite-dimensional
$\s_{\kb}$-module $T$. By Lemma~\ref{lem:exceptional} we may therefore fix vectors $w_0$ and
$w_\beta$ which span the lines $W_0$ and $W_\beta$ and satisfy $e_\beta w_0=w_\beta$. We also fix
an integer $N_2\geq1$ which is larger than the absolute value of every coefficient, in the basis
of fundamental weights, of the elements $w\zeta-\zeta$ with $w\in\W$ and
$\zeta=\rho-\lambda_\gamma$ for some $\gamma\in\Pi$. It does not depend on $\beta$. We put
\begin{equation}\label{eq:wallpoint}
    Y_0=-\lambda_\beta+\tfrac1{N_2}\,(\rho-\lambda_\beta)\in\car^* .
\end{equation}
Thus $\langle Y_0,\beta^\vee\rangle=-1$, that is, $s_\beta Y_0=Y_0+\beta$, and
$\langle Y_0,\gamma^\vee\rangle=1/N_2$ for the simple roots $\gamma\neq\beta$. The coordinates of
$Y_0$ in the basis of fundamental weights are rational numbers whose denominators divide $N_2$,
and $X$ has finite index in $X_{\mathrm{sc}}$, so that $Y_0$ reduces to a point of $X/pX$ in every
reduction with $p$ large.

\begin{lemma}\label{lem:wallpoint}
Let $\xi\in X_{\mathrm{sc}}$. If $Y_0+\xi$ is conjugate to $Y_0$ under $\W$, then $\xi=0$ or
$\xi=\beta$.
\end{lemma}
\begin{proof}
Let $w\in\W$ with $wY_0=Y_0+\xi$, and put $\zeta=\rho-\lambda_\beta$, which is the sum of the
fundamental weights $\lambda_\gamma$ with $\gamma\neq\beta$. We have
\[
    \xi=-(w\lambda_\beta-\lambda_\beta)+\tfrac1{N_2}\,(w\zeta-\zeta),
\]
and the first term lies in $X_{\mathrm{sc}}$. Hence every coefficient of $w\zeta-\zeta$ in the
basis of fundamental weights is divisible by $N_2$. By the choice of $N_2$ these coefficients
vanish, and $w\zeta=\zeta$. We show by induction on the length of $w$ that $w\in\{1,s_\beta\}$. If
$w\neq1$, choose $\gamma\in\Pi$ such that $w\gamma$ is negative. Since $\zeta$ is dominant, we get
$0\leq\langle\zeta,\gamma^\vee\rangle=\langle\zeta,(w\gamma)^\vee\rangle\leq0$. Hence
$\langle\zeta,\gamma^\vee\rangle=0$, which means that $\gamma=\beta$, and $ws_\beta$ is a shorter
element which fixes $\zeta$. Thus $\xi=0$ or $\xi=s_\beta Y_0-Y_0=\beta$.
\end{proof}

For $Y\in\car^*$ let $\kb_{Y-\rho}$ be the one-dimensional $\bbb$-module on which $\car$ acts
through $Y-\rho$ and $\n$ acts by zero, and let
\[
    M(Y)=U_{\kb}\otimes_{U(\bbb)}\kb_{Y-\rho}
\]
be the \emph{Verma module} of highest weight $Y-\rho$, which is the module $M_{C_0}(Y)$ of
Subsection~\ref{ssec:step}. We use the following facts, for which we refer
to~\cite{HumphreysO}. The module $M(Y)$ is free of rank one over $U(\n^-)$ on its highest weight
vector, its only endomorphisms are the scalars, and $z\in Z(U_{\kb})$ acts on it by the scalar
$\ev_Y(z)$. Moreover $\ev_Y=\ev_{Y'}$ as characters of $Z(U_{\kb})$ if and only if $Y'\in\W Y$. The
functor $D\mapsto U_{\kb}\otimes_{U(\bbb)}D$ from $\bbb$-modules to $U_{\kb}$-modules, which we call
\emph{induction}, is exact. For a finite-dimensional $\s_{\kb}$-module $T$ and a $\bbb$-module $D$
there is the \emph{tensor identity}, an isomorphism of $U_{\kb}$-modules
\[
    U_{\kb}\otimes_{U(\bbb)}(T\otimes D)\iso T\otimes\big(U_{\kb}\otimes_{U(\bbb)}D\big)
\]
which sends $1\otimes(t\otimes d)$ to $t\otimes(1\otimes d)$. Finally, let $E$ be a
$U_{\kb}$-module which has a finite filtration by submodules such that $Z(U_{\kb})$ acts by a
character on each subquotient. Then $E$ is the direct sum of its generalised eigenspaces
$E^{\theta}$, where $\theta$ runs over the characters of $Z(U_{\kb})$. Homomorphisms between such
modules respect these decompositions, and $E\mapsto E^\theta$ is an exact functor.

We put
\[
    M=M(Y_0),\qquad M^+=M(Y_0+\beta)=M(s_\beta Y_0),
\]
with highest weight vectors $m$ and $m^+$. Both modules have the central character $\ev_{Y_0}$. For
a finite-dimensional $\s_{\kb}$-module $T$ we call the generalised eigenspace
\[
    \pk_T=(T\otimes M)^{\ev_{Y_0}}
\]
the \defn{packet} of $T$, and we write $\pi_T$ for the projection of $T\otimes M$ onto $\pk_T$
along the other generalised eigenspaces. Let $\mathsf D$ be the vector space with basis $v_+$,
$v_0$ on which $\car$ acts through $Y_0+\beta-\rho$ on $v_+$ and through $Y_0-\rho$ on $v_0$, on
which $e_\beta$ sends $v_0$ to $v_+$ and $v_+$ to zero, and on which the root vectors $e_\gamma$ of
the positive roots $\gamma\neq\beta$ act by zero. This is a $\bbb$-module because $\beta$ is
simple: the coefficient of $e_\beta$ is a linear form on $\n$ which vanishes on $[\n,\n]$. The
\defn{two-step module} is
\[
    \pk=U_{\kb}\otimes_{U(\bbb)}\mathsf D .
\]
We write $v_+$ and $v_0$ also for the vectors $1\otimes v_+$ and $1\otimes v_0$ of $\pk$. Since
induction is exact, $\pk$ is free over $U(\n^-)$ on $v_+$ and $v_0$, and there is an exact sequence
$0\to M^+\to\pk\to M\to0$ in which $m^+$ maps to $v_+$ and $v_0$ maps to $m$.

\begin{lemma}\label{lem:packet}
The packets and the two-step module have the following properties.
\begin{enumerate}
\item For every finite-dimensional $\s_{\kb}$-module $T$ there is an isomorphism
\begin{equation}\label{eq:packet}
    \pk_T\iso\pk^{\oplus\dim T_\beta}\oplus M^{\oplus(\dim T_0-\dim T_\beta)} .
\end{equation}
\item There is an isomorphism $\pk_W\to\pk$ which maps $\pi_W(w_\beta\otimes m)$ to $v_+$.
\item We have
\begin{equation}\label{eq:line}
    \Hom_{\s}(M,\pk)=\kb\,j_*,\qquad j_*(m)=Fv_+ ,
\end{equation}
and $j_*$ is injective.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\Xi_2$ be the set of weights of $T$ which are sums of positive roots, the empty sum included,
and put $\Xi_1=\Xi_2\setminus\{0,\beta\}$. If $\xi\in\Xi_1$ and $\gamma\in\Sigma^+$, then
$\xi+\gamma$ is not $0$, and it is not $\beta$ because the simple root $\beta$ is not the sum of
two nonzero sums of positive roots. Hence the sums $T_{(i)}$ of the weight spaces $T_\xi$ with
$\xi\in\Xi_i$ are stable under $\bbb$, and $D_i=T_{(i)}\otimes\kb_{Y_0-\rho}$ are
$\bbb$-submodules of $T\otimes\kb_{Y_0-\rho}$ with $D_1\subseteq D_2$. The quotient $D_2/D_1$ is
spanned by the images of $T_\beta$ and $T_0$. A positive root vector $e_\gamma$ maps $T_\beta$ into
$T_{\beta+\gamma}\subseteq T_{(1)}$, and it maps $T_0$ into $T_\gamma$, which lies in $T_{(1)}$
unless $\gamma=\beta$. Thus the only root vector which acts nontrivially on $D_2/D_1$ is
$e_\beta$, which maps $T_0$ onto $T_\beta$. Choosing a basis of $T_\beta$, lifting it to $T_0$ and
completing the lifts by a basis of the kernel of $e_\beta$ on $T_0$, we obtain an isomorphism of
$\bbb$-modules
\[
    D_2/D_1\iso\mathsf D^{\oplus\dim T_\beta}\oplus\kb_{Y_0-\rho}^{\oplus(\dim T_0-\dim T_\beta)} .
\]
For $T=W$ it is an isomorphism $D_2/D_1\iso\mathsf D$ which maps the classes of
$w_\beta\otimes1$ and $w_0\otimes1$ to $v_+$ and $v_0$.

By the tensor identity $T\otimes M$ is induced from $T\otimes\kb_{Y_0-\rho}$, the vector
$t\otimes m$ corresponding to $1\otimes(t\otimes1)$. Let $E_1\subseteq E_2$ be the submodules of
$T\otimes M$ induced from $D_1$ and $D_2$. The $\bbb$-modules $D_1$ and
$(T\otimes\kb_{Y_0-\rho})/D_2$ have filtrations whose subquotients are modules
$\kb_{Y_0+\xi-\rho}$, where $\xi$ is a weight of $T$ different from $0$ and $\beta$. Hence $E_1$
and $(T\otimes M)/E_2$ are filtered by Verma modules $M(Y_0+\xi)$ with
$\ev_{Y_0+\xi}\neq\ev_{Y_0}$, by Lemma~\ref{lem:wallpoint}, and their generalised eigenspaces for
$\ev_{Y_0}$ vanish. On the other hand $E_2/E_1$, which is induced from $D_2/D_1$, is filtered by
copies of $M^+$ and $M$, so that it is its own generalised eigenspace for $\ev_{Y_0}$. Since the
passage to this eigenspace is exact, $\pk_T$ is contained in $E_2$, and the quotient map
$E_2\to E_2/E_1$ restricts to an isomorphism from $\pk_T$ onto $E_2/E_1$. This proves~(1). For
$T=W$ we obtain an isomorphism $\pk_W\to\pk$ which is the restriction of a homomorphism
$q\colon E_2\to\pk$ with $q(w_\beta\otimes m)=v_+$. Since $q$ respects the generalised
eigenspaces, $q(\pi_W(w_\beta\otimes m))=q(w_\beta\otimes m)$, which proves~(2).

For~(3) we determine the vectors of $\pk$ of weight $Y_0-\rho$ which are annihilated by $\n$. The
weights of $\pk$ are of the form $Y_0+\beta-\rho-\eta$ with $\eta$ a sum of positive roots. Since
$\beta$ is simple, the weight space of weight $Y_0-\rho$ is spanned by $Fv_+$ and $v_0$, and
$Y_0-\rho+\gamma$ is not a weight of $\pk$ for the positive roots $\gamma\neq\beta$, so that the
corresponding root vectors $e_\gamma$ annihilate this weight space. Moreover
$e_\beta Fv_+=h_\beta v_+=0$, because $\langle Y_0+\beta-\rho,\beta^\vee\rangle=-1+2-1=0$, while
$e_\beta v_0=v_+$. Hence the vectors in question are the multiples of $Fv_+$, which
proves~\eqref{eq:line}. The homomorphism $j_*$ is injective because $M$ is free over the domain
$U(\n^-)$ on $m$ and $\pk$ is free over $U(\n^-)$ on $v_+$ and $v_0$.
\end{proof}

\subsection{Invariant matrices at the wall}\label{ssec:wallmatrices}
Let $T$ and $T'$ be finite-dimensional $\s_{\kb}$-modules. As in Subsection~\ref{ssec:modsetting},
the space $T\otimes U_{\kb}$ is a bimodule over $U_{\kb}$, for the diagonal action on the left and
the multiplication of the second factor on the right. A homomorphism of bimodules
$\phi\colon T\otimes U_{\kb}\to T'\otimes U_{\kb}$ is determined by its restriction to $T\otimes1$,
which is an element of $\Hom(T,T')\otimes U_{\kb}$. The elements which arise in this way are the
invariants of $\s$, for the natural action on $\Hom(T,T')$ and the adjoint action on $U_{\kb}$. We
call them \defn{invariant matrices}, and we put
\[
    \mathcal I(T,T')=\big(\Hom(T,T')\otimes U_{\kb}\big)^{\s} .
\]
For the trivial module $T=\kb$ these are the invariant columns of Section~\ref{sec:paths}. With the
notation of Subsection~\ref{ssec:modsetting}, the evaluation
$\phi[E]\colon T\otimes E\to T'\otimes E$ of an invariant matrix on a $U_{\kb}$-module $E$ is a
homomorphism of modules, and $(\phi\psi)[E]=\phi[E]\,\psi[E]$. We write $J_0\subseteq Z(U_{\kb})$
for the kernel of the character $\ev_{Y_0}$.

\begin{lemma}\label{lem:end}
Let $T$ and $T'$ be finite-dimensional $\s_{\kb}$-modules. The evaluation on $M$ induces an
isomorphism
\[
    \big(\Hom(T,T')\otimes U_{\kb}/U_{\kb}J_0\big)^{\s}\iso\Hom_{\s}(T\otimes M,T'\otimes M).
\]
In particular every homomorphism of $\s_{\kb}$-modules $T\otimes M\to T'\otimes M$ is of the form
$\phi[M]$ with $\phi\in\mathcal I(T,T')$, and $\phi[M]=0$ if and only if $\phi$ lies in
$\Hom(T,T')\otimes U_{\kb}J_0$.
\end{lemma}
\begin{proof}
Put $H=\Hom(T,T')$ and $\bar U=U_{\kb}/U_{\kb}J_0$. By Duflo's theorem the annihilator of a Verma
module is generated by its intersection with the centre, see~\cite{Dixmier}, so that the
annihilator of $M$ is $U_{\kb}J_0$ and $\bar U$ acts faithfully on $M$. Let $(\epsilon_i)$ be a
basis of $H$. An element $\sum_i\epsilon_i\otimes u_i$ of $H\otimes\bar U$ sends
$t\otimes n\in T\otimes M$ to $\sum_i\epsilon_i(t)\otimes u_in$, and this vanishes for all $t$ and
$n$ only if every $u_i$ annihilates $M$, that is, only if every $u_i$ is zero. Hence the
evaluation is injective on $H\otimes\bar U$, and it maps invariants to homomorphisms of modules.
Moreover every invariant of $H\otimes\bar U$ is the image of an invariant of $H\otimes U_{\kb}$,
because $H\otimes U_{\kb}$ is a sum of finite-dimensional $\s$-modules and is therefore semisimple.
It remains to show that both sides have the same finite dimension.

By Kostant's separation of variables~\cite{Kostant} there is a subspace $\mathcal G$ of $U_{\kb}$,
stable under the adjoint action, such that the multiplication
$\mathcal G\otimes Z(U_{\kb})\to U_{\kb}$ is bijective, and every simple finite-dimensional module
$L$ occurs in $\mathcal G$ with multiplicity $\dim L_0$. Thus $\bar U\iso\mathcal G$ as
$\s$-modules, and
\[
    \dim(H\otimes\bar U)^{\s}=\dim\Hom_{\s}(H^*,\mathcal G)=\dim(H^*)_0=\dim H_0 .
\]
For the right-hand side we use the adjunction
$\Hom_{\s}(T\otimes M,T'\otimes M)\iso\Hom_{\s}(M,H\otimes M)$. A homomorphism from $M$ takes its
values in the packet $\pk_H$. By~\eqref{eq:packet} the packet is the sum of $\dim H_\beta$ copies
of $\pk$ and $\dim H_0-\dim H_\beta$ copies of $M$. The space $\Hom_{\s}(M,\pk)$ is a line
by~\eqref{eq:line}, and so is $\Hom_{\s}(M,M)$, because the endomorphisms of $M$ are scalars. Hence
the right-hand side has dimension $\dim H_0$ as well.
\end{proof}

We also need twisted maps between different modules. Let $\varphi$ be an automorphism of the
algebra $U_{\kb}$. A linear map $a\colon T\otimes U_{\kb}\to T'\otimes U_{\kb}$ is \emph{twisted by
$\varphi$} if $a(x\cdot m\cdot y)=\varphi(x)\cdot a(m)\cdot\varphi(y)$ for $x$,
$y\in U_{\kb}$, as in Subsection~\ref{ssec:modsetting}. Such a map is determined by its restriction
to $T\otimes1$, and we do not distinguish between the two. The composite of a map twisted by
$\varphi$ with a map twisted by $\varphi'$ is twisted by the composite of the automorphisms. In
particular, composing a map twisted by $\alpha$ with homomorphisms of bimodules gives a map
twisted by $\alpha$. Since $\alpha$ fixes $Z(U_{\kb})$ pointwise, a map $a$ twisted by $\alpha$ or
by $\alpha^{-1}$ maps $T\otimes U_{\kb}J_0$ into $T'\otimes U_{\kb}J_0$. Finally, as in
Section~\ref{sec:paths}, such a map sends invariant columns to invariant columns: an element $I$
of $T\otimes U_{\kb}$ is invariant if and only if $x\cdot I=I\cdot x$ for all $x\in U_{\kb}$, and
then $\varphi(x)\cdot a(I)=a(I)\cdot\varphi(x)$ for all $x$.

\begin{lemma}\label{lem:block}
\begin{enumerate}
\item The space $\Hom_{\s}(M,W\otimes M)$ is a line, it is spanned by $I[M]$ for some invariant
column $I\in(W\otimes U_{\kb})^{\s}$, and an invariant column $I'$ satisfies $I'[M]=0$ if and only
if $I'\in W\otimes U_{\kb}J_0$.
\item For every twisted block $a$ on $W$ there is a unique scalar $\ell_b(a)\in\kb$ such that
\begin{equation}\label{eq:wallell}
    a(I')[M]=\ell_b(a)\,I'[M]
\end{equation}
for every invariant column $I'\in(W\otimes U_{\kb})^{\s}$, and $\ell_b(a)$ depends linearly on $a$.
\item There is a twisted block $a$ on $W$ with $\ell_b(a)\neq0$.
\end{enumerate}
\end{lemma}
\begin{proof}
A homomorphism from $M$ to $W\otimes M$ takes its values in $\pk_W$, which is isomorphic to $\pk$
by Lemma~\ref{lem:packet}, so that $\Hom_{\s}(M,W\otimes M)$ is a line by~\eqref{eq:line}. The
rest of~(1) is Lemma~\ref{lem:end} for the trivial module and $W$. A twisted block $a$ on $W$
sends invariant columns to invariant columns and preserves $W\otimes U_{\kb}J_0$. By~(1) the rule
$I'[M]\mapsto a(I')[M]$ is therefore a well-defined endomorphism of the line
$\Hom_{\s}(M,W\otimes M)$, which depends linearly on $a$. This proves~(2).

For~(3) recall from the proof of Lemma~\ref{lem:added} that there are an injective homomorphism
$\iota$ from $W$ to a tensor power $T$ of the $\s_{\kb}$-module $V_{\kb}$ and a twisted map
$\tilde b_T$ on $T$ whose extension is a bijection of $T\otimes U_{\kb}$, with inverse twisted by
$\alpha^{-1}$. Let $I$ be an invariant column as in~(1). Then $(\iota\otimes\id)(I)$ is an
invariant column of $T$ whose evaluation $(\iota\otimes1)\,I[M]$ on $M$ is not zero, and
$I_T=\tilde b_T((\iota\otimes\id)(I))$ is an invariant column of $T$. If $I_T[M]$ were zero, then
$I_T$ would lie in $T\otimes U_{\kb}J_0$ by Lemma~\ref{lem:end}, and so would its image
$(\iota\otimes\id)(I)$ under $\tilde b_T^{-1}$. Hence $I_T[M]$ is a nonzero homomorphism from $M$
to $T\otimes M$. Its image lies in $\pk_T$. By Lemma~\ref{lem:packet} the packet $\pk_T$ is a
direct sum of copies of $\pk$ and of $M$, and $\pk_W$ is isomorphic to $\pk$. Each summand has an
injective homomorphism to $\pk_W$, given by this isomorphism or by its composite with $j_*$.
Composing the projection of $T\otimes M$ onto a summand in which $I_T[M]$ has a nonzero component
with such a homomorphism, we obtain a homomorphism $g\colon T\otimes M\to W\otimes M$ with
$g\,I_T[M]\neq0$. By Lemma~\ref{lem:end} we have $g=G[M]$ for some $G\in\mathcal I(T,W)$. The map
$a=G\,\tilde b_T\,(\iota\otimes\id)$ is a twisted block on $W$, and
$a(I)[M]=G[M]\,I_T[M]\neq0$. Hence $\ell_b(a)\neq0$.
\end{proof}

For the Galois action we let the exceptional root vary. We write $Y_0^\beta$ for the
point~\eqref{eq:wallpoint} attached to $\beta$ and $J_0^\beta$ for the kernel of
$\ev_{Y_0^\beta}$, and we recall from
Subsection~\ref{ssec:added} the action of $\Gk$ on $\car^*$, on the labels and on the blocks, the
spaces $\mathcal H_b$ of twisted blocks, the spaces $\mathcal P_b$ of pairs of degree at most
$n_0$, and their open subsets $\Omega_b$.

\begin{lemma}\label{lem:wallgalois}
Let $\sigma\in\Gk$ and let $\beta$ be an exceptional simple root, with label $b\in\Bl_1$.
\begin{enumerate}
\item The root $\sigma\beta$ is an exceptional simple root, its label is $\sigma b$, and
$\sigma Y_0^\beta=Y_0^{\sigma\beta}$. Moreover
$\sigma\big(\ev_Y(z)\big)=\ev_{\sigma Y}(\sigma z)$ for all $Y\in\car^*$ and $z\in Z(U_{\kb})$, so
that $\sigma(J_0^\beta)=J_0^{\sigma\beta}$.
\item For every $a\in\mathcal H_b$ we have $\ell_{\sigma b}(\sigma(a))=\sigma(\ell_b(a))$.
\item The set $\Omega'_b$ of the pairs $(a,a')\in\Omega_b$ with $\ell_b(a)\neq0$ is Zariski open in
$\mathcal P_b$, it is nonempty if $n_0$ is large, and $\sigma(\Omega'_b)=\Omega'_{\sigma b}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The action of $\sigma$ on $X$ preserves $\Sigma^+$, hence $\Pi$, and it is compatible with the
pairing between roots and coroots. Therefore
$\langle X,(\sigma\beta)^\vee\rangle=\langle X,\beta^\vee\rangle$, the root $\sigma\beta$ is
exceptional, and its orbit is $\sigma(\W\beta)$, whose label is $\sigma b$. The action permutes the
fundamental weights and fixes $\rho$, the integer $N_2$ does not depend on $\beta$, and the
coordinates of $Y_0^\beta$ are rational, whence $\sigma Y_0^\beta=Y_0^{\sigma\beta}$. With the
notation of Subsection~\ref{ssec:added}, transport of structure by $\tilde\sigma$ maps a vector of
highest weight $Y-\rho$ to a vector of highest weight $\sigma Y-\rho$, and $\tilde\sigma$ acts on
$Z(U_{\kb})$ as $\sigma$ does, because inner automorphisms fix the centre. Comparing the scalars by
which $z$ and $\sigma z$ act on these vectors gives
$\sigma(\ev_Y(z))=\ev_{\sigma Y}(\sigma z)$. This proves~(1).

For~(2) choose a $\sigma$-semilinear bijection $\varkappa\colon W_b\to W_{\sigma b}$ with
$\varkappa(xv)=\sigma(x)\varkappa(v)$ for $x\in U_{\kb}$, which exists because $W_{\sigma b}$ is
obtained from $W_b$ by transport of structure. The map $\varkappa\otimes\sigma$ from
$W_b\otimes U_{\kb}$ to $W_{\sigma b}\otimes U_{\kb}$ is bijective, it sends invariant columns to
invariant columns and $W_b\otimes U_{\kb}J_0^\beta$ onto
$W_{\sigma b}\otimes U_{\kb}J_0^{\sigma\beta}$, and it intertwines $a$ with $\sigma(a)$, because
$\alpha$ commutes with $\sigma$. By Lemma~\ref{lem:block} the scalar $\ell_b(a)$ is characterised
by the fact that $a(I)-\ell_b(a)I$ lies in $W_b\otimes U_{\kb}J_0^\beta$ for an invariant column
$I$ which does not. Applying $\varkappa\otimes\sigma$ we obtain the same relation for
$\sigma(a)$, the column $(\varkappa\otimes\sigma)(I)$ and the scalar $\sigma(\ell_b(a))$.

For~(3), the function $(a,a')\mapsto\ell_b(a)$ is a linear form on $\mathcal P_b$. If $n_0$
exceeds the degrees of the entries of the block $a$ of Lemma~\ref{lem:block}(3), the pair $(a,0)$
lies in $\mathcal P_b$ and this linear form is not zero. Its nonvanishing set and the set
$\Omega_b$, which is open and nonempty for $n_0$ large by Lemma~\ref{lem:added}, are nonempty
open subsets of a vector space. Hence their intersection $\Omega'_b$ is open and nonempty. The
last statement follows from~(2) and from $\sigma(\Omega_b)=\Omega_{\sigma b}$.
\end{proof}

From now on the added blocks on the labels of the exceptional roots are chosen in the subsets
$\Omega'_b$ of Lemma~\ref{lem:wallgalois}, as in Lemma~\ref{lem:added}, for an integer $n_0$ which
is large enough for all these labels. For the other labels of $\Bl_1$ we take
$\Omega'_b=\Omega_b$. This is the choice of the subsets $\Omega'_b$ which was left open in
Subsection~\ref{ssec:added}, and all the results of Section~\ref{sec:paths} apply to it. For an
exceptional root $\beta$ with label $b$ we put $\ell_b=\ell_b(a_b)$. Thus
\[
    \ell_b\neq0
    \qquad\text{and}\qquad
    \sigma(\ell_b)=\ell_{\sigma b}\quad\text{for all }\sigma\in\Gk ,
\]
because $\sigma(a_b)=a_{\sigma b}$.

\subsection{The singular map}\label{ssec:singular}
From now on the normalising polynomials $f_e$ are chosen as in Theorem~\ref{thm:paths}, for the
added blocks fixed above, and $\widehat F_\pth$, $\widehat K_e$ and $d_p$ are the constants, the
units and the tuples of that theorem for this choice. We fix a reduction with $p$ large and use
the notation and the results of Subsection~\ref{ssec:normalised} for these data. Since
$f_{we}(wY)=f_e(Y)$, Lemma~\ref{lem:family}(3) gives the relation~\eqref{eq:wallreflection} for
all steps $e$, all $w\in\W$ and all $u\in X/pX$. As in that subsection, $\alpha$, $a_b$ and $a'_b$
denote the normalised data of Subsections~\ref{ssec:modsetting} and~\ref{ssec:step}, for all
labels $b\in\Bl$, in the present subsection and in the proof of Proposition~\ref{prop:sign}.

We return to the exceptional root $\beta$, which is a simple root of the reference chamber $C_0$,
and we put $C'=s_\beta C_0$. Let $u\in X/pX$ be such that $\langle u,\beta^\vee\rangle=-1$ in $\Fp$,
and put $v=u+\beta=s_\beta u$. We abbreviate
\[
    Z_u=\bar Z_{C_0}(u),\qquad Z_v=\bar Z_{C_0}(v),\qquad
    P_u(n)=P_{C_0,u}(n),\qquad P_v(n)=P_{C_0,v}(n),
\]
we write $m_u$ and $m_v$ for the generators, and $P_u=P_u(1)$, $P_v=P_v(1)$. The coroot $h_\beta$
acts on $m_u$ by $\langle u-\rho,\beta^\vee\rangle=-2$ and on $m_v$ by $0$. We use the
following two identities of $\sltwo$, valid in any module. If a vector $m'$ is annihilated by
$e_\beta$ and $h_\beta m'=cm'$, then
\begin{equation}\label{eq:rankone}
    e_\beta F^im'=i(c-i+1)\,F^{i-1}m'\qquad(i\geq1).
\end{equation}
If $m'$ is annihilated by $F$ and $h_\beta m'=cm'$, then
\begin{equation}\label{eq:rankoneopp}
    Fe_\beta^im'=-i(c+i-1)\,e_\beta^{i-1}m'\qquad(i\geq1).
\end{equation}
By~\eqref{eq:rankone} the vector $Fm_v$ is annihilated by $e_\beta$. It is also annihilated by the
root vectors $e_\gamma$ of the positive roots $\gamma\neq\beta$, because $[e_\gamma,F]$ is zero or a
root vector of the positive root $\gamma-\beta$. Its weight is $v-\rho-\beta=u-\rho$. By the
universal property of the baby Verma module there is a homomorphism
\[
    \varsigma\colon Z_u\to Z_v,\qquad \varsigma(m_u)=Fm_v ,
\]
which we call the \defn{singular map}. Let $\n^-_\beta$ be the span of the $f_\gamma$ with
$\gamma\in\Sigma^+$, $\gamma\neq\beta$, which is an ideal of $\n^-$, and $u(\n^-_\beta)$ the
subalgebra of $U_0(\s)$ which it generates. Ordering the positive roots with $\beta$ last, we see
that $Z_u$ has the basis $f^{\underline a}F^im_u$, where $f^{\underline a}$ runs through the
monomials of $u(\n^-_\beta)$ and $0\leq i<p$, and similarly for $Z_v$. Since
$\varsigma(f^{\underline a}F^im_u)=f^{\underline a}F^{i+1}m_v$ and $F^p=0$, the kernel of
$\varsigma$ is $u(\n^-_\beta)F^{p-1}m_u$. We put
\[
    N=Z_u/\ker\varsigma ,
\]
with projection $\pi_N\colon Z_u\to N$, and we write $\bar\varsigma\colon N\to Z_v$ for the
injective homomorphism induced by $\varsigma$.

\begin{lemma}\label{lem:sing}
Let $p$ be large. If $P_v\,\varsigma=c\,\varsigma\,P_u$ for some $c\in\kk^\times$, then $c=1$.
\end{lemma}
\begin{proof}
We compare $P_u$ with the intertwiners $P_u(n)$, for $n$ in the subgroup of type $\mathrm{SL}_2$
attached to $\beta$, through the action of this subgroup on $N$.

We first show that every $P_u(n)$ preserves $\ker\varsigma$. Let $m'$ be the generator of
$\bar Z_{C'}(u)$. The positive roots of $C'$ are $-\beta$ and the positive roots $\gamma\neq\beta$,
and $\rho_{C'}=\rho-\beta$, so that $m'$ is annihilated by $F$, the coroot $h_\beta$ acts on it by
$\langle u-\rho+\beta,\beta^\vee\rangle=0$, and $\bar Z_{C'}(u)$ has the basis
$f^{\underline a}e_\beta^im'$. Let $\vartheta'\colon Z_u\to\bar Z_{C'}(u)$ be the homomorphism of
Subsection~\ref{ssec:normalised} for $\gamma=\beta$, which sends $m_u$ to $e_\beta^{p-1}m'$.
By~\eqref{eq:rankoneopp} with $c=0$ we have $Fe_\beta^km'=-k(k-1)e_\beta^{k-1}m'$, whence
\[
    \vartheta'(f^{\underline a}F^im_u)=f^{\underline a}F^ie_\beta^{p-1}m'
    =\prod_{k=p-i}^{p-1}\big(-k(k-1)\big)\;f^{\underline a}e_\beta^{p-1-i}m' .
\]
The product is nonzero for $0\leq i\leq p-2$, and it vanishes for $i=p-1$ because of the factor
with $k=1$. Hence $\ker\vartheta'=u(\n^-_\beta)F^{p-1}m_u=\ker\varsigma$. Since
$P_{C',u}(n)\vartheta'=\vartheta'P_u(n)$ by Lemma~\ref{lem:transport}(2), the automorphism
$P_u(n)$ preserves this kernel, and it induces an automorphism $P_N(n)$ of the vector space $N$.
By~\eqref{eq:wallPn} we have $P_N(n)\rho_N(a)=\rho_N(\alpha_n(a))P_N(n)$ for $a\in U(\s_{\kk})$.

Next we describe $N$. Let $l_i\in N$ be the image of $F^im_u$ for $0\leq i\leq p-2$, and $L$ the
span of these vectors. The root vectors $e_\gamma$ with $\gamma\in\Sigma^+$, $\gamma\neq\beta$,
annihilate $F^im_u$, because $e_\gamma F^i$ is a combination of the elements
$F^{i-k}(\ad F)^k(e_\gamma)$ and $(\ad F)^k(e_\gamma)$ is zero or a root vector of the positive root
$\gamma-k\beta$. Moreover $Fl_{p-2}=0$ in $N$, and~\eqref{eq:rankone} with $c=-2$ gives
$e_\beta l_i=-i(i+1)\,l_{i-1}$, which is nonzero for $1\leq i\leq p-2$. Thus $L$ is stable under
the subalgebra $\pp_\beta$ spanned by $\bbb$ and $F$, it is annihilated by the $e_\gamma$ with
$\gamma\neq\beta$, and it is a simple module over the Lie algebra $\sltwo$ spanned by $e_\beta$,
$h_\beta$ and $F$, of dimension $p-1$ and highest weight $p-2$. By the description of
$\ker\varsigma$, the module $N$ is free over $u(\n^-_\beta)$ on the basis $(l_i)$, so that
\[
    N=U_0(\s)\otimes_{U_0(\pp_\beta)}L=L\oplus\n^-_\beta N .
\]

Let $\varphi_\beta\colon\mathrm{SL}_2\to S$ be the homomorphism attached to the root $\beta$, whose
differential maps the standard basis of $\sltwo$ to $e_\beta$, $h_\beta$, $F$. For
$n\in\mathrm{SL}_2(\kk)$ we write $\Ad(n)$, $\alpha_n$, $P_u(n)$ and $P_N(n)$ for the objects
attached to $\varphi_\beta(n)$. The automorphism $\Ad(n)$ preserves $\pp_\beta$, the span of the
$e_\gamma$ with $\gamma\neq\beta$ and the ideal $\n^-_\beta$, and it fixes the kernel of $\beta$ in
$\car$. The simple module of highest weight $p-2$ is the differential of the representation of
$\mathrm{SL}_2$ on the homogeneous polynomials of degree $p-2$ in two variables. Hence there is a
rational representation $\varrho_L$ of $\mathrm{SL}_2$ on $L$ whose differential is the action of
$\sltwo$, and then $\varrho_L(n)\rho_L(a)=\rho_L(\Ad(n)a)\varrho_L(n)$ for all
$a\in U_0(\pp_\beta)$.
Indeed, for $a$ in $\sltwo$ this is the compatibility of a rational representation with its
differential, the kernel of $\beta$ in $\car$ is fixed by $\Ad(n)$ and acts on $L$ by scalars, and
the $e_\gamma$ with $\gamma\neq\beta$ act by zero. It follows that
\[
    R_N(n)(a\otimes l)=\Ad(n)(a)\otimes\varrho_L(n)l
\]
is a well-defined automorphism of $N$, that $R_N(n)\rho_N(a)=\rho_N(\Ad(n)a)R_N(n)$ for
$a\in U_0(\s)$, and that the entries of $R_N(n)$ and of its inverse, in the basis
$f^{\underline a}\otimes l_i$, are regular functions of $n$.

Consider now, for $n\in\mathrm{SL}_2(\kk)$, the automorphism
\[
    \Delta(n)=P_N(1)^{-1}\,R_N(n)\,P_N(n)\,R_N(n)^{-1}
\]
of the vector space $N$. Since $\alpha_n=\Ad(n)^{-1}\alpha\Ad(n)$, the relations satisfied by the
three factors give
\[
    R_N(n)P_N(n)R_N(n)^{-1}\,\rho_N(a)=\rho_N(\alpha(a))\,R_N(n)P_N(n)R_N(n)^{-1},
\]
so that $\Delta(n)$ commutes with $\rho_N(a)$ for every $a$. It therefore preserves
$\n^-_\beta N$, and it induces an endomorphism of the module $N/\n^-_\beta N\iso L$ over the Lie
algebra spanned by $\car$, $e_\beta$ and $F$. This module is absolutely simple, so that $\Delta(n)$
acts on it by a scalar $d(n)\in\kk^\times$, which is the coefficient of $1\otimes l_0$ in
$\Delta(n)(1\otimes l_0)$. Raising all the entries of a matrix to the $\delta$th power is
compatible with products. Hence $d(n)^\delta$ is an entry of the product of the four matrices
obtained in this way from the factors of $\Delta(n)$. The entries of $P_N(n)$ are entries of
$P_u(n)$ in the basis of monomials, and their $\delta$th powers are regular functions of $n$ by
Lemma~\ref{lem:family}(1). Thus $n\mapsto d(n)^\delta$ is a regular function without zeros on
$\mathrm{SL}_2$. As in the proof of Lemma~\ref{lem:family} it is constant, and since $\Delta(1)$ is
the identity we get $d(n)=1$ for all $n\in\mathrm{SL}_2(\kk)$.

Finally let $\dot s$ be the image under $\varphi_\beta$ of the matrix which sends the first basis
vector $\epsilon_1$ of $\kk^2$ to the second one $\epsilon_2$, and $\epsilon_2$ to $-\epsilon_1$.
It represents $s_\beta$, and $\Ad(\dot s)F=-e_\beta$. Identify $L$ with the polynomials of degree
$p-2$ in $\epsilon_1$, $\epsilon_2$ so that $l_0=\epsilon_1^{p-2}$. Then
$l_i=F^il_0=\frac{(p-2)!}{(p-2-i)!}\,\epsilon_1^{p-2-i}\epsilon_2^i$, and in particular
\[
    \varrho_L(\dot s)\,l_0=\epsilon_2^{p-2}=\frac{1}{(p-2)!}\,l_{p-2} .
\]
We use the constructions of Subsection~\ref{ssec:normalised} for $w=s_\beta$ with the
representative $\dot s$, and for the simple root $\beta$ of $C_0$ at the parameter $v$. They give
the bijection $\tau\colon Z_u\to\bar Z_{C'}(v)$ with $\tau(am_u)=\Ad(\dot s)(a)m'_v$, where $m'_v$
is the generator, and the homomorphism $\vartheta\colon\bar Z_{C'}(v)\to Z_v$ with
$\vartheta(m'_v)=F^{p-1}m_v$. By Lemma~\ref{lem:transport}(3) and~(2) we have
\[
    \tau\,P_u(\dot s)=P_{C',v}\,\tau,\qquad P_v\,\vartheta=\vartheta\,P_{C',v} .
\]
Hence $P_v\,\vartheta\tau=\vartheta\tau\,P_u(\dot s)$. We claim that
\begin{equation}\label{eq:wallcomposite}
    \vartheta\tau=(p-2)!\;\bar\varsigma\,R_N(\dot s)\,\pi_N .
\end{equation}
Indeed, both sides are linear maps $\psi\colon Z_u\to Z_v$ with
$\psi\rho(a)=\rho(\Ad(\dot s)a)\psi$, so that it is enough to compare their values at the generator
$m_u$. The left-hand side gives $\vartheta(m'_v)=F^{p-1}m_v$, and the right-hand side gives
$\bar\varsigma(l_{p-2})=\varsigma(F^{p-2}m_u)=F^{p-1}m_v$.
Inserting~\eqref{eq:wallcomposite} into $P_v\,\vartheta\tau=\vartheta\tau\,P_u(\dot s)$, and using
that $\pi_NP_u(\dot s)=P_N(\dot s)\pi_N$ and that $\pi_N$ is onto, we obtain
\[
    P_v\,\bar\varsigma=\bar\varsigma\,R_N(\dot s)\,P_N(\dot s)\,R_N(\dot s)^{-1}.
\]
On the other hand the hypothesis says that $P_v\,\bar\varsigma=c\,\bar\varsigma\,P_N(1)$. Since
$\bar\varsigma$ is injective, $R_N(\dot s)P_N(\dot s)R_N(\dot s)^{-1}=c\,P_N(1)$, that is,
$\Delta(\dot s)=c$. Therefore $c=d(\dot s)=1$.
\end{proof}

\subsection{The value of the modular tuple at the wall}\label{ssec:wallvalue}
We return to characteristic zero and make the line $\Hom_{\s}(M,W\otimes M)$ explicit, in a form
which passes to the reductions. By Lemma~\ref{lem:wallpoint} the characters $\ev_{Y_0+\xi}$, for
the weights $\xi$ of $W$ other than $0$ and $\beta$, are different from $\ev_{Y_0}$. Hence there
is $z_1\in Z(U_{\kb})$ with $\ev_{Y_0+\xi}(z_1)\neq\ev_{Y_0}(z_1)$ for all these $\xi$. The
polynomials
\[
    g_1(T)=\big(T-\ev_{Y_0}(z_1)\big)^2,
    \qquad
    g_2(T)=\prod_{\xi\neq0,\beta}\big(T-\ev_{Y_0+\xi}(z_1)\big)^{\dim W_\xi}
\]
are coprime, and we choose $r_1$, $r_2\in\kb[T]$ with $r_1g_1+r_2g_2=1$ and put
$z_2=(r_2g_2)(z_1)\in Z(U_{\kb})$. The packet $\pk_W$ is an extension of $M$ by $M^+$, by
Lemma~\ref{lem:packet}, so that $g_1(z_1)$ annihilates it. The module $W\otimes M$ has a filtration
with quotients $M(Y_0+\xi)$, where $\xi$ runs through the weights of $W$ with multiplicity. Its
generalised eigenspaces other than $\pk_W$ are therefore filtered by modules $M(Y_0+\xi)$ with
$\xi\neq0,\beta$, each of which occurs at most $\dim W_\xi$ times, and $g_2(z_1)$ annihilates
them. Hence $z_2$ acts on $W\otimes M$ as the projection $\pi_W$. By Lemma~\ref{lem:packet} the
line $\Hom_{\s}(M,W\otimes M)$ is spanned by the homomorphism which sends $m$ to
$F\,z_2\cdot(w_\beta\otimes m)$. We fix an invariant column $I$ whose evaluation on $M$ is this
homomorphism, as in Lemma~\ref{lem:block}, and we write $\ell=\ell_b$.
By~\eqref{eq:wallell} we have
\begin{equation}\label{eq:wallcolumn}
    I[M](m)=F\,z_2\cdot(w_\beta\otimes m),
    \qquad
    a_b(I)[M](m)=\ell\,F\,z_2\cdot(w_\beta\otimes m).
\end{equation}

\begin{proposition}\label{prop:sign}
Let $\beta$ be an exceptional simple root, $b\in\Bl_1$ the label of its orbit and $e=(b,\beta)$.
Then $f_e(Y_0)\neq0$, and in every reduction with $p$ large the entry of the tuple $d_p$ of
Theorem~\ref{thm:paths} on the label $b$ is
\begin{equation}\label{eq:wallsign}
    d_{b,p}=\frac{\ell_b}{f_e(Y_0)},
\end{equation}
where the right-hand side stands for its reduction.
\end{proposition}
\begin{proof}
We pass to a reduction in~\eqref{eq:wallcolumn}, compare the result with the
identity~\eqref{eq:edge} for the step $e$ at $x=0$, and apply Lemma~\ref{lem:sing}.

We include in the finite data the vectors $w_\beta$ and $w_0$, the elements $z_1$, $z_2$ and $I$,
the nonzero scalar $\ell$, the Harish-Chandra values which occur in $g_1$ and $g_2$, the
polynomials $r_1$ and $r_2$, and the closed path formed by the steps $e$ and $(b,-\beta)$. Let $p$
be large, and let $u\in X/pX$ be the reduction of $Y_0$, so that
$\langle u,\beta^\vee\rangle=-1$ and $f_e(u)$ is the reduction of $f_e(Y_0)$. We use the notation
of Subsection~\ref{ssec:singular} with this $u$ and $v=u+\beta$, and we write $y=t+u$. In this
reduction $\alpha$ and $a_b$ denote the normalised data, and we write $\alpha^\circ$ and
$a_b^\circ$ for the reductions of the automorphism and of the block of characteristic zero, so that
$\alpha=\alpha^\circ\Ad(g)^{-1}$ and $a_b=a_b^\circ\Ad(g)^{-1}$.

Both identities~\eqref{eq:wallcolumn} are equalities between elements of $W\otimes M$, and $M$ is
the quotient of $U_{\kb}$ by the left ideal generated by $\n$ and by the elements
$h-(Y_0-\rho)(h)$ with $h\in\car$. They are therefore congruences in $W\otimes U_{\kb}$ modulo this
left ideal, between elements which involve finitely many monomials, and they hold over the ring of
definition. In the reduction they become congruences modulo the left ideal generated by $\n$ and
the $h-(u-\rho)(h)$, which annihilates the generator $m_u$ of $Z_u$. Hence
\[
    I[Z_u](m_u)=F\,z_2\cdot(w_\beta\otimes m_u),
    \qquad
    a_b^\circ(I)[Z_u](m_u)=\ell\,F\,z_2\cdot(w_\beta\otimes m_u)
\]
in $W\otimes Z_u$. The column $I$ is invariant under the group $S$ in characteristic zero, and this
is a finite set of polynomial identities, so that its reduction is fixed by $\Ad(g)$. Consequently
$a_b(I)=a_b^\circ(\Ad(g)^{-1}I)=a_b^\circ(I)$, and the second identity holds for the normalised
block $a_b$. In the same way the reductions of $I$ and of $a_b(I)$ commute with $U(\s_{\kk})$, so
that $I[Z_u]$ and $a_b(I)[Z_u]$ are homomorphisms of modules from $Z_u$ to $W\otimes Z_u$.

Next we construct a homomorphism $j$ as in~\eqref{eq:edge} for the chamber $C_0$, which does not
make $\beta$ highest in general, in such a way that it can be specialised at $x=0$. We use the
filtration of Lemma~\ref{lem:babyverma}(4) for $W\otimes Z_{C_0}(y)$, with a basis of weight
vectors of $W$ ordered as follows: first the vectors whose weights are sums of positive roots and
are different from $0$ and $\beta$, then $w_\beta$, then $w_0$, then the remaining ones, each
group being ordered so that $\n$ maps every vector into the span of the preceding ones. Such an
order exists because $\beta$ is simple, as in the proof of Lemma~\ref{lem:packet}. We obtain
submodules
$N_{(1)}\subseteq N_{(2)}$ of $W\otimes Z_{C_0}(y)$, generated by the vectors $w'\otimes m$ with
$w'$ in the first group, respectively in the first group or in $\{w_\beta,w_0\}$. They are direct
summands as $\Ox$-modules, the quotient $N_{(2)}/N_{(1)}$ contains the submodule generated by the
class of $w_\beta\otimes m$, which is a direct summand isomorphic to $Z_{C_0}(y+\beta)$, and the
other quotients of the filtration are modules $Z_{C_0}(y+\xi)$ with $\xi\neq0,\beta$.

The element $z_1$ acts on $Z_{C_0}(y+\xi)$ by $\ev_{y+\xi}(z_1)\in\Ox$, whose constant term is the
reduction of $\ev_{Y_0+\xi}(z_1)$. Thus the constant terms of the coefficients of
\[
    g_{1,x}(T)=\big(T-\ev_y(z_1)\big)\big(T-\ev_{y+\beta}(z_1)\big),
    \qquad
    g_{2,x}(T)=\prod_{\xi\neq0,\beta}\big(T-\ev_{y+\xi}(z_1)\big)^{\dim W_\xi}
\]
are the coefficients of the reductions of $g_1$ and $g_2$. For $p$ large these reductions are
coprime, so that the resultant of the monic polynomials $g_{1,x}$ and $g_{2,x}$ is a unit of
$\Ox$. Hence there are $r_{1,x}$, $r_{2,x}\in\Ox[T]$ with $r_{1,x}g_{1,x}+r_{2,x}g_{2,x}=1$.
Since $g_{1,x}(z_1)g_{2,x}(z_1)$ annihilates $W\otimes Z_{C_0}(y)$, the operator
$\epsilon_x=(r_{2,x}g_{2,x})(z_1)$ is an idempotent endomorphism of this module. It vanishes on
$N_{(1)}$, where $g_{2,x}(z_1)=0$, and it induces the identity on $N_{(2)}/N_{(1)}$, where
$g_{1,x}(z_1)=0$. At $x=0$ it specialises to the projection onto the kernel of $g_1(z_1)$ along
the kernel of $g_2(z_1)$ in $W\otimes Z_u$, which is also the action of $z_2$.

The vector $\epsilon_x(w_\beta\otimes m)$ has weight $y+\beta-\rho$, and it is annihilated by $\n$,
because $\epsilon_x$ commutes with the action of $\s$ and $\n$ maps $w_\beta\otimes m$ into
$N_{(1)}$. Let
\[
    j\colon Z_{C_0}(y+\beta)\to W\otimes Z_{C_0}(y),
    \qquad
    j(m)=\epsilon_x(w_\beta\otimes m),
\]
be the corresponding homomorphism. Its image lies in $N_{(2)}$, and its composite with the
projection $N_{(2)}\to N_{(2)}/N_{(1)}$ sends $m$ to the class of $w_\beta\otimes m$, so that this
composite is an isomorphism onto a direct summand. Therefore $j$ has a retraction as a map of
$\Ox$-modules. In particular $j$ is nonzero over $\Kx$, and its specialisation
\[
    j_0\colon Z_v\to W\otimes Z_u,
    \qquad
    j_0(m_v)=z_2\cdot(w_\beta\otimes m_u),
\]
is injective. We write~\eqref{eq:edge} for the aligned block of the label $b$, for $n=1$, with the
intertwiners $\tilde P_y(1)$ of determinant one of Subsection~\ref{ssec:normalised} and with this
$j$. All the terms have entries in $\Ox^\flat$, and setting $x=0$ we obtain
\begin{equation}\label{eq:wallstep}
    a_b[Z_u]\,(1\otimes P_u)\,j_0=\kappa\,j_0\,P_v,
    \qquad
    \kappa=f_e(u)\,q_e(u).
\end{equation}

We combine the two computations. The homomorphisms $I[Z_u]$ and $j_0\varsigma$ from $Z_u$ to
$W\otimes Z_u$ take the same value $F\,z_2\cdot(w_\beta\otimes m_u)$ at $m_u$, and similarly for
$a_b(I)[Z_u]$ and $\ell\,j_0\varsigma$. Hence $I[Z_u]=j_0\,\varsigma$ and
$a_b(I)[Z_u]=\ell\,j_0\,\varsigma$. By~\eqref{eq:wallPn} the automorphism $P_u$ of the vector space
$Z_u$ implements $\alpha$, and~\eqref{eq:columneval} gives
\[
    a_b(I)[Z_u]=a_b[Z_u]\,(1\otimes P_u)\,I[Z_u]\,P_u^{-1} .
\]
Inserting the two formulas above and~\eqref{eq:wallstep} we get
$\ell\,j_0\,\varsigma=\kappa\,j_0\,P_v\,\varsigma\,P_u^{-1}$, and since $j_0$ is injective
\[
    \kappa\,P_v\,\varsigma=\ell\,\varsigma\,P_u .
\]
The scalar $\ell$ is nonzero in characteristic zero, hence in the reduction, and
$\varsigma P_u\neq0$. Thus $\kappa\neq0$, and Lemma~\ref{lem:sing} with $c=\ell/\kappa$ gives
$\kappa=\ell$, that is,
\[
    f_e(u)\,q_e(u)=\ell .
\]
In particular $f_e(u)\neq0$. Since this holds in reductions with $p$ arbitrarily large, and
$f_e(u)$ is the reduction of $f_e(Y_0)$, we have $f_e(Y_0)\neq0$.

It remains to pass from the value $q_e(u)$ to the product along $p$ steps. Put $e^-=(b,-\beta)$,
which is the step $s_\beta e$, and let $\widehat F$ be the constant of the closed path $(e,e^-)$.
By~\eqref{eq:wallproducts} we have $q_e(u')\,q_{e^-}(u'+\beta)=\widehat F$ for every $u'\in X/pX$,
and~\eqref{eq:wallreflection} for $w=s_\beta$ gives
$q_{e^-}(u'+\beta)=q_e(s_\beta(u'+\beta))$. For $u'=u+i\beta$ we have
$s_\beta(u'+\beta)=v-(i+1)\beta=u-i\beta$, whence
\[
    q_e(u+i\beta)\,q_e(u-i\beta)=\widehat F\qquad(i\in\Z/p\Z).
\]
Grouping the factors of the second product of~\eqref{eq:wallproducts} in pairs, with the single
unpaired factor $q_e(u)$, we find $\widehat K_e(0)=q_e(u)\,\widehat F^{(p-1)/2}$. On the other
hand Theorem~\ref{thm:paths}, applied to a finite set of closed paths which contains $(e,e^-)$,
gives $d_{b,p}^{\,p}=\widehat K_e(0)$ and $d_{b,p}^{\,2}=\widehat F$. Hence
$d_{b,p}^{\,p}=q_e(u)\,d_{b,p}^{\,p-1}$, and $d_{b,p}=q_e(u)=\ell/f_e(u)$, which
is~\eqref{eq:wallsign}.
\end{proof}

\subsection{The tuple and its cocycle}\label{ssec:tuple}
We return to characteristic zero and to all the labels. Two groups act on the set
$(\kb^\times)^{\Bl}$ of tuples. For $z\in\cZ(\kb)$ and a tuple $d$ we write $z\cdot d$ for the tuple
with entries $\omega_b(z)\,d_b$. For $\sigma\in\Gk$ we write ${}^\sigma d$ for the tuple with
entries
\[
    ({}^\sigma d)_{\sigma b}=\sigma(d_b)\qquad(b\in\Bl).
\]
On the entries with labels in $\Bl_0$ the first action is the multiplication by the image of $z$
in $\cT(\kb)$, and the second one is the action of $\Gk$ on $\cT(\kb)$. For every $b\in\Bl$ there
is a $\sigma$-semilinear bijection $\varkappa\colon W_b\to W_{\sigma b}$ with
$\varkappa(xv)=\sigma(x)\varkappa(v)$ for $x\in U_{\kb}$, as in the proof of
Lemma~\ref{lem:wallgalois}. It satisfies $\varkappa(gv)=\sigma(g)\varkappa(v)$ for
$g\in\Sb(\kb)$, because this group is generated by exponentials of nilpotent elements of
$\s_{\kb}$. Applying this to the elements of the centre we find
$\sigma(\omega_b(z))=\omega_{\sigma b}(\sigma z)$, and therefore
\begin{equation}\label{eq:wallactions}
    {}^\sigma(z\cdot d)=\sigma(z)\cdot{}^\sigma d .
\end{equation}

\begin{theorem}\label{thm:tuple}
There is a tuple $d=(d_b)_{b\in\Bl}$ of nonzero elements of $\kb$ with the following properties.
\begin{enumerate}
\item The tuple $r=(d_b)_{b\in\Bl_0}$ belongs to $\cR$.
\item For every closed path $\pth=(e_1,\dots,e_l)$ we have
$\prod_{j=1}^{l}d_{b(e_j)}=\widehat F_\pth$.
\item For every $\sigma\in\Gk$ there is an element $c_\sigma\in\cZ(\kb)$ such that
\[
    \sigma(d_b)=\omega_{\sigma b}(c_\sigma)\,d_{\sigma b}\quad\text{for }b\in\Bl_0
    \qquad\text{and}\qquad
    \sigma(d_b)=d_{\sigma b}\quad\text{for }b\in\Bl_1 .
\]
\end{enumerate}
The element $c_\sigma$ is unique, and $\sigma\mapsto c_\sigma$ is a continuous cocycle of $\Gk$
with values in $\cZ(\kb)$, that is, $c_{\sigma\tau}=c_\sigma\,\sigma(c_\tau)$ for all $\sigma$,
$\tau\in\Gk$.
\end{theorem}
\begin{proof}
Let $\mathcal D$ be the set of the tuples $d\in(\kb^\times)^{\Bl}$ which satisfy~(1) and~(2) and
\begin{equation}\label{eq:wallsystem}
    d_b=\frac{\ell_b}{f_{(b,\beta)}(Y_0^\beta)}
    \qquad\text{for every exceptional simple root $\beta$, with label $b$.}
\end{equation}
The right-hand side is defined by Proposition~\ref{prop:sign}, and the label $b$ determines $\beta$
by Lemma~\ref{lem:exceptional}. We show that $\mathcal D$ is not empty, that $\cZ(\kb)$ acts simply
transitively on it, and that it is stable under $\Gk$.

For $b\in\Bl$ let $\pth_b$ be a closed path whose steps are the $(b,\chi)$, where $\chi$ runs once
through the orbit $\W\mu_b$. Its equation reads $d_b^{n_b}=\widehat F_{\pth_b}$, where $n_b$ is the
number of elements of the orbit. Hence the set $\mathcal D_0$ of the solutions of the equations of
the paths $\pth_b$ is finite. Suppose that $\mathcal D$ is empty. Then every element of
$\mathcal D_0$ violates the equation of some closed path, or the condition $r\in\cR$,
or~\eqref{eq:wallsystem}. Choosing a violated path whenever there is one, we obtain a finite set of
closed paths, which we take to contain the $\pth_b$, such that the system formed by their
equations, by the condition $r\in\cR$ and by~\eqref{eq:wallsystem} has no solution in
$(\kb^\times)^{\Bl}$. By Lemma~\ref{lem:coset}(2) the set $\cR$ is the set of zeros of finitely
many polynomials in the entries of $r$ and their inverses. By the Nullstellensatz there is an
identity which expresses $1$ as a combination of the equations of this finite system, with
coefficients which are polynomials in the $d_b$ and the $d_b^{-1}$. We add this identity to the
finite data, together with the closed paths of the system and the data used in
Proposition~\ref{prop:sign}. In a reduction with $p$ large the identity persists, so that the
reduced system has no solution in $(\kk^\times)^{\Bl}$. On the other hand the tuple $d_p$ of
Theorem~\ref{thm:paths} satisfies the reduced path equations, its part with labels in $\Bl_0$ is
the tuple $r_p$, which lies in the reduction of $\cR$ by Lemma~\ref{lem:coset}(4), and it
satisfies the reduction of~\eqref{eq:wallsystem} by Proposition~\ref{prop:sign}. This
contradiction shows that $\mathcal D\neq\varnothing$.

Let $d$ and $d'$ be elements of $\mathcal D$. They satisfy the path equations, and
by~\eqref{eq:wallsystem} they have the same entries on the labels of the exceptional roots. By
Lemma~\ref{lem:ambiguity} there is a unique $z\in\cZ(\kb)$ with $d'=z\cdot d$. Conversely let
$d\in\mathcal D$ and $z\in\cZ(\kb)$. The tuple $z\cdot d$ satisfies the path equations by
Lemma~\ref{lem:ambiguity}, its part in $\cT(\kb)$ lies in $\cR$ because $\cR$ is a coset of a
subgroup which contains $\cZ$, by Lemma~\ref{lem:coset}(2), and its entries on $\Bl_1$ are those
of $d$. Hence $z\cdot d\in\mathcal D$, and $\cZ(\kb)$ acts simply transitively on $\mathcal D$.

Let now $\sigma\in\Gk$ and $d\in\mathcal D$. We claim that ${}^\sigma d\in\mathcal D$. Let $\pth$ be
a closed path. Then $\sigma^{-1}\pth$ is a closed path whose labels are the $\sigma^{-1}b(e_j)$, and
Theorem~\ref{thm:paths} gives
\[
    \prod_{j=1}^{l}({}^\sigma d)_{b(e_j)}
    =\sigma\Big(\prod_{j=1}^{l}d_{\sigma^{-1}b(e_j)}\Big)
    =\sigma\big(\widehat F_{\sigma^{-1}\pth}\big)=\widehat F_\pth .
\]
The part of ${}^\sigma d$ in $\cT(\kb)$ is the conjugate of $r$ under $\sigma$, and it lies in $\cR$
because $\cR$ is stable under $\Gk$ by Lemma~\ref{lem:coset}(3). Finally let $\beta$ be an
exceptional simple root with label $b$. By Lemma~\ref{lem:wallgalois}(1) the root $\sigma\beta$ is
exceptional with label $\sigma b$, every exceptional root arises in this way, and
\[
    ({}^\sigma d)_{\sigma b}=\sigma(d_b)
    =\frac{\sigma(\ell_b)}{\sigma\big(f_{(b,\beta)}(Y_0^\beta)\big)}
    =\frac{\ell_{\sigma b}}{f_{(\sigma b,\sigma\beta)}(Y_0^{\sigma\beta})} ,
\]
where the last equality uses the relation $\sigma(f_e(Y))=f_{\sigma e}(\sigma Y)$ of
Theorem~\ref{thm:paths}. This proves the claim.

Fix $d\in\mathcal D$. It satisfies~(1) and~(2). For $\sigma\in\Gk$ the tuple ${}^\sigma d$ lies in
$\mathcal D$, so that there is a unique $c_\sigma\in\cZ(\kb)$ with ${}^\sigma d=c_\sigma\cdot d$.
Reading this equality at the label $\sigma b$ gives~(3), and conversely~(3) says that
${}^\sigma d=c_\sigma\cdot d$, so that $c_\sigma$ is unique. For $\sigma$, $\tau\in\Gk$ we get
from~\eqref{eq:wallactions}
\[
    c_{\sigma\tau}\cdot d={}^{\sigma}({}^{\tau}d)={}^\sigma(c_\tau\cdot d)
    =\sigma(c_\tau)\cdot{}^\sigma d=\sigma(c_\tau)\,c_\sigma\cdot d ,
\]
whence $c_{\sigma\tau}=c_\sigma\,\sigma(c_\tau)$. For the continuity, let $k'\subseteq\kb$ be a
finite Galois extension of $k$ which contains the entries of $d$ and such that $\Gal(\kb/k')$ acts
trivially on $\Bl$. Such an extension exists because the stabilisers of the labels are open
subgroups. For $\tau\in\Gal(\kb/k')$ we have ${}^\tau d=d$, hence $c_\tau=1$ and
$c_{\sigma\tau}=c_\sigma$ for all $\sigma$. Thus $c$ is constant on the cosets of an open subgroup,
which is the continuity.
\end{proof}

\section{Operators on the group and the central twist}\label{sec:twist}

In this section we prove Theorem~\ref{thm:reduction}. The Galois group moves the tuple $d$ of
Theorem~\ref{thm:tuple} by a cocycle $c$ with values in the centre $\cZ$ of $\Sb$, and by
Proposition~\ref{prop:lifting} it is enough to show that $c$ is a coboundary in $\Sb(\kb)$. To this
end we build from the blocks and from $d$ a homomorphism $\Xi$ from the coordinate ring of
$\Sb_{\kb}$ to the division ring of fractions of the ring of differential operators on $\Sb_{\kb}$
(Proposition~\ref{prop:operators}). It restricts to a homomorphism from the coordinate ring of the
torsor $Y_c$ defined by $c$ to the fractions of the operators defined over $k$, and the theorem of
Grothendieck and Serre then gives a rational point of $Y_c$ (Corollary~\ref{cor:valuation}).

\subsection{Notation and conventions}
Throughout this section we are in the standing situation of Subsection~\ref{ssec:standing}, with
the hypothesis and the identifications of Subsection~\ref{ssec:identified}, and until the proof of
Theorem~\ref{thm:reduction} we assume that $\s\neq0$. We write $U_{\kb}=U\otimes_k\kb$ and we
denote again by $\alpha$ the automorphism $\alpha\otimes\id$ of $U_{\kb}$. It commutes with the
action of $\Gk$ on the second factor, and it fixes the centre $Z(U_{\kb})=Z(U)\otimes_k\kb$
pointwise.

We keep the notation of Sections~\ref{sec:verma} to~\ref{sec:walls}. Positive roots, simple roots
and dominant weights refer to the reference chamber, whose half sum of positive roots is $\rho$.
Let $X^+$ be the set of the dominant elements of $X$, and for $\lambda\in X^+$ let $L_\lambda$ be
the simple $\s_{\kb}$-module of highest weight $\lambda$. By an \defn{ordinary module} we mean a
finite-dimensional $\Sb_{\kb}$-module, regarded as a module over $U_{\kb}$. Since $X$ is the
character lattice of a maximal torus of the connected semisimple group $\Sb_{\kb}$, the ordinary
modules are the direct sums of modules $L_\lambda$ with $\lambda\in X^+$. A \emph{homomorphism}
between ordinary modules is a homomorphism of $U_{\kb}$-modules. It commutes with the action of
$\Sb(\kb)$, because this group is generated by the exponentials of the nilpotent elements of
$\s_{\kb}$. The group $\cZ(\kb)$ acts on $L_\lambda$ through the character
$\omega_\lambda$ of Section~\ref{sec:walls}.

We write $\kb[\car^*]$ and $\kb(\car^*)$ for the algebra of polynomial functions and for the field
of rational functions on $\car^*$, and $Y$ for the variable in $\car^*$. The centre $Z(U_{\kb})$
acts on $L_\lambda$ through $\ev_{\lambda+\rho}$, and the map which sends $z$ to the function
$Y\mapsto\ev_Y(z)$ is an isomorphism from $Z(U_{\kb})$ onto the algebra $\kb[\car^*]^{\W}$ of
invariant polynomial functions~\cite{Dixmier}. Since every invariant rational function is a
quotient of invariant polynomials, it extends to an isomorphism from the field $\Frac Z(U_{\kb})$
onto $\kb(\car^*)^{\W}$.

The action of $\Gk$ on $\car^*$ defined in Section~\ref{sec:paths} preserves $X$, $Q$ and $X^+$, it
permutes the simple roots compatibly with the pairing with the coroots, and it fixes $\rho$. Let
$\sigma\in\Gk$ and let $T$ and $T'$ be modules over $U_{\kb}$. A \defn{$\sigma$-isomorphism} from
$T$ to $T'$ is a bijective additive map $\phi\colon T\to T'$ such that $\phi(tv)=\sigma(t)\phi(v)$
and $\phi(uv)=\sigma(u)\phi(v)$ for all $t\in\kb$, $u\in U_{\kb}$ and $v\in T$. By transport of
structure, for every $\lambda\in X^+$ there is a $\sigma$-isomorphism from $L_\lambda$ to
$L_{\sigma\lambda}$, and it is unique up to a nonzero scalar by Schur's lemma. A
$\sigma$-isomorphism $\phi$ between ordinary modules satisfies $\phi(gv)=\sigma(g)\phi(v)$ for
$g\in\Sb(\kb)$, again because $\Sb(\kb)$ is generated by exponentials. The composite of a
$\sigma$-isomorphism and of a $\tau$-isomorphism is a $\tau\sigma$-isomorphism.

The twisted maps, their product $\boxtimes$, the labels $b\in\Bl=\Bl_0\sqcup\Bl_1$ with their
modules $W_b$ and blocks $a_b$, the steps and the paths are those of Section~\ref{sec:paths}. The
modules $W_b$ are ordinary. A twisted map $a$ on a module $W$ satisfies
\begin{equation}\label{eq:tw-twisted}
    \alpha(x)\cdot a(w)-a(w)\cdot\alpha(x)=a(xw)
\end{equation}
for all $x\in\s_{\kb}$ and $w\in W$, where the dots denote the diagonal left action and the right
multiplication of the bimodule $W\otimes U_{\kb}$. For $b\in\Bl_0$ the block $a_b$ is the chosen
diagonal block of type $b$, evaluated at zero in the variables of $\dd$, and for $b\in\Bl_1$ it is
the added block, chosen as in Section~\ref{sec:walls}. If $a$ is a twisted map on $W_b$ and
$\phi\colon W_b\to W_{\sigma b}$ is a $\sigma$-isomorphism, the conjugate $\sigma(a)$ is the twisted
map $(\phi\otimes\sigma)\,a\,\phi^{-1}$ on $W_{\sigma b}$, because the conjugation by $\phi$ is
the isomorphism from $\End(W_b)$ onto $\End(W_{\sigma b})$ induced by the action of $\sigma$ on
$U_{\kb}$. For a path $\pth=(e_1,\dots,e_l)$ with steps $e_j=(b_j,\chi_j)$ we write
$\eta_j=\chi_1+\dots+\chi_j$ for its partial sums and $|\pth|=\eta_l$ for its weight. Every element
of $X$ is the weight of a path.

By Theorems~\ref{thm:paths} and~\ref{thm:tuple} there are nonzero polynomial functions
$f_e\in\kb[\car^*]$, one for each step $e$, a tuple $d=(d_b)_{b\in\Bl}$ of nonzero elements of
$\kb$ whose part $r=(d_b)_{b\in\Bl_0}$ belongs to $\cR$, and a continuous cocycle
$\sigma\mapsto c_\sigma$ of $\Gk$ with values in $\cZ(\kb)$, with the following properties. For
every closed path $\pth$ the rational function $F_\pth$ of Lemma~\ref{lem:loop} is
\begin{equation}\label{v2:tw-F}
    F_\pth(Y)=\prod_{j=1}^{l}d_{b_j}\,f_{e_j}(Y+\eta_{j-1}) ,
\end{equation}
and for all steps $e$, all labels $b$, all $w\in\W$ and all $\sigma\in\Gk$ we have
\begin{equation}\label{eq:tw-dgalois}
    f_{we}(wY)=f_e(Y),
    \qquad
    \sigma\bigl(f_e(Y)\bigr)=f_{\sigma e}(\sigma Y),
    \qquad
    \sigma(d_b)=\omega_{\sigma b}(c_\sigma)\,d_{\sigma b} .
\end{equation}
Here $\omega_b=\omega_{\mu_b}$ is the character of $\cZ(\kb)$ on $W_b$. It coincides with
$\omega_\chi$ for every weight $\chi$ of $W_b$, and it is trivial for $b\in\Bl_1$.

\subsection{Matrices, evaluations and generic weights}
Let $W_1$ and $W_2$ be finite-dimensional vector spaces over $\kb$ and let $R$ be a $\kb$-algebra.
A \defn{matrix from $W_1$ to $W_2$ with coefficients in $R$} is an element of
$\Hom(W_1,W_2)\otimes R$. Matrices are composed by composing the first factors and multiplying the
coefficients. A linear map $a\colon W\to W\otimes R$ is the same thing as a matrix from $W$ to
$W$. In particular the twisted maps are matrices with coefficients in $U_{\kb}$, and the invariant
columns and rows of Subsection~\ref{ssec:loop} are matrices from $\kb$ to $W$ and from $W$ to
$\kb$. Besides $U_{\kb}$ we use the algebras of coefficients
\[
    U_{\kb}(Y)=U_{\kb}\otimes_{\kb}\kb(\car^*)
    \qquad\text{and}\qquad
    \widetilde U=U_{\kb}\otimes_{Z(U_{\kb})}\Frac Z(U_{\kb}) .
\]
Every element of $\widetilde U$ is of the form $uz^{-1}$ with $u\in U_{\kb}$ and $z\in Z(U_{\kb})$
nonzero. The automorphism $\alpha$ acts on these algebras through the factor $U_{\kb}$, and on
matrices through their coefficients.

Let $A=\sum_s\phi_s\otimes u_s$ be a matrix from $W_1$ to $W_2$ with coefficients in $U_{\kb}$, and
let $T$ be a module over $U_{\kb}$. As in Section~\ref{sec:verma}, the \emph{evaluation} of $A$ on
$T$ is the linear map
\[
    A[T]\colon W_1\otimes T\to W_2\otimes T,
    \qquad
    w\otimes m\mapsto\sum_s\phi_s(w)\otimes u_sm .
\]
The evaluation of a composite is the composite of the evaluations, and
$A[T']\,(1\otimes\phi)=(1\otimes\phi)\,A[T]$ for every homomorphism of modules $\phi\colon T\to T'$.
For $\lambda\in X^+$ we write $A[\lambda]=A[L_\lambda]$. If $A$ has coefficients in $U_{\kb}(Y)$
without pole at $\lambda+\rho$, we write $A[\lambda]$ for the evaluation on $L_\lambda$ of the
matrix obtained by specialising the parameter to $Y=\lambda+\rho$. If $A$ has coefficients in
$\widetilde U$ whose denominators do not vanish at $\lambda+\rho$, we write $A[\lambda]$ for the
map obtained by letting $uz^{-1}$ act on $L_\lambda$ as $\ev_{\lambda+\rho}(z)^{-1}u$. The three
conventions are related by the homomorphism of algebras
\begin{equation}\label{eq:tw-hc}
    U_{\kb}\otimes_{\kb}\kb(\car^*)^{\W}\to\widetilde U,
\end{equation}
which is the identity on $U_{\kb}$ and the inverse of the isomorphism of Harish-Chandra on
$\kb(\car^*)^{\W}$. A matrix with coefficients in the source of~\eqref{eq:tw-hc} and its image
have the same evaluations $[\lambda]$, because $z\in Z(U_{\kb})$ acts on $L_\lambda$ by
$\ev_{\lambda+\rho}(z)$.

Let now $W_1$ and $W_2$ be ordinary modules. The Lie algebra $\s_{\kb}$ acts on $\Hom(W_1,W_2)$ by
$x\cdot\phi=x\phi-\phi x$ and on $U_{\kb}$ by the adjoint action, hence on the matrices from $W_1$
to $W_2$ with coefficients in $U_{\kb}$ or in $U_{\kb}(Y)$. A matrix is \defn{invariant} if it is
annihilated by this action. A composite of invariant matrices is invariant, and the evaluations
$A[T]$ and $A[\lambda]$ of an invariant matrix $A$ are homomorphisms of modules, where the tensor
products carry the diagonal action. If $A$ is an invariant matrix from $W$ to $W$ with coefficients
in $U_{\kb}(Y)$, its partial trace $\tr_W(A)$, obtained by applying the trace to the first factor,
is invariant under the adjoint action, so that it lies in $Z(U_{\kb})\otimes_{\kb}\kb(\car^*)$,
on which $\ev_Y$ is defined as in Subsection~\ref{ssec:loop}. Since $\tr_W(A)$ acts on
$L_\lambda$ as the partial trace of $A[\lambda]$, we have
\begin{equation}\label{eq:tw-trace}
    \ev_{\lambda+\rho}\bigl(\tr_W(A)\bigr)=\frac{\tr\bigl(A[\lambda]\bigr)}{\dim L_\lambda}
\end{equation}
whenever the coefficients of $A$ have no pole at $\lambda+\rho$.

A subset $\Omega$ of $X^+$ is \defn{generic} if there are an integer $n$ and a nonzero polynomial
function $q$ on $\car^*$ such that $\Omega$ contains every $\lambda\in X^+$ with $q(\lambda)\neq0$
and $\langle\lambda,\beta^\vee\rangle\geq n$ for all simple roots $\beta$. A statement holds
\defn{for generic $\lambda$} if it holds for all $\lambda$ in some generic set. The intersection of
finitely many generic sets is generic. If $\Omega$ is generic, then so are its image under an
element of $\Gk$ and, for every $\eta\in X$, the set of the $\lambda\in X^+$ with
$\lambda+\eta\in\Omega$. Hence finitely many statements which hold for generic $\lambda$ hold
simultaneously for generic $\lambda$, also after finitely many translations of $\lambda$, and each
argument below involves finitely many of them. A generic set is not empty. Indeed, $X^+$ contains a
basis $\nu_1,\dots,\nu_r$ of $\car^*$, and if $n$ and $q$ are as above and $\lambda_0\in X^+$ is
far enough from the walls, then $\Omega$ contains all the weights $\lambda_0+\sum_in_i\nu_i$, with
nonnegative integers $n_i$, at which $q$ does not vanish, and $q$ does not vanish at all of them.

Finally let $W$ be an ordinary module, with weight spaces $W_\eta$. For generic $\lambda$ the
weight $\lambda+\eta$ is dominant for every weight $\eta$ of $W$, and then
\begin{equation}\label{eq:tw-dec}
    W\otimes L_\lambda\iso\bigoplus_{\eta}L_{\lambda+\eta}^{\oplus\dim W_\eta},
\end{equation}
where $\eta$ runs through the weights of $W$. Indeed, by Weyl's character
formula~\cite{Jacobson} the character of $L_\lambda$ is $A_{\lambda+\rho}/A_\rho$, where
$A_\mu=\sum_{w\in\W}\det(w)\,e^{w\mu}$, and since the character of $W$ is invariant under $\W$, its
product with $A_{\lambda+\rho}$ is $\sum_\eta\dim W_\eta\,A_{\lambda+\eta+\rho}$. Thus the two sides
of~\eqref{eq:tw-dec} have the same character. When~\eqref{eq:tw-dec} holds we denote by
$(W\otimes L_\lambda)_\eta$ the isotypic component of type $L_{\lambda+\eta}$ of
$W\otimes L_\lambda$. If $W$ is simple and $\eta$ is an extremal weight of $W$, then
$\dim W_\eta=1$ and this component is a simple module.

\subsection{The intertwiners}
As in Section~\ref{sec:layer}, for every $\lambda\in X^+$ there is an invertible linear map
$P_\lambda\colon L_\lambda\to L_\lambda$, unique up to a nonzero scalar, such that
\begin{equation}\label{eq:tw-P}
    \alpha(u)\,P_\lambda v=P_\lambda\,uv
    \qquad\text{for all }u\in U_{\kb}\text{ and }v\in L_\lambda ,
\end{equation}
because the module obtained from $L_\lambda$ by letting $u$ act as $\alpha(u)$ is simple and has
the central character of $L_\lambda$. In this section we choose these maps anew, in such a way that
\begin{equation}\label{eq:tw-Pgalois}
    \phi\,P_\lambda\,\phi^{-1}=P_{\sigma\lambda}
\end{equation}
for every $\sigma\in\Gk$, every $\lambda\in X^+$ and every $\sigma$-isomorphism
$\phi\colon L_\lambda\to L_{\sigma\lambda}$. This is possible. For any solution $P$
of~\eqref{eq:tw-P} the map $\phi P\phi^{-1}$ is linear, it does not depend on the choice of
$\phi$, and it solves~\eqref{eq:tw-P} for the weight $\sigma\lambda$, because $\alpha$ commutes
with $\sigma$. Let $\Gamma_\lambda$ be the stabiliser of $\lambda$ in $\Gk$, an open subgroup, and
choose for every $\sigma\in\Gamma_\lambda$ a $\sigma$-isomorphism $\phi_\sigma$ from $L_\lambda$ to
itself. Fix a solution $P$ and write $\phi_\sigma P\phi_\sigma^{-1}=u_\sigma P$ with
$u_\sigma\in\kb^\times$. Since $\phi_\sigma\phi_\tau$ is a $\sigma\tau$-isomorphism, we have
$u_{\sigma\tau}=u_\sigma\,\sigma(u_\tau)$ for $\sigma,\tau\in\Gamma_\lambda$, and $u_\sigma=1$ for
$\sigma$ in an open subgroup, because $L_\lambda$ and $P$ are defined over a finite extension of
$k$. By Hilbert's Theorem~90~\cite{Serre} there is $t\in\kb^\times$ with
$u_\sigma=t\,\sigma(t)^{-1}$ for all $\sigma\in\Gamma_\lambda$, and then
$\phi_\sigma(tP)\phi_\sigma^{-1}=tP$. We take $P_\lambda=tP$ for one weight $\lambda$ in each orbit
of $\Gk$ on $X^+$, and we use~\eqref{eq:tw-Pgalois} as the definition of $P_{\sigma\lambda}$ for
the other weights of the orbit. This is consistent, because $P_\lambda$ is fixed by
$\Gamma_\lambda$, and~\eqref{eq:tw-Pgalois} then holds for all weights, because a composite of
semilinear isomorphisms is one.

For an ordinary module $T$ we denote by $P[T]$ the linear automorphism of $T$ which acts on the
canonical decomposition $T=\bigoplus_\nu L_\nu\otimes\Hom_{U_{\kb}}(L_\nu,T)$ as the direct sum of
the maps $P_\nu\otimes\id$. Equivalently, $P[T]\,j=j\,P_\nu$ for every $\nu\in X^+$ and every
homomorphism $j\colon L_\nu\to T$. Thus $P[L_\lambda]=P_\lambda$, and by~\eqref{eq:tw-P} we have
\begin{equation}\label{eq:tw-PT}
    \alpha(u)\,P[T]\,v=P[T]\,uv
    \qquad\text{for all }u\in U_{\kb}\text{ and }v\in T .
\end{equation}
If $\phi\colon T\to T'$ is a homomorphism of ordinary modules, then
\begin{equation}\label{eq:tw-natural}
    \phi\,P[T]=P[T']\,\phi ,
\end{equation}
because $\phi j$ is a homomorphism from $L_\nu$ to $T'$ for every homomorphism
$j\colon L_\nu\to T$, and the images of the homomorphisms $j$ span $T$.

\subsection{The scalars of steps and of paths}
Let $a$ be a twisted map on an ordinary module $W$ and let $T$ be an ordinary module. The left
action on $W\otimes U_{\kb}$ is the diagonal one, so that the evaluation of~\eqref{eq:tw-twisted}
on $T$ reads
\[
    a[T](xw\otimes m)=\alpha(x)\,a[T](w\otimes m)-a[T]\bigl(w\otimes\alpha(x)m\bigr)
\]
for $x\in\s_{\kb}$, $w\in W$ and $m\in T$, where $\alpha(x)$ acts on $W\otimes T$ through the
diagonal action of $U_{\kb}$. We replace $m$ by $P[T]m$. Since $\alpha(x)P[T]m=P[T]xm$
by~\eqref{eq:tw-PT}, we find that
\[
    \alpha(x)\,a[T]\,(1\otimes P[T])\,(w\otimes m)
    =a[T]\,(1\otimes P[T])\,\bigl(xw\otimes m+w\otimes xm\bigr).
\]
Thus $a[T]\,(1\otimes P[T])$ intertwines the action of $x$ on $W\otimes T$ with the action of
$\alpha(x)$. By~\eqref{eq:tw-PT} the map $P[W\otimes T]$ has the same property. Hence
\begin{equation}\label{v2:tw-Theta}
    P[W\otimes T]^{-1}\,a[T]\,(1\otimes P[T])
    \quad\text{is an endomorphism of the $U_{\kb}$-module }W\otimes T .
\end{equation}

Let $e=(b,\chi)$ be a step. For generic $\lambda$ the decomposition~\eqref{eq:tw-dec} holds for
$W=W_b$, and the component $(W_b\otimes L_\lambda)_\chi$ is simple because $\chi$ is an extremal
weight of $W_b$. Hence the endomorphism~\eqref{v2:tw-Theta}, for $a=a_b$ and $T=L_\lambda$, acts
on this component by a scalar, which we denote by $k_e(\lambda)$.
Since $P[W_b\otimes L_\lambda]\,j=j\,P_{\lambda+\chi}$ for every homomorphism $j$ from
$L_{\lambda+\chi}$ to $W_b\otimes L_\lambda$, the definition reads
\begin{equation}\label{eq:k}
    a_b[\lambda]\,(1\otimes P_\lambda)\,j_e=k_e(\lambda)\,j_e\,P_{\lambda+\chi},
\end{equation}
where $j_e\colon L_{\lambda+\chi}\to W_b\otimes L_\lambda$ is any nonzero homomorphism.

Let $\pth=(e_1,\dots,e_l)$ be a path. Recall from Section~\ref{sec:paths} the module
$W_\pth=W_{b_l}\otimes\dots\otimes W_{b_1}$ and the twisted map
$a_\pth=a_{b_l}\boxtimes\dots\boxtimes a_{b_1}$ on $W_\pth$. For the empty path $W_\pth=\kb$ and
$a_\pth(1)=1\otimes1$. If $l\geq1$ and $\pth'=(e_1,\dots,e_{l-1})$, then~\eqref{eq:tensoreval}
gives
\begin{equation}\label{eq:tw-evalpath}
    a_\pth[T]=a_{b_l}[W_{\pth'}\otimes T]\,\bigl(1\otimes a_{\pth'}[T]\bigr)
\end{equation}
for every module $T$, where $W_{\pth'}\otimes T$ carries the diagonal action. For generic $\lambda$
we define a nonzero homomorphism $J_\pth\colon L_{\lambda+|\pth|}\to W_\pth\otimes L_\lambda$ by
induction on $l$. For the empty path it is the identity of $L_\lambda$, and for $l\geq1$ we put
$J_\pth=(1\otimes J_{\pth'})\,j_{e_l}$, where
$j_{e_l}\colon L_{\lambda+\eta_l}\to W_{b_l}\otimes L_{\lambda+\eta_{l-1}}$ is a nonzero
homomorphism. The map $J_\pth$ is well defined up to a nonzero scalar, and we call its image the
\defn{path copy} of $\pth$ in $W_\pth\otimes L_\lambda$.

\begin{lemma}\label{lem:tw-path}
Let $\pth=(e_1,\dots,e_l)$ be a path. For generic $\lambda$ we have
\begin{equation}\label{eq:tw-kpath}
    a_\pth[\lambda]\,(1\otimes P_\lambda)\,J_\pth=k_\pth(\lambda)\,J_\pth\,P_{\lambda+|\pth|},
    \qquad\text{where }
    k_\pth(\lambda)=\prod_{j=1}^{l}k_{e_j}(\lambda+\eta_{j-1}).
\end{equation}
\end{lemma}

\begin{proof}
We argue by induction on $l$. For the empty path both sides are $P_\lambda$. Let $l\geq1$.
By~\eqref{eq:tw-evalpath} and by the induction hypothesis the left-hand side is
\[
    k_{\pth'}(\lambda)\,a_{b_l}[W_{\pth'}\otimes L_\lambda]\,
    \bigl(1\otimes J_{\pth'}P_{\lambda+\eta_{l-1}}\bigr)\,j_{e_l} .
\]
Since $J_{\pth'}\colon L_{\lambda+\eta_{l-1}}\to W_{\pth'}\otimes L_\lambda$ is a homomorphism of
modules and evaluations commute with homomorphisms, this is equal to
$k_{\pth'}(\lambda)\,(1\otimes J_{\pth'})\,a_{b_l}[\lambda+\eta_{l-1}]\,
(1\otimes P_{\lambda+\eta_{l-1}})\,j_{e_l}$, and~\eqref{eq:k} for the step $e_l$ at the weight
$\lambda+\eta_{l-1}$ gives the claim.
\end{proof}

The isotypic components of $W\otimes L_\lambda$ are cut out by spectral projectors. For
$z\in Z(U_{\kb})$ and an ordinary module $W$ let
$\Delta_W(z)$ be the image of $z$ under the coproduct of $U_{\kb}$ followed by the representation
on $W$ in the first factor. It is an invariant matrix from $W$ to $W$ with coefficients in
$U_{\kb}$, and $\Delta_W(z)[T]$ is the action of $z$ on $W\otimes T$. We fix for every ordinary
module $W$ an element $z_W\in Z(U_{\kb})$ such that the polynomial functions
$g_\eta(Y)=\ev_{Y+\eta}(z_W)$ attached to the weights $\eta$ of $W$ are pairwise distinct. Such an
element exists, by the argument which gave the element $z_0$ of Subsection~\ref{ssec:loop}. For a
weight $\eta$ of $W$ we put
\[
    E^W_\eta(Y)=\prod_{\eta'\neq\eta}\frac{\Delta_W(z_W)-g_{\eta'}(Y)}{g_\eta(Y)-g_{\eta'}(Y)},
\]
where $\eta'$ runs through the weights of $W$ different from $\eta$. This is an invariant matrix
from $W$ to $W$ with coefficients in $U_{\kb}(Y)$. For generic $\lambda$ the
decomposition~\eqref{eq:tw-dec} holds, $\Delta_W(z_W)[\lambda]$ acts on
$(W\otimes L_\lambda)_{\eta'}$ by the scalar $g_{\eta'}(\lambda+\rho)$, and these scalars are
pairwise distinct. Hence $E^W_\eta[\lambda]$ is the projector of $W\otimes L_\lambda$ onto
$(W\otimes L_\lambda)_\eta$ along the other isotypic components. The set of weights of $W$ is
stable under $\W$ and $\ev_{wY+\eta}=\ev_{Y+w^{-1}\eta}$, so that $g_\eta(wY)=g_{w^{-1}\eta}(Y)$
and therefore
\begin{equation}\label{eq:tw-weyl}
    E^W_\eta(wY)=E^W_{w^{-1}\eta}(Y)
    \qquad\text{for all }w\in\W .
\end{equation}
Here and below, for a matrix $A$ with coefficients in $U_{\kb}(Y)$ we write $A(wY)$ for the matrix
obtained by substituting $wY$ for $Y$ in the coefficients.

Let now $\pth=(e_1,\dots,e_l)$ be a path. The spectral projector $E_\pth(Y)$ of~\eqref{eq:projector}
is an invariant matrix from $W_\pth$ to $W_\pth$ with coefficients in $U_{\kb}(Y)$. As we saw in
Subsection~\ref{ssec:loop}, for the weights $\lambda$ which are admissible for $\pth$, hence for
generic $\lambda$, its evaluation $E_\pth[\lambda]$ is a projector of $W_\pth\otimes L_\lambda$
which commutes with $U_{\kb}$, and its image is the path copy: by induction on $l$ this image is
the isotypic component of type $L_{\lambda+\eta_l}$ of
$W_{b_l}\otimes J_{\pth'}(L_{\lambda+\eta_{l-1}})$, which is the image of $J_\pth$ because $\chi_l$
has multiplicity one in $W_{b_l}$. The paths $w\pth$ with $w\in\W$ have the same labels as $\pth$,
and their partial sums are the $w\eta_j$. We form their spectral projectors with the same element
$z_0$ and the same exponent $N_0$. The reindexing which gave~\eqref{eq:tw-weyl} then shows that
\begin{equation}\label{eq:tw-weylpath}
    E_\pth(wY)=E_{w^{-1}\pth}(Y)
    \qquad\text{for all }w\in\W .
\end{equation}

The scalars $\kappa_e$, $\kappa_\pth$ and $\kappa_\eta$ of the following lemma are not the
functions $\kappa_\mu$ of Proposition~\ref{prop:mix}, whose symbol is not used in this section.

\begin{lemma}\label{lem:chains}
For a step $e=(b,\chi)$ and a path $\pth=(e_1,\dots,e_l)$ put
\[
    \kappa_e(\lambda)=\frac{k_e(\lambda)}{d_b\,f_e(\lambda+\rho)},
    \qquad
    \kappa_\pth(\lambda)=\prod_{j=1}^{l}\kappa_{e_j}(\lambda+\eta_{j-1}).
\]
\begin{enumerate}
\item If $\pth$ is a closed path, then $k_\pth(\lambda)=F_\pth(\lambda+\rho)$ and
$\kappa_\pth(\lambda)=1$ for generic $\lambda$.
\item If $\pth$ and $\pth'$ are two paths of the same weight $\eta$, then
$\kappa_\pth(\lambda)=\kappa_{\pth'}(\lambda)\neq0$ for generic $\lambda$. We denote this common
value by $\kappa_\eta(\lambda)$. It is a function of $\lambda$ on a generic set, and two such
functions are identified when they agree on a generic set.
\item For all $\eta,\zeta\in X$ and for generic $\lambda$ we have
\begin{equation}\label{eq:flat}
    \kappa_0(\lambda)=1,
    \qquad
    \kappa_{\eta+\zeta}(\lambda)=\kappa_\eta(\lambda)\,\kappa_\zeta(\lambda+\eta).
\end{equation}
\item For all $\sigma\in\Gk$ and $\eta\in X$ and for generic $\lambda$ we have
\begin{equation}\label{eq:conj}
    \sigma\bigl(\kappa_\eta(\lambda)\bigr)
    =\omega_{\sigma\eta}(c_\sigma)^{-1}\,\kappa_{\sigma\eta}(\sigma\lambda).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\pth$ be a closed path. By Lemma~\ref{lem:loop} we have
\[
    F_\pth(Y)=\frac{\ev_Y\bigl(\Lambda\,a_\pth(I_Y)\bigr)}{\ev_Y(\Lambda\,I_Y)},
    \qquad
    I_Y=E_\pth(Y)\,I .
\]
Here $I$ is an invariant column and $\Lambda$ is an invariant row for $W_\pth$, with coefficients
in $U_{\kb}$, the column $a_\pth(I_Y)$ is the image of $I_Y$ under the extension
$w\otimes u\mapsto a_\pth(w)\cdot\alpha(u)$ of $a_\pth$, and the denominator is not the zero
function. Let $\lambda$ be generic. Since $I$ is invariant,
$I_Y[\lambda]=E_\pth[\lambda]\,I[\lambda]$ is a homomorphism from $L_\lambda$ to
$W_\pth\otimes L_\lambda$ with image in the path copy. As $\pth$ is closed, the path copy is the
image of $J_\pth\colon L_\lambda\to W_\pth\otimes L_\lambda$, and Schur's lemma gives
$I_Y[\lambda]=t\,J_\pth$ for some $t\in\kb$. By~\eqref{eq:columneval}, applied to the module
$L_\lambda$ and to the map $P_\lambda$, and by Lemma~\ref{lem:tw-path},
\[
    a_\pth(I_Y)[\lambda]
    =t\,a_\pth[\lambda]\,(1\otimes P_\lambda)\,J_\pth\,P_\lambda^{-1}
    =t\,k_\pth(\lambda)\,J_\pth
    =k_\pth(\lambda)\,I_Y[\lambda] .
\]
Composing with $\Lambda[\lambda]$ on the left, we see that the central element
$\Lambda\,a_\pth(I_Y)$, specialised at $Y=\lambda+\rho$, acts on $L_\lambda$ as $k_\pth(\lambda)$
times the specialisation of $\Lambda\,I_Y$. These two actions are the scalars
$\ev_Y(\Lambda\,a_\pth(I_Y))$ and $\ev_Y(\Lambda\,I_Y)$ at $Y=\lambda+\rho$, and the second one does
not vanish for generic $\lambda$. Hence $k_\pth(\lambda)=F_\pth(\lambda+\rho)$.
By~\eqref{v2:tw-F} this is the scalar by which $k_\pth(\lambda)$ is divided in the definition of
$\kappa_\pth(\lambda)$, so that $\kappa_\pth(\lambda)=1$. This proves~(1).

Let $\pth$ and $\pth'$ be two paths of the same weight $\eta$, and let $\pth''$ be a path of weight
$-\eta$. The concatenations $(\pth,\pth'')$ and $(\pth',\pth'')$ are closed paths, and by~(1)
\[
    \kappa_\pth(\lambda)\,\kappa_{\pth''}(\lambda+\eta)=1
    =\kappa_{\pth'}(\lambda)\,\kappa_{\pth''}(\lambda+\eta)
\]
for generic $\lambda$, which proves~(2). The empty path gives $\kappa_0=1$, and the concatenation
of a path of weight $\eta$ and of a path of weight $\zeta$ is a path of weight $\eta+\zeta$ whose
product is $\kappa_\eta(\lambda)\,\kappa_\zeta(\lambda+\eta)$. This proves~(3).

For~(4) we fix $\sigma\in\Gk$. For a step $e=(b,\chi)$ let $k^\sigma_e(\lambda)$ be the
scalar defined as in~\eqref{eq:k}, with the twisted map $\sigma(a_{\sigma^{-1}b})$ on $W_b$ in
place of $a_b$. We claim that
\begin{equation}\label{eq:tw-kgalois}
    \sigma\bigl(k_e(\lambda)\bigr)=k^\sigma_{\sigma e}(\sigma\lambda)
\end{equation}
for generic $\lambda$. To see this, choose $\sigma$-isomorphisms $\phi$ from $W_b$ to
$W_{\sigma b}$, $\psi$ from $L_\lambda$ to $L_{\sigma\lambda}$ and $\psi'$ from $L_{\lambda+\chi}$
to $L_{\sigma\lambda+\sigma\chi}$. Since $\sigma(a_b)=(\phi\otimes\sigma)\,a_b\,\phi^{-1}$, the map
$(\phi\otimes\psi)\,a_b[\lambda]\,(\phi\otimes\psi)^{-1}$ is the evaluation of $\sigma(a_b)$ on
$L_{\sigma\lambda}$. The map $(\phi\otimes\psi)\,j_e\,\psi'^{-1}$ is a nonzero homomorphism from
$L_{\sigma\lambda+\sigma\chi}$ to $W_{\sigma b}\otimes L_{\sigma\lambda}$, and
by~\eqref{eq:tw-Pgalois} we have $\psi P_\lambda\psi^{-1}=P_{\sigma\lambda}$ and
$\psi'P_{\lambda+\chi}\psi'^{-1}=P_{\sigma\lambda+\sigma\chi}$. Multiplying~\eqref{eq:k} by
$\phi\otimes\psi$ on the left and by $\psi'^{-1}$ on the right, and using that $\phi\otimes\psi$ is
semilinear with respect to $\sigma$, we obtain the identity which defines
$k^\sigma_{\sigma e}(\sigma\lambda)$, with the scalar $\sigma(k_e(\lambda))$.

Call a step $(b,\chi)$ \emph{special} if $b\in\Bl_1$, or if $b\in\Bl_0$ and $\chi=\mu_b$. The
group $\Gk$ permutes the special steps, because it preserves $\Bl_0$ and $\Bl_1$ and
$\sigma\mu_b=\mu_{\sigma b}$. We show that $k^\sigma_e=k_e$ for every special step $e=(b,\chi)$.
If $b\in\Bl_1$, then $\sigma(a_{\sigma^{-1}b})=a_b$, because the added blocks have been chosen as
in Lemma~\ref{lem:added}. Let $b\in\Bl_0$ and $\chi=\mu_b$. As we saw in Section~\ref{sec:paths},
the twisted map $\sigma(a_{\sigma^{-1}b})$ is again a diagonal block of type $b$, evaluated at
zero in the variables of $\dd$, but it need not be equal to $a_b$. Comparing~\eqref{eq:k}
with~\eqref{eq:cartan}, we see that $k_e(\lambda)$ and $k^\sigma_e(\lambda)$ are the Cartan
coefficients of these two diagonal blocks at the pair $(\lambda,0)$, which is a label in the sense
of Subsection~\ref{ssec:blocks}, computed with the present maps $P_\lambda$. By
Proposition~\ref{prop:mix} all the diagonal blocks of type $b$, of any weight, have the same
Cartan coefficient at every label of this kind. This holds for every choice of the maps
$P_\lambda$, because the multiplication of $P_\lambda$ and $P_{\lambda+\mu_b}$ by scalars
multiplies the Cartan coefficients at $(\lambda,0)$ of all the blocks of type $b$ by the same
factor. Hence $k^\sigma_e=k_e$. Together with~\eqref{eq:tw-kgalois} and~\eqref{eq:tw-dgalois} this
gives, for a special step $e=(b,\chi)$ and for generic $\lambda$,
\[
    \sigma\bigl(\kappa_e(\lambda)\bigr)
    =\frac{k_{\sigma e}(\sigma\lambda)}
          {\omega_{\sigma b}(c_\sigma)\,d_{\sigma b}\,f_{\sigma e}(\sigma\lambda+\rho)}
    =\omega_{\sigma\chi}(c_\sigma)^{-1}\,\kappa_{\sigma e}(\sigma\lambda),
\]
since $\sigma\rho=\rho$ and $\omega_{\sigma b}=\omega_{\sigma\chi}$.

Let now $\eta\in X$. Recall from Section~\ref{sec:paths} that $X=Q+\sum_{b\in\Bl_0}\Z\mu_b$ and
that every root is the weight of a step on a label of $\Bl_1$. Since $X/Q$ is finite, $\eta$ is the
sum of a combination of the weights $\mu_b$, $b\in\Bl_0$, with nonnegative integral coefficients
and of an element of $Q$, which is a sum of roots. Hence $\eta$ is the weight of a path
$\pth=(e_1,\dots,e_l)$ all of whose steps are special. The path $\sigma\pth$ has weight
$\sigma\eta$ and partial sums $\sigma\eta_j$. Multiplying the previous equalities along $\pth$, and
using that $\omega_{\sigma\chi_1}\cdots\omega_{\sigma\chi_l}=\omega_{\sigma\eta}$, we obtain
\[
    \sigma\bigl(\kappa_\pth(\lambda)\bigr)
    =\omega_{\sigma\eta}(c_\sigma)^{-1}\,\kappa_{\sigma\pth}(\sigma\lambda)
\]
for generic $\lambda$. By~(2) this is~\eqref{eq:conj}.
\end{proof}

\subsection{The matrix of an ordinary module}

\begin{proposition}\label{prop:matrix}
Let $W$ be an ordinary module. There is a matrix $M_W$ from $W$ to $W$ with coefficients in
$\widetilde U$ such that, for generic $\lambda$,
\begin{equation}\label{eq:matrix}
    M_W[\lambda]\,(1\otimes P_\lambda)
    =P[W\otimes L_\lambda]\,\sum_{\eta}\kappa_\eta(\lambda)\,E^W_\eta[\lambda],
\end{equation}
where $\eta$ runs through the weights of $W$ and $E^W_\eta[\lambda]$ is the projector of
$W\otimes L_\lambda$ onto its isotypic component of type $L_{\lambda+\eta}$.
\end{proposition}

\begin{proof}
We construct, for each weight $\eta$ of $W$, a matrix with coefficients in $U_{\kb}(Y)$ whose
generic evaluations give the summand of index $\eta$ in~\eqref{eq:matrix}, and we average the sum
of these matrices over $\W$.

Let $\eta$ be a weight of $W$, let $m=\dim W_\eta$, and let $\pth=(e_1,\dots,e_l)$ be a path of
weight $\eta$. Consider the matrix
\[
    N_\pth(Y)=\Bigl(\prod_{j=1}^{l}d_{b_j}\,f_{e_j}(Y+\eta_{j-1})\Bigr)^{-1}a_\pth
\]
from $W_\pth$ to $W_\pth$, with coefficients in $U_{\kb}(Y)$. For generic $\lambda$ the
identity~\eqref{eq:tw-kpath} gives
$N_\pth[\lambda]\,(1\otimes P_\lambda)\,J_\pth=\kappa_\pth(\lambda)\,J_\pth\,P_{\lambda+\eta}$.
Here $\kappa_\pth(\lambda)=\kappa_\eta(\lambda)$ by Lemma~\ref{lem:chains}, and
$J_\pth\,P_{\lambda+\eta}=P[W_\pth\otimes L_\lambda]\,J_\pth$. Since $E_\pth[\lambda]$ is a
projector onto the image of $J_\pth$, we obtain
\begin{equation}\label{eq:tensor}
    N_\pth[\lambda]\,(1\otimes P_\lambda)\,E_\pth[\lambda]
    =\kappa_\eta(\lambda)\,P[W_\pth\otimes L_\lambda]\,E_\pth[\lambda] .
\end{equation}

Let $C_1,\dots,C_m$ be invariant matrices from $W_\pth$ to $W$ and let $R_1,\dots,R_m$ be invariant
matrices from $W$ to $W_\pth$, all with coefficients in $U_{\kb}$. We put
\[
    C^\pth_i=E^W_\eta\,C_i\,E_\pth,
    \qquad
    R^\pth_j=E_\pth\,R_j\,E^W_\eta .
\]
These are invariant matrices with coefficients in $U_{\kb}(Y)$. For generic $\lambda$ the composite
$R^\pth_j[\lambda]\,C^\pth_i[\lambda]$ is an endomorphism of the module $W_\pth\otimes L_\lambda$
which vanishes on the kernel of $E_\pth[\lambda]$ and maps the path copy, a simple module, into
itself. By Schur's lemma it is a scalar multiple of $E_\pth[\lambda]$. Taking traces and
using~\eqref{eq:tw-trace}, we see that the scalar is the value at $\lambda+\rho$ of the rational
function
\begin{equation}\label{eq:tw-gram}
    g^\pth_{ji}(Y)
    =\frac{\ev_Y\bigl(\tr_{W_\pth}(R^\pth_j\,C^\pth_i)\bigr)}
          {\ev_Y\bigl(\tr_{W_\pth}(E_\pth)\bigr)} ,
\end{equation}
whose denominator takes the nonzero value $\dim L_{\lambda+\eta}/\dim L_\lambda$ at
$\lambda+\rho$. We call $g^\pth=(g^\pth_{ji})$ the \emph{Gram matrix} of the path $\pth$ and of the
matrices $C_i$ and $R_j$.

Assume that the Gram matrix is invertible over $\kb(\car^*)$, and let
$R''_i=\sum_j(g^\pth)^{-1}_{ij}\,R^\pth_j$. For generic $\lambda$ we then have
$R''_i[\lambda]\,C^\pth_{i'}[\lambda]=\delta_{ii'}\,E_\pth[\lambda]$. The maps $C^\pth_i[\lambda]$
send the path copy, which is isomorphic to $L_{\lambda+\eta}$, into the component
$(W\otimes L_\lambda)_\eta$, which is a sum of $m$ copies of $L_{\lambda+\eta}$
by~\eqref{eq:tw-dec}. By the previous relations their restrictions to the path copy are linearly
independent. Hence they form a basis of the space of homomorphisms from the path copy to
$(W\otimes L_\lambda)_\eta$, which has dimension $m$, and the restrictions of the maps
$R''_i[\lambda]$ form the dual basis of the space of homomorphisms from $(W\otimes L_\lambda)_\eta$
to the path copy. Since the maps $R''_i[\lambda]$ vanish on the other isotypic components of
$W\otimes L_\lambda$, it follows that
\begin{equation}\label{eq:tw-dual}
    \sum_{i=1}^{m}C^\pth_i[\lambda]\,R''_i[\lambda]=E^W_\eta[\lambda],
    \qquad
    E_\pth[\lambda]\,R''_i[\lambda]=R''_i[\lambda] .
\end{equation}
We define the \emph{contribution} of the path $\pth$ and of the matrices $C_i$ and $R_j$ as the
matrix
\begin{equation}\label{eq:contribution}
    M^\pth(Y)=\sum_{i=1}^{m}C^\pth_i\,N_\pth\,\alpha(R''_i)
\end{equation}
from $W$ to $W$, with coefficients in $U_{\kb}(Y)$. Here $\alpha$ is applied to the coefficients in
$U_{\kb}$ and not to the parameter. By~\eqref{eq:tw-P} the evaluation of $\alpha(R''_i)$ at
$\lambda$ is $(1\otimes P_\lambda)\,R''_i[\lambda]\,(1\otimes P_\lambda)^{-1}$. We use successively
this remark and the second relation of~\eqref{eq:tw-dual}, the identity~\eqref{eq:tensor}, the
naturality~\eqref{eq:tw-natural} of $P[\,\cdot\,]$ with respect to the homomorphism
$C^\pth_i[\lambda]$, and the first relation of~\eqref{eq:tw-dual}. For generic $\lambda$ we obtain
\begin{align*}
    M^\pth[\lambda]\,(1\otimes P_\lambda)
    &=\sum_iC^\pth_i[\lambda]\,N_\pth[\lambda]\,(1\otimes P_\lambda)\,
       E_\pth[\lambda]\,R''_i[\lambda]\\
    &=\kappa_\eta(\lambda)\sum_iC^\pth_i[\lambda]\,P[W_\pth\otimes L_\lambda]\,
       E_\pth[\lambda]\,R''_i[\lambda]\\
    &=\kappa_\eta(\lambda)\,P[W\otimes L_\lambda]\sum_iC^\pth_i[\lambda]\,R''_i[\lambda]\\
    &=\kappa_\eta(\lambda)\,P[W\otimes L_\lambda]\,E^W_\eta[\lambda] .
\end{align*}
Thus the generic evaluations of the contribution give the summand of index $\eta$
in~\eqref{eq:matrix}. The only hypothesis on the matrices $C_i$ and $R_j$ is that their Gram matrix
is invertible.

Such matrices exist. To see this, fix a weight $\lambda_0$ in the generic set on which the
evaluations of $E^W_\eta$ and of $E_\pth$ are the projectors described above. For ordinary modules
$W_1$ and $W_2$ the evaluation $A\mapsto A[\lambda_0]$ maps the space of matrices from $W_1$ to
$W_2$ with coefficients in $U_{\kb}$ onto the space of linear maps from $W_1\otimes L_{\lambda_0}$
to $W_2\otimes L_{\lambda_0}$, because $U_{\kb}$ maps onto the algebra of endomorphisms of the
simple module $L_{\lambda_0}$. It commutes with the actions of $\s_{\kb}$, where $x\in\s_{\kb}$
acts on a linear map $\psi$ by $x\psi-\psi x$. Both spaces are sums of finite-dimensional
submodules, hence semisimple by Weyl's theorem, so that the invariants of the first space map onto
the invariants of the second one, which are the homomorphisms from $W_1\otimes L_{\lambda_0}$ to
$W_2\otimes L_{\lambda_0}$. We may therefore choose the invariant matrices $C_i$ in such a way that
the maps $C_i[\lambda_0]$, restricted to the path copy, form a basis of the space of homomorphisms
from the path copy to $(W\otimes L_{\lambda_0})_\eta$, and the invariant matrices $R_j$ in such a
way that the maps $E_\pth[\lambda_0]\,R_j[\lambda_0]$, restricted to this component, form the dual
basis. Then $g^\pth_{ji}$ takes the value $\delta_{ji}$ at $\lambda_0+\rho$, and the Gram matrix is
invertible.

For every weight $\eta$ of $W$ we choose a path $\pth_\eta$ of weight $\eta$ and matrices $C_i$
and $R_j$ with an invertible Gram matrix. We denote by $M^{\eta}(Y)$ the corresponding
contribution and we put $M(Y)=\sum_\eta M^{\eta}(Y)$. By what we have seen,
$M[\lambda]\,(1\otimes P_\lambda)$ is the right-hand side of~\eqref{eq:matrix} for generic
$\lambda$. We claim that, for every $w\in\W$, the matrix $M(wY)$ has the same generic evaluations
as $M(Y)$.

Fix $\eta$ and write $\pth=\pth_\eta$. The path $w^{-1}\pth$ has the same labels as $\pth$, so that
$W_{w^{-1}\pth}=W_\pth$ and $a_{w^{-1}\pth}=a_\pth$. Its partial sums are the $w^{-1}\eta_j$ and
its weight is $w^{-1}\eta$, a weight of $W$ of multiplicity $m$. By~\eqref{eq:tw-dgalois} we have
$f_{e_j}(wY+\eta_{j-1})=f_{w^{-1}e_j}(Y+w^{-1}\eta_{j-1})$, hence $N_\pth(wY)=N_{w^{-1}\pth}(Y)$.
Together with~\eqref{eq:tw-weyl} and~\eqref{eq:tw-weylpath} this shows that the substitution
transforms $C^\pth_i$ and $R^\pth_j$ into the matrices $C^{w^{-1}\pth}_i$ and $R^{w^{-1}\pth}_j$
formed with the path $w^{-1}\pth$, with the weight $w^{-1}\eta$ and with the same matrices $C_i$
and $R_j$. Since $\ev_{wY}=\ev_Y$, the Harish-Chandra value of an element of
$Z(U_{\kb})\otimes_{\kb}\kb(\car^*)$ becomes, after the substitution, the Harish-Chandra value of
the substituted element. By~\eqref{eq:tw-gram} we therefore have $g^\pth(wY)=g^{w^{-1}\pth}(Y)$,
and this matrix is invertible, because the substitution is an automorphism of the field
$\kb(\car^*)$. Altogether $M^{\eta}(wY)$ is the contribution~\eqref{eq:contribution} of the path
$w^{-1}\pth$ and of the matrices $C_i$ and $R_j$. The computation above applies to it and shows
that, for generic $\lambda$,
\[
    M^{\eta}(wY)[\lambda]\,(1\otimes P_\lambda)
    =\kappa_{w^{-1}\eta}(\lambda)\,P[W\otimes L_\lambda]\,E^W_{w^{-1}\eta}[\lambda] .
\]
As $\eta$ runs through the weights of $W$, so does $w^{-1}\eta$, which proves the claim.

Finally let $\overline M(Y)=|\W|^{-1}\sum_{w\in\W}M(wY)$. Its coefficients lie in
$U_{\kb}\otimes_{\kb}\kb(\car^*)^{\W}$, and its generic evaluations are those of $M$. The image
$M_W$ of $\overline M$ under the homomorphism~\eqref{eq:tw-hc}, which is compatible with
evaluations, satisfies~\eqref{eq:matrix}.
\end{proof}

\subsection{Differential operators on the group}
Let $K$ be a field with $k\subseteq K\subseteq\kb$. We denote by $\D(\Sb_K)$ the ring of
differential operators on the affine variety $\Sb_K$, a subring of the ring of $K$-linear
endomorphisms of the coordinate ring $K[\Sb]$, and we write $\D(\Sb)$ when $K=k$. We recall the
standard facts on these rings~\cite{McConnellRobson}. Since $\Sb$ is smooth, the ring $\D(\Sb_K)$ is
generated by the multiplications $m_f$ by the functions $f\in K[\Sb]$ and by the derivations of
$K[\Sb]$. It is filtered by the order of operators, and its associated graded ring is the ring
$K[T^*\Sb]$ of functions on the cotangent bundle. The group $\Sb$ acts on its coordinate ring by the
left regular representation, $(g\cdot f)(h)=f(g^{-1}h)$. The differential of this action is an
action of $\s$ on $k[\Sb]$ by derivations, and it extends to a homomorphism of algebras from $U$ to
$\D(\Sb)$. The derivations which come from a basis of $\s$ form a basis of the module of derivations
of $k[\Sb]$, so that $T^*\Sb\iso\Sb\times\s^*$, and the map $f\otimes u\mapsto m_fu$ from
$k[\Sb]\otimes U$ to $\D(\Sb)$ is bijective, as one sees on the associated graded rings. In
particular we may regard $U$ as a subalgebra of $\D(\Sb)$, and $\D(\Sb_K)=\D(\Sb)\otimes_kK$. Since
$\Sb$ is smooth and geometrically connected, $K[T^*\Sb]$ is a noetherian domain. Consequently
$\D(\Sb_K)$ is a noetherian domain, hence an Ore domain (Subsection~\ref{v2:ssec:orders}) with a
division ring of fractions $\Frac\D(\Sb_K)$. The inclusions
$\D(\Sb)\subseteq\D(\Sb_K)\subseteq\D(\Sb_{\kb})$ extend to inclusions of the division rings of
fractions.

The group $\Gk$ acts on $\kb[\Sb]=k[\Sb]\otimes_k\kb$ through the second factor, that is, by
$(\sigma f)(h)=\sigma(f(\sigma^{-1}h))$ for $h\in\Sb(\kb)$, and on
$\D(\Sb_{\kb})=\D(\Sb)\otimes_k\kb$ through the second factor, that is, by
$D\mapsto\sigma D\sigma^{-1}$. The latter action extends uniquely to an action on the division ring
$\Frac\D(\Sb_{\kb})$, which we denote in the same way by $q\mapsto\sigma q\sigma^{-1}$. We have
$\sigma m_f\sigma^{-1}=m_{\sigma f}$ for $f\in\kb[\Sb]$ and $\sigma u\sigma^{-1}=\sigma(u)$ for
$u\in U_{\kb}$.

Until the end of Subsection~\ref{ssec:tw-operators} we work over $\kb$. For an ordinary module $T$,
a vector $v\in T$ and a linear form $l\in T^*$ we consider the \emph{matrix coefficient}
\[
    f_{v,l}(h)=l(h^{-1}v)
    \qquad(h\in\Sb(\kb)),
\]
which is an element of $\kb[\Sb]$. We have $g\cdot f_{v,l}=f_{gv,l}$ for $g\in\Sb(\kb)$, hence
\begin{equation}\label{eq:tw-coeff}
    u\,f_{v,l}=f_{uv,l}
    \qquad\text{for all }u\in U_{\kb} .
\end{equation}
Moreover $f_{v,l}\,f_{v',l'}=f_{v\otimes v',\,l\otimes l'}$, and $f_{\phi(v),l}=f_{v,\,l\phi}$ for
a homomorphism $\phi\colon T\to T'$ of ordinary modules, $v\in T$ and $l\in T'^*$. For
$\lambda\in X^+$ let $\mathcal{H}_\lambda\subseteq\kb[\Sb]$ be the span of the matrix coefficients
of $L_\lambda$. Then
\begin{equation}\label{eq:tw-peterweyl}
    \kb[\Sb]=\bigoplus_{\lambda\in X^+}\mathcal{H}_\lambda ,
\end{equation}
and the map $v\otimes l\mapsto f_{v,l}$ is an isomorphism from $L_\lambda\otimes L_\lambda^*$ onto
$\mathcal{H}_\lambda$. Indeed, the left regular representation is a union of ordinary modules,
hence a semisimple module. For an ordinary module $T$, the map which sends $l\in T^*$ to
$v\mapsto f_{v,l}$ is a bijection from $T^*$ onto the space of homomorphisms from $T$ to
$\kb[\Sb]$. Its inverse sends a homomorphism $\varphi$ to the linear form $v\mapsto\varphi(v)(1)$,
because $\varphi(v)(h)=(h^{-1}\cdot\varphi(v))(1)=\varphi(h^{-1}v)(1)$. For $T=L_\lambda$ this
shows that $\mathcal{H}_\lambda$ is the isotypic component of type $L_\lambda$ of $\kb[\Sb]$ and
that it is isomorphic to $L_\lambda\otimes L_\lambda^*$. More generally, if $v$ lies in the
isotypic component of type $L_\nu$ of an ordinary module $T$, then $f_{v,l}\in\mathcal{H}_\nu$ for
every $l\in T^*$.

By~\eqref{eq:tw-coeff} an element $z\in Z(U_{\kb})$ acts on $\mathcal{H}_\lambda$ by the scalar
$\ev_{\lambda+\rho}(z)$. Let $\Pi_\lambda$ be the automorphism of the vector space
$\mathcal{H}_\lambda$ such that $\Pi_\lambda f_{v,l}=f_{P_\lambda v,l}$. If $T$ is an ordinary
module and $v$ lies in its isotypic component of type $L_\nu$, then
\begin{equation}\label{eq:tw-PiP}
    \Pi_\nu\,f_{v,l}=f_{P[T]v,\,l} .
\end{equation}
To see this, write $v$ as a sum of vectors $j(v')$, where $j\colon L_\nu\to T$ is a homomorphism
and $v'\in L_\nu$, and use that $f_{j(v'),l}=f_{v',\,lj}$ and that $P[T]\,j=j\,P_\nu$.

For a linear map $q$ from $\mathcal{H}_\lambda$ to $\kb[\Sb]$ and $\nu\in X^+$ we denote by
$q_{\nu,\lambda}\colon\mathcal{H}_\lambda\to\mathcal{H}_\nu$ the composite of $q$ with the
projection onto $\mathcal{H}_\nu$ in~\eqref{eq:tw-peterweyl}, and we call it a \emph{block} of $q$.
The blocks of a multiplication operator are computed as follows. Let $f=f_{v,l}$ be a matrix
coefficient of an ordinary module $W$, and let $\lambda$ be generic. For $w\in L_\lambda$ and
$l'\in L_\lambda^*$ we have
\begin{equation}\label{eq:tw-mult}
    f_{v,l}\,f_{w,l'}=\sum_\eta f_{E^W_\eta[\lambda](v\otimes w),\,l\otimes l'},
\end{equation}
where $\eta$ runs through the weights of $W$, and the term of index $\eta$ lies in
$\mathcal{H}_{\lambda+\eta}$. Thus the terms of~\eqref{eq:tw-mult} are the blocks
$(m_f)_{\lambda+\eta,\lambda}\,f_{w,l'}$, and the other blocks of $m_f$ on $\mathcal{H}_\lambda$
vanish.

We say that a finite subset $S$ of $X$ is a \defn{shift set} of an operator $D\in\D(\Sb_{\kb})$ if
$D(\mathcal{H}_\lambda)\subseteq\bigoplus_{\eta\in S}\mathcal{H}_{\lambda+\eta}$ for generic
$\lambda$. Every operator has a shift set. Indeed, $\{0\}$ is a shift set of every element of
$U_{\kb}$, the set of weights of $W$ is a shift set of the multiplication by a matrix coefficient
of $W$, the operators of these two kinds generate $\D(\Sb_{\kb})$, and if $S_1$ and $S_2$ are shift
sets of $D_1$ and $D_2$, then $S_1\cup S_2$ and $S_1+S_2$ are shift sets of $D_1+D_2$ and of
$D_1D_2$.

\begin{lemma}\label{lem:detect}
Let $\D_Z$ be the set of the elements of $\Frac\D(\Sb_{\kb})$ of the form $Dz^{-1}$, with
$D\in\D(\Sb_{\kb})$ and $z\in Z(U_{\kb})$ nonzero.
\begin{enumerate}
\item The set $\D_Z$ is a subring of $\Frac\D(\Sb_{\kb})$. It contains $\D(\Sb_{\kb})$ and the image
of the homomorphism $\widetilde U\to\Frac\D(\Sb_{\kb})$ which extends the inclusion of $U_{\kb}$.
\item Let $q=Dz^{-1}$ be an element of $\D_Z$. For generic $\lambda$ the map
\[
    q_\lambda=\ev_{\lambda+\rho}(z)^{-1}\,D|_{\mathcal{H}_\lambda}
    \colon\mathcal{H}_\lambda\to\kb[\Sb]
\]
does not depend on the way in which $q$ is written as a fraction, and it maps
$\mathcal{H}_\lambda$ into $\bigoplus_{\eta\in S}\mathcal{H}_{\lambda+\eta}$ for every shift set
$S$ of $D$.
\item Let $q,q'\in\D_Z$. For generic $\lambda$ we have $(q+q')_\lambda=q_\lambda+q'_\lambda$ and
\[
    (qq')_\lambda\,f=\sum_{\eta}q_{\lambda+\eta}(f_\eta)
    \qquad\text{for all }f\in\mathcal{H}_\lambda ,
\]
where $q'_\lambda f=\sum_\eta f_\eta$ with $f_\eta\in\mathcal{H}_{\lambda+\eta}$.
\item If $q\in\D_Z$ satisfies $q_\lambda=0$ for generic $\lambda$, then $q=0$.
\end{enumerate}
\end{lemma}

We call $q_\lambda$ the \defn{generic action} of $q$ on $\mathcal{H}_\lambda$, and we write
$q_{\nu,\lambda}$ for its blocks.

\begin{proof}
Let first $D\in\D(\Sb_{\kb})$ be an operator which vanishes on $\mathcal{H}_\lambda$ for generic
$\lambda$. Thus there are an integer $n\geq0$ and a nonzero polynomial function $g$ such that $D$
vanishes on $\mathcal{H}_\lambda$ whenever $g(\lambda)\neq0$ and
$\langle\lambda,\beta^\vee\rangle\geq n$ for all simple roots $\beta$. Consider the polynomial
function
\[
    g_1(Y)=g(Y-\rho)\prod_{\beta}\prod_{i=1}^{n}\bigl(\langle Y,\beta^\vee\rangle-i\bigr),
\]
where $\beta$ runs through the simple roots. Since
$\langle\lambda+\rho,\beta^\vee\rangle=\langle\lambda,\beta^\vee\rangle+1$, it vanishes at
$\lambda+\rho$ for every $\lambda\in X^+$ which violates one of these conditions. The product $g_2$
of the functions $Y\mapsto g_1(wY)$ over $w\in\W$ has the same property. It is nonzero and
invariant under $\W$, so that $g_2(Y)=\ev_Y(z)$ for a nonzero element $z\in Z(U_{\kb})$. For every
$\lambda\in X^+$ the element $z$ acts on $\mathcal{H}_\lambda$ by a scalar, and either this scalar
is zero or $D$ vanishes on $\mathcal{H}_\lambda$. Hence $Dz$ vanishes on $\kb[\Sb]$, that is,
$Dz=0$, and $D=0$ because $\D(\Sb_{\kb})$ is a domain.

Next let $b\in Z(U_{\kb})$ be nonzero and let $D\in\D(\Sb_{\kb})$. We claim that there are
$D'\in\D(\Sb_{\kb})$ and a nonzero $z\in Z(U_{\kb})$ such that $b\,D'=D\,z$. Let $S$ be a shift set
of $D$, put $b(Y)=\ev_Y(b)$ and consider the polynomial in an indeterminate $t$
\[
    \prod_{\eta\in S}\prod_{w\in\W}\bigl(t-b(wY+\eta)\bigr)=\sum_{i=0}^{N}p_i(Y)\,t^i .
\]
Its coefficients $p_i$ are polynomial functions of $Y$ which are invariant under $\W$, and $p_0$ is
not zero because $b(Y)$ is not zero. Let $z_i\in Z(U_{\kb})$ be the element with
$\ev_Y(z_i)=p_i(Y)$. For generic $\lambda$ and for $f\in\mathcal{H}_\lambda$ write
$Df=\sum_{\eta\in S}f_\eta$ with $f_\eta\in\mathcal{H}_{\lambda+\eta}$. Since $z_i$ acts on
$\mathcal{H}_\lambda$ by $p_i(\lambda+\rho)$ and $b$ acts on $\mathcal{H}_{\lambda+\eta}$ by
$b(\lambda+\rho+\eta)$, we get
\[
    \sum_{i=0}^{N}b^i\,D\,z_i\,f
    =\sum_{\eta\in S}\Bigl(\sum_{i=0}^{N}p_i(\lambda+\rho)\,b(\lambda+\rho+\eta)^i\Bigr)f_\eta
    =0 ,
\]
because $b(\lambda+\rho+\eta)$ is a root of the polynomial above for $Y=\lambda+\rho$. By the
first part of the proof, $\sum_ib^iDz_i=0$. Hence the claim holds with $z=z_0$ and
$D'=-\sum_{i\geq1}b^{i-1}Dz_i$.

Let $q=D_1z_1^{-1}$ and $q'=D_2z_2^{-1}$ be elements of $\D_Z$. Since $Z(U_{\kb})$ is commutative,
$q+q'=(D_1z_2+D_2z_1)(z_1z_2)^{-1}$. By the claim there are $D_3\in\D(\Sb_{\kb})$ and a nonzero
$z_3\in Z(U_{\kb})$ with $z_1D_3=D_2z_3$, so that $z_1^{-1}D_2=D_3z_3^{-1}$ and
$qq'=D_1D_3(z_2z_3)^{-1}$. Hence $\D_Z$ is a subring. It contains $\D(\Sb_{\kb})$, and it contains
the image of $\widetilde U$ because every element of $\widetilde U$ is of the form $uz^{-1}$. This
proves~(1). If $Dz^{-1}=D'z'^{-1}$, then $Dz'=D'z$, because $z$ and $z'$ commute. On
$\mathcal{H}_\lambda$ this reads $\ev_{\lambda+\rho}(z')\,D=\ev_{\lambda+\rho}(z)\,D'$, so that the
two expressions of $q_\lambda$ agree whenever both scalars are nonzero, which is the case for
generic $\lambda$. This proves~(2). If $q=Dz^{-1}$ and $q_\lambda=0$ for generic $\lambda$, then
$D$ vanishes on $\mathcal{H}_\lambda$ for generic $\lambda$, so that $D=0$ by the first part of the
proof. This proves~(4).

The formula for $(q+q')_\lambda$ follows from the expression of $q+q'$ with the denominator
$z_1z_2$. For the product we keep the notation above, and we let $S$ be a shift set of both $D_2$
and $D_3$. For generic $\lambda$ and for $f\in\mathcal{H}_\lambda$ write
$D_2f=\sum_{\eta\in S}g_\eta$ and $D_3f=\sum_{\eta\in S}g'_\eta$ with
$g_\eta,g'_\eta\in\mathcal{H}_{\lambda+\eta}$. The equality $z_1D_3f=D_2z_3f$ gives
$\ev_{\lambda+\eta+\rho}(z_1)\,g'_\eta=\ev_{\lambda+\rho}(z_3)\,g_\eta$ for every $\eta\in S$. For
generic $\lambda$ all the scalars involved are nonzero, and
\[
    (qq')_\lambda\,f
    =\frac{1}{\ev_{\lambda+\rho}(z_2)\,\ev_{\lambda+\rho}(z_3)}\sum_{\eta\in S}D_1g'_\eta
    =\sum_{\eta\in S}\frac{1}{\ev_{\lambda+\eta+\rho}(z_1)}\,
      D_1\Bigl(\frac{g_\eta}{\ev_{\lambda+\rho}(z_2)}\Bigr) .
\]
The right-hand side is $\sum_\eta q_{\lambda+\eta}(f_\eta)$, where
$f_\eta=\ev_{\lambda+\rho}(z_2)^{-1}g_\eta$ is the component of $q'_\lambda f$ in
$\mathcal{H}_{\lambda+\eta}$. This proves~(3).
\end{proof}

\subsection{The operators attached to functions}\label{ssec:tw-operators}
For $z\in\Sb(\kb)$ we denote by $L_z$ the left translation of functions, $(L_zf)(h)=f(z^{-1}h)$.

\begin{proposition}\label{prop:operators}
There is a unital homomorphism of $\kb$-algebras
\[
    \Xi\colon\kb[\Sb]\to\Frac\D(\Sb_{\kb}),
\]
with values in the subring $\D_Z$ of Lemma~\ref{lem:detect}, which has the following two
properties.
\begin{enumerate}
\item Let $f\in\kb[\Sb]$ and let $S$ be a shift set of $m_f$. For generic $\lambda$ the generic
action of $\Xi(f)$ is
\begin{equation}\label{eq:block}
    \Xi(f)_\lambda
    =\sum_{\eta\in S}\kappa_\eta(\lambda)\,\Pi_{\lambda+\eta}\,(m_f)_{\lambda+\eta,\lambda}\,
     \Pi_\lambda^{-1} .
\end{equation}
\item For every $\sigma\in\Gk$ and every $f\in\kb[\Sb]$ we have
\begin{equation}\label{eq:twistrule}
    \sigma\,\Xi(f)\,\sigma^{-1}=\Xi\bigl(L_{c_\sigma^{-1}}\,\sigma f\bigr).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\mu\in X^+$ and write the matrix $M_{L_\mu}$ of Proposition~\ref{prop:matrix} as
$\sum_s\phi_s\otimes q_s$, with linear endomorphisms $\phi_s$ of $L_\mu$ and with
$q_s\in\widetilde U$. For $v\in L_\mu$ and $l\in L_\mu^*$ we put
\[
    \Xi(f_{v,l})=\sum_sm_{f_{\phi_s(v),l}}\,q_s ,
\]
where $q_s$ is regarded as an element of $\D_Z$. This expression is bilinear in $v$ and $l$ and
does not depend on the way in which $M_{L_\mu}$ is written, so that it defines a linear map from
$\mathcal{H}_\mu$ to $\D_Z$. By~\eqref{eq:tw-peterweyl} these maps define a linear map $\Xi$ from
$\kb[\Sb]$ to $\D_Z$.

We compute the generic action of $\Xi(f)$ for $f=f_{v,l}\in\mathcal{H}_\mu$. Let $\lambda$ be
generic and let $w\in L_\lambda$ and $l'\in L_\lambda^*$. By~\eqref{eq:tw-coeff} an element
$q\in\widetilde U$ acts on $f_{w,l'}$ through its evaluation on $L_\lambda$, that is,
$q_\lambda f_{w,l'}=f_{q[\lambda]w,\,l'}$. By the third assertion of Lemma~\ref{lem:detect} we get
\[
    \Xi(f)_\lambda\,f_{w,l'}
    =\sum_sf_{\phi_s(v),l}\,f_{q_s[\lambda]w,\,l'}
    =f_{M_{L_\mu}[\lambda](v\otimes w),\,l\otimes l'} ,
\]
and by~\eqref{eq:matrix}
\[
    M_{L_\mu}[\lambda](v\otimes w)
    =\sum_\eta\kappa_\eta(\lambda)\,
      P[L_\mu\otimes L_\lambda]\,E^{L_\mu}_\eta[\lambda]\,\bigl(v\otimes P_\lambda^{-1}w\bigr),
\]
where $\eta$ runs through the weights of $L_\mu$, and the term of index $\eta$ lies in the
component $(L_\mu\otimes L_\lambda)_\eta$. Hence the block $\Xi(f)_{\lambda+\eta,\lambda}$ sends
$f_{w,l'}$ to the matrix coefficient of this term and of $l\otimes l'$. On the other hand,
by~\eqref{eq:tw-mult} the map $(m_f)_{\lambda+\eta,\lambda}\,\Pi_\lambda^{-1}$ sends $f_{w,l'}$ to
the matrix coefficient of $E^{L_\mu}_\eta[\lambda](v\otimes P_\lambda^{-1}w)$ and of $l\otimes l'$,
and by~\eqref{eq:tw-PiP} the map $\Pi_{\lambda+\eta}$ replaces this vector by its image under
$P[L_\mu\otimes L_\lambda]$. This proves~\eqref{eq:block} for $f\in\mathcal{H}_\mu$, with $S$ the
set of weights of $L_\mu$. By linearity~\eqref{eq:block} holds for every $f\in\kb[\Sb]$, with $S$
the union of the sets of weights of the modules $L_\mu$ which contribute to $f$. It then holds for
every shift set $S$ of $m_f$, because the terms with $(m_f)_{\lambda+\eta,\lambda}=0$ may be added
or omitted.

Let $f,g\in\kb[\Sb]$, with shift sets $S_f$ and $S_g$ of $m_f$ and $m_g$. By the third assertion of
Lemma~\ref{lem:detect} and by~\eqref{eq:block}, for generic $\lambda$ we have
\[
    \bigl(\Xi(f)\,\Xi(g)\bigr)_\lambda
    =\sum_{\zeta\in S_g}\sum_{\xi\in S_f}\kappa_\xi(\lambda+\zeta)\,\kappa_\zeta(\lambda)\,
      \Pi_{\lambda+\zeta+\xi}\,(m_f)_{\lambda+\zeta+\xi,\lambda+\zeta}\,
      (m_g)_{\lambda+\zeta,\lambda}\,\Pi_\lambda^{-1} ,
\]
where the two maps $\Pi_{\lambda+\zeta}$ in the middle have cancelled. By~\eqref{eq:flat} the
scalar $\kappa_\zeta(\lambda)\,\kappa_\xi(\lambda+\zeta)$ is equal to $\kappa_{\zeta+\xi}(\lambda)$.
For a given $\eta$, the sum of the maps
$(m_f)_{\lambda+\eta,\lambda+\zeta}\,(m_g)_{\lambda+\zeta,\lambda}$ over the pairs with
$\zeta+\xi=\eta$ is the block $(m_{fg})_{\lambda+\eta,\lambda}$ of the product $m_fm_g=m_{fg}$. As
$S_f+S_g$ is a shift set of $m_{fg}$, the right-hand side is $\Xi(fg)_\lambda$. Thus
$\Xi(f)\,\Xi(g)$ and $\Xi(fg)$ have the same generic action, and they are equal by the fourth
assertion of Lemma~\ref{lem:detect}. In the same way $\Xi(1)$ and $1$ have the same generic action,
since $\kappa_0=1$, so that $\Xi(1)=1$. Hence $\Xi$ is a unital homomorphism of algebras.

It remains to prove~\eqref{eq:twistrule}. Let $\sigma\in\Gk$, let $\lambda\in X^+$ and let
$\phi\colon L_\lambda\to L_{\sigma\lambda}$ be a $\sigma$-isomorphism. For $v\in L_\lambda$ and
$l\in L_\lambda^*$ the map $l^\sigma=\sigma\,l\,\phi^{-1}$ is a linear form on $L_{\sigma\lambda}$,
and since $\phi$ is compatible with the actions of the group we find
$\sigma f_{v,l}=f_{\phi(v),\,l^\sigma}$. Hence $\sigma$ maps $\mathcal{H}_\lambda$ onto
$\mathcal{H}_{\sigma\lambda}$, and~\eqref{eq:tw-Pgalois} gives
$\sigma\,\Pi_\lambda\,\sigma^{-1}=\Pi_{\sigma\lambda}$. Moreover $\sigma$ preserves $Z(U_{\kb})$,
and $\ev_{\sigma\lambda+\rho}(\sigma z)=\sigma(\ev_{\lambda+\rho}(z))$ for $z\in Z(U_{\kb})$,
because $\sigma(z)$ acts on $\mathcal{H}_{\sigma\lambda}$ as $\sigma z\sigma^{-1}$. It follows that
$\D_Z$ is stable under the maps $q\mapsto\sigma q\sigma^{-1}$ and that
$(\sigma q\sigma^{-1})_{\sigma\lambda}=\sigma\,q_\lambda\,\sigma^{-1}$ for generic $\lambda$. Let
$f\in\kb[\Sb]$ and let $S$ be a shift set of $m_f$. Then $\sigma S$ is a shift set of
$m_{\sigma f}=\sigma m_f\sigma^{-1}$, and the conjugate by $\sigma$ of the block
$(m_f)_{\lambda+\eta,\lambda}$ is the block
$(m_{\sigma f})_{\sigma\lambda+\sigma\eta,\sigma\lambda}$. Since $\sigma$ is semilinear, the
formula~\eqref{eq:block} and the rule~\eqref{eq:conj} give, for generic $\lambda$,
\begin{align*}
    \bigl(\sigma\,\Xi(f)\,\sigma^{-1}\bigr)_{\sigma\lambda}
    &=\sum_{\eta\in S}\sigma\bigl(\kappa_\eta(\lambda)\bigr)\,\Pi_{\sigma\lambda+\sigma\eta}\,
      (m_{\sigma f})_{\sigma\lambda+\sigma\eta,\sigma\lambda}\,\Pi_{\sigma\lambda}^{-1}\\
    &=\sum_{\eta\in S}\omega_{\sigma\eta}(c_\sigma)^{-1}\,\kappa_{\sigma\eta}(\sigma\lambda)\,
      \Pi_{\sigma\lambda+\sigma\eta}\,
      (m_{\sigma f})_{\sigma\lambda+\sigma\eta,\sigma\lambda}\,\Pi_{\sigma\lambda}^{-1} .
\end{align*}
Renaming $\sigma\lambda$ and $\sigma\eta$ as $\lambda$ and $\eta$, we see that for generic
$\lambda$
\[
    \bigl(\sigma\,\Xi(f)\,\sigma^{-1}\bigr)_\lambda
    =\sum_{\eta\in\sigma S}\omega_\eta(c_\sigma)^{-1}\,\kappa_\eta(\lambda)\,\Pi_{\lambda+\eta}\,
    (m_{\sigma f})_{\lambda+\eta,\lambda}\,\Pi_\lambda^{-1} .
\]
On the other hand, an element $z\in\cZ(\kb)$ acts on $L_\mu$ by the scalar $\omega_\mu(z)$, so that
$L_z$ acts on $\mathcal{H}_\mu$ by this scalar. If $g\in\mathcal{H}_\mu$, the block
$(m_g)_{\lambda+\eta,\lambda}$ vanishes unless $\eta$ is a weight of $L_\mu$, and in this case
$\omega_\mu=\omega_\eta$. Hence
$(m_{L_zg})_{\lambda+\eta,\lambda}=\omega_\eta(z)\,(m_g)_{\lambda+\eta,\lambda}$ for every
$g\in\kb[\Sb]$. Taking $z=c_\sigma^{-1}$ and $g=\sigma f$, and using~\eqref{eq:block} for the
function $L_{c_\sigma^{-1}}\sigma f$, we conclude that the two sides of~\eqref{eq:twistrule} have
the same generic action. They are equal by the fourth assertion of Lemma~\ref{lem:detect}.
\end{proof}

\subsection{The central twist}
For $\sigma\in\Gk$ and $h\in\Sb(\kb)$ we put $\sigma*h=c_\sigma^{-1}\,\sigma(h)$. Since the values
of $c$ are central in $\Sb(\kb)$, the cocycle identity
$c_{\sigma\tau}=c_\sigma\,\sigma(c_\tau)$ gives
\[
    \sigma*(\tau*h)=c_\sigma^{-1}\,\sigma(c_\tau)^{-1}\,\sigma\tau(h)=(\sigma\tau)*h ,
\]
so that we have defined an action of $\Gk$ on the set $\Sb(\kb)$. The corresponding action on
functions is $(\sigma*f)(h)=\sigma\bigl(f(\sigma^{-1}*h)\bigr)$. The cocycle identity gives
$\sigma^{-1}*h=\sigma^{-1}(c_\sigma h)$, hence $(\sigma*f)(h)=(\sigma f)(c_\sigma h)$, that is,
$\sigma*f=L_{c_\sigma^{-1}}\,\sigma f$. The maps $f\mapsto\sigma*f$ are automorphisms of the ring
$\kb[\Sb]$, they are semilinear with respect to $\sigma$, and they form an action of $\Gk$. Every
function is fixed by an open subgroup, because $c$ is continuous. By Galois
descent~\cite{Serre}, the ring of invariants
\[
    k[Y_c]=\bigl\{f\in\kb[\Sb]\mid L_{c_\sigma^{-1}}\,\sigma f=f\text{ for all }\sigma\in\Gk\bigr\}
\]
is a finitely generated $k$-algebra such that $k[Y_c]\otimes_k\kb=\kb[\Sb]$. We denote by $Y_c$ the
affine variety over $k$ with coordinate ring $k[Y_c]$, and we call it the \emph{twist} of $\Sb$ by
$c$. By construction $Y_c(\kb)=\Sb(\kb)$, with $\Gk$ acting through $*$, so that
\begin{equation}\label{eq:tw-points}
    Y_c(k)=\bigl\{h\in\Sb(\kb)\mid\sigma(h)=c_\sigma h\text{ for all }\sigma\in\Gk\bigr\} .
\end{equation}
The variety $Y_c$ is a torsor under $\Sb$. Indeed, the multiplication $(y,g)\mapsto yg$ of
$\Sb_{\kb}$ satisfies $(\sigma*y)\,\sigma(g)=\sigma*(yg)$. It therefore descends to a morphism
$Y_c\times\Sb\to Y_c$ over $k$, which is a right action of $\Sb$ on $Y_c$, and the morphism
$(y,g)\mapsto(y,yg)$ from $Y_c\times\Sb$ to $Y_c\times Y_c$ is an isomorphism, because it is one
over $\kb$.

By~\eqref{eq:twistrule} the homomorphism $\Xi$ intertwines this action of $\Gk$ on $\kb[\Sb]$ with
its action on $\Frac\D(\Sb_{\kb})$.

\begin{lemma}\label{lem:fracdescent}
An element of $\Frac\D(\Sb_{\kb})$ which is fixed by $\Gk$ belongs to $\Frac\D(\Sb)$.
\end{lemma}

\begin{proof}
Write $\D=\D(\Sb)$ and $\D_{\kb}=\D(\Sb_{\kb})=\D\otimes_k\kb$, and let $q=ab^{-1}$ be fixed by
$\Gk$, with $a,b\in\D_{\kb}$. The element $b$ lies in $\D\otimes_kk'$ for a finite extension $k'$
of $k$, so that it has finitely many conjugates $\sigma b\sigma^{-1}$ under $\Gk$. By the Ore
condition, the intersection $I$ of the right ideals $(\sigma b\sigma^{-1})\,\D_{\kb}$ is a nonzero
right ideal. It is a $\kb$-subspace of $\D\otimes_k\kb$ which is stable under $\Gk$, and every
element of it is fixed by an open subgroup. By Galois descent~\cite{Serre} it is spanned over
$\kb$ by its elements fixed by $\Gk$, which are the elements of $I\cap\D$. Hence there is a nonzero
$s\in\D$ of the form $s=bb'$ with $b'\in\D_{\kb}$. Then $q=(ab')s^{-1}$, and the element $ab'=qs$
of $\D_{\kb}$ is fixed by $\Gk$, so that it lies in $\D$. Thus $q\in\Frac\D$.
\end{proof}

\subsection{The valuation test}\label{v2:ssec:valuation}
The following lemma finds a rational point on a torsor by means of a valuation on a division ring,
in the sense of Subsection~\ref{v2:ssec:orders}.

\begin{lemma}\label{lem:GS}
Let $H$ be a connected reductive group over $k$ and let $\mathcal{Y}$ be a torsor under $H$. Let
$\Delta$ be a division ring which contains $k$ in its centre, with a valuation $v$ which vanishes on
the nonzero elements of $k$. Suppose that the residue division ring of $v$ embeds, as a $k$-algebra,
into the function field $k(\mathcal{X})$ of a smooth integral variety $\mathcal{X}$ over $k$ which
has a $k$-rational point. If there is a unital homomorphism of $k$-algebras from $k[\mathcal{Y}]$ to
$\Delta$, then $\mathcal{Y}$ has a $k$-rational point.
\end{lemma}

\begin{proof}
We use the theorem of Grothendieck and Serre, which Fedorov and Panin~\cite{FedorovPanin} proved for
regular local rings containing an infinite field, in the following form. The field $k$ is infinite,
because it has characteristic zero. Let $A$ be a regular local ring which contains $k$, with
fraction field $F$. The base change of $\mathcal{Y}$ to $A$ is a torsor under the reductive group
scheme obtained from $H$ by base change. If $\mathcal{Y}$ has a point with values in $F$, this
torsor is trivial over $F$, hence trivial by the theorem, and $\mathcal{Y}$ has a point with values
in $A$.

Let $\xi$ be a unital homomorphism of $k$-algebras from $k[\mathcal{Y}]$ to $\Delta$. Its image is a
commutative subring of a division ring, hence a commutative domain $A_0$ which contains $k$, and the
elements $ab^{-1}$ with $a,b\in A_0$ and $b\neq0$ form a commutative subfield $F$ of $\Delta$. The
homomorphism $\xi$, viewed with values in $F$, is a point of $\mathcal{Y}$ with values in $F$. The
restriction of $v$ to $F$ is a valuation of the field $F$ which vanishes on the nonzero elements of
$k$. If this restriction is trivial, then $F$ is contained in $\OO_v$ and meets $\m_v$ only in zero,
so that $F$ embeds into $\OO_v/\m_v$, hence into $k(\mathcal{X})$, as a $k$-algebra. In this case
$\mathcal{Y}$ has a point with values in $k(\mathcal{X})$. Otherwise the values of $v$ on $F$ form a
nonzero subgroup of $\Z$, and $A=F\cap\OO_v$ is a discrete valuation ring with fraction field $F$.
It contains $k$, and its residue field embeds into $\OO_v/\m_v$, hence into $k(\mathcal{X})$. By the
theorem $\mathcal{Y}$ has a point with values in $A$. Its image in the residue field of $A$ gives
again a point of $\mathcal{Y}$ with values in $k(\mathcal{X})$.

Let now $x$ be a $k$-rational point of $\mathcal{X}$. The local ring of $\mathcal{X}$ at $x$ is
regular because $\mathcal{X}$ is smooth, it contains $k$, its fraction field is $k(\mathcal{X})$
because $\mathcal{X}$ is integral, and its residue field is $k$. A second application of the theorem
gives a point of $\mathcal{Y}$ with values in this local ring, and its image in the residue field is
a $k$-rational point of $\mathcal{Y}$.
\end{proof}

\begin{corollary}\label{cor:valuation}
Let $\mathcal{Y}$ be a torsor under $\Sb$ over $k$. If there is a unital homomorphism of
$k$-algebras from $k[\mathcal{Y}]$ to $\Frac\D(\Sb)$, then $\mathcal{Y}$ has a $k$-rational point.
\end{corollary}

\begin{proof}
Write $\D=\D(\Sb)$ and $\Delta=\Frac\D$. The ring $\D$, filtered by the order of operators, and its
associated graded ring $k[T^*\Sb]$ are noetherian domains, hence Ore domains, and the nonzero
operators have order at least zero. Lemma~\ref{lem:orderextension} therefore applies to $\D$. It
shows that the order extends to a homomorphism $\ord$ from the multiplicative group of $\Delta$ to
$\Z$, that $v=-\ord$ is a valuation on $\Delta$, and that the principal symbol induces an embedding
of the residue division ring of $v$ into the field $k(T^*\Sb)$. The nonzero elements of $k$ are
operators of order zero which are equal to their symbols. Hence $v$ vanishes on them, and the
embedding is a homomorphism of $k$-algebras. The cotangent bundle $T^*\Sb\iso\Sb\times\s^*$ is a
smooth integral variety over $k$, and the zero covector at the identity is a $k$-rational point. The
group $\Sb$ is connected and semisimple, hence reductive, and Lemma~\ref{lem:GS} applies with
$H=\Sb$, with the division ring $\Delta$ and with $\mathcal{X}=T^*\Sb$.
\end{proof}

\subsection{The Lie isomorphism over the ground field}

\begin{theorem}\label{thm:reduction}
Let $k$ be a field of characteristic zero, let $\g$ and $\h$ be finite-dimensional Lie algebras
over $k$ without nonzero semisimple ideals, and let $\Phi\colon U(\g)\to U(\h)$ be an augmented
isomorphism of $k$-algebras. Suppose that the isomorphism $\alpha_0\colon U(\s)\to U(\s')$ of
Proposition~\ref{prop:tensor}, between the enveloping algebras of the Levi factors, is induced on
the centre by a Lie isomorphism over $k$ in the sense of Definition~\ref{def:comparison}. Then $\g$
and $\h$ are isomorphic as Lie algebras over $k$.
\end{theorem}

\begin{proof}
We are in the standing situation of Subsection~\ref{ssec:standing}, with the hypothesis of
Subsection~\ref{ssec:identified}. Recall from Section~\ref{sec:ideals} that $\s$ is a Levi factor
of $\g$. If $\s=0$, then $\g$ is solvable and the result is Theorem~\ref{thm:solvable}. We assume
from now on that $\s\neq0$, so that the results of this section apply.

Let $d$ and $c$ be the tuple and the cocycle of Theorem~\ref{thm:tuple}, and let $Y_c$ be the twist
of $\Sb$ by $c$, a torsor under $\Sb$. For $f\in k[Y_c]$ we have $L_{c_\sigma^{-1}}\,\sigma f=f$
for all $\sigma\in\Gk$, so that~\eqref{eq:twistrule} gives
$\sigma\,\Xi(f)\,\sigma^{-1}=\Xi(f)$, and $\Xi(f)$ belongs to $\Frac\D(\Sb)$ by
Lemma~\ref{lem:fracdescent}. Thus the homomorphism $\Xi$ of Proposition~\ref{prop:operators}
restricts to a unital homomorphism of $k$-algebras from $k[Y_c]$ to $\Frac\D(\Sb)$. By
Corollary~\ref{cor:valuation} the torsor $Y_c$ has a $k$-rational point. By~\eqref{eq:tw-points}
this means that there is $h\in\Sb(\kb)$ with $\sigma(h)=c_\sigma\,h$ for all $\sigma\in\Gk$. Put
$a=h^{-1}$. Since $c_\sigma$ is central, we have $\sigma(a)=a\,c_\sigma^{-1}$ for all
$\sigma\in\Gk$.

Let $r=(d_b)_{b\in\Bl_0}$, an element of $\cR$. By the definition of $\cT$ in
Subsection~\ref{ssec:groups}, it acts on $V'_{\kb}$ by the scalar $d_b$ on the isotypic component
of type $W_b$, for $b\in\Bl_0$, and trivially on the isotypic component of the trivial module. We
claim that the pair
\[
    \bigl(\Ad a,\ \rho_{V'}(a)\,r\,B^\circ\bigr)
\]
is fixed by $\Gk$, where $\sigma\in\Gk$ acts on an automorphism of $\s_{\kb}$ and on a linear map
from $V_{\kb}$ to $V'_{\kb}$ by conjugation. First, $\sigma\,(\Ad a)\,\sigma^{-1}=\Ad\sigma(a)$ is
equal to $\Ad(a)\,\Ad(c_\sigma)^{-1}=\Ad a$, because the centre of $\Sb$ acts trivially on $\s$.
Second, the representation $\rho_{V'}$ and the comparison map $B^\circ$ are defined over $k$, so
that
\[
    \sigma\,\bigl(\rho_{V'}(a)\,r\,B^\circ\bigr)\,\sigma^{-1}
    =\rho_{V'}(a)\,\rho_{V'}(c_\sigma)^{-1}\,\bigl(\sigma\,r\,\sigma^{-1}\bigr)\,B^\circ .
\]
The map $\sigma$ sends the isotypic component of type $W_b$ of $V'_{\kb}$ onto the component of
type $W_{\sigma b}$. Hence $\sigma\,r\,\sigma^{-1}$ acts on the component of type $W_{\sigma b}$ by
the scalar $\sigma(d_b)$, which is $\omega_{\sigma b}(c_\sigma)\,d_{\sigma b}$
by~\eqref{eq:tw-dgalois}, and trivially on the trivial component. On the other hand
$\rho_{V'}(c_\sigma)$ acts on the component of type $W_{\sigma b}$ by $\omega_{\sigma b}(c_\sigma)$
and trivially on the trivial component. Therefore
$\sigma\,r\,\sigma^{-1}=\rho_{V'}(c_\sigma)\,r$, and the right-hand side of the last display is
$\rho_{V'}(a)\,r\,B^\circ$. This proves the claim. Proposition~\ref{prop:lifting}, applied to
$r\in\cR$ and to $a\in\Sb(\kb)$, shows that $\g$ and $\h$ are isomorphic over $k$.
\end{proof}

\section{Comparison of semisimple Lie algebras}\label{sec:semisimple}

Theorem~\ref{thm:reduction} assumes that an isomorphism between the enveloping algebras of two
semisimple Lie algebras is induced on the centre by a Lie isomorphism over the ground field, in the
sense of Definition~\ref{def:comparison}. In this section and in the next four we prove that every
isomorphism has this property. Throughout, $k$ is a field of characteristic zero, $\kb$ is an
algebraic closure of $k$ and $\Gk=\Gal(\kb/k)$.

\begin{theorem}\label{thm:comparison}
Let $\s$ and $\s'$ be semisimple Lie algebras over a field $k$ of characteristic zero. Then every
isomorphism of $k$-algebras $\varphi\colon U(\s)\to U(\s')$ is induced on the centre by a Lie
isomorphism over $k$. In particular $\s\iso\s'$.
\end{theorem}

In this section we treat the algebraically closed fields, where the theorem follows from the work
of Polo (Lemma~\ref{lem:polo}), we reduce it to absolutely simple Lie algebras
(Proposition~\ref{prop:absolutelysimple}), and we prove it for the anisotropic Lie algebras, those
without nonzero ad-nilpotent elements (Proposition~\ref{prop:anisotropic}). For the other ones,
Section~\ref{sec:parabolic} shows that $\varphi$ respects the types of the parabolic subalgebras,
Sections~\ref{sec:kernel} and~\ref{sec:ktwo} give a Lie isomorphism over $k$ between the simply
laced components of the anisotropic kernels of $\s$ and $\s'$, which are the derived algebras of
the Levi subalgebras of their minimal parabolic subalgebras, and Section~\ref{sec:classical} treats
the remaining components, extends the isomorphism to $\s$ and completes the proof.
Lemma~\ref{lem:killing} is not used in this proof. It extracts from an augmented isomorphism
between the enveloping algebras of two arbitrary Lie algebras an isomorphism between the enveloping
algebras of their Levi factors, and it is applied in Section~\ref{sec:main}.

\subsection{Conventions}\label{ssec:ssconv}
For a vector space $M$ over $k$ we write $M_{\kb}=M\otimes_k\kb$, and we let $\Gk$ act on $M_{\kb}$
through the second factor. The space of fixed points is $M$. If $f\colon M_{\kb}\to M'_{\kb}$ is a
$\kb$-linear map and $\sigma\in\Gk$, then $\sigma(f)=\sigma\circ f\circ\sigma^{-1}$ is again
$\kb$-linear, and $f$ is the extension of a $k$-linear map $M\to M'$ if and only if $\sigma(f)=f$
for every $\sigma\in\Gk$. For a semisimple Lie algebra $\s$ over $k$ we have
$U(\s_{\kb})=U(\s)_{\kb}$, and the centre of this algebra is $Z(U(\s))_{\kb}$, because $Z(U(\s))$ is
the kernel of a $k$-linear map.

Let $K$ be an algebraically closed field of characteristic zero and assume for a moment that $\s$
is a semisimple Lie algebra over $K$. We consider pairs $(\car,\Delta)$ which consist of a Cartan
subalgebra $\car$ of $\s$ and of a base $\Delta$ of the root system $\Sigma\subseteq\car^*$. Such a
pair determines the set $\Sigma^+$ of positive roots, the Weyl group $\W$ and the half sum $\rho$
of the positive roots. For a root $\gamma$ we write $\s_\gamma$ for its root space and $\gamma^\vee$
for its coroot. For every dominant integral weight $\lambda$ there is a simple module $L_\lambda$ of
highest weight $\lambda$, and every finite-dimensional simple $\s$-module is isomorphic to exactly
one of them. The centre $Z(U(\s))$ acts on $L_\lambda$ through a homomorphism
$\chi_\lambda\colon Z(U(\s))\to K$, the \emph{central character} of $L_\lambda$. We shall use three
facts. First, \emph{a nonzero element of $U(\s)$ does not act by zero on every finite-dimensional
simple module}. This is the first assertion of Proposition~\ref{prop:J} for $\g=\s$: the radical of
$\s$ is zero, so that the ideal $J$ of that proposition is zero. Next, \emph{two finite-dimensional
simple modules with the same central character are isomorphic}. Indeed, by the theorem of
Harish-Chandra~\cite{Dixmier} the equality $\chi_\lambda=\chi_\mu$ implies that the dominant weights
$\lambda+\rho$ and $\mu+\rho$ are conjugate under $\W$, and a $\W$-orbit contains at most one
dominant weight. Finally, \emph{there are only finitely many simple modules of a given dimension $n$
up to isomorphism}. Indeed, for $\beta\in\Delta$ the highest weight vector of $L_\lambda$ generates
a simple module of dimension $\langle\lambda,\beta^\vee\rangle+1$ over the copy of $\sltwo$ attached
to $\beta$, so that $\langle\lambda,\beta^\vee\rangle<n$ for every $\beta$ when $\dim L_\lambda=n$.

We write $G$ for the \emph{adjoint group} of $\s$, that is, the identity component of the algebraic
group of automorphisms of the Lie algebra $\s$. It is a connected semisimple group with trivial
centre whose Lie algebra is $\ad(\s)\iso\s$~\cite{Milne}. An automorphism of $\s$ is called
\defn{inner} if it belongs to $G(K)$. Inner automorphisms preserve every ideal of $\s$, and the
adjoint group of a direct sum of semisimple Lie algebras is the product of their adjoint groups.
The group $G(K)$ acts on $U(\s)$ by the automorphisms $U(g)$, and the differential of this action
is the adjoint action of $\s$ on $U(\s)$. Since $G$ is connected and the centre of $U(\s)$ is the
space of invariants of $\s$, \emph{the automorphism $U(g)$ fixes $Z(U(\s))$ pointwise when $g$ is
inner}.

The group $G(K)$ acts transitively on the pairs $(\car,\Delta)$, and the stabiliser of a pair is the
maximal torus with Lie algebra $\car$, which acts trivially on $\car$~\cite{Milne}. Hence all the
inner automorphisms which map a pair $(\car,\Delta)$ to a pair $(\car_1,\Delta_1)$ induce the same
bijection $\Delta\to\Delta_1$. These bijections preserve the Cartan integers and are compatible
with composition. We use them to identify all the bases $\Delta$ with one set, the set of vertices
of the \defn{Dynkin diagram} $\operatorname{Dyn}(\s)$ of $\s$. An isomorphism of Lie algebras
$\theta\colon\s\to\s'$ maps pairs to pairs and inner automorphisms to inner automorphisms. It
therefore induces an isomorphism of diagrams
$\theta_*\colon\operatorname{Dyn}(\s)\to\operatorname{Dyn}(\s')$, and $(g\theta)_*=\theta_*$ for
every inner automorphism $g$ of $\s'$.

We return to a semisimple Lie algebra $\s$ over the field $k$. We write $\operatorname{Dyn}(\s)$ for
the Dynkin diagram of $\s_{\kb}$, and $G$ for the adjoint group of $\s$, which is an algebraic group
over $k$. An element $\sigma\in\Gk$ maps a pair $(\car,\Delta)$ of $\s_{\kb}$ to the pair
$(\sigma(\car),\sigma(\Delta))$, where $\sigma(\Delta)$ is the set of the linear forms
$\sigma\circ\beta\circ\sigma^{-1}$ with $\beta\in\Delta$, and it maps an inner automorphism $g$ to
the inner automorphism $\sigma(g)$. Hence $\sigma$ induces an automorphism $\sigma^*$ of
$\operatorname{Dyn}(\s)$. This is the \defn{$*$-action} of $\Gk$ on the Dynkin
diagram~\cite{Tits}. If $\theta\colon\s_{\kb}\to\s'_{\kb}$ is an isomorphism of Lie algebras, the
definitions give
\begin{equation}\label{eq:stardiagram}
    \sigma(\theta)_*=\sigma^*\circ\theta_*\circ(\sigma^*)^{-1}
\end{equation}
for every $\sigma\in\Gk$. For an extension field $K$ of $k$ we choose an algebraic closure $\bar{K}$
which contains $\kb$. A pair of $\s_{\kb}$ gives a pair of $\s_{\bar{K}}$ by extension of scalars,
so that $\operatorname{Dyn}(\s_K)=\operatorname{Dyn}(\s)$, and $\Gamma_K=\Gal(\bar{K}/K)$ acts on
this diagram through its restriction to $\kb$. The objects attached to $\s'$ are denoted by primes.
For instance $G'$ is the adjoint group of $\s'$.

\subsection{The Levi factors of two Lie algebras with isomorphic enveloping algebras}
Let $\g$ and $\h$ be Lie algebras over $k$, with Levi factors $\s$ and $\s'$. We use the notation of
Section~\ref{sec:ideals}. Thus $\q=\g/\m$ is the direct sum of the image of $\s$ and of the central
ideal $E=\rr/\m$, so that $U(\q)=U(\s)\otimes\Sym E$, and in the same way
$U(\q')=U(\s')\otimes\Sym E'$ for $\q'=\h/\m'$.

\begin{lemma}\label{lem:killing}
Let $\Phi\colon U(\g)\to U(\h)$ be an augmented isomorphism and let
$\beta\colon U(\q)\to U(\q')$ be the isomorphism induced by $\Phi$, as in
Proposition~\ref{prop:J}. Then $\beta$ maps $Z(U(\s))$ onto $Z(U(\s'))$. Moreover, the composite
\[
    \varphi_\Phi\colon U(\s)\hookrightarrow U(\q)\xrightarrow{\ \beta\ }U(\q')
    \longrightarrow U(\s'),
\]
where the last map is induced by the projection of $\q'$ onto $\s'$ with kernel $E'$, is an
isomorphism of $k$-algebras which agrees with $\beta$ on $Z(U(\s))$.
\end{lemma}

\begin{proof}
Write $Z=Z(U(\s))$ and $Z'=Z(U(\s'))$. Since $\Sym E$ is commutative, the centre of $U(\q)$ is
$Z\otimes\Sym E$, and $\beta$ maps it onto $Z'\otimes\Sym E'$.

We first work over $\kb$. By Schur's lemma the central ideal $E_{\kb}$ acts by scalars on every
finite-dimensional simple $\q_{\kb}$-module. Hence these modules are the modules $L\otimes\kb_b$,
that is, the finite-dimensional simple $\s_{\kb}$-modules $L$ on which $E_{\kb}$ is made to act
through a linear form $b$. Let $e_1,\dots,e_r$ be a basis of $E$ and let
$c=\sum_\nu z_\nu e^\nu$ be an element of $Z_{\kb}\otimes\Sym E$, where $\nu$ runs over the
multi-indices, $z_\nu\in Z_{\kb}$ and $e^\nu$ is the corresponding monomial in the $e_i$. If $\chi$
is the central character of $L$, then $c$ acts on $L\otimes\kb_b$ by the scalar
$\sum_\nu\chi(z_\nu)\,b(e)^\nu$, which is a polynomial function of $b\in(E_{\kb})^*$. We claim that
$c$ belongs to $Z_{\kb}$ if and only if, for every $n$, it acts by only finitely many different
scalars on the simple $\q_{\kb}$-modules of dimension $n$. If $c\in Z_{\kb}$, the scalar is
$\chi(c)$, and there are only finitely many modules $L$ of dimension $n$ up to isomorphism.
Conversely, suppose that $c$ has this property, and fix $L$. The polynomial function above takes
finitely many values, so that it is constant, because $\kb$ is infinite. Hence $\chi(z_\nu)=0$ for
every $\nu\neq0$. As this holds for every $L$, the element $z_\nu$ acts by zero on every
finite-dimensional simple $\s_{\kb}$-module, and $z_\nu=0$ for $\nu\neq0$ by the first fact of
Subsection~\ref{ssec:ssconv}. This proves the claim.
The pullback along $\beta$ is a bijection from the simple $\q'_{\kb}$-modules of dimension $n$ onto
the simple $\q_{\kb}$-modules of dimension $n$, up to isomorphism. The claim, applied to $\q$ and to
$\q'$, therefore shows that $\beta(Z_{\kb})=Z'_{\kb}$. As $\beta$ is defined over $k$, it maps
$Z=Z_{\kb}\cap U(\q)$ onto $Z'_{\kb}\cap U(\q')=Z'$.

Let $e'_1,\dots,e'_q$ be a basis of $E'$ and put $y_i=\beta^{-1}(e'_i)$. The algebra
$Z'\otimes\Sym E'$ is the polynomial ring over $Z'$ in the variables $e'_i$, and $\beta^{-1}$ maps
it onto $Z\otimes\Sym E$ and $Z'$ onto $Z$. Hence $Z\otimes\Sym E$ is the polynomial ring over $Z$
in the variables $y_1,\dots,y_q$. Since $U(\q)=U(\s)\otimes_Z(Z\otimes\Sym E)$, every element of
$U(\q)$ can be written in a unique way as a finite sum $\sum_\nu u_\nu y^{\nu}$ with
$u_\nu\in U(\s)$. In particular $U(\q)=U(\s)\oplus\mathfrak{y}$, where $\mathfrak{y}$ is the
two-sided ideal generated by the central elements $y_1,\dots,y_q$. The kernel of the homomorphism
$U(\q')\to U(\s')$ of the statement is the ideal $\mathfrak{e}'$ generated by $E'$, and
$\beta(\mathfrak{y})=\mathfrak{e}'$. Therefore $\beta$ induces an isomorphism from
$U(\q)/\mathfrak{y}=U(\s)$ onto $U(\q')/\mathfrak{e}'=U(\s')$, and this isomorphism is the composite
$\varphi_\Phi$. For $z\in Z$ we have $\beta(z)\in Z'\subseteq U(\s')$, so that
$\varphi_\Phi(z)=\beta(z)$.
\end{proof}

\subsection{Algebraically closed fields}

\begin{lemma}\label{lem:polo}
Assume that $k$ is algebraically closed. Let $\s$ and $\s'$ be semisimple Lie algebras over $k$ and
let $\varphi\colon U(\s)\to U(\s')$ be an isomorphism of $k$-algebras.
\begin{enumerate}
\item There is an isomorphism of Lie algebras $\theta\colon\s\to\s'$ such that $U(\theta)$ and
$\varphi$ agree on $Z(U(\s))$.
\item An automorphism $\delta$ of the Lie algebra $\s'$ is inner if and only if $U(\delta)$ fixes
$Z(U(\s'))$ pointwise, and if and only if $\delta_*$ is the identity of $\operatorname{Dyn}(\s')$.
\item If $\theta$ and $\theta_1$ are two isomorphisms as in the first statement, then
$\theta_1\theta^{-1}$ is an inner automorphism of $\s'$. In particular $\theta_*=(\theta_1)_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first statement rests on two theorems of Polo, which are proved over an arbitrary algebraically
closed field of characteristic zero. By the first one~\cite[Theorem~B]{Polo} two semisimple Lie
algebras with isomorphic enveloping algebras are isomorphic. Let $\theta_1\colon\s\to\s'$ be an
isomorphism of Lie algebras. By the second one~\cite[Theorem~C(b)]{Polo} an automorphism of the
algebra $U(\s)$ acts on the centre in the same way as an automorphism of the Lie algebra $\s$.
Hence there is an automorphism $\delta$ of $\s$ such that $U(\delta)$ and $U(\theta_1)^{-1}\varphi$
agree on $Z(U(\s))$, and the isomorphism $\theta=\theta_1\delta$ satisfies the first statement.

Let $\delta$ be an automorphism of $\s'$. We have seen in Subsection~\ref{ssec:ssconv} that
$U(\delta)$ fixes the centre and that $\delta_*$ is the identity when $\delta$ is inner. The three
properties of the second statement are not affected if we compose $\delta$ with an inner
automorphism. For the converse implications we may therefore assume that $\delta$ maps a pair
$(\car,\Delta)$ of $\s'$ to itself. Then $\delta_*$ is the permutation of $\Delta$ induced by
$\delta$.

Suppose that $U(\delta)$ fixes $Z(U(\s'))$ pointwise. For a dominant integral weight $\lambda$ let
$L_\lambda^\delta$ be the space $L_\lambda$ on which $x\in\s'$ acts as $\delta(x)$. It is a simple
module. Since $\delta$ permutes the root spaces of the positive roots, the highest weight vector of
$L_\lambda$ is a highest weight vector of $L_\lambda^\delta$, of weight $\lambda\circ\delta$. The
centre acts on $L_\lambda^\delta$ through $\chi_\lambda\circ U(\delta)=\chi_\lambda$, so that
$L_\lambda^\delta\iso L_\lambda$ and $\lambda\circ\delta=\lambda$. As the dominant integral weights
span $\car^*$, the automorphism $\delta$ is the identity on $\car$, and $\delta_*$ is the identity.

Suppose now that $\delta_*$ is the identity. Then $\delta$ fixes the elements of $\Delta$, which
span $\car^*$, so that it is the identity on $\car$ and preserves every root space. For
$\beta\in\Delta$ choose a nonzero $e_\beta\in\s'_\beta$, and let $c_\beta$ be the scalar with
$\delta(e_\beta)=c_\beta e_\beta$. The simple roots form a basis of the character group of the
maximal torus of $G'$ with Lie algebra $\car$, so that this torus contains an element $t$ with
$\beta(t)=c_\beta$ for every $\beta\in\Delta$. The automorphism $t^{-1}\delta$ fixes $\car$
pointwise and fixes the vectors $e_\beta$. It multiplies the vector $f_\beta\in\s'_{-\beta}$ with
$[e_\beta,f_\beta]=\beta^\vee$ by a scalar and it fixes $\beta^\vee$, so that it fixes $f_\beta$. As
the vectors $e_\beta$ and $f_\beta$ generate $\s'$, we conclude that $\delta=t$ is inner.

The third statement follows from the second one, because $U(\theta_1\theta^{-1})$ fixes
$\varphi(Z(U(\s)))=Z(U(\s'))$ pointwise.
\end{proof}

\subsection{The Lie isomorphisms which induce an isomorphism on the centre}
We return to an arbitrary field $k$ of characteristic zero and to an isomorphism of $k$-algebras
$\varphi\colon U(\s)\to U(\s')$, where $\s$ and $\s'$ are semisimple Lie algebras over $k$. We keep
the letter $\varphi$ for the isomorphism $U(\s_{\kb})\to U(\s'_{\kb})$ obtained by extension of
scalars, and we let $\Theta_\varphi$ be the set of the isomorphisms of Lie algebras
$\theta\colon\s_{\kb}\to\s'_{\kb}$ such that $U(\theta)$ and $\varphi$ agree on $Z(U(\s_{\kb}))$.

\begin{lemma}\label{lem:torsor}
Let $\varphi\colon U(\s)\to U(\s')$ be as above.
\begin{enumerate}
\item The set $\Theta_\varphi$ is nonempty and stable under $\Gk$, and the group $G'(\kb)$ acts
simply transitively on it by composition.
\item The isomorphism $\varphi$ is induced on the centre by a Lie isomorphism over $k$ if and only
if $\Theta_\varphi$ contains an element which is fixed by $\Gk$.
\item The isomorphism of diagrams
$\theta_*\colon\operatorname{Dyn}(\s)\to\operatorname{Dyn}(\s')$ is the same for all
$\theta\in\Theta_\varphi$, and it commutes with the $*$-actions of $\Gk$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:polo}, applied over $\kb$, the set $\Theta_\varphi$ is nonempty and two of its
elements differ by an inner automorphism of $\s'_{\kb}$. Conversely, if $\theta\in\Theta_\varphi$
and $g\in G'(\kb)$, then $U(g\theta)=U(g)U(\theta)$ agrees with $U(\theta)$ on the centre, so that
$g\theta\in\Theta_\varphi$. Hence $G'(\kb)$ acts simply transitively. Let $\sigma\in\Gk$ and
$\theta\in\Theta_\varphi$. The maps $U(\theta)$ and $\varphi$ agree on the centre of $U(\s_{\kb})$,
which is stable under $\sigma$. Hence $\sigma(U(\theta))=U(\sigma(\theta))$ and $\sigma(\varphi)$
agree on it as well, and $\sigma(\varphi)=\varphi$ because $\varphi$ is defined over $k$. Thus
$\sigma(\theta)\in\Theta_\varphi$, which proves the first statement. The second one holds because
the elements of $\Theta_\varphi$ which are fixed by $\Gk$ are the extensions to $\kb$ of the
isomorphisms of Lie algebras $\s\to\s'$ over $k$ which induce $\varphi$ on the centre. Finally,
$\theta_*$ is unchanged when $\theta$ is composed with an inner automorphism, so that it is the same
for all the elements of $\Theta_\varphi$. Since $\sigma(\theta)\in\Theta_\varphi$, the
formula~\eqref{eq:stardiagram} gives $\theta_*=\sigma^*\circ\theta_*\circ(\sigma^*)^{-1}$ for every
$\sigma\in\Gk$, which is the last statement.
\end{proof}

We write $\varphi_*\colon\operatorname{Dyn}(\s)\to\operatorname{Dyn}(\s')$ for the common value of
the maps $\theta_*$ with $\theta\in\Theta_\varphi$. If $K$ is an extension field of $k$ and
$\varphi_K\colon U(\s_K)\to U(\s'_K)$ is the extension of $\varphi$, then extension of scalars from
$\kb$ to $\bar{K}$ maps $\Theta_\varphi$ into $\Theta_{\varphi_K}$, and therefore
$(\varphi_K)_*=\varphi_*$.

\subsection{Central elements in ideals}
The enveloping algebra $U(\s)$ is a noetherian domain~\cite{Dixmier}, hence an Ore domain with a
division ring of fractions $\Frac U(\s)$ (Subsection~\ref{v2:ssec:orders}).

\begin{lemma}\label{lem:centralideals}
Let $\s$ be a semisimple Lie algebra over $k$ and let $Z$ be the centre of $U(\s)$.
\begin{enumerate}
\item Every nonzero two-sided ideal of $U(\s)$ contains a nonzero element of $Z$.
\item The centre of the division ring $\Frac U(\s)$ is the field of fractions $\Frac Z$ of $Z$.
\item For every extension field $C$ of $\Frac Z$ the ring $U(\s)\otimes_ZC$ is simple.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $I$ be a nonzero two-sided ideal of $U(\s)$. The intersection $I\cap Z$ is the kernel of the
linear map from $I$ to $\Hom_k(\s,U(\s))$ which sends $u$ to $x\mapsto xu-ux$, so that its formation
commutes with the extension of scalars to $\kb$. Hence we may assume that $k$ is algebraically
closed in the proof of the first statement. By the first fact of Subsection~\ref{ssec:ssconv} there
is a finite-dimensional simple $\s$-module $X$ which is not killed by $I$. By Burnside's theorem
$U(\s)$ maps onto $\End_k(X)$, so that the image of $I$ is a nonzero two-sided ideal of
$\End_k(X)$, hence the whole of $\End_k(X)$. Let $u\in I$ be an element which acts on $X$ as the
identity. The adjoint action of $\s$ on $U(\s)$ preserves $I$ and the degree, so that $u$ generates
a finite-dimensional $\s$-submodule $M$ of $I$. By complete reducibility $M=M^{\s}\oplus\s M$, where
$M^{\s}\subseteq Z$ is the space of invariants, and we write $u=z+u'$ accordingly. The homomorphism
$U(\s)\to\End_k(X)$ is $\s$-equivariant. Hence the images of $z$ and of $u'$ are the components of
the identity in $\End_k(X)^{\s}$ and in $\s\End_k(X)$, and the image of $z$ is the identity, because
the identity is invariant. Thus $z$ is a nonzero element of $I\cap Z$.

The elements of $\Frac Z$ are central in $\Frac U(\s)$. Conversely, let $v$ be an element of the
centre of $\Frac U(\s)$ and let $I$ be the set of the elements $w\in U(\s)$ such that
$wv\in U(\s)$. It is nonzero, because $v$ is of the form $w^{-1}u$ with $u,w\in U(\s)$. It is a left
ideal, and it is a right ideal because $wav=(wv)a$ for $a\in U(\s)$. By the first statement there is
a nonzero element $z\in I\cap Z$. The element $zv$ of $U(\s)$ commutes with $U(\s)$, so that it
belongs to $Z$, and $v=(zv)z^{-1}$ belongs to $\Frac Z$.

Consider finally the ring $B=U(\s)\otimes_Z\Frac Z$, which we regard as the subring of
$\Frac U(\s)$ formed by the fractions with denominator in $Z$. A nonzero two-sided ideal of $B$ has
a nonzero intersection with $U(\s)$, which by the first statement contains a nonzero element of $Z$,
and this element is invertible in $B$. Hence $B$ is simple. An element of the centre of $B$ commutes
with $U(\s)$ and therefore with $\Frac U(\s)$, so that the centre of $B$ is $\Frac Z$ by the second
statement. Let now $J$ be a nonzero two-sided ideal of $U(\s)\otimes_ZC=B\otimes_{\Frac Z}C$, and
let $\sum_{i=1}^ra_i\otimes c_i$ be a nonzero element of $J$ with $r$ minimal, so that the $c_i$ are
linearly independent over $\Frac Z$. Since $B$ is simple, there are $b_l,b'_l\in B$ with
$\sum_lb_la_1b'_l=1$, and replacing the element by the sum of its products with $b_l$ on the left
and $b'_l$ on the right we may assume that $a_1=1$. For $a\in B$ the commutator of $a$ with the
element is $\sum_{i\geq2}(aa_i-a_ia)\otimes c_i$, which vanishes by the minimality of $r$. Thus all
the $a_i$ belong to $\Frac Z$, the element is of the form $1\otimes c$ with $c\in C$ nonzero, and
$J$ contains a unit.
\end{proof}

\subsection{Reduction to absolutely simple Lie algebras}
We say that a Lie algebra $\s$ over $k$ is \defn{absolutely simple} if $\s_{\kb}$ is simple.

\begin{proposition}\label{prop:absolutelysimple}
Suppose that, for every finite extension $k_1$ of $k$, every isomorphism of $k_1$-algebras between
the enveloping algebras of two absolutely simple Lie algebras over $k_1$ is induced on the centre by
a Lie isomorphism over $k_1$. Then the conclusion of Theorem~\ref{thm:comparison} holds over $k$.
\end{proposition}

\begin{proof}
Let $\varphi\colon U(\s)\to U(\s')$ be as in the theorem, let $\theta\in\Theta_\varphi$ and let
$\mathfrak{i}$ be a simple ideal of $\s_{\kb}$. The simple ideal
$\mathfrak{i}'=\theta(\mathfrak{i})$ of $\s'_{\kb}$ does not depend on the choice of $\theta$,
because inner automorphisms preserve the ideals. For $\sigma\in\Gk$ we have
$\sigma(\theta)\in\Theta_\varphi$, so that
$\sigma(\mathfrak{i}')=\sigma(\theta)\bigl(\sigma(\mathfrak{i})\bigr)=\sigma(\mathfrak{i})'$. Hence
$\mathfrak{i}\mapsto\mathfrak{i}'$ is a bijection between the sets of simple ideals of $\s_{\kb}$
and of $\s'_{\kb}$ which commutes with the actions of $\Gk$. Let $k_1\subseteq\kb$ be the finite
extension of $k$ whose Galois group $\Gal(\kb/k_1)$ is the stabiliser of $\mathfrak{i}$. By Galois
descent there are ideals $\s_1$ of $\s_{k_1}$ and $\s'_1$ of $\s'_{k_1}$ such that
$\mathfrak{i}=(\s_1)_{\kb}$ and $\mathfrak{i}'=(\s'_1)_{\kb}$, and they are absolutely simple. The
centraliser of $\s_1$ in $\s_{k_1}$ is an ideal which is a complement of $\s_1$. The projection
$\s_{k_1}\to\s_1$ with this kernel gives a surjective homomorphism $U(\s_{k_1})\to U(\s_1)$, and
similarly for $\s'$.

We claim that $\varphi$ maps the kernel $I$ of the first homomorphism onto the kernel $I'$ of the
second one. It is enough to prove that $\varphi(I_{\kb})=I'_{\kb}$. By the first fact of
Subsection~\ref{ssec:ssconv}, applied to $\mathfrak{i}$, the ideal $I_{\kb}$ is the intersection of
the annihilators of those finite-dimensional simple $\s_{\kb}$-modules which factor through the
projection $\s_{\kb}\to\mathfrak{i}$. Let $X'$ be a finite-dimensional simple $\s'_{\kb}$-module
which factors through the projection to $\mathfrak{i}'$. The pullbacks of $X'$ along $\varphi$ and
along $U(\theta)$ are finite-dimensional simple $U(\s_{\kb})$-modules with the same central
character, so that they are isomorphic, and the second one factors through the projection to
$\mathfrak{i}$. The same argument applies to $\varphi^{-1}$ and to $\theta^{-1}$. Hence the pullback
along $\varphi$ induces a bijection between the two sets of modules, up to isomorphism, and
$\varphi(I_{\kb})=I'_{\kb}$. This proves the claim. As a consequence $\varphi$ induces an
isomorphism of $k_1$-algebras $\varphi_1\colon U(\s_1)\to U(\s'_1)$. If $z$ is an element of the
centre of $U(\mathfrak{i})$, then $z$ is central in $U(\s_{\kb})$ and
$\varphi(z)=U(\theta)(z)\in U(\mathfrak{i}')$. Therefore $\varphi_1$ agrees on the centre of
$U(\mathfrak{i})$ with $U(\theta|_{\mathfrak{i}})$.

By hypothesis there is a Lie isomorphism $\vartheta\colon\s_1\to\s'_1$ over $k_1$ which induces
$\varphi_1$ on the centre, and by Lemma~\ref{lem:polo} the isomorphisms $\vartheta$ and
$\theta|_{\mathfrak{i}}$ from $\mathfrak{i}$ to $\mathfrak{i}'$ differ by an inner automorphism of
$\mathfrak{i}'$. We choose such a $\vartheta$ for one ideal $\mathfrak{i}$ in each orbit of $\Gk$ on
the set of simple ideals of $\s_{\kb}$. On the ideal $\sigma(\mathfrak{i})$, with $\sigma\in\Gk$, we
define $\theta_0$ as the isomorphism $\sigma\vartheta\sigma^{-1}$ from $\sigma(\mathfrak{i})$ to
$\sigma(\mathfrak{i}')$. It only depends on $\sigma(\mathfrak{i})$, since $\vartheta$ commutes with
the stabiliser $\Gal(\kb/k_1)$ of $\mathfrak{i}$. We obtain an isomorphism of Lie algebras
$\theta_0\colon\s_{\kb}\to\s'_{\kb}$ which is fixed by $\Gk$. On $\sigma(\mathfrak{i})$ it differs
by an inner automorphism of $\sigma(\mathfrak{i}')$ from $\sigma\theta\sigma^{-1}=\sigma(\theta)$,
and hence from $\theta$. As the adjoint group of $\s'_{\kb}$ is the product of the adjoint groups of
the simple ideals, $\theta_0$ is the composite of $\theta$ and of an inner automorphism of
$\s'_{\kb}$. Thus $\theta_0\in\Theta_\varphi$, and $\varphi$ is induced on the centre by a Lie
isomorphism over $k$ by the second statement of Lemma~\ref{lem:torsor}.
\end{proof}

\subsection{Anisotropic Lie algebras}
An element $x$ of a semisimple Lie algebra $\s$ is called \emph{ad-nilpotent} if $\ad x$ is a
nilpotent endomorphism of $\s$. A semisimple Lie algebra over $k$ is \defn{anisotropic} if it has no
nonzero ad-nilpotent element, and \defn{isotropic} otherwise. Valuations of fields and of division
rings are understood in the sense of Subsection~\ref{v2:ssec:orders}: their values are integers,
and they are allowed to be trivial.

\begin{lemma}\label{lem:anisotropic}
Let $\s$ be a semisimple Lie algebra over $k$ and let $K$ be an extension field of $k$.
\begin{enumerate}
\item Let $v$ be a valuation of $K$ which vanishes on the nonzero elements of $k$, with residue
field $K_1$. If $\s_{K_1}$ is anisotropic, then $\s_K$ is anisotropic.
\item If $\s$ is anisotropic and $K$ is contained in a finitely generated purely transcendental
extension of $k$, then $\s_K$ is anisotropic.
\end{enumerate}
\end{lemma}

\begin{proof}
We fix a basis of $\s$ over $k$. An element of $\s_K$ is ad-nilpotent if and only if the
coefficients of the characteristic polynomial of its adjoint endomorphism, except the leading one,
vanish. This is a system of homogeneous polynomial equations with coefficients in $k$ in the
coordinates of the element. Suppose that $\s_K$ contains a nonzero ad-nilpotent element $x$, and let
$c$ be a coordinate of $x$ for which $v(c)$ is minimal among the nonzero coordinates. We may replace
$x$ by $c^{-1}x$. Then the coordinates of $x$ belong to the valuation ring and one of them is $1$.
Their residues are the coordinates of a nonzero ad-nilpotent element of $\s_{K_1}$. This proves the
first statement.

For the second statement we may assume that $K=k(T_1,\dots,T_n)$ is itself purely transcendental,
because a nonzero ad-nilpotent element of $\s_K$ remains nonzero and ad-nilpotent over every
extension of $K$. The residue field of the $T_n$-adic valuation of $k(T_1,\dots,T_{n-1})(T_n)$ is
$k(T_1,\dots,T_{n-1})$. Hence the result follows from the first statement by induction on $n$.
\end{proof}

\begin{proposition}\label{prop:anisotropic}
Let $\s$ and $\s'$ be semisimple Lie algebras over $k$ and let $\varphi\colon U(\s)\to U(\s')$ be an
isomorphism of $k$-algebras. If $\s$ is anisotropic, then $\varphi(\s)=\s'$. In particular
$\varphi$ is induced on the centre by a Lie isomorphism over $k$.
\end{proposition}

\begin{proof}
We may assume that $\s\neq0$. Let $x_1,\dots,x_n$ be a basis of $\s$ and let $d$ be the maximum of
the degrees of the elements $\varphi(x_i)$ of $U(\s')$. Since $\varphi$ is injective, no
$\varphi(x_i)$ is a scalar, and $d\geq1$. Let $p_i\in\Sym^d\s'$ be the component of degree $d$ of
$\varphi(x_i)$, that is, its class modulo the elements of degree less than $d$. The $p_i$ are not
all zero. Suppose that $d\geq2$. Let $f=f(x_1,\dots,x_n)$ be a homogeneous element of degree
$m\geq1$ of the algebra $(\Sym\s)^{\s}$ of invariants. Since the symmetrisation map is a morphism of
$\s$-modules, $\sym(f)$ belongs to the centre of $U(\s)$. Let $\theta\in\Theta_\varphi$. The
isomorphism $U(\theta)$ commutes with symmetrisation and preserves the degree, so that
$\varphi(\sym(f))=U(\theta)(\sym(f))$ has degree $m$. On the other hand, $\varphi(\sym(f))$ is
obtained by substituting the elements $\varphi(x_i)$ for the $x_i$ in the symmetrised expression of
$\sym(f)$, and the associated graded algebra of $U(\s')$ is commutative. Hence the component of
degree $md$ of $\varphi(\sym(f))$ is $f(p_1,\dots,p_n)$. As $m<md$, we obtain $f(p_1,\dots,p_n)=0$
in $\Sym\s'$, for every homogeneous invariant $f$ of positive degree.

We regard the elements of $\Sym\s'$ as polynomial functions on the dual of $\s'$. Since $k$ is
infinite, there is a point $\xi\in(\s')^*$ at which the $p_i$ do not all vanish. Let $\kappa$ be the
Killing form of $\s$ and let $y$ be the nonzero element of $\s$ with $\kappa(y,x_i)=p_i(\xi)$ for
all $i$. By what precedes, every homogeneous invariant polynomial function of positive degree on
$\s$ vanishes at $y$. We apply this to the coefficients of the characteristic polynomial of $\ad y$
and we find that $y$ is ad-nilpotent, which contradicts the hypothesis on $\s$.

Hence $d=1$, and $\varphi(\s)\subseteq k\oplus\s'$. It follows that $\varphi([x,y])$, which is the
commutator of $\varphi(x)$ and $\varphi(y)$, belongs to $\s'$ for all $x,y\in\s$. As $\s=[\s,\s]$ we
conclude that $\varphi(\s)\subseteq\s'$. The restriction of $\varphi$ to $\s$ is an injective
homomorphism of Lie algebras $\s\to\s'$. By Lemma~\ref{lem:torsor} the two Lie algebras have the
same dimension, so that this homomorphism is an isomorphism $\theta_0$, and $\varphi=U(\theta_0)$.
\end{proof}

\section{Parabolic subalgebras}\label{sec:parabolic}

Let $\s$ and $\s'$ be semisimple Lie algebras over $k$ and let $\varphi\colon U(\s)\to U(\s')$ be
an isomorphism of $k$-algebras. We show that, over every extension of $k$, the parabolic
subalgebras of $\s$ and of $\s'$ have the same types with respect to the isomorphism of Dynkin
diagrams $\varphi_*$ of Section~\ref{sec:semisimple} (Proposition~\ref{prop:index}), and that the
same holds for the anisotropic kernels (Proposition~\ref{prop:minimal}). The parabolic subalgebras
of type $I$ are the points of a projective variety $X_I$. We attach to $I$ an algebra $A_I$, used
again in Section~\ref{sec:kernel}, which contains $U(\s)$, to which $\varphi$ extends and whose
division ring of fractions contains the function field of $X_I$, and a valuation of this division
ring transports rational points. From now on the letter $\q$ stands for a parabolic subalgebra, and
no longer for the reductive quotient of $\g$.

\subsection{Varieties of parabolic subalgebras}\label{ssec:varieties}
Let $\kappa$ be the Killing form of $\s$ and let $G$ be its adjoint group. We first work over $\kb$
and fix a pair $(\car,\Delta)$ of $\s_{\kb}$. For $I\subseteq\Delta$ let $\Sigma_I$ be the set of
the roots which are linear combinations of elements of $I$, and put
\[
    \lL_I=\car\oplus\bigoplus_{\gamma\in\Sigma_I}\s_\gamma,
    \qquad
    \n_I=\bigoplus_{\gamma\in\Sigma^+\setminus\Sigma_I}\s_\gamma,
    \qquad
    \pp_I=\lL_I\oplus\n_I .
\]
A subalgebra of $\s_{\kb}$ is \emph{parabolic} if it is conjugate under $G(\kb)$ to one of the
subalgebras $\pp_I$. The subset $I$ is then unique~\cite{BorelTits}. As a subset of
$\operatorname{Dyn}(\s)$ it does not depend on the pair, and we call it the \defn{type} of the
parabolic subalgebra. The Borel subalgebras are the parabolic subalgebras of type $\emptyset$, and
$\s_{\kb}$ is the only one of type $\operatorname{Dyn}(\s)$. A parabolic subalgebra which contains
one of type $J$ has a type which contains $J$, and for $J\subseteq I$ a parabolic subalgebra of
type $J$ is contained in exactly one of type $I$.

For a parabolic subalgebra $\q$ let $\n(\q)$ be its orthogonal with respect to $\kappa$. Since
$\kappa(\s_\gamma,\s_\delta)=0$ unless $\gamma+\delta=0$, we have $\n(\pp_I)=\n_I$. Hence $\n(\q)$
is an ideal of $\q$ which consists of ad-nilpotent elements, and $\q/\n(\q)$ is reductive. A
\emph{Levi subalgebra} of $\q$ is a subalgebra $\lL$ such that $\q=\lL\oplus\n(\q)$. Every Levi
subalgebra $\lL$ of $\pp_I$ is conjugate to $\lL_I$ under the stabiliser of $\pp_I$ in $G(\kb)$.
Indeed, let $h\in\car$ be the element with $\beta(h)=0$ for $\beta\in I$ and $\beta(h)=1$ for
$\beta\in\Delta\setminus I$. Its centraliser in $\s_{\kb}$ is $\lL_I$, and $\ad h$ is
diagonalisable on $\n_I$ with positive integral eigenvalues. Since $\lL$ maps isomorphically onto
$\pp_I/\n_I$, where the class of $h$ is central, it has a central element of the form $h+\nu$ with
$\nu\in\n_I$. If $\nu\neq0$, let $j$ be the least eigenvalue of $\ad h$ which occurs in $\nu$ and
let $\nu_j$ be the corresponding component of $\nu$. Then $\exp(\ad(\nu_j/j))$ is an element of
$G(\kb)$ which preserves $\pp_I$ and maps $h+\nu$ to $h+\nu'$, where $\nu'\in\n_I$ and only
eigenvalues greater than $j$ occur in $\nu'$. After finitely many such steps we obtain an element
$g$ of the stabiliser of $\pp_I$ with $g(h+\nu)=h$. Then $g\lL$ centralises $h$. Hence it is
contained in $\lL_I$, and equal to it, because both are complements of $\n_I$ in $\pp_I$.

Consequently, if $\q$ has type $I$ and $\lL$ is a Levi subalgebra of $\q$, there are pairs for
which $\q=\pp_I$ and $\lL=\lL_I$. We call them \defn{adapted} to $(\q,\lL)$. As $G(\kb)$ acts
transitively on the pairs, they are conjugate under the stabiliser of $\q$ and $\lL$ in $G(\kb)$.
The stabiliser of $\q$ in $G$ is a connected group with Lie algebra $\q$, and the stabiliser of
$\q$ and $\lL$ is a connected group with Lie algebra $\lL$~\cite{Milne}. All this applies to
$\s_{\bar{K}}$ for every extension field $K$ of $k$.

Let $K$ be an extension field of $k$ and let $I\subseteq\operatorname{Dyn}(\s)$. A \defn{parabolic
subalgebra of $\s_K$ of type $I$} is a subalgebra $\q$ of $\s_K$ such that $\q_{\bar{K}}$ is a
parabolic subalgebra of $\s_{\bar{K}}$ of type $I$. Its orthogonal $\n(\q)$ and its Levi
subalgebras are defined as above. An element $\sigma$ of $\Gamma_K$ maps the parabolic subalgebras
of $\s_{\bar{K}}$ of type $I$ to those of type $\sigma^*(I)$, so that the type of a parabolic
subalgebra of $\s_K$ is stable under the $*$-action of $\Gamma_K$. Every parabolic subalgebra of
$\s_K$ has a Levi subalgebra which is defined over $K$, and two parabolic subalgebras of $\s_K$ of
the same type are conjugate under $G(K)$~\cite{BorelTits}.

Suppose that $I$ is stable under the $*$-action of $\Gk$. The parabolic subalgebras of $\s_{\kb}$
of type $I$ form a closed orbit of $G$ in a Grassmannian of subspaces of $\s_{\kb}$, and this orbit
is stable under $\Gk$. Hence it is defined over $k$. We obtain a smooth projective variety $X_I$
over $k$, which is geometrically integral because $G$ is connected, and whose points with values in
an extension field $K$ of $k$ are the parabolic subalgebras of $\s_K$ of type $I$.

\begin{lemma}\label{lem:jacobsonmorozov}
A semisimple Lie algebra $\s$ over $k$ is anisotropic if and only if $\s$ is its only parabolic
subalgebra over $k$.
\end{lemma}

\begin{proof}
If $\q\neq\s$ is a parabolic subalgebra of $\s$ over $k$, then $\n(\q)$ is a nonzero subspace of
$\s$ which consists of ad-nilpotent elements, and $\s$ is isotropic. Conversely, let $e$ be a
nonzero ad-nilpotent element of $\s$. By the theorem of Jacobson and Morozov~\cite{Jacobson} there
are $h,f\in\s$ such that $e,h,f$ satisfy the relations of the standard basis of $\sltwo$. The
endomorphism $\ad h$ of $\s$ is diagonalisable with integral eigenvalues. The sum $\q$ of its
eigenspaces for the nonnegative eigenvalues is a subalgebra of $\s$, different from $\s$ because
$[h,f]=-2f$. Over $\kb$ we choose a Cartan subalgebra $\car$ which contains $h$ and a base $\Delta$
such that $\beta(h)\geq0$ for $\beta\in\Delta$. Then $\q_{\kb}=\pp_I$, where $I$ is the set of the
$\beta\in\Delta$ with $\beta(h)=0$.
\end{proof}

\subsection{A sheaf of algebras}\label{ssec:sheaf}
Until the end of Subsection~\ref{ssec:fractions} we fix a subset $I$ of $\operatorname{Dyn}(\s)$
which is stable under $\Gk$, and we write $X=X_I$. The trivial vector bundle $\OO_X\otimes\s$
contains the tautological subbundle $\mathcal{Q}$, whose fibre at a point $\q$ is $\q$, and its
orthogonal $\mathcal{N}$ with respect to $\kappa$, whose fibre at $\q$ is $\n(\q)$. For $x\in\s$
let $D_x$ be the derivation of $\OO_X$ given by the infinitesimal action of $x$ on $X$, that is,
\[
    (D_xf)(\q)=\frac{d}{d\varepsilon}\,
    f\bigl(\exp(-\varepsilon\ad x)\,\q\bigr)\Big|_{\varepsilon=0} .
\]
The map $x\mapsto D_x$ is a homomorphism of Lie algebras. Let $\OO_X\#U(\s)$ be the sheaf of
algebras which is $\OO_X\otimes U(\s)$ as an $\OO_X$-module, and whose multiplication extends those
of $\OO_X$ and of $U(\s)$ and satisfies $xf=fx+D_x(f)$ for $x\in\s$ and $f\in\OO_X$. It contains
$\OO_X\otimes\s$. For a section $\nu=\sum_if_ix_i$ of $\OO_X\otimes\s$, with $f_i\in\OO_X$ and
$x_i\in\s$, we put $D_\nu=\sum_if_iD_{x_i}$, so that
\[
    \nu f=f\nu+D_\nu(f),
    \qquad
    y\nu-\nu y=\sum_i\bigl(D_y(f_i)\,x_i+f_i\,[y,x_i]\bigr)
\]
for $f\in\OO_X$ and $y\in\s$. Let $\nu$ be a section of $\mathcal{N}$. Then $D_\nu=0$, because the
value of $D_\nu(f)$ at a point $\q$ is that of $D_xf$ for the element $x=\nu(\q)$ of
$\n(\q)\subseteq\q$, and the infinitesimal action of $\q$ fixes the point $\q$ of $X$. Moreover
$y\nu-\nu y$ is a section of $\mathcal{N}$: it is the image of $\nu$ under the differential, in the
direction of $y$, of the action of $G$ on the equivariant bundle $\OO_X\otimes\s$, and this action
preserves $\mathcal{N}$. Hence the left ideal and the right ideal of $\OO_X\#U(\s)$ generated by
$\mathcal{N}$ coincide, and
\[
    \mathcal{U}=\bigl(\OO_X\#U(\s)\bigr)\big/\bigl(\OO_X\#U(\s)\bigr)\,\mathcal{N}
\]
is a sheaf of algebras. Let $F_n\mathcal{U}$ be the image of $\OO_X\otimes F_nU(\s)$, where
$F_nU(\s)$ is the space of the elements of $U(\s)$ of degree at most $n$. This is an increasing
filtration of $\mathcal{U}$ by coherent $\OO_X$-modules, compatible with the multiplication. The
construction of $\mathcal{U}$ commutes with the extension of the ground field. The group $G$ acts
on $\mathcal{U}$, compatibly with its action on $X$, and the differential of this action in the
direction of $y\in\s$ is the commutator with $y$.

Let $K$ be an extension field of $k$, let $\pp\in X(K)$, let $\lL$ be a Levi subalgebra of $\pp$
and put $\n=\n(\pp)$. There is a unique parabolic subalgebra of $\s_K$ whose intersection with
$\pp$ is $\lL$~\cite{BorelTits}. We write $\nm$ for its orthogonal, so that
\begin{equation}\label{eq:triangular}
    \s_K=\nm\oplus\lL\oplus\n .
\end{equation}
For a pair adapted to $(\pp_{\bar{K}},\lL_{\bar{K}})$ the subalgebra $\nm_{\bar{K}}$ is the sum of
the root spaces $\s_{-\gamma}$ with $\gamma\in\Sigma^+\setminus\Sigma_I$. Let $N^-$ be the
unipotent subgroup of $G_K$ with Lie algebra $\nm$. The exponential map is an isomorphism of
varieties from $\nm$ to $N^-$, and $n\mapsto n\pp$ is an isomorphism from $N^-$ onto an open subset
of $X_K$~\cite{BorelTits}. We call this open subset the \defn{open cell} of $(\pp,\lL)$, we
identify it with $N^-$, and we write $\mathcal{U}(N^-)$ for the algebra of the sections of
$\mathcal{U}$ over it. For $y\in\nm$ let $R_y$ be the left invariant vector field on $N^-$ with
\[
    (R_yf)(n)=\frac{d}{d\varepsilon}\,f\bigl(n\exp(\varepsilon y)\bigr)\Big|_{\varepsilon=0} .
\]
The algebra $\D(N^-)$ of differential operators on the affine space $N^-$ is a free left module
over $\OO(N^-)$ on the ordered monomials in the vector fields $R_y$, where $y$ runs through a basis
of $\nm$. Therefore it is generated by $\OO(N^-)$ and by the $R_y$, which depend linearly on $y$,
and besides the relations of $\OO(N^-)$ its defining relations are $R_yf=fR_y+R_y(f)$ and
$R_yR_{y'}-R_{y'}R_y=R_{[y,y']}$.

\begin{lemma}\label{lem:chart}
Let $(v_b)$ be a basis of $\lL$. For $x\in\s_K$ and $n\in N^-$ write $\sum_bc^x_b(n)\,v_b$ for the
component of $n^{-1}x$ in $\lL$ with respect to the decomposition~\eqref{eq:triangular}. There is
an isomorphism of algebras
\[
    \mathcal{U}(N^-)\iso\D(N^-)\otimes_KU(\lL)
\]
which is the identity on $\OO(N^-)$ and which maps $x\in\s_K$ to
\[
    \nabla_x=D_x\otimes1+\sum_bc^x_b\otimes v_b .
\]
It maps $F_m\mathcal{U}(N^-)$ onto the sum of the spaces $\D_i(N^-)\otimes F_jU(\lL)$ with $i+j\leq
m$, where $\D_i(N^-)$ is the space of the differential operators of order at most $i$.
\end{lemma}

\begin{proof}
For $v\in\s_K$ let $\tilde v$ be the section of $\OO_X\otimes\s$ over the open cell with $\tilde
v(n)=nv$. If $v$ runs through a basis of $\s_K$, the sections $\tilde v$ form a basis of the
$\OO(N^-)$-module $\OO(N^-)\otimes\s_K$, and those with $v\in\n$ form a basis of $\mathcal{N}$,
whose fibre at $n\pp$ is $n\n$. The value of $D_{\tilde v}(f)$ at $n\pp$ is the derivative of $f$
along the curve $\exp(-\varepsilon\ad(nv))\,n\pp=n\exp(-\varepsilon\ad v)\,\pp$. Hence
\begin{equation}\label{eq:chartfields}
    D_{\tilde v}=-R_v\quad\text{for }v\in\nm,
    \qquad
    D_{\tilde v}=0\quad\text{for }v\in\pp .
\end{equation}
The commutator of $\tilde v$ and $\tilde w$ in $\OO_X\#U(\s)$ is the section whose value at $n$ is
$[nv,nw]+(D_{\tilde v}\tilde w)(n)-(D_{\tilde w}\tilde v)(n)$, where the derivations act on the
coefficients of the sections. By~\eqref{eq:chartfields} the value of $D_{\tilde v}\tilde w$ at $n$
is $-n[v,w]$ for $v\in\nm$, and zero for $v\in\pp$. Therefore $\tilde v\tilde w-\tilde w\tilde v$
is equal to $-\widetilde{[v,w]}$ if $v,w\in\nm$, to zero if $v\in\nm$ and $w\in\pp$, and to
$\widetilde{[v,w]}$ if $v,w\in\pp$. With~\eqref{eq:chartfields} this shows that the rules $f\mapsto
f$ for $f\in\OO(N^-)$, $R_y\mapsto-\tilde y$ for $y\in\nm$ and $v\mapsto\tilde v$ for $v\in\lL$
respect the defining relations of $\D(N^-)\otimes_KU(\lL)$. They define a homomorphism of algebras
from $\D(N^-)\otimes_KU(\lL)$ to $\mathcal{U}(N^-)$.

Let $(y_a)$ and $(w_c)$ be bases of $\nm$ and $\n$. The associated graded algebra of
$\OO(N^-)\#U(\s_K)$, filtered by the degree in $U(\s_K)$, is $\OO(N^-)\otimes\Sym\s_K$. Hence the
ordered monomials in the sections $\tilde y_a$, $\tilde v_b$ and $\tilde w_c$, with the factors
$\tilde w_c$ on the right, form a basis of the left $\OO(N^-)$-module $\OO(N^-)\#U(\s_K)$, and
those of length at most $m$ form a basis of its part of degree at most $m$. Since $w\mapsto\tilde
w$ respects the brackets on $\n$, it extends to a homomorphism from $U(\n)$ to $\OO(N^-)\#U(\s_K)$,
whose image is the span over $K$ of the ordered monomials in the $\tilde w_c$. It follows that the
product of an ordered monomial with some $\tilde w_c$ on the right is a combination of ordered
monomials which contain a factor of this form. Hence the left ideal generated by $\mathcal{N}$ is
spanned over $\OO(N^-)$ by the ordered monomials with at least one factor $\tilde w_c$, and the
ordered monomials in the $\tilde y_a$ and the $\tilde v_b$ form a basis of $\mathcal{U}(N^-)$ over
$\OO(N^-)$, those of length at most $m$ a basis of $F_m\mathcal{U}(N^-)$. Up to signs they are the
images of the ordered monomials in the elements $R_{y_a}\otimes1$ and $1\otimes v_b$, which form a
basis of $\D(N^-)\otimes U(\lL)$ over $\OO(N^-)$. Thus the homomorphism is bijective, and it is
compatible with the filtrations as stated.

Finally let $x\in\s_K$, and let $\sum_aa_a(n)\,y_a$ be the component of $n^{-1}x$ in $\nm$. The
value of the constant section $x$ at $n$ is $n(n^{-1}x)$, so that $x=\sum_aa_a\,\tilde
y_a+\sum_bc_b^x\,\tilde v_b$ modulo $\mathcal{N}$. The first sum corresponds to the vector field
$-\sum_aa_aR_{y_a}$, which is equal to $D_x$ by~\eqref{eq:chartfields}. Hence $x$ corresponds to
$\nabla_x$.
\end{proof}

Let $\tilde\s=\{(\q,y)\in X\times\s\mid y\in\q\}$ be the total space of the vector bundle
$\mathcal{Q}$, with its projections $\pi\colon\tilde\s\to X$ and $\mu\colon\tilde\s\to\s$. We grade
the functions on $\tilde\s$ by the degree along the fibres of $\pi$, and we identify $\Sym\s$ with
the algebra $k[\s]$ of the polynomial functions on $\s$ by means of $\kappa$.

\begin{lemma}\label{lem:gradedsheaf}
There is an isomorphism of sheaves of graded algebras $\gr\mathcal{U}\iso\pi_*\OO_{\tilde\s}$ for
which the class of $x\in\s$ is the function $(\q,y)\mapsto\kappa(x,y)$.
\end{lemma}

\begin{proof}
The associated graded sheaf of $\OO_X\#U(\s)$ is $\OO_X\otimes\Sym\s$, and the sections of
$\mathcal{N}$ vanish in $\mathcal{U}$. Hence there is a surjective homomorphism from the symmetric
algebra of the vector bundle $(\OO_X\otimes\s)/\mathcal{N}$ to $\gr\mathcal{U}$. The Killing form
identifies this vector bundle with the dual of $\mathcal{N}^\perp=\mathcal{Q}$, so that its
symmetric algebra is $\pi_*\OO_{\tilde\s}$, where $x\in\s$ is the function of the statement.
Whether the homomorphism is injective may be checked over $\kb$ on the open cells, which cover
$X_{\kb}$ because $G(\kb)$ acts transitively on $X(\kb)$. On the open cell of $(\pp,\lL)$ both
algebras are free over $\OO(N^-)$ on the ordered monomials in the classes of the sections $\tilde
y_a$ and $\tilde v_b$, by the proof of Lemma~\ref{lem:chart}.
\end{proof}

In particular the quotients $F_n\mathcal{U}/F_{n-1}\mathcal{U}$ are vector bundles, and
$\mathcal{U}$ is a sheaf of domains. The \emph{order} of a nonzero section $u$ of $\mathcal{U}$ is
the least $n$ such that $u$ belongs to $F_n\mathcal{U}$, and its \emph{symbol} is its class in
$F_n\mathcal{U}/F_{n-1}\mathcal{U}$, a function on an open subset of $\tilde\s$ which is
homogeneous of degree $n$. In the situation of Lemma~\ref{lem:chart} the part of $\tilde\s_K$ which
lies above the open cell is $N^-\times\pp$, where $(n,\zeta)$ stands for the point $(n\pp,n\zeta)$.
Since $\kappa$ is invariant under $G$, in these coordinates
\begin{equation}\label{eq:chartsymbols}
    \text{the class of }\tilde v\text{ in }F_1\mathcal{U}/F_0\mathcal{U}
    \text{ is the function }(n,\zeta)\mapsto\kappa(v,\zeta)
\end{equation}
for every $v\in\s_K$.

\subsection{Invariant sections}\label{ssec:invariantsections}
Since $X$ is projective, the spaces $\Gamma(X,F_n\mathcal{U})$ are finite-dimensional. They are
rational representations of $G$, whose differential is given by the commutators with the elements
of $\s$. Let $Z_I=\Gamma(X,\mathcal{U})^{\s}$ be the algebra of the global sections of
$\mathcal{U}$ which commute with $\s$. As $G$ is connected, these are the global sections which are
invariant under $G$. The formation of $Z_I$ commutes with the extension of the ground field, and
the symbols of its elements are functions on $\tilde\s$ which are invariant under $G$.

\begin{lemma}\label{lem:invariantsections}
\begin{enumerate}
\item Let $K$, $\pp$ and $\lL$ be as in Lemma~\ref{lem:chart}. The restriction to the open cell of
$(\pp,\lL)$ is an isomorphism from $Z_I\otimes_kK$ onto the subalgebra $1\otimes Z(U(\lL))$ of
$\D(N^-)\otimes_KU(\lL)$. In particular $Z_I$ is commutative.
\item Every nonzero homogeneous function on $\tilde\s$ which is invariant under $G$ is the symbol
of an element of $Z_I$. Over $\kb$, and for every pair $(\car,\Delta)$, the restriction to
$\{\pp_I\}\times\car$ is an isomorphism from the algebra of the functions on $\tilde\s$ which are
invariant under $G$ onto $\kb[\car]^{\W_I}$, where $\W_I$ is the subgroup of $\W$ generated by the
reflections in the elements of $I$.
\item The homomorphism $U(\s)\to\Gamma(X,\mathcal{U})$ is injective and sends an element of degree
$n$ to a section of order $n$. It maps $Z(U(\s))$ into $Z_I$, and $Z_I$ is a finitely generated
module over $Z(U(\s))$.
\end{enumerate}
\end{lemma}

\begin{proof}
The restriction to the open cell is injective, because $\mathcal{U}$ is the union of the vector
bundles $F_n\mathcal{U}$ and $X$ is integral. The first two statements may be proved after an
extension of the scalars. In their proof we assume that $K=k$ is algebraically closed, and we fix a
pair $(\car,\Delta)$ which is adapted to $(\pp,\lL)$. Every pair is adapted to some $(\pp,\lL)$.
Let $V$ be the open cell and let $P$ be the stabiliser of $\pp$ in $G$.

Let $z\in Z(U(\lL))$ and let $s$ be the section of $\mathcal{U}$ over $V$ which corresponds to
$1\otimes z$. It is a section of a vector bundle $F_m\mathcal{U}$, and it commutes with $\s$,
because $1\otimes z$ is central in $\D(N^-)\otimes U(\lL)$. For $g\in G(k)$ the translate $gs$ is a
section over $gV$. Let $\q$ be a point of $X$. The map $g\mapsto(gs)(\q)$, from the open subset of
$G$ formed by the elements $g$ with $g^{-1}\q\in V$ to the fibre of $F_m\mathcal{U}$ at $\q$, has
zero differential. Indeed, its derivative at $g$ in the direction of $y\in\s$ is the value at
$\q$ of the commutator of $y$ and $gs$, and this commutator is the translate by $g$ of the
commutator of $g^{-1}y$ and $s$, which is zero. Since this open subset is connected and the
characteristic is zero, the map is constant. Thus the sections $gs$ have the same values at the
common points of their domains. As a section of a vector bundle on a reduced variety is determined
by its values, they agree on the intersections of their domains and define a global section $u_z$
of $\mathcal{U}$, which is invariant under $G$ and restricts to $1\otimes z$.

Let now $F$ be a function on $\tilde\s$ which is invariant under $G$ and homogeneous of degree $m$.
Since the translates of $\{\pp\}\times\pp$ under $G$ cover $\tilde\s$, it is determined by the
function $F_{\pp}(\zeta)=F(\pp,\zeta)$ on $\pp$, which is invariant under $P$. The base $\Delta$ is
a basis of the character lattice of the maximal torus of $G$ with Lie algebra $\car$. Hence there
is a one-parameter subgroup $\lambda$ of this torus with $\langle\beta,\lambda\rangle=0$ for
$\beta\in I$ and $\langle\beta,\lambda\rangle=1$ for $\beta\in\Delta\setminus I$. It acts trivially
on $\lL$ and with positive weights on $\n$. In particular it preserves $\pp$, and
$F_{\pp}(\lambda(a)\zeta)=F_{\pp}(\zeta)$ for every nonzero scalar $a$. Both sides are polynomial
functions of $a$, and for $a=0$ we find that $F_{\pp}(\zeta)=F_{\pp}(\zeta_{\lL})$, where
$\zeta_{\lL}$ is the component of $\zeta$ in $\lL$. Thus $F$ is determined by the restriction $f$
of $F_{\pp}$ to $\lL$, a polynomial function on $\lL$ which is homogeneous of degree $m$ and
invariant under $\lL$. Conversely, let $f\neq0$ be such a function on $\lL$. The restriction of
$\kappa$ to $\lL$ is nondegenerate, and we use it to regard $f$ as an element of
$(\Sym^m\lL)^{\lL}$. Then $z=\sym(f)$ belongs to $Z(U(\lL))$. By Lemma~\ref{lem:chart} the section
$1\otimes z$ has order $m$, and by~\eqref{eq:chartsymbols} its symbol is the function
$(n,\zeta)\mapsto f(\zeta_{\lL})$, because $\kappa(v,\zeta)=\kappa(v,\zeta_{\lL})$ for $v\in\lL$.
Hence the symbol $F$ of $u_z$ satisfies $F(\pp,\zeta)=f(\zeta_{\lL})$. We have shown that $F\mapsto
f$ is an isomorphism from the algebra of the invariant functions on $\tilde\s$ onto the algebra of
the invariant polynomial functions on $\lL$, and that every nonzero homogeneous invariant function
on $\tilde\s$ is the symbol of an element $u_z$. By Chevalley's restriction theorem~\cite{Dixmier},
applied to $\lL$, the restriction to $\car$ is an isomorphism from the second algebra onto
$k[\car]^{\W_I}$. This proves the second statement. For the first one, let $u$ be an element of
$Z_I$ of order $m$. There is an element $z\in Z(U(\lL))$ such that $u_z$ has the same symbol as
$u$. The difference $u-u_z$ is zero or an element of $Z_I$ of order less than $m$, and by induction
on $m$ the restriction of $u$ to $V$ belongs to $1\otimes Z(U(\lL))$.

For the third statement let $u\in U(\s)$ be an element of degree $n$, and let $f\in\Sym^n\s$ be its
class modulo $F_{n-1}U(\s)$. By Lemma~\ref{lem:gradedsheaf} the class of $u$ in
$F_n\mathcal{U}/F_{n-1}\mathcal{U}$ is the function $f\circ\mu$. Every element of $\s_{\kb}$
belongs to a Borel subalgebra, hence to a parabolic subalgebra of type $I$, so that $\mu$ is
surjective and $f\circ\mu\neq0$. This proves the first assertion. The second one holds because the
elements of $Z(U(\s))$ commute with $\s$. For the last one it is enough to show that the algebra
spanned by the symbols of the elements of $Z_I$ is a finitely generated module over the algebra
spanned by the symbols of the elements of $Z(U(\s))$, because generators can be lifted by induction
on the order. We may work over $\kb$.
The symbols of the elements of $Z(U(\s))$ are the functions $f\circ\mu$, where $f$ runs through the
nonzero homogeneous invariant polynomial functions on $\s$. By the second statement and by
Chevalley's restriction theorem for $\s$, the restriction to $\{\pp_I\}\times\car$ identifies the
two algebras with $\kb[\car]^{\W_I}$ and with its subalgebra $\kb[\car]^{\W}$. The ring
$\kb[\car]$ is a finitely generated module over the noetherian ring $\kb[\car]^{\W}$, and so is its
submodule $\kb[\car]^{\W_I}$.
\end{proof}

We regard $U(\s)$ as a subalgebra of $\Gamma(X,\mathcal{U})$.

\subsection{The algebra attached to a type}\label{ssec:AI}
Let $A_I$ be the subalgebra of $\Gamma(X,\mathcal{U})$ generated by $U(\s)$ and $Z_I$. The elements
of $Z_I$ commute with $U(\s)$, and with each other by Lemma~\ref{lem:invariantsections}, so that
$Z_I$ is central in $A_I$ and $A_I=U(\s)Z_I$. By Lemma~\ref{lem:torsor} the subset
$I'=\varphi_*(I)$ of $\operatorname{Dyn}(\s')$ is stable under $\Gk$, and we write $X'$,
$\mathcal{U}'$, $Z'_{I'}$ and $A'_{I'}$ for the objects attached to $\s'$ and $I'$.

Let $\theta\in\Theta_\varphi$. It maps the parabolic subalgebras of $\s_{\kb}$ of type $I$ onto
those of $\s'_{\kb}$ of type $I'$. Hence it induces an isomorphism $X_{\kb}\to X'_{\kb}$ and an
isomorphism between the sheaves of algebras $\mathcal{U}_{\kb}$ and $\mathcal{U}'_{\kb}$ which lies
over it. On global sections the latter extends $U(\theta)$, and it maps $(Z_I)_{\kb}$ onto
$(Z'_{I'})_{\kb}$. If $\theta$ is replaced by $g\theta$ with $g\in G'(\kb)$, the map from
$(Z_I)_{\kb}$ to $(Z'_{I'})_{\kb}$ does not change, because $G'$ acts trivially on $Z'_{I'}$. By
Lemma~\ref{lem:torsor} this map only depends on $\varphi$, and since $\Theta_\varphi$ is stable
under $\Gk$ it commutes with the action of $\Gk$. It is therefore the extension of an isomorphism
of $k$-algebras $\tau\colon Z_I\to Z'_{I'}$, which satisfies $\tau(z)=U(\theta)(z)=\varphi(z)$ for
$z\in Z(U(\s))$.

\begin{lemma}\label{lem:AI}
The algebra $A_I$ is a noetherian domain, and there is a unique isomorphism of $k$-algebras
$\varphi_I\colon A_I\to A'_{I'}$ which extends $\varphi$ and $\tau$.
\end{lemma}

\begin{proof}
The algebra $A_I$ is a domain because $\mathcal{U}$ is a sheaf of domains. By
Lemma~\ref{lem:invariantsections}, and since $Z_I$ is central, it is finitely generated as a left
module and as a right module over the noetherian ring $U(\s)$, so that it is noetherian. Write
$Z=Z(U(\s))$ and let $C$ be the field of fractions of $Z_I$. The division ring $\Frac A_I$ contains
$C$ in its centre, so that there is a homomorphism from $U(\s)\otimes_ZC$ to $\Frac A_I$. Its
source is a simple ring by Lemma~\ref{lem:centralideals}, and therefore it is injective. Hence
$A_I$ is identified with the subring of $U(\s)\otimes_ZC$ generated by $U(\s)$ and $Z_I$. The same
holds for $\s'$, with $Z'=Z(U(\s'))$ and $C'=\Frac Z'_{I'}$. As $\tau$ extends the restriction of
$\varphi$ to $Z$, the tensor product of $\varphi$ and of the extension $C\to C'$ of $\tau$ is an
isomorphism from $U(\s)\otimes_ZC$ to $U(\s')\otimes_{Z'}C'$, and it maps $A_I$ onto $A'_{I'}$. The
extension is unique, because $A_I$ is generated by $U(\s)$ and $Z_I$.
\end{proof}

\subsection{Fractions}\label{ssec:fractions}
Let $\mathcal{U}_\eta$ be the stalk of $\mathcal{U}$ at the generic point of $X$. It is a filtered
algebra which contains the function field $k(X)$, and by Lemma~\ref{lem:gradedsheaf} its associated
graded algebra is a polynomial algebra over $k(X)$ in finitely many variables. Hence
$\mathcal{U}_\eta$ is a noetherian domain~\cite{McConnellRobson}. It contains the sections of
$\mathcal{U}$ over the nonempty open subsets of $X$, and in particular $A_I$.

\begin{proposition}\label{prop:fractions}
The inclusion of $A_I$ in $\mathcal{U}_\eta$ induces an equality $\Frac A_I=\Frac\mathcal{U}_\eta$.
\end{proposition}

\begin{proof}
We write every nonzero element $u$ of $\mathcal{U}_\eta$ as a fraction $ab^{-1}$ with $a,b\in A_I$,
by showing that for some $n$ the space of the elements of $A_I$ of order at most $n$ meets its left
translate by $u$.

Let $S$ be the subalgebra of $k[\tilde\s]$ generated by the functions $f\circ\mu$ with $f\in k[\s]$
and by the functions which are invariant under $G$. By Lemma~\ref{lem:invariantsections} the latter
form an algebra which becomes finitely generated over $\kb$, so that it is finitely generated. Thus
$S$ is a finitely generated graded algebra, and its component of degree zero is $k$. We claim that
the morphism $\psi\colon\tilde\s\to\Spec S$ given by the inclusion of $S$ in $k[\tilde\s]$ is
proper and birational. The variety $\tilde\s$ is closed in $X\times\s$ and $X$ is projective, so
that $\mu$ is proper. As $\mu$ is the composite of $\psi$ and of a morphism of affine schemes
$\Spec S\to\s$, the morphism $\psi$ is proper. It is dominant. Since the characteristic is zero, it
is birational if, over $\kb$, it is injective on the nonempty open set of the points $(\q,x)$ such
that $x$ is a regular semisimple element of $\s$. Two points of $\tilde\s$ with the same image
under $\psi$ have the same second component $x$, because $S$ contains the functions $f\circ\mu$.
Let $x$ be regular and semisimple, let $\car$ be its centraliser, a Cartan subalgebra of
$\s_{\kb}$, and let $\q$ be a parabolic subalgebra which contains $x$. The endomorphism $\ad x$ of
$\n(\q)$ is semisimple, and it is injective, because an element of $\n(\q)\cap\car$ is both
ad-nilpotent and ad-semisimple. The Killing form induces a perfect pairing between $\n(\q)$ and
$\s_{\kb}/\q$ which is invariant under $\ad x$. Hence $\ad x$ is injective on $\s_{\kb}/\q$, and
$\car\subseteq\q$. It follows that the parabolic subalgebras of type $I$ which contain $x$ are the
subalgebras $w\pp_I$ with $w\in\W$, where $\pp_I$ is defined by a base $\Delta$ of the root system
of $\car$. For a function $F$ on $\tilde\s$ which is invariant under $G$ we have
$F(w\pp_I,x)=F(\pp_I,w^{-1}x)$, and by Lemma~\ref{lem:invariantsections} the functions
$F(\pp_I,\cdot)$ are the polynomial functions on $\car$ which are invariant under $\W_I$. These
functions separate the orbits of $\W_I$. Hence, if $(w\pp_I,x)$ and $(w_1\pp_I,x)$ have the same
image under $\psi$, there is $w_2\in\W_I$ with $w_1^{-1}x=w_2w^{-1}x$. As $\W$ acts freely on the
orbit of the regular element $x$, we obtain $w_1=ww_2^{-1}$, and $w_1\pp_I=w\pp_I$ because $\W_I$
preserves $\pp_I$. This proves the claim. In particular the function field $k(\tilde\s)$ is the
field of fractions of $S$.

For $n\geq0$ let $h(n)$ be the dimension of the space of the elements of $S$ of degree at most $n$,
and let $F_nA_I$ be the space of the elements of $A_I$ of order at most $n$. Every homogeneous
element of $S$ of degree $j$ is a sum of products $(f\circ\mu)F$, where $f$ is homogeneous, $F$ is
homogeneous and invariant under $G$ and the degrees of $f$ and $F$ add up to $j$. By
Lemma~\ref{lem:invariantsections} it is therefore the class in $F_j\mathcal{U}/F_{j-1}\mathcal{U}$
of an element of $F_jA_I$, and we get $\dim F_nA_I\geq h(n)$. For an upper bound, let $H$ be an
effective divisor on $X$ and put
\[
    M=\Gamma\bigl(\tilde\s,\pi^*\OO_X(H)\bigr)=\bigoplus_{j\geq0}
    \Gamma\bigl(X,\OO_X(H)\otimes F_j\mathcal{U}/F_{j-1}\mathcal{U}\bigr) .
\]
Since $\psi$ is proper, $M$ is a finitely generated graded module over $S$. We regard $\OO_X(H)$ as
a subsheaf of the constant sheaf $k(X)$, so that $M$ is contained in $k(\tilde\s)=\Frac S$. Let
$m_1,\dots,m_r$ be homogeneous generators of $M$. For each $i$ there is a nonzero $q\in S$ with
$qm_i\in S$. The components of $qm_i$ are the products of the components of $q$ with $m_i$, and
they belong to $S$. Hence we may choose $q$ homogeneous. The product $q_0$ of the elements $q$
obtained for the various $i$ is a nonzero homogeneous element of $S$, of some degree $c$, and
$q_0M\subseteq S$. Thus the component $M_j$ of degree $j$ of $M$ is mapped injectively by $q_0$
into the component of degree $j+c$ of $S$, and the left exactness of the functor of global sections
gives
\begin{equation}\label{eq:upperbound}
    \dim\Gamma\bigl(X,\OO_X(H)\otimes F_n\mathcal{U}\bigr)\leq\sum_{j\leq n}\dim M_j\leq h(n+c)
\end{equation}
for every $n\geq0$.

Let now $u$ be a nonzero element of $\mathcal{U}_\eta$, of order $d$. It is a rational section of
the vector bundle $F_d\mathcal{U}$, so that there is an effective divisor $H$ on $X$ with
$u\in\Gamma(X,\OO_X(H)\otimes F_d\mathcal{U})$. The multiplication on the right by an element of
$F_nA_I$ maps $\OO_X(H)\otimes F_d\mathcal{U}$ to $\OO_X(H)\otimes F_{n+d}\mathcal{U}$. Hence the
spaces $F_nA_I$ and $uF_nA_I$, which have dimension at least $h(n)$, are both contained in
$\Gamma(X,\OO_X(H)\otimes F_{n+d}\mathcal{U})$, which has dimension at most $h(n+d+c)$
by~\eqref{eq:upperbound}, where $c$ does not depend on $n$. If $h(n+d+c)\geq2h(n)$ for every $n$,
then $h(j(d+c))\geq2^j$ for every $j\geq0$, which is impossible because $h$ grows at most like a
polynomial. Hence there is an integer $n$ for which the two subspaces have a nonzero intersection.
This gives nonzero elements $a,b\in F_nA_I$ with $a=ub$, that is, $u=ab^{-1}$.
\end{proof}

\subsection{The types of the parabolic subalgebras}

\begin{proposition}\label{prop:index}
Let $\varphi\colon U(\s)\to U(\s')$ be an isomorphism of $k$-algebras between the enveloping
algebras of two semisimple Lie algebras over $k$. Let $K$ be an extension field of $k$, let $I$ be
a subset of $\operatorname{Dyn}(\s)$ which is stable under the $*$-action of $\Gamma_K$ and put
$I'=\varphi_*(I)$. Then $\s_K$ has a parabolic subalgebra of type $I$ if and only if $\s'_K$ has a
parabolic subalgebra of type $I'$.
\end{proposition}

\begin{proof}
We may replace $k$ by $K$ and $\varphi$ by its extension $\varphi_K$, for which
$(\varphi_K)_*=\varphi_*$. Hence we assume that $K=k$. By symmetry it is enough to show that the
variety $X=X_I$ has a $k$-rational point if $X'=X'_{I'}$ has one.

Let $E$ be an extension field of $k$ and let $v$ be a valuation of $E$ which vanishes on the
nonzero elements of $k$, with residue field $E_1$. \emph{If $X$ has a point with values in $E$,
then it has a point with values in $E_1$.} If $v$ is trivial, then $E_1=E$. Otherwise the valuation
ring of $v$ is a discrete valuation ring which contains $k$ and whose field of fractions is $E$.
Since $X$ is projective, the given point extends to a point with values in this ring, and we reduce
it.

By Lemma~\ref{lem:AI} and Proposition~\ref{prop:fractions}, applied to $\s$ and to $\s'$, the
isomorphism $\varphi_I$ extends to an isomorphism of $k$-algebras
$\Frac\mathcal{U}_\eta\iso\Frac\mathcal{U}'_{\eta'}$, where $\eta'$ is the generic point of $X'$.
It embeds the subfield $k(X)$ of $\mathcal{U}_\eta$ into $\Frac\mathcal{U}'_{\eta'}$. We apply
Lemma~\ref{lem:orderextension} to the filtered ring $\mathcal{U}'_{\eta'}$, which is a noetherian
domain by Subsection~\ref{ssec:fractions}. Its associated graded ring is the ring of functions on
the generic fibre of $\tilde\s'\to X'$, a commutative domain whose field of fractions is the
function field $k(\tilde\s')$. Hence the opposite of the order is a valuation of
$\Frac\mathcal{U}'_{\eta'}$ whose residue division ring embeds into $k(\tilde\s')$. The nonzero
elements of $k$ have order zero and are equal to their symbols, so that the valuation vanishes on
them and the embedding is a homomorphism of $k$-algebras. The restriction of the valuation to
$k(X)$ is a valuation of this field whose residue field embeds into $k(\tilde\s')$ over $k$. By the
fact above, applied to the generic point of $X$, the variety $X$ has a point with values in
$k(\tilde\s')$.

Suppose now that $X'$ has a $k$-rational point $\pp'$. The open cell attached to $\pp'$ and to a
Levi subalgebra of $\pp'$ over $k$ is an affine space over $k$, and the part of $\tilde\s'$ above
it is the product of this affine space with the vector space $\pp'$. Therefore $k(\tilde\s')$ is a
purely transcendental extension $k(T_1,\dots,T_m)$ of $k$. We apply the fact above to the
$T_i$-adic valuation of the field $k(T_1,\dots,T_i)$, whose residue field is
$k(T_1,\dots,T_{i-1})$, for $i=m,\dots,1$. We find that $X$ has a $k$-rational point.
\end{proof}

\subsection{Minimal parabolic subalgebras and anisotropic kernels}\label{ssec:minimal}
A parabolic subalgebra of $\s$ over $k$ is \emph{minimal} if it contains no other parabolic
subalgebra of $\s$ over $k$. The minimal parabolic subalgebras of $\s$ are conjugate under
$G(k)$~\cite{BorelTits}, so that they have the same type, which we denote by $I_0$. We fix a
minimal parabolic subalgebra $\pp$ of $\s$ and a Levi subalgebra $\lL$ of $\pp$ over $k$. Let
$\mathfrak{z}$ be the centre of $\lL$, let $\ka=[\lL,\lL]$ and $\n=\n(\pp)$, so that
$\pp=\lL\oplus\n=\mathfrak{z}\oplus\ka\oplus\n$. The semisimple Lie algebra $\ka$ is called the
\defn{anisotropic kernel} of $\s$~\cite{Tits}.

Let $(\car,\Delta)$ be a pair of $\s_{\kb}$ which is adapted to $(\pp_{\kb},\lL_{\kb})$. Then
$\car\cap\ka_{\kb}$ is a Cartan subalgebra of $\ka_{\kb}$, and the restrictions of the elements of
$I_0$ form a base of its root system. We use this to identify $\operatorname{Dyn}(\ka)$ with the
subset $I_0$ of $\operatorname{Dyn}(\s)$. The identification does not depend on the adapted pair,
because the stabiliser of $\pp$ and $\lL$ in $G(\kb)$ acts on $\ka_{\kb}$ by inner automorphisms,
being a connected group with Lie algebra $\lL_{\kb}$. Since the elements of $\Gk$ map adapted pairs
to adapted pairs, the $*$-action on $\operatorname{Dyn}(\ka)$ is the restriction of the $*$-action
on $\operatorname{Dyn}(\s)$. Let $K$ be an extension field of $k$. We claim that
\begin{equation}\label{eq:kernelparabolic}
    \q_1\mapsto\mathfrak{z}_K\oplus\q_1\oplus\n_K
\end{equation}
is a bijection from the set of the parabolic subalgebras of $\ka_K$ onto the set of the parabolic
subalgebras of $\s_K$ which are contained in $\pp_K$, and that it preserves the types. The inverse
map is $\q\mapsto\q\cap\ka_K$, so that we may assume that $K$ is algebraically closed. Let
$(\car_1,\Delta_1)$ be a pair of $\ka_K$ and let $\bbb_1$ be the corresponding Borel subalgebra.
Then $\mathfrak{z}_K\oplus\car_1$ is a Cartan subalgebra of $\s_K$ which is contained in the Borel
subalgebra $\mathfrak{z}_K\oplus\bbb_1\oplus\n_K$. The two of them give a pair of $\s_K$ which is
adapted to $(\pp_K,\lL_K)$ and which restricts to $(\car_1,\Delta_1)$, and for $J\subseteq I_0$ the
parabolic subalgebra of type $J$ of $\ka_K$ which contains $\bbb_1$ is mapped to the subalgebra
$\pp_J$ of this pair. Conversely, let $\q$ be a parabolic subalgebra of $\s_K$ contained in
$\pp_K$. It contains a Borel subalgebra $\bbb$, and the orthogonal $\n_K$ of $\pp_K$ is contained
in the orthogonal of $\bbb$, hence in $\bbb$. It follows that $\bbb\cap\lL_K$ is a Borel subalgebra
of $\lL_K$, that is, of the form $\mathfrak{z}_K\oplus\bbb_1$, and $\q$ is obtained as above from
$\bbb_1$. This proves the claim. For $K=k$ the minimality of $\pp$ shows that $\ka$ has no
parabolic subalgebra over $k$ other than itself. By Lemma~\ref{lem:jacobsonmorozov} \emph{the Lie
algebra $\ka$ is anisotropic}.

\begin{proposition}\label{prop:minimal}
Let $\varphi\colon U(\s)\to U(\s')$ be an isomorphism of $k$-algebras, let $\pp$ be a minimal
parabolic subalgebra of $\s$ of type $I_0$ and let $\ka$ be the anisotropic kernel of $\s$ as above.
\begin{enumerate}
\item The minimal parabolic subalgebras of $\s'$ have the type $\varphi_*(I_0)$.
\item Let $\ka'$ be the anisotropic kernel of $\s'$, defined by a minimal parabolic subalgebra
$\pp'$ of $\s'$ and a Levi subalgebra of $\pp'$. Let $K$ be an extension field of $k$ and let $J$
be a subset of $I_0$ which is stable under the $*$-action of $\Gamma_K$. Then $\ka_K$ has a
parabolic subalgebra of type $J$ if and only if $\ka'_K$ has a parabolic subalgebra of type
$\varphi_*(J)$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:index} the Lie algebra $\s'$ has a parabolic subalgebra of type
$\varphi_*(I_0)$ over $k$. It contains a minimal parabolic subalgebra, of type $\varphi_*(I_1)$
with $I_1\subseteq I_0$. By Proposition~\ref{prop:index} again, $\s$ has a parabolic subalgebra of
type $I_1$ over $k$, and it contains a minimal one, of type $I_0$. Hence $I_0\subseteq I_1$, and
$I_1=I_0$. This proves the first statement.

For the second one, by symmetry it is enough to prove that the existence of a parabolic subalgebra
of $\ka_K$ of type $J$ implies the existence of a parabolic subalgebra of $\ka'_K$ of type
$\varphi_*(J)$. By~\eqref{eq:kernelparabolic} the Lie algebra $\s_K$ has a parabolic subalgebra of
type $J$. By Proposition~\ref{prop:index} the Lie algebra $\s'_K$ has a parabolic subalgebra $\q'$
of type $\varphi_*(J)$. There is exactly one parabolic subalgebra of $\s'_{\bar{K}}$ of type
$\varphi_*(I_0)$ which contains $\q'_{\bar{K}}$. It is stable under $\Gamma_K$, so that it is
defined over $K$, and by the first statement it is conjugate to $\pp'_K$ under $G'(K)$. We may
therefore assume that $\q'$ is contained in $\pp'_K$, and~\eqref{eq:kernelparabolic} for $\s'$
shows that $\q'\cap\ka'_K$ is a parabolic subalgebra of $\ka'_K$ of type $\varphi_*(J)$.
\end{proof}

\section{The anisotropic kernel}\label{sec:kernel}

Let $\varphi\colon U(\s)\to U(\s')$ be an isomorphism of $k$-algebras between the enveloping
algebras of two isotropic semisimple Lie algebras over $k$, and let $\ka$ and $\ka'$ be their
anisotropic kernels. We prove Theorem~\ref{thm:orbitmap}: over a purely transcendental extension of
$k$ there is a morphism from the generic adjoint orbit of $\ka$ to that of $\ka'$ which respects
the Poisson brackets. It is used in Sections~\ref{sec:ktwo} and~\ref{sec:classical} to show that
$\ka$ and $\ka'$ are isomorphic. For a Lie algebra $\aaa$ over a field we write $Q(\aaa)$ for the
division ring of fractions of $U(\aaa)$.

\subsection{Generic orbits}\label{ssec:genericorbit}
Let $\ka$ be a nonzero semisimple Lie algebra over $k$ and let $F$ be an extension field of $k$. We
write $J=(\Sym\ka_F)^{\ka}$ for the algebra of invariants and $K$ for its field of fractions. The
\defn{generic orbit} of $\ka_F$ is the affine variety $\mathbb{O}$ over $K$ with the coordinate ring
\[
    K[\mathbb{O}]=\Sym\ka_F\otimes_JK ,
\]
the generic fibre of the quotient morphism from the dual of $\ka_F$ to $\Spec J$. We identify $\ka$
with its dual by means of the Killing form. Then a point of $\mathbb{O}$ with values in an extension
field $K_1$ of $K$ is an element $y$ of $\ka_{K_1}$ such that, for every $g\in J$, the value at $y$
of the polynomial function $g$ is the element $g$ of $K\subseteq K_1$. Such a point is regular
semisimple. Indeed, let $r$ be the rank of $\ka$. The coefficient of $X^r$ in the characteristic
polynomial $\det(X-\ad y)$ is a nonzero element of $J$, and it vanishes at $y$ unless $y$ is regular
semisimple. By the results of Kostant~\cite{Kostant}, over an algebraically closed extension $\Om$
of $K$ the variety $\mathbb{O}_{\Om}$ is a single orbit of the adjoint group of $\ka_{\Om}$. The
elements of $J$ have zero Poisson bracket with all the elements of $\Sym\ka_F$. Hence the Poisson
bracket of $\Sym\ka_F$, which extends the Lie bracket of $\ka_F$, induces a $K$-bilinear Poisson
bracket on $K[\mathbb{O}]$. Finally, $K[\mathbb{O}]$ is a ring of fractions of the domain
$\Sym\ka_F$, so that the field of rational functions on $\mathbb{O}$ is the field of fractions of
$\Sym\ka_F$. We denote it by $F(\ka)$. It is a purely transcendental extension of $F$.

\subsection{The division rings}
We use the notation of Subsection~\ref{ssec:minimal}. Thus $\pp$ is a minimal parabolic subalgebra
of $\s$ over $k$, of type $I_0$, with a Levi subalgebra $\lL=\mathfrak{z}\oplus\ka$. By
Proposition~\ref{prop:minimal} the minimal parabolic subalgebras of $\s'$ have the type
$I'_0=\varphi_*(I_0)$. We fix one of them, $\pp'$, and a Levi subalgebra
$\lL'=\mathfrak{z}'\oplus\ka'$ of $\pp'$ over $k$. Since $\s'$ is isotropic, $\pp'$ is a proper
subalgebra by Lemma~\ref{lem:jacobsonmorozov}, and $\mathfrak{z}'$ is not zero. There is an
isomorphism $\theta\in\Theta_\varphi$ such that $\theta(\pp_{\kb})=\pp'_{\kb}$ and
$\theta(\lL_{\kb})=\lL'_{\kb}$. Indeed, for every $\theta\in\Theta_\varphi$ the parabolic subalgebra
$\theta(\pp_{\kb})$ has the type $I'_0$. By Subsection~\ref{ssec:varieties} it is conjugate to
$\pp'_{\kb}$ under $G'(\kb)$, and the Levi subalgebras of $\pp'_{\kb}$ are conjugate under its
stabiliser in $G'(\kb)$. By Lemma~\ref{lem:torsor} the group $G'(\kb)$ acts on $\Theta_\varphi$.

We apply the results of Section~\ref{sec:parabolic} to the type $I_0$. Let $N^-$ be the unipotent
group attached to $(\pp,\lL)$ in Subsection~\ref{ssec:sheaf}. By Lemma~\ref{lem:chart} the algebra
of sections of $\mathcal{U}$ over the open cell is
$\mathcal{A}=\D(N^-)\otimes\Sym\mathfrak{z}\otimes U(\ka)$. It lies between $A=A_{I_0}$ and
$\mathcal{U}_\eta$. By Proposition~\ref{prop:fractions} every element of $\Frac\mathcal{U}_\eta$ is
a fraction of elements of the noetherian domain $A$, on either side. Hence $\mathcal{A}$ is an Ore
domain, with the same division ring of fractions $R$ as $A$ and $\mathcal{U}_\eta$. The
corresponding objects for $\s'$ are denoted by primes. By Lemma~\ref{lem:invariantsections} the
restriction to the open cells identifies $Z_{I_0}$ with $Z(U(\lL))$ and $Z'_{I'_0}$ with
$Z(U(\lL'))$. For $\theta$ as above, the isomorphism of sheaves of algebras induced by $\theta$ in
Subsection~\ref{ssec:AI} maps the section $\tilde v$ in the proof of Lemma~\ref{lem:chart} to the
section attached to $\theta(v)$, so that its restriction to $1\otimes U(\lL_{\kb})$ is $U(\theta)$.
Hence the isomorphism $Z_{I_0}\to Z'_{I'_0}$ of Subsection~\ref{ssec:AI} becomes an isomorphism of
$k$-algebras
\begin{equation}\label{eq:tau}
    \tau\colon Z(U(\lL))\to Z(U(\lL')) ,
\end{equation}
whose extension to $\kb$ is the restriction of $U(\theta)$, for every $\theta$ as above. It maps
$\mathfrak{z}$ onto $\mathfrak{z}'$ and $Z(U(\ka))$ onto $Z(U(\ka'))$. The symmetrisation map is a
bijection from $(\Sym\ka)^{\ka}$ onto $Z(U(\ka))$, and it commutes with the maps induced by
$\theta$. Hence the isomorphism of graded algebras from $(\Sym\ka_{\kb})^{\ka}$ to
$(\Sym\ka'_{\kb})^{\ka'}$ induced by $\theta$ is defined over $k$ as well, and it does not depend
on $\theta$. We denote it again by $\tau$, so that $\sym(\tau(g))=\tau(\sym(g))$. By
Lemma~\ref{lem:AI} the isomorphisms $\varphi$ and $\tau$ extend to an isomorphism $A\to A'$, and
therefore to an isomorphism of $k$-algebras
\begin{equation}\label{eq:hatphi}
    \hat\varphi\colon R\to R',\qquad\hat\varphi(u)=\varphi(u)\text{ for }u\in U(\s),
    \qquad\hat\varphi(z)=\tau(z)\text{ for }z\in Z(U(\lL)) .
\end{equation}
From now on we assume that $\ka\neq0$. Then $\ka'\neq0$, because $\theta$ maps $\ka_{\kb}$ onto
$\ka'_{\kb}$.

\subsection{The first filtration}\label{ssec:firstfiltration}
Let $q_1,\dots,q_r$ be linear coordinates on the affine space $N'^-$, let
$\partial_1,\dots,\partial_r$ be the partial derivatives and let $t_1,\dots,t_m$ be a basis of
$\mathfrak{z}'$, where $m\geq1$. We consider the filtration of $\mathcal{A}'$ for which the $q_i$
and the elements of $\ka'$ have degree zero and the $\partial_i$ and the $t_j$ have degree one. Its
associated graded algebra is
\begin{equation}\label{eq:grA}
    \gr\mathcal{A}'=U(\ka')\otimes k[q_1,\dots,q_r,\xi_1,\dots,\xi_r,t_1,\dots,t_m] ,
\end{equation}
where $\xi_i$ is the class of $\partial_i$. It is a polynomial algebra over the noetherian domain
$U(\ka')$, hence a noetherian domain. By Lemma~\ref{lem:orderextension} the order and the symbol
$\varsigma$ attached to this filtration extend to $R'$. In this section $\ord$ denotes this order,
and we agree that the element $0$ has order at most $d$ for every $d\in\Z$. Put $t=t_1$, and let $F$
be the field generated over $k$ by the elements $q_i$ and $\xi_i/t$ for $1\leq i\leq r$ and $t_j/t$
for $2\leq j\leq m$. This is a finitely generated purely transcendental extension of $k$. A
homogeneous element of $\gr\mathcal{A}'$ of degree $e$ is the product of $t^e$ and of an element of
the subalgebra $U(\ka')\otimes k[q_i,\xi_i/t,t_j/t]$ of $\Frac(\gr\mathcal{A}')$, whose division
ring of fractions is $Q(\ka'_F)$. Since $\varsigma$ is multiplicative and $t$ is central in
$\gr\mathcal{A}'$, it follows that $t^{-\ord(a)}\varsigma(a)$ belongs to $Q(\ka'_F)$ for every
nonzero $a\in R'$. For $d\in\Z$ and for an element $a$ of $R'$ of order at most $d$ we put
$[a]_d=t^{-d}\varsigma(a)$ if $a$ has order $d$, and $[a]_d=0$ otherwise. By
Lemma~\ref{lem:orderextension}, for $a$ and $a_1$ of order at most $d$ and $e$ of order at most
$d_1$ we have
\begin{equation}\label{eq:residues}
    [a+a_1]_d=[a]_d+[a_1]_d,\qquad[ae]_{d+d_1}=[a]_d\,[e]_{d_1} ,
\end{equation}
and $[u]_0=u$ for $u\in U(\ka')$, because a nonzero element of $U(\ka')$ has order zero and is its
own symbol. For a nonzero $a\in R'$ we write $[a]$ for $[a]_{\ord(a)}$ and call it the
\defn{normalised symbol} of $a$.

Recall from Subsection~\ref{ssec:minimal} that $\ka$ is anisotropic. We fix a basis $x_1,\dots,x_n$
of $\ka$ and write the elements of $\Sym\ka$ as polynomials $g=g(x_1,\dots,x_n)$.

\begin{lemma}\label{lem:subfield}
Let $E$ be a commutative field which contains $k$ and which is a subring of $Q(\ka'_F)$ or of
$F(\ka')$, and let $u_1,\dots,u_n\in E$. If $g(u_1,\dots,u_n)=0$ for every homogeneous element $g$
of positive degree of $(\Sym\ka)^{\ka}$, then $u_1=\dots=u_n=0$.
\end{lemma}

\begin{proof}
The field $F(\ka')$ is a finitely generated purely transcendental extension of $k$. We apply
Lemma~\ref{lem:orderextension} to the filtration of $U(\ka'_F)$ by the degree, whose associated
graded algebra is $\Sym\ka'_F$. The opposite of the degree is a valuation of $Q(\ka'_F)$, and its
residue division ring embeds into $F(\ka')$. If $E$ is contained in $Q(\ka'_F)$, the restriction of
this valuation to $E$ vanishes on the nonzero elements of $k$, and its residue field embeds into
$F(\ka')$. In both cases $\ka_E$ is anisotropic by Lemma~\ref{lem:anisotropic}. Let $y$ be the
element of $\ka_E$ whose product with $x_i$ for the Killing form of $\ka$ is $u_i$, for all $i$. The
value at $y$ of the polynomial function $g$ is $g(u_1,\dots,u_n)$. The coefficients of the
characteristic polynomial of $\ad y$, except the leading one, are the values at $y$ of homogeneous
invariants of positive degree. They vanish, so that $y$ is ad-nilpotent. Hence $y=0$, and the $u_i$
are zero.
\end{proof}

\begin{lemma}\label{lem:orderzero}
The elements of $\hat\varphi(U(\ka))$ have order at most zero. The map $b\colon U(\ka)\to Q(\ka'_F)$
with $b(u)=[\hat\varphi(u)]_0$ is a homomorphism of $k$-algebras, and $b(z)=\tau(z)$ for every
$z\in Z(U(\ka))$.
\end{lemma}

\begin{proof}
Let $d$ be the maximum of the orders of the elements $\hat\varphi(x_i)$. Suppose that $d>0$, and put
$u_i=[\hat\varphi(x_i)]_d$. These elements are not all zero. The commutator of $\hat\varphi(x_i)$
and $\hat\varphi(x_j)$ is $\hat\varphi([x_i,x_j])$, whose order is at most $d<2d$.
By~\eqref{eq:residues} it follows that $u_iu_j=u_ju_i$. Hence $k$ and the elements $u_1,\dots,u_n$
generate a commutative subfield of $Q(\ka'_F)$. Let $g$ be a homogeneous element of
$(\Sym\ka)^{\ka}$ of degree $e\geq1$. Then $\sym(g)\in Z(U(\ka))$, and
$\hat\varphi(\sym(g))=\tau(\sym(g))$ is an element of $U(\ka')$. It has order at most $0<ed$. On the
other hand, by~\eqref{eq:residues} and since the $u_i$ commute, we have
$[\hat\varphi(\sym(g))]_{ed}=g(u_1,\dots,u_n)$. Therefore $g(u_1,\dots,u_n)=0$, which contradicts
Lemma~\ref{lem:subfield}. Hence $d\leq0$, and the elements of $\hat\varphi(U(\ka))$ have order at
most zero. By~\eqref{eq:residues} the map $b$ is a homomorphism of algebras, and
$b(z)=[\tau(z)]_0=\tau(z)$ for $z\in Z(U(\ka))$.
\end{proof}

The field $F$ is contained in the centre of $Q(\ka'_F)$. Hence $b$ extends to a homomorphism of
$F$-algebras $b\colon U(\ka_F)\to Q(\ka'_F)$, and we have $b(z)=\tau(z)$ for $z$ in the centre
$Z(U(\ka_F))=Z(U(\ka))\otimes_kF$, where $\tau$ is extended to an $F$-linear map.

\subsection{The second filtration}
By Lemma~\ref{lem:orderextension} the degree of the elements of $U(\ka'_F)$ extends to $Q(\ka'_F)$,
and the symbols are elements of the field $F(\ka')$. Again $0$ has degree at most $d$ for every
$d\in\Z$. For an element $a$ of $Q(\ka'_F)$ of degree at most $d$ we write $a^{(d)}\in F(\ka')$ for
its component of degree $d$, that is, its symbol if its degree is $d$, and zero otherwise. The map
$a\mapsto a^{(d)}$ is additive. The Poisson bracket of $\Sym\ka'_F$ extends to its field of
fractions $F(\ka')$. For $a$ and $e$ of degrees at most $d$ and $d_1$ the commutator $ae-ea$ has
degree at most $d+d_1-1$, and
\begin{equation}\label{eq:poissonsymbol}
    (ae)^{(d+d_1)}=a^{(d)}\,e^{(d_1)},\qquad(ae-ea)^{(d+d_1-1)}=\{a^{(d)},e^{(d_1)}\} .
\end{equation}
For elements of $U(\ka'_F)$ this is well known. It extends to fractions, in each of the two
arguments, by the identity $uc^{-1}e-euc^{-1}=(ue-eu)c^{-1}-uc^{-1}(ce-ec)c^{-1}$ and by the
corresponding identity for the Poisson bracket. The same definitions apply to $Q(\ka_F)$. Let
$J=(\Sym\ka_F)^{\ka}$ and $J'=(\Sym\ka'_F)^{\ka'}$ be the algebras of invariants. We extend $\tau$
to an isomorphism of $F$-algebras $J\to J'$.

\begin{lemma}\label{lem:poissonmap}
\begin{enumerate}
\item For every $x\in\ka_F$ the element $b(x)$ has degree at most one. The homomorphism of
$F$-algebras $P\colon\Sym\ka_F\to F(\ka')$ with $P(x)=b(x)^{(1)}$ for $x\in\ka_F$ is injective and
respects the Poisson brackets, and $P(g)=\tau(g)$ for every $g\in J$.
\item For every nonzero $u\in U(\ka_F)$ the elements $b(u)$ and $u$ have the same degree. In
particular $b$ is injective, and it extends to an embedding $b\colon Q(\ka_F)\to Q(\ka'_F)$ which
preserves the degree.
\item The centraliser of $b(\ka)$ in $Q(\ka'_F)$ is the field of fractions $C'$ of $Z(U(\ka'_F))$,
and $b$ maps the field of fractions $C$ of $Z(U(\ka_F))$ onto $C'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that some $b(x_i)$ has degree at least two, let $d$ be the maximum of the degrees of the
nonzero elements among the $b(x_i)$, and put $p_i=b(x_i)^{(d)}$. Let $g$ be a homogeneous element of
$(\Sym\ka)^{\ka}$ of degree $e\geq1$. The element $b(\sym(g))=\tau(\sym(g))=\sym(\tau(g))$ has
degree at most $e<ed$, and by~\eqref{eq:poissonsymbol} its component of degree $ed$ is
$g(p_1,\dots,p_n)$. Hence $g(p_1,\dots,p_n)=0$ in $F(\ka')$. As the $p_i$ are not all zero, this
contradicts Lemma~\ref{lem:subfield}. Therefore the elements $b(x_i)$, and all the elements $b(x)$
with $x\in\ka_F$, have degree at most one, and $P$ is well defined. By the first formula
in~\eqref{eq:poissonsymbol}, if $u\in U(\ka_F)$ has degree at most $e$, then so has $b(u)$, and
\begin{equation}\label{eq:bsymbol}
    b(u)^{(e)}=P(u^{(e)}) .
\end{equation}
By the second formula, $\{P(x),P(y)\}=(b(x)b(y)-b(y)b(x))^{(1)}=b([x,y])^{(1)}=P([x,y])$ for
$x,y\in\ka_F$, so that $P$ respects the Poisson brackets. For a homogeneous element $g$ of $J$ of
degree $e$ we apply~\eqref{eq:bsymbol} to $u=\sym(g)$. Since $b(u)=\sym(\tau(g))$, we get
$P(g)=\tau(g)$.

The kernel of $P$ is an ideal of $\Sym\ka_F$. It is stable under the brackets with the elements of
$\ka_F$, because $P(\{x,g\})=\{P(x),P(g)\}$, and it meets $J$ only in zero, because $P$ coincides
with $\tau$ on $J$. Let $\mathbb{O}$ be the generic orbit of $\ka_F$. The ideal of $K[\mathbb{O}]$
generated by $\ker P$ is stable under $\ka$ and does not contain $1$. Over an algebraic closure
$\Om$ of $K$ its zeros form a nonempty closed subset of $\mathbb{O}_{\Om}$ which is stable under the
adjoint group, because this group is connected. This subset is the whole of $\mathbb{O}_{\Om}$,
which is a single orbit. Since $K[\mathbb{O}]$ is a domain and the characteristic is zero,
$\mathbb{O}_{\Om}$ is reduced, and the ideal is zero. Hence $\ker P=0$, because $\Sym\ka_F$ is
contained in $K[\mathbb{O}]$. This proves the first statement. The second one follows
from~\eqref{eq:bsymbol} and from the injectivity of $P$.

Let $h$ be a nonzero element of $Q(\ka'_F)$ which commutes with $b(\ka)$, let $e$ be its degree and
let $p=h^{(e)}$ be its symbol. By~\eqref{eq:poissonsymbol} we have
$\{P(x),p\}=(b(x)h-hb(x))^{(e)}=0$ for $x\in\ka_F$. Hence the derivation $\{\cdot,p\}$ of $F(\ka')$
vanishes on the subfield generated by $F$ and by the image of $P$. Since $P$ is injective and
$\dim\ka=\dim\ka'$, the field $F(\ka')$ is algebraic over this subfield. In characteristic zero a
derivation which vanishes on a subfield vanishes on every element which is algebraic over it.
Therefore $\{y,p\}=0$ for all $y\in\ka'$. The symbol $p$ is a quotient of homogeneous elements of
the factorial ring $\Sym\ka'_F$, and the factors of a homogeneous element are homogeneous. Hence we
can write $p=a/c$ with $a$ and $c$ homogeneous and coprime. For $y\in\ka'$ the equality
$\{y,a\}c=a\{y,c\}$ shows that $a$ divides $\{y,a\}$, which has the same degree as $a$ unless it is
zero. Thus $\{y,a\}=\lambda(y)a$ with $\lambda(y)\in F$. The linear form $\lambda$ vanishes on
$[\ka',\ka']=\ka'$, so that $a$ belongs to $J'$, and so does $c$. Consequently
$h_1=\sym(a)\sym(c)^{-1}$ belongs to $C'$ and has the same symbol as $h$. The difference $h-h_1$
commutes with $b(\ka)$, and it is zero or has a degree less than $e$. By repeating this argument we
find, for every integer $i$, an element $h_i\in C'$ such that $h-h_i$ is zero or has a degree less
than $i$. For $y\in\ka'$ the commutator of $y$ and $h$ is equal to the commutator of $y$ and
$h-h_i$. It is therefore zero or of degree less than $i$, for every $i$, so that it vanishes. Hence
$h$ commutes with $U(\ka'_F)$, and it belongs to the centre of $Q(\ka'_F)$, which is $C'$ by
Lemma~\ref{lem:centralideals}. Conversely $C'$ commutes with $b(\ka)$. Finally, $b$ coincides on
$Z(U(\ka_F))$ with the isomorphism $\tau$ onto $Z(U(\ka'_F))$, so that $b(C)=C'$.
\end{proof}

\subsection{Denominators}
Let $\mathcal{E}=U(\ka_F)\otimes_{Z(U(\ka_F))}C$ be the ring of the fractions with central
denominators, a subring of $Q(\ka_F)$.

\begin{lemma}\label{lem:symbols}
For every nonzero element $a$ of $\mathcal{A}$ the normalised symbol $[\hat\varphi(a)]$ belongs to
$b(\mathcal{E})$.
\end{lemma}

\begin{proof}
Let $Z=Z(U(\ka))$ and let $(u_i)$ be a family of elements of $U(\ka)$ which is a basis of
$U(\ka)\otimes_Z\Frac Z$ over $\Frac Z$. Every element of $U(\ka)$ is a combination of the $u_i$
with coefficients in $\Frac Z$. Hence $\mathcal{A}=\D(N^-)\otimes\Sym\mathfrak{z}\otimes U(\ka)$
gives $a=\sum_iu_ic_i$, where the sum is finite and where the $c_i$ belong to the subring of $R$
generated by $\D(N^-)$, $\Sym\mathfrak{z}$ and $\Frac Z$. In particular the $c_i$ commute with
$\ka$. Let $d$ be the maximum of the orders of the nonzero elements among the $\hat\varphi(c_i)$.
Since the $\hat\varphi(u_i)$ have order at most zero, \eqref{eq:residues} gives
$[\hat\varphi(a)]_d=\sum_ib(u_i)\,[\hat\varphi(c_i)]_d$. The elements $[\hat\varphi(c_i)]_d$ are not
all zero, and they commute with $b(x)=[\hat\varphi(x)]_0$ for $x\in\ka$. By the third statement of
Lemma~\ref{lem:poissonmap} there are elements $e_i\in C$, not all zero, such that
$[\hat\varphi(c_i)]_d=b(e_i)$. We have $\mathcal{E}=(U(\ka)\otimes_Z\Frac Z)\otimes_{\Frac Z}C$, so
that the $u_i$ are linearly independent over $C$ in $\mathcal{E}$. Hence $\sum_iu_ie_i$ is a nonzero
element of $\mathcal{E}$, and $[\hat\varphi(a)]_d=b\bigl(\sum_iu_ie_i\bigr)$ is nonzero because $b$
is injective. It follows that $\hat\varphi(a)$ has order $d$ and that its normalised symbol belongs
to $b(\mathcal{E})$.
\end{proof}

\begin{lemma}\label{lem:conormal}
The $F$-linear subspace of $Q(\ka'_F)$ generated by the normalised symbols of the nonzero elements
of $U(\s')$ contains $\ka'$.
\end{lemma}

\begin{proof}
Let $\kappa'$ be the Killing form of $\s'$. By Lemma~\ref{lem:chart} the image of $x\in\s'$ in
$\mathcal{A}'=\D(N'^-)\otimes\Sym\mathfrak{z}'\otimes U(\ka')$ is $\nabla_x=\delta_x+\omega_x$,
where $\omega_x\in\OO(N'^-)\otimes\ka'$ is the function whose value at $n$ is the component of
$n^{-1}x$ in $\ka'$, and where $\delta_x\in\D(N'^-)\otimes\Sym\mathfrak{z}'$ is the sum of the
vector field $D_x$ and of the component of $n^{-1}x$ in $\mathfrak{z}'$. Thus $\delta_x$ has order
at most one and $\omega_x$ has order at most zero. The form $\kappa'$ gives a perfect pairing
between $\mathfrak{n}'^-\oplus\mathfrak{z}'$ and $\mathfrak{z}'\oplus\n'$. Hence we may regard the
polynomial algebra $k[q_i,\xi_i,t_j]$ in~\eqref{eq:grA}, which is the associated graded algebra of
$\D(N'^-)\otimes\Sym\mathfrak{z}'$, as the algebra of functions on the affine space
$\mathcal{V}=N'^-\times(\mathfrak{z}'\oplus\n')$, in such a way that the classes of $R_y$ for
$y\in\mathfrak{n}'^-$ and of $s\in\mathfrak{z}'$ are the functions
$(n,\zeta)\mapsto-\kappa'(y,\zeta)$ and $(n,\zeta)\mapsto\kappa'(s,\zeta)$.
By~\eqref{eq:chartfields} the vector field $D_x$ is $-R_y$, where $y$ is the component of $n^{-1}x$
in $\mathfrak{n}'^-$ and depends on $n$. Since $\ka'$ and $\n'$ are orthogonal to
$\mathfrak{z}'\oplus\n'$, the class of $\delta_x$ in degree one is the function
\begin{equation}\label{eq:momentmap}
    (n,\zeta)\mapsto\kappa'(n^{-1}x,\zeta)=\kappa'\bigl(x,M(n,\zeta)\bigr),
    \qquad M(n,\zeta)=n\zeta\in\s' .
\end{equation}
We regard the elements of $\Sym\s'$ as polynomial functions on $\s'$ through $\kappa'$.

Let $Y$ be the closure of the image of the morphism $M\colon\mathcal{V}\to\s'$. As $M$ is linear in
$\zeta$, the variety $Y$ is a cone, and its ideal is generated by homogeneous elements. Let
$f\in\Sym^e\s'$ be a homogeneous element of the ideal of $Y$, with $e\geq1$. We expand $\sym(f)$
into products of $e$ elements $x$ of $\s'$, and we replace each factor by $\delta_x+\omega_x$. The
products which contain only factors $\delta_x$ add up to an element of
$\D(N'^-)\otimes\Sym\mathfrak{z}'$ of order at most $e$, whose class in degree $e$ is $f\circ M=0$
by~\eqref{eq:momentmap}. This element has therefore order at most $e-1$, and its class in degree
$e-1$ is a function $g_f\in k[\mathcal{V}]$. The products with exactly one factor of the form
$\omega_x$ have order at most $e-1$. Let $(w_i)$ be a basis of $\s'$ and let
$\partial f/\partial w_i$ be the partial derivatives of the polynomial $f$ in the $w_i$. Since the
algebra $k[\mathcal{V}]$ is central in $\gr\mathcal{A}'$, the classes in degree $e-1$ of these
products add up to the element $\ell_f$ of $k[\mathcal{V}]\otimes\ka'$ with
\[
    \ell_f(n,\zeta)=\sum_i\frac{\partial f}{\partial w_i}(n\zeta)\,\omega_{w_i}(n) .
\]
The products with at least two factors of the form $\omega_x$ have order at most $e-2$. Hence
$\sym(f)$ has order at most $e-1$, and $[\sym(f)]_{e-1}=t^{1-e}g_f+t^{1-e}\ell_f$. Here
$t^{1-e}g_f\in F$ and $t^{1-e}\ell_f\in\ka'_F$, because $g_f$ and $\ell_f$ are homogeneous of degree
$e-1$ in the variables $\xi_i$ and $t_j$. The element $[\sym(f)]_{e-1}$ is either zero or the
normalised symbol of $\sym(f)$, and the normalised symbol of $1$ is $1$. Consequently the elements
$t^{1-e}\ell_f$ belong to the $F$-linear subspace of the statement. We show that they generate
$\ka'_F$.

For $y\in\ka'$ and $x\in\s'$ we have $\kappa'(\omega_x(n),y)=\kappa'(n^{-1}x,y)=\kappa'(x,ny)$,
because $\ka'$ is orthogonal to $\mathfrak{n}'^-$, $\mathfrak{z}'$ and $\n'$. Hence
\begin{equation}\label{eq:conormal}
    \kappa'\bigl(\ell_f(v),y\bigr)=(df)_{M(v)}(ny)
\end{equation}
for every point $v=(n,\zeta)$ of $\mathcal{V}$, where $(df)_{M(v)}$ is the differential of the
function $f$ at $M(v)$. The ideal of $Y$ is the kernel of the linear map $f\mapsto f\circ M$, so
that its formation commutes with the extension of the scalars, and $\ell_f$ depends linearly on
$f$. Hence we may extend the scalars to $\kb$ until the end of this paragraph. Let $v$ be a point
of $\mathcal{V}$ and let $y\in\ka'$ be orthogonal to the values $\ell_f(v)$ for all $f$.
By~\eqref{eq:conormal} the vector $ny$ belongs to the tangent space of $Y$ at $M(v)$. Since the
characteristic is zero and $M\colon\mathcal{V}\to Y$ is dominant, for $v$ in a nonempty open subset
of $\mathcal{V}$ this tangent space is the image of the differential $(dM)_v$. On the other hand
the linear map
\[
    T_v\mathcal{V}\oplus\ka'\to\s',\qquad(\dot v,y)\mapsto(dM)_v(\dot v)+ny,
\]
is injective for $v$ in a nonempty open subset of $\mathcal{V}$. Indeed, injectivity is an open
condition, so that it suffices to check it at one point. We take $v=(1,z)$, where $z$ is an element
of $\mathfrak{z}'$ whose centraliser in $\s'$ is $\lL'$. Such an element exists, because for an
adapted pair the roots which do not belong to $\lL'$ restrict to nonzero linear forms on
$\mathfrak{z}'$. A tangent vector at this point is a pair $(u,\dot\zeta)$ with $u\in\mathfrak{n}'^-$
and $\dot\zeta\in\mathfrak{z}'\oplus\n'$, and the map sends $(u,\dot\zeta,y)$ to
$[u,z]+\dot\zeta+y$. The three terms lie in $\mathfrak{n}'^-$, in $\mathfrak{z}'\oplus\n'$ and in
$\ka'$, whose sum is direct, and $\ad z$ is injective on $\mathfrak{n}'^-$. Hence the map is
injective at this point. For $v$ in both open subsets we conclude that $y=0$. Since the restriction
of $\kappa'$ to $\ka'$ is nondegenerate, the values $\ell_f(v)$ generate $\ka'$.

Therefore the elements $\ell_f$, where $f$ runs through the homogeneous elements of the ideal of
$Y$ over $k$, generate $\ka'\otimes\kb(\mathcal{V})$ over $\kb(\mathcal{V})$. This field contains
$k(\mathcal{V})=F(t)$, and the elements $t^{1-e}\ell_f$ belong to $\ka'_F$. The rank of a family of
vectors does not change under an extension of the field, so that these elements generate $\ka'_F$
over $F$.
\end{proof}

\subsection{The map between the generic orbits}
Let $K$ be the field of fractions of $J$. The isomorphism $\tau\colon J\to J'$ extends to the fields
of fractions, and we use it to regard the generic orbit $\mathbb{O}'$ of $\ka'_F$ as a variety over
$K$. Thus the points of $\mathbb{O}'$ with values in an extension $K_1$ of $K$ are the elements $y'$
of $\ka'_{K_1}$ such that $\tau(g)(y')=g$ for all $g\in J$.

\begin{theorem}\label{thm:orbitmap}
Let $\varphi\colon U(\s)\to U(\s')$ be an isomorphism of $k$-algebras between the enveloping
algebras of two isotropic semisimple Lie algebras over $k$, and suppose that the anisotropic kernel
$\ka$ of $\s$ is not zero. Then there is a finitely generated purely transcendental extension $F$ of
$k$ with the following property. Let $K$ be the field of fractions of $(\Sym\ka_F)^{\ka}$, let
$\mathbb{O}$ be the generic orbit of $\ka_F$, and let $\mathbb{O}'$ be the generic orbit of
$\ka'_F$, regarded as a variety over $K$ by means of $\tau$. There is a morphism of $K$-varieties
$f\colon\mathbb{O}\to\mathbb{O}'$ such that the homomorphism
$f^*\colon K[\mathbb{O}']\to K[\mathbb{O}]$ respects the Poisson brackets.
\end{theorem}

\begin{proof}
We take the field $F$ of Subsection~\ref{ssec:firstfiltration} and the embedding $b$ of
Lemma~\ref{lem:poissonmap}. By~\eqref{eq:hatphi} every nonzero element of $U(\s')$ is of the form
$\hat\varphi(a)$ with $a\in U(\s)\subseteq\mathcal{A}$, so that its normalised symbol belongs to
$b(\mathcal{E})$ by Lemma~\ref{lem:symbols}. Since $b(\mathcal{E})$ is an $F$-linear subspace of
$Q(\ka'_F)$, Lemma~\ref{lem:conormal} gives $\ka'_F\subseteq b(\mathcal{E})$.

Let $y\in\ka'_F$. By Lemma~\ref{lem:poissonmap} the element $b^{-1}(y)$ of $\mathcal{E}$ is zero or
has degree one. It is of the form $uc^{-1}$ with $u\in U(\ka_F)$ and with a nonzero
$c\in Z(U(\ka_F))$. The symbol of the central element $c$ belongs to $J$. Hence the component
$b^{-1}(y)^{(1)}$ belongs to $\Sym\ka_F\otimes_JK=K[\mathbb{O}]$. The map $y\mapsto b^{-1}(y)^{(1)}$
is $F$-linear, so that it extends to a homomorphism of $F$-algebras
$f^*\colon\Sym\ka'_F\to K[\mathbb{O}]$. By~\eqref{eq:poissonsymbol}, applied in $Q(\ka_F)$, it
respects the Poisson brackets, since $b^{-1}([y,y_1])$ is the commutator of $b^{-1}(y)$ and
$b^{-1}(y_1)$. Let $g$ be a homogeneous element of $J'$ of degree $e$. By the first formula
in~\eqref{eq:poissonsymbol}, $f^*(g)$ is the component of degree $e$ of $b^{-1}(\sym(g))$. As $b$
coincides with $\tau$ on the centre, we have
$b^{-1}(\sym(g))=\tau^{-1}(\sym(g))=\sym(\tau^{-1}(g))$, and therefore $f^*(g)=\tau^{-1}(g)$. It
follows that $f^*$ extends to a homomorphism of $K$-algebras from
$K[\mathbb{O}']=\Sym\ka'_F\otimes_{J'}\Frac J'$ to $K[\mathbb{O}]$, where $K$ acts on the source
through $\tau$. It respects the Poisson brackets, and it corresponds to the morphism $f$ of the
statement.
\end{proof}

\section{Line bundles and central extensions by \texorpdfstring{$\mathcal{K}_2$}{K2}}\label{sec:ktwo}

The morphism $f$ of Theorem~\ref{thm:orbitmap} respects the Poisson brackets, but it has no reason
to be the restriction of a linear map. In this section we deduce from it a Lie isomorphism between
the simply laced components of the two anisotropic kernels (Theorem~\ref{thm:simplylaced}). Over an
algebraically closed field there are algebraic families of Lie isomorphisms which map every point
$x$ of the first orbit to $f(x)$, because $f$ and the Lie isomorphisms have the same effect on line
bundles (Proposition~\ref{prop:picpullback}). A torus permutes these families simply transitively,
and a central extension by the sheaf $\mathcal{K}_2$, due to Brylinski and
Deligne~\cite{BrylinskiDeligne}, singles out families which agree on the simply laced components and
are therefore defined over the ground field. Section~\ref{sec:classical} uses
Theorem~\ref{thm:simplylaced}, Proposition~\ref{prop:picpullback} and Lemma~\ref{lem:picard}.

\subsection{The setting}\label{ssec:setting}
Let $\ka$ and $\ka'$ be nonzero semisimple Lie algebras over $k$ and let
$\tau\colon(\Sym\ka)^{\ka}\to(\Sym\ka')^{\ka'}$ be an isomorphism of $k$-algebras. For an extension
field $K_1$ of $k$, an isomorphism of Lie algebras $\beta\colon\ka_{K_1}\to\ka'_{K_1}$
\defn{induces} $\tau$ if the isomorphism $\Sym\ka_{K_1}\to\Sym\ka'_{K_1}$ given by $\beta$ agrees
with $\tau$ on $(\Sym\ka)^{\ka}$. We assume that some isomorphism $\ka_{\kb}\to\ka'_{\kb}$ induces
$\tau$. Let $F$ be a finitely generated purely transcendental extension of $k$. As in
Subsection~\ref{ssec:genericorbit} we write $J=(\Sym\ka_F)^{\ka}$ and $K=\Frac J$, and we consider
the generic orbit $\mathbb{O}$ of $\ka_F$ and the generic orbit $\mathbb{O}'$ of $\ka'_F$, the
latter regarded as a variety over $K$ by means of $\tau$. We assume that we are given a morphism of
$K$-varieties $f\colon\mathbb{O}\to\mathbb{O}'$ such that $f^*$ respects the Poisson brackets.

The Lie algebras $\ka$ and $\ka'$ are identified with their duals by means of their Killing forms,
and isomorphisms of Lie algebras preserve the Killing forms. Hence, if $K_1$ is an extension field
of $K$ and $\beta\colon\ka_{K_1}\to\ka'_{K_1}$ is an isomorphism of Lie algebras which induces
$\tau$, then $\beta$ maps the points of $\mathbb{O}$ with values in the extensions of $K_1$
bijectively onto those of $\mathbb{O}'$. We obtain an isomorphism of varieties
$\mathbb{O}_{K_1}\to\mathbb{O}'_{K_1}$, which we denote again by $\beta$, and $\beta^*$ respects the
Poisson brackets. Let now $K_1$ be an algebraically closed extension field of $k$. Since Lie
isomorphisms commute with symmetrisation, an automorphism of $\ka_{K_1}$ acts trivially on the
invariants of the symmetric algebra if and only if it acts trivially on the centre of the enveloping
algebra, and by Lemma~\ref{lem:polo} this is the case if and only if it is inner. Hence \emph{the
isomorphisms $\ka_{K_1}\to\ka'_{K_1}$ which induce $\tau$ are the composites of one of them with the
inner automorphisms of $\ka_{K_1}$}. Such isomorphisms exist, by extension of scalars from $\kb$.

\subsection{Line bundles on the generic orbit}\label{ssec:homogeneous}
Let $\bar{F}$ be an algebraic closure of $F$ and let $\tq_0$ be a Cartan subalgebra of
$\ka_{\bar{F}}$, with Weyl group $\W$. By Chevalley's restriction theorem~\cite{Dixmier}, the
restriction to $\tq_0$ identifies $J\otimes_F\bar{F}$ with the algebra $\bar{F}[\tq_0]^{\W}$ of the
polynomial functions on $\tq_0$ which are invariant under $\W$. Hence $J$, and therefore $K$, embeds
into the field $\bar{F}(\tq_0)$ of rational functions on $\tq_0$. This field is algebraic over $K$,
because it is a finite extension of the field of fractions of $\bar{F}[\tq_0]^{\W}$, which is
generated by $K$ and $\bar{F}$. Let $\Om$ be an algebraically closed extension field of $K$. We fix
an embedding of $\bar{F}(\tq_0)$ into $\Om$ over $K$, and we regard $\bar{F}$ as a subfield of
$\Om$. The restriction of this embedding to the polynomial functions on $\tq_0$ is a point $x_0$ of
$\tq_0$ with values in $\Om$, that is, an element of $\tq=\tq_0\otimes_{\bar{F}}\Om$. It belongs to
$\mathbb{O}(\Om)$, and \emph{its coordinates with respect to a basis of $\tq_0$ are algebraically
independent over $\bar{F}$}.

Let $H$ be the simply connected semisimple algebraic group over $\Om$ with Lie algebra $\ka_{\Om}$,
which acts on $\ka_{\Om}$ by the adjoint action, and let $T$ be its maximal torus with Lie algebra
$\tq$. By Subsection~\ref{ssec:genericorbit} the variety $\mathbb{O}_{\Om}$ is the orbit of $x_0$,
and $x_0$ is regular, so that its centraliser in $\ka_{\Om}$ is $\tq$. An element of $H$ which fixes
$x_0$ normalises $\tq$, and it acts on $\tq$ by an element of $\W$ which fixes $x_0$. Such an
element of $\W$ is trivial, because it preserves $\tq_0$ and the coordinates of $x_0$ are linearly
independent over $\bar{F}$. Therefore the stabiliser of $x_0$ is $T$, and the orbit map induces an
isomorphism $H/T\iso\mathbb{O}_{\Om}$, $gT\mapsto\Ad(g)x_0$, by which we identify these two
varieties. We choose a base $\alpha_1,\dots,\alpha_n$ of the root system of $H$ with respect to $T$,
and we let $\varpi_1,\dots,\varpi_n$ be the fundamental weights. Since $H$ is simply connected, the
coroots $\alpha_1^\vee,\dots,\alpha_n^\vee$ form a basis of the group of cocharacters of $T$, and
$\varpi_1,\dots,\varpi_n$ is the dual basis of the group $X(T)$ of characters. For $\chi\in X(T)$
let $L_\chi$ be the line bundle on $\mathbb{O}_{\Om}$ whose sections over an open subset are the
regular functions $s$ on the inverse image of this subset in $H$ such that $s(gt)=\chi(t)s(g)$ for
$t\in T$. The map $\chi\mapsto[L_\chi]$ is a homomorphism from $X(T)$ to $\Pic(\mathbb{O}_{\Om})$.

\begin{lemma}\label{lem:picard}
\begin{enumerate}
\item There are an open subset $V$ of $\mathbb{O}_{\Om}$ which is isomorphic to an affine space, and
prime divisors $D_1,\dots,D_n$, such that $V$ is the complement of $D_1\cup\dots\cup D_n$. Each
$D_i$ has an open subset $D_i^\circ$ which is isomorphic to an affine space and which does not meet
$D_j$ for $j\neq i$.
\item The line bundle $L_{\varpi_i}$ has a section with divisor $D_i$.
\item The invertible regular functions on $\mathbb{O}_{\Om}$ are constant, and the map
$\chi\mapsto[L_\chi]$ is an isomorphism from $X(T)$ onto $\Pic(\mathbb{O}_{\Om})$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $B$ and $B^-$ be the Borel subgroups of $H$ which contain $T$ and whose unipotent radicals $B_u$
and $B_u^-$ correspond to the positive and to the negative roots. By the Bruhat
decomposition~\cite{Milne}, $H$ is the disjoint union of the locally closed subsets $B_u^-\dot wB$,
where $w$ runs through $\W$ and $\dot w$ is a representative of $w$ in $H$, and the codimension of
$B_u^-\dot wB$ is the length of $w$. Let $V$ be the image of $B_u^-B$ in $H/T$. For $1\leq i\leq n$
let $s_i$ be the reflection in $\alpha_i$, let $D_i^\circ$ be the image of $B_u^-\dot s_iB$ and let
$D_i$ be the closure of $D_i^\circ$. The maps $(u_1,u)\mapsto u_1uT$ and
$(u_1,u)\mapsto u_1\dot s_iuT$ are isomorphisms from $B_u^-\times B_u$ onto $V$ and from
$(B_u^-\cap\dot s_iB_u^-\dot s_i^{-1})\times B_u$ onto $D_i^\circ$, so that $V$ and $D_i^\circ$ are
affine spaces. The complement of the affine open subset $V$ has pure codimension one, and therefore
it is the union of the $D_i$.

Let $M_i$ be the simple $H$-module of highest weight $\varpi_i$, let $v_i\in M_i$ be a highest
weight vector, and let $v_i^*$ be the linear form on $M_i$ with $v_i^*(v_i)=1$ which vanishes on the
other weight spaces. The function $\Delta_i(g)=v_i^*(gv_i)$ on $H$ satisfies
$\Delta_i(u_1gut)=\varpi_i(t)\Delta_i(g)$ for $u_1\in B_u^-$, $u\in B_u$ and $t\in T$. Hence it is a
section of $L_{\varpi_i}$ without zeros on $V$, and it vanishes on $D_j^\circ$ if
$v_i^*(\dot s_jv_i)=0$ and has no zero on $D_j^\circ$ otherwise. The vector $\dot s_jv_i$ has the
weight $s_j\varpi_i$, which is $\varpi_i$ for $j\neq i$ and $\varpi_i-\alpha_i$ for $j=i$. Thus
$\Delta_i$ vanishes on $D_i$ and has no zero on $D_j^\circ$ for $j\neq i$. It follows that $D_i$
does not meet $D_j^\circ$, and that the divisor of $\Delta_i$ is $mD_i$ for an integer $m\geq1$. Let
$y$ be a nonzero element of the root space of $-\alpha_i$. Since
$\langle\varpi_i,\alpha_i^\vee\rangle=1$, the vector $yv_i$ is not zero. It has the weight
$\varpi_i-\alpha_i$, so that $\dot s_iyv_i$ is a nonzero multiple of $v_i$. Hence the derivative
$v_i^*(\dot s_iyv_i)$ of $\Delta_i$ at the point $\dot s_i$ in the direction of the left invariant
vector field attached to $y$ is not zero. As $\dot s_i$ lies above $D_i$, the function $\Delta_i$
does not vanish to the second order along the inverse image of $D_i$ in $H$, and $m=1$.

An invertible regular function on $\mathbb{O}_{\Om}$ is constant on the affine space $V$, hence
constant. As $\Pic(V)=0$, the group $\Pic(\mathbb{O}_{\Om})$ is generated by the classes of the
divisors $D_i$, and there is no relation between them, because a rational function whose divisor is
a combination of the $D_i$ is invertible on $V$. Thus $\Pic(\mathbb{O}_{\Om})$ is a free abelian
group with the basis $[L_{\varpi_1}],\dots,[L_{\varpi_n}]$.
\end{proof}

\subsection{The class of the symplectic form}
For a smooth affine variety $Y$ over $\Om$ let $H^2_{\mathrm{dR}}(Y)$ be the quotient of the space
of the closed regular $2$-forms on $Y$ by the space of the differentials of the regular $1$-forms.
Since $Y$ is affine, a line bundle $\LL$ on $Y$ has a connection, that is, there is a map $\nabla$
from the sections of $\LL$ to the $1$-forms with values in $\LL$ which satisfies
$\nabla(as)=a\nabla(s)+da\otimes s$. The curvature of $\nabla$ is a closed $2$-form, and two
connections differ by a $1$-form. Hence the class $c(\LL)$ of the curvature in
$H^2_{\mathrm{dR}}(Y)$ only depends on the isomorphism class of $\LL$. The map
$c\colon\Pic(Y)\to H^2_{\mathrm{dR}}(Y)$ is a homomorphism, and it is compatible with inverse
images.

\begin{proposition}\label{prop:picpullback}
Let $\beta\colon\ka_{\Om}\to\ka'_{\Om}$ be an isomorphism of Lie algebras which induces $\tau$. Then
the homomorphisms $f^*$ and $\beta^*$ from $\Pic(\mathbb{O}'_{\Om})$ to $\Pic(\mathbb{O}_{\Om})$ are
equal.
\end{proposition}

\begin{proof}
Let $\lambda$ be a linear form on $\tq$. We extend it to $\ka_{\Om}$ by zero on the root spaces, and
we let $\eta_\lambda$ be the left invariant $1$-form on $H$ whose value at the identity is
$\lambda$. For the left invariant vector fields attached to two elements $x$ and $y$ of $\ka_{\Om}$
we have $d\eta_\lambda(x,y)=-\lambda([x,y])$. Since $\lambda$ is invariant under $T$ and vanishes on
$[\tq,\ka_{\Om}]$, the form $d\eta_\lambda$ is invariant under the right translations by $T$ and
vanishes when one of its arguments is tangent to the fibres of $H\to H/T$. Hence it is the inverse
image of a closed $2$-form $\omega_\lambda$ on $\mathbb{O}_{\Om}$, which is invariant under $H$ and
depends linearly on $\lambda$. Let $\chi\in X(T)$ and let $d\chi\in\tq^*$ be its differential. If
$s$ is a section of $L_\chi$, the form $ds-s\,\eta_{d\chi}$ vanishes on the vectors tangent to the
fibres of $H\to H/T$, and the right translation by $t\in T$ multiplies it by $\chi(t)$. Therefore
the formula $\nabla(s)=ds-s\,\eta_{d\chi}$ defines a connection on $L_\chi$. Its curvature is
$-\omega_{d\chi}$, so that
\begin{equation}\label{eq:chernclass}
    c(L_\chi)=-[\omega_{d\chi}] .
\end{equation}

The map $\lambda\mapsto[\omega_\lambda]$ is injective. Indeed, suppose that $\omega_\lambda$ is the
differential of a regular $1$-form $\mu$ on $\mathbb{O}_{\Om}$. The space of the regular $1$-forms
is a union of finite-dimensional representations of the semisimple group $H$, and the projection
onto its invariants commutes with the differential. As $\omega_\lambda$ is invariant, we may assume
that $\mu$ is invariant. Then $\mu$ is determined by its value at the point $x_0$, a linear form on
the tangent space $\ka_{\Om}/\tq$ which is invariant under $T$. The weights of $T$ on
$\ka_{\Om}/\tq$ are the roots, so that $\mu=0$ and $\omega_\lambda=0$. It follows that $\lambda$
vanishes on $[\ka_{\Om},\ka_{\Om}]=\ka_{\Om}$.

Let $\kappa_{\ka}$ be the Killing form of $\ka$. For $x,y\in\ka$, regarded as functions on
$\mathbb{O}_{\Om}$, the value of $\{x,y\}$ at a point $\xi$ is
$\kappa_{\ka}(\xi,[x,y])=\kappa_{\ka}([\xi,x],y)$. Hence the vector field $\{x,\cdot\}$ has the
value $[\xi,x]$ at $\xi$. These vectors span the tangent space of the orbit at $\xi$. Thus the
Poisson bracket is nondegenerate, and it corresponds to the symplectic form $\omega$ with
$\omega_\xi([\xi,x],[\xi,y])=\kappa_{\ka}(\xi,[x,y])$. The inverse image of $\omega$ under the map
$g\mapsto\Ad(g)x_0$ is invariant under left translations, and its value on the left invariant vector
fields attached to $x$ and $y$ is $\kappa_{\ka}(x_0,[x,y])$. The linear form
$\kappa_{\ka}(x_0,\cdot)$ on $\ka_{\Om}$ vanishes on the root spaces. Let $\lambda_0$ be its
restriction to $\tq$. Then $\omega=-\omega_{\lambda_0}$. We write $\lambda_0=\sum_il_i\,d\varpi_i$.
The coefficient $l_i$ is the value of $\lambda_0$ at the element $y_i$ of $\tq$ which corresponds to
the coroot $\alpha_i^\vee$. The elements $y_1,\dots,y_n$ form a basis of $\tq_0$ over $\bar{F}$, the
Killing form is nondegenerate on $\tq_0$, and the coordinates of $x_0$ are linearly independent over
$\bar{F}$. Hence so are the elements $l_i=\kappa_{\ka}(x_0,y_i)$ of $\Om$, and in particular
\emph{they are linearly independent over $\Q$}.

The morphism $h=\beta^{-1}\circ f$ from $\mathbb{O}_{\Om}$ to itself respects the Poisson brackets,
that is, its differential at a point $\xi$ maps the bivector which defines the bracket at $\xi$ to
the bivector which defines it at $h(\xi)$. Since these bivectors are nondegenerate, the differential
of $h$ is bijective, and we obtain $h^*\omega=\omega$. By Lemma~\ref{lem:picard} there are integers
$m_{ij}$ with $h^*[L_{\varpi_i}]=\sum_jm_{ij}[L_{\varpi_j}]$. From~\eqref{eq:chernclass} we get
\[
    \sum_jl_j[\omega_{d\varpi_j}]=[\omega_{\lambda_0}]=h^*[\omega_{\lambda_0}]
    =\sum_{i,j}l_im_{ij}[\omega_{d\varpi_j}] .
\]
The map $\lambda\mapsto[\omega_\lambda]$ is linear over $\Om$ and injective. Hence
$l_j=\sum_il_im_{ij}$ for every $j$, and the linear independence of the $l_i$ over $\Q$ shows that
$(m_{ij})$ is the identity matrix. Therefore $h^*$ is the identity of $\Pic(\mathbb{O}_{\Om})$, and
$f^*=h^*\beta^*=\beta^*$.
\end{proof}

\subsection{Families of Lie isomorphisms}\label{ssec:families}
Let $\Isom(\ka_{\Om},\ka'_{\Om})$ be the affine variety of the isomorphisms of Lie algebras from
$\ka_{\Om}$ to $\ka'_{\Om}$. We denote by $\mathcal{F}$ the set of the morphisms
$\psi\colon\mathbb{O}_{\Om}\to\Isom(\ka_{\Om},\ka'_{\Om})$, $x\mapsto\psi_x$, of varieties over
$\Om$ such that, for every $x\in\mathbb{O}(\Om)$, the isomorphism $\psi_x$ induces $\tau$ and
$\psi_x(x)=f(x)$. Let $H_{\mathrm{ad}}$ be the adjoint group of $\ka_{\Om}$ and let
$T_{\mathrm{ad}}$ be the image of $T$ in $H_{\mathrm{ad}}$, a maximal torus. Let
$t\in T_{\mathrm{ad}}(\Om)$ and let $\hat t\in T(\Om)$ be an element with image $t$. Since $T$ is
commutative, there is a morphism
\begin{equation}\label{eq:hatht}
    \hat\zeta_t\colon\mathbb{O}_{\Om}\to H,
    \qquad
    \Ad(g)x_0\mapsto g\hat tg^{-1} .
\end{equation}
The automorphism $\zeta_t(x)=\Ad(\hat\zeta_t(x))$ of $\ka_{\Om}$ only depends on $t$, and it fixes
$x$. Hence for $\psi\in\mathcal{F}$ the family $\psi t$ with $(\psi t)_x=\psi_x\circ\zeta_t(x)$
belongs again to $\mathcal{F}$. If $\psi_x=\beta\circ\Ad(a(x))$ for an isomorphism $\beta$ and a
morphism $a\colon\mathbb{O}_{\Om}\to H$, then $(\psi t)_x=\beta\circ\Ad(a(x)\hat\zeta_t(x))$.

\begin{lemma}\label{lem:families}
\begin{enumerate}
\item The set $\mathcal{F}$ is nonempty, and the group $T_{\mathrm{ad}}(\Om)$ acts simply
transitively on it.
\item Let $\beta\colon\ka_{\Om}\to\ka'_{\Om}$ be an isomorphism which induces $\tau$ and let
$\psi\in\mathcal{F}$. Then there is a morphism of varieties $a\colon\mathbb{O}_{\Om}\to H$ such that
$\psi_x=\beta\circ\Ad(a(x))$ for every $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\beta$ be as in the second statement and put $h=\beta^{-1}\circ f$. By
Proposition~\ref{prop:picpullback} the homomorphism $h^*$ is the identity of
$\Pic(\mathbb{O}_{\Om})$. The orbit map $H\to\mathbb{O}_{\Om}$ is a torsor under the torus $T$,
which acts on $H$ by right translations, and the $L_\chi$ are the line bundles attached to this
torsor and to the characters of $T$. As $T$ is a product of multiplicative groups, a torsor under
$T$ is determined up to isomorphism by the classes of these line bundles. Therefore the torsor
$H\to\mathbb{O}_{\Om}$ is isomorphic to its inverse image under $h$, that is, there is a morphism of
varieties $\hat h\colon H\to H$ with $\hat h(gt)=\hat h(g)t$ and $\Ad(\hat h(g))x_0=h(\Ad(g)x_0)$
for $g\in H$ and $t\in T$. The morphism $g\mapsto\hat h(g)g^{-1}$ is constant on the cosets $gT$, so
that it induces a morphism $a\colon\mathbb{O}_{\Om}\to H$. For $x=\Ad(g)x_0$ we have
$\Ad(a(x))x=\Ad(\hat h(g))x_0=h(x)$, and hence $\beta(\Ad(a(x))x)=f(x)$. Thus the family
$\beta\circ\Ad(a)$ belongs to $\mathcal{F}$.

Let $\psi,\psi'\in\mathcal{F}$. For $x=\Ad(g)x_0$ the automorphism $\psi_x^{-1}\psi'_x$ of
$\ka_{\Om}$ is inner, because it acts trivially on the invariants, and it fixes $x$. Hence
$\Ad(g)^{-1}\psi_x^{-1}\psi'_x\Ad(g)$ is an element of $H_{\mathrm{ad}}$ which fixes $x_0$, that is,
an element of $T_{\mathrm{ad}}$. It only depends on $x$, and it defines a morphism from
$\mathbb{O}_{\Om}$ to the torus $T_{\mathrm{ad}}$. By Lemma~\ref{lem:picard} this morphism is
constant. Its value $t$ is the unique element of $T_{\mathrm{ad}}(\Om)$ with $\psi'=\psi t$. This
proves the first statement. The second one follows, because the family
$(\beta\circ\Ad(a))t=\beta\circ\Ad(a\hat\zeta_t)$ is of the required form for every $t$.
\end{proof}

\subsection{Cohomology of \texorpdfstring{$\mathcal{K}_2$}{K2}}\label{ssec:kcohomology}
Let $\mathcal{K}_2$ be the sheaf on the category of the smooth schemes over $\Om$, with the Zariski
topology, which is associated with the presheaf $Y\mapsto K_2(\OO(Y))$. We write it additively, and
we write $\{u,v\}$ for the symbol of two invertible functions $u$ and $v$. For an irreducible smooth
variety $Y$, the work of Quillen~\cite{Quillen} shows that the groups $H^0(Y,\mathcal{K}_2)$ and
$H^1(Y,\mathcal{K}_2)$ are the first two cohomology groups of the complex
\begin{equation}\label{eq:gersten}
    K_2(\Om(Y))\longrightarrow\bigoplus_{y\in Y^{(1)}}\Om(y)^\times
    \longrightarrow\bigoplus_{y\in Y^{(2)}}\Z ,
\end{equation}
where $Y^{(i)}$ is the set of the points of codimension $i$ of $Y$, the first map is given by the
tame symbols and the second one by the divisors of functions. The cohomology of $\mathcal{K}_2$ does
not change when $Y$ is replaced by its product with an affine line~\cite{BrylinskiDeligne}. In
particular, if $Y$ is an affine space, then $H^0(Y,\mathcal{K}_2)=K_2(\Om)$ and
$H^1(Y,\mathcal{K}_2)=0$. For a line bundle $\LL$ on $Y$, given by a cocycle $(u_{ij})$ of
invertible functions, and for $c\in\Om^\times$ we write $[\LL]\cup c$ for the class of the cocycle
$(\{u_{ij},c\})$ in $H^1(Y,\mathcal{K}_2)$. It is additive in $\LL$ and in $c$.

\begin{lemma}\label{lem:kcohomology}
The map
\[
    (\Om^\times)^n\to H^1(\mathbb{O}_{\Om},\mathcal{K}_2),
    \qquad
    (c_1,\dots,c_n)\mapsto\sum_{i=1}^n[L_{\varpi_i}]\cup c_i,
\]
is an isomorphism of groups.
\end{lemma}

\begin{proof}
We use the complex~\eqref{eq:gersten} for $Y=\mathbb{O}_{\Om}$ and the subsets $V$, $D_i$ and
$D_i^\circ$ of Lemma~\ref{lem:picard}. Since $H^1(V,\mathcal{K}_2)=0$, every class in
$H^1(\mathbb{O}_{\Om},\mathcal{K}_2)$ is represented by an element of the second term of the complex
whose components at the points of $V$ are trivial. It is a family $(u_1,\dots,u_n)$ of rational
functions $u_i\in\Om(D_i)^\times$ such that the sum of the divisors of the $u_i$, as cycles of
codimension two on $\mathbb{O}_{\Om}$, is zero. As $D_i^\circ$ does not meet the other components,
the restriction of $u_i$ to $D_i^\circ$ is an invertible function on an affine space, and $u_i$ is a
constant $c_i$. Conversely every family of constants defines a class. If this class is zero, then
$(c_i)$ is the image of an element of $K_2(\Om(\mathbb{O}_{\Om}))$ whose tame symbols at the points
of $V$ are trivial. This element belongs to $H^0(V,\mathcal{K}_2)=K_2(\Om)$, so that all its tame
symbols are trivial and $c_i=1$ for every $i$. Hence $H^1(\mathbb{O}_{\Om},\mathcal{K}_2)$ is
isomorphic to $(\Om^\times)^n$. It remains to compare this isomorphism with the map of the
statement. By Lemma~\ref{lem:picard} the line bundle $L_{\varpi_i}$ is isomorphic to $\OO(D_i)$. Let
$(w_j)$ be local equations of $D_i$ on the members of an open covering. The class
$[L_{\varpi_i}]\cup c$ is given by the cocycle $\{w_j/w_l,c\}=\{w_j,c\}-\{w_l,c\}$, up to the sign.
It is therefore represented in the complex~\eqref{eq:gersten} by the tame symbols of the elements
$\{w_j,c\}$, that is, by the element whose component at $D_i$ is $c$ or $c^{-1}$, according to the
conventions, and whose other components are trivial.
\end{proof}

\subsection{The class of a family}\label{ssec:classfamily}
Consider the quadratic forms on the vector space over $\Q$ spanned by the cocharacters of $T$ which
are invariant under $\W$. The spans of the simple components of the root system are orthogonal for
them, and on each of these spans they are proportional to the square of the length. Hence there is
exactly one such form $Q$ which takes the value $1$ at the short coroots of each simple component.
In a simply laced component it takes the value $1$ at all the coroots, and its value at a long
coroot is $2$ or $3$. Let $B_Q(y,y')=Q(y+y')-Q(y)-Q(y')$ be the bilinear form associated with $Q$.
The invariance under the reflection in a root $\alpha$ gives
\begin{equation}\label{eq:quadraticform}
    B_Q(\alpha^\vee,y)=Q(\alpha^\vee)\,\langle\alpha,y\rangle
\end{equation}
for every cocharacter $y$. Hence the numbers $B_Q(\alpha^\vee,y)$ are integers, and since the
coroots generate the group of cocharacters, $Q$ takes integral values on this group.

By a theorem of Brylinski and Deligne~\cite[Theorem~4.7]{BrylinskiDeligne} the central extensions of
the simply connected group $H$ by $\mathcal{K}_2$, as sheaves of groups on the category of the
smooth schemes over $\Om$, are classified up to isomorphism by the integral quadratic forms on the
group of cocharacters of $T$ which are invariant under $\W$. Let
$0\to\mathcal{K}_2\to\widetilde H\to H\to1$ be the extension which corresponds to $Q$. Let $y$ and
$y'$ be cocharacters of $T$ and let $u$ and $v$ be invertible functions on a smooth scheme over
$\Om$. The commutator of two local lifts of $y(u)$ and $y'(v)$ to $\widetilde H$ does not depend on
the choice of the lifts, because the extension is central. The restriction of the extension to $T$
is described by the same quadratic form~\cite[Compatibility~4.9]{BrylinskiDeligne}, and the
computation of the commutators for a torus~\cite[Proposition~3.13]{BrylinskiDeligne} shows that this
commutator is equal to
\begin{equation}\label{eq:commutator}
    \pm B_Q(y,y')\{u,v\} ,
\end{equation}
where the sign only depends on the conventions, and not on $y$, $y'$, $u$ and $v$.

The extension $\widetilde H$ is in particular a torsor under $\mathcal{K}_2$ on the variety $H$. Let
$e\in H^1(H,\mathcal{K}_2)$ be its class. For a morphism $a\colon\mathbb{O}_{\Om}\to H$ we put
$\delta(a)=a^*(e)\in H^1(\mathbb{O}_{\Om},\mathcal{K}_2)$. This class is the obstruction to lifting
$a$ to a section of $\widetilde H$ over $\mathbb{O}_{\Om}$. Since the extension is central, we have
$\delta(aa_1)=\delta(a)+\delta(a_1)$ for two morphisms $a$ and $a_1$. If $a$ is constant, then it
factors through $\Spec\Om$, so that $\delta(a)=0$.

Let $\psi\in\mathcal{F}$. By Lemma~\ref{lem:families} we can write $\psi_x=\beta\circ\Ad(a(x))$,
where $\beta$ induces $\tau$ and $a\colon\mathbb{O}_{\Om}\to H$ is a morphism. The class $\delta(a)$
only depends on $\psi$. Indeed, let $\psi_x=\beta_1\circ\Ad(a_1(x))$ be another expression of this
form. The isomorphisms $\beta$ and $\beta_1$ differ by an inner automorphism, so that
$\beta_1=\beta\Ad(g)$ for some $g\in H(\Om)$. Then $a(x)a_1(x)^{-1}g^{-1}$ belongs to the centre of
$H$ for every $x$. This centre is finite and $\mathbb{O}_{\Om}$ is connected, so that $a=zga_1$ for
an element $z$ of the centre. Hence $\delta(a)=\delta(zg)+\delta(a_1)=\delta(a_1)$. We write
$\nu(\psi)$ for this class and call it the \defn{class} of the family $\psi$.

\begin{proposition}\label{prop:variation}
Let $\psi\in\mathcal{F}$ and $t\in T_{\mathrm{ad}}(\Om)$. Then
\[
    \nu(\psi t)=\nu(\psi)\pm\sum_{i=1}^n[L_{\varpi_i}]\cup\alpha_i(t)^{Q(\alpha_i^\vee)} ,
\]
where the sign does not depend on $\psi$ and $t$.
\end{proposition}

\begin{proof}
We write $\psi=\beta\circ\Ad(a)$ and we choose $\hat t\in T(\Om)$ with image $t$. Then
$\psi t=\beta\circ\Ad(a\hat\zeta_t)$, where $\hat\zeta_t$ is the morphism~\eqref{eq:hatht}, so that
$\nu(\psi t)=\nu(\psi)+\delta(\hat\zeta_t)$. We compute $\delta(\hat\zeta_t)$ by means of local
lifts to $\widetilde H$.

The torsor $H\to\mathbb{O}_{\Om}$ under $T$ is locally trivial for the Zariski topology. Let $(V_j)$
be an open covering of $\mathbb{O}_{\Om}$ with sections $g_j\colon V_j\to H$ of the orbit map. After
refining it we may assume that $g_j$ lifts to a section $\tilde g_j$ of $\widetilde H$ over $V_j$.
On $V_j\cap V_l$ we have $g_l=g_jc_{jl}$ for a morphism $c_{jl}$ from $V_j\cap V_l$ to $T$, and
$\tilde g_l=\tilde g_j\tilde c_{jl}$, where $\tilde c_{jl}$ is a lift of $c_{jl}$. Let
$\tilde t\in\widetilde H(\Om)$ be a lift of $\hat t$. The restriction of $\hat\zeta_t$ to $V_j$ is
$g_j\hat tg_j^{-1}$, and it lifts to the section $\tilde g_j\tilde t\tilde g_j^{-1}$ of
$\widetilde H$. On $V_j\cap V_l$ we get
\[
    \tilde g_l\tilde t\tilde g_l^{-1}
    =\tilde g_j\,\tilde c_{jl}\tilde t\tilde c_{jl}^{-1}\,\tilde g_j^{-1}
    =[c_{jl},\hat t\,]\;\tilde g_j\tilde t\tilde g_j^{-1} ,
\]
where $[c_{jl},\hat t\,]$ is the commutator of the lifts, a section of $\mathcal{K}_2$. Hence
$\delta(\hat\zeta_t)$ is, up to a sign which is given by the conventions, the class of the cocycle
$([c_{jl},\hat t\,])$. Since the fundamental weights and the simple coroots are dual bases, we have
\[
    c_{jl}=\prod_{i=1}^n\alpha_i^\vee\bigl(\varpi_i(c_{jl})\bigr),
    \qquad
    \hat t=\prod_{m=1}^n\alpha_m^\vee\bigl(\varpi_m(\hat t\,)\bigr) .
\]
The commutator is bimultiplicative. By~\eqref{eq:commutator} and~\eqref{eq:quadraticform} it is, up
to the sign, equal to
\begin{align*}
    \sum_{i,m}B_Q(\alpha_i^\vee,\alpha_m^\vee)\bigl\{\varpi_i(c_{jl}),\varpi_m(\hat t\,)\bigr\}
    &=\sum_{i=1}^nQ(\alpha_i^\vee)
    \Bigl\{\varpi_i(c_{jl}),
    \prod_{m=1}^n\varpi_m(\hat t\,)^{\langle\alpha_i,\alpha_m^\vee\rangle}\Bigr\}\\
    &=\sum_{i=1}^n\bigl\{\varpi_i(c_{jl}),\alpha_i(t)^{Q(\alpha_i^\vee)}\bigr\} .
\end{align*}
A local section of $L_{\varpi_i}$ is determined by its restriction to $g_j$, and the resulting
trivialisations of $L_{\varpi_i}$ over the $V_j$ differ by the functions $\varpi_i(c_{jl})$.
Therefore the cocycle $(\varpi_i(c_{jl}))$ represents the class of $L_{\varpi_i}$ or its inverse,
with the same sign for all $i$. This gives the formula of the statement.
\end{proof}

\subsection{The simply laced components}
A simple ideal of $\ka_{\kb}$ is \emph{simply laced} if all its roots have the same length, that is,
if it is of type $A$, $D$ or $E$. The sum of the simply laced simple ideals of $\ka_{\kb}$ is stable
under $\Gk$, so that it comes from an ideal of $\ka$.

\begin{theorem}\label{thm:simplylaced}
Let $\ka$, $\ka'$, $\tau$ and $f$ be as in Subsection~\ref{ssec:setting}, and let $\ka_1$ and
$\ka'_1$ be the ideals of $\ka$ and $\ka'$ such that $(\ka_1)_{\kb}$ and $(\ka'_1)_{\kb}$ are the
sums of the simply laced simple ideals of $\ka_{\kb}$ and $\ka'_{\kb}$. Then there is an isomorphism
of Lie algebras $\ka_1\to\ka'_1$ over $k$ which agrees with $\tau$ on $(\Sym\ka_1)^{\ka_1}$.
\end{theorem}

\begin{proof}
We take for $\Om$ an algebraic closure of $K$, and we choose $\psi\in\mathcal{F}$, which is possible
by Lemma~\ref{lem:families}. By Lemma~\ref{lem:kcohomology} and Proposition~\ref{prop:variation},
the condition $\nu(\psi t)=0$ on an element $t$ of $T_{\mathrm{ad}}(\Om)$ prescribes the elements
$\alpha_i(t)^{Q(\alpha_i^\vee)}$ of $\Om^\times$ for $1\leq i\leq n$. The simple roots form a basis
of the character group of $T_{\mathrm{ad}}$ and $\Om$ is algebraically closed, so that this
condition has a solution. Hence the subset $\mathcal{F}_0=\{\psi\in\mathcal{F}\mid\nu(\psi)=0\}$ is
nonempty, and by Lemma~\ref{lem:families} two of its elements differ by an element
$t\in T_{\mathrm{ad}}(\Om)$ such that $\alpha_i(t)^{Q(\alpha_i^\vee)}=1$ for every $i$. If
$\alpha_i$ is a root of $\ka_1$, then $Q(\alpha_i^\vee)=1$ and $\alpha_i(t)=1$. Thus $t$ acts
trivially on $(\ka_1)_{\Om}$, and so do its conjugates $\zeta_t(x)$. We conclude that \emph{the
restriction of $\psi_x$ to $(\ka_1)_{\Om}$ is the same for all $\psi\in\mathcal{F}_0$}.

Next we show that $\mathcal{F}_0$ is stable under the Galois group $\Gamma_K=\Gal(\Om/K)$. This
group acts on the points of $\mathbb{O}$ and on the Lie algebras $\ka_{\Om}$ and $\ka'_{\Om}$, hence
on the morphisms from $\mathbb{O}_{\Om}$ to $\Isom(\ka_{\Om},\ka'_{\Om})$, by
$\gamma(\psi)_x=\gamma\circ\psi_{\gamma^{-1}(x)}\circ\gamma^{-1}$ for $\gamma\in\Gamma_K$. Since $f$
and $\tau$ are defined over $K$, the set $\mathcal{F}$ is stable under $\Gamma_K$. The simply
connected group $H$ comes from the simply connected group with Lie algebra $\ka$ over
$k$~\cite{Milne}. Hence $\Gamma_K$ also acts on $H$ and on the morphisms from $\mathbb{O}_{\Om}$ to
$H$. If $\psi=\beta\circ\Ad(a)$ as in Lemma~\ref{lem:families}, then
$\gamma(\psi)=\gamma(\beta)\circ\Ad(\gamma(a))$, and $\gamma(\beta)$ induces $\tau$. By transport of
structure, $\gamma$ transforms the central extension $\widetilde H$ into a central extension of $H$
by $\mathcal{K}_2$, whose quadratic form on the cocharacters of the maximal torus $\gamma(T)$ takes
the value $1$ at the short coroots of each simple component. The quadratic form of a central
extension does not depend on the choice of the maximal torus, when the groups of cocharacters are
identified by means of inner automorphisms~\cite[Lemma~4.8.6]{BrylinskiDeligne}. Hence the quadratic
form of the new extension on the cocharacters of $T$ is again $Q$, and the two extensions are
isomorphic. It follows that the class $e\in H^1(H,\mathcal{K}_2)$ is fixed by $\Gamma_K$, and we
obtain $\nu(\gamma(\psi))=\delta(\gamma(a))=\gamma(\delta(a))=\gamma(\nu(\psi))$. This proves that
$\mathcal{F}_0$ is stable under $\Gamma_K$. An isomorphism from $\ka_{\Om}$ to $\ka'_{\Om}$ maps
$(\ka_1)_{\Om}$ onto $(\ka'_1)_{\Om}$. For $\psi\in\mathcal{F}_0$ the morphism
$x\mapsto\psi_x|_{(\ka_1)_{\Om}}$ from $\mathbb{O}_{\Om}$ to $\Isom((\ka_1)_{\Om},(\ka'_1)_{\Om})$
is therefore fixed by $\Gamma_K$, and it comes from a morphism of $K$-varieties
$\mathbb{O}\to\Isom(\ka_1,\ka'_1)_K$.

Let $E$ be the variety over $k$ of the isomorphisms $\ka_1\to\ka'_1$ which agree with $\tau$ on
$(\Sym\ka_1)^{\ka_1}$. It is a closed subvariety of the variety of all isomorphisms, and the
morphism that we have constructed takes its values in $E$. We compose it with the generic point of
$\mathbb{O}$, whose residue field $F(\ka)$ is a finitely generated purely transcendental extension
of $k$, of some transcendence degree $m$. We obtain a rational map from the affine space of
dimension $m$ over $k$ to $E$. It is defined on a nonempty open subset, which contains a point with
coordinates in the infinite field $k$. Hence $E$ has a $k$-rational point.
\end{proof}

\section{Orthogonal and symplectic components}\label{sec:classical}

In this section we complete the proof of Theorem~\ref{thm:comparison}. By
Propositions~\ref{prop:absolutelysimple} and~\ref{prop:anisotropic} we may assume that $\s$ is
isotropic and absolutely simple. Theorem~\ref{thm:simplylaced} provides an isomorphism between the
simply laced components of the anisotropic kernels $\ka$ and $\ka'$. There is at most one other
component, which is orthogonal or symplectic, and we compare it with its counterpart by means of the
theory of quadratic and hermitian forms. In the last subsection we extend the isomorphism
$\ka\iso\ka'$ to an isomorphism $\s\iso\s'$ by means of Hilbert's Theorem~90.

\subsection{The components of the anisotropic kernels}\label{ssec:components}
Let $\s$ be an isotropic absolutely simple Lie algebra over $k$, let $\s'$ be a semisimple Lie
algebra over $k$ and let $\varphi\colon U(\s)\to U(\s')$ be an isomorphism of $k$-algebras. By
Lemma~\ref{lem:polo} the Lie algebra $\s'$ is absolutely simple, and it is isotropic by
Proposition~\ref{prop:index} and Lemma~\ref{lem:jacobsonmorozov}. We keep the notation of
Section~\ref{sec:kernel}. Thus $\lL=\mathfrak{z}\oplus\ka$ and $\lL'=\mathfrak{z}'\oplus\ka'$ are
Levi subalgebras of minimal parabolic subalgebras $\pp$ and $\pp'$, the type of $\pp$ is $I_0$, and
$\theta\in\Theta_\varphi$ maps $\pp_{\kb}$ to $\pp'_{\kb}$ and $\lL_{\kb}$ to $\lL'_{\kb}$. The
restriction of $\theta$ to $\ka_{\kb}$ induces the isomorphism
$\tau\colon(\Sym\ka)^{\ka}\to(\Sym\ka')^{\ka'}$ over $k$. We suppose until the end of
Subsection~\ref{ssec:typeC} that $\ka\neq0$, and we prove the following result.

\begin{proposition}\label{prop:kernels}
There is an isomorphism of Lie algebras $\vartheta\colon\ka\to\ka'$ over $k$ which induces $\tau$.
\end{proposition}

The Dynkin diagram of $\ka$ is the subset $I_0$ of $\operatorname{Dyn}(\s)$, and $I_0$ is different
from $\operatorname{Dyn}(\s)$ because $\s$ is isotropic. A connected Dynkin diagram has at most one
multiple edge. Hence at most one simple ideal of $\ka_{\kb}$ is not simply laced, and it is not of
type $F_4$ or $G_2$, since no other connected Dynkin diagram contains one of these. We write
$\ka=\ka_1\oplus\ka_2$, where $\ka_1$ is the ideal of the simply laced components as in
Theorem~\ref{thm:simplylaced}, and where $\ka_2$ is either zero, or absolutely simple of type $B_n$
with $n\geq2$ or of type $C_n$ with $n\geq3$. Let $\ka'=\ka'_1\oplus\ka'_2$ be the corresponding
decomposition of $\ka'$. The isomorphism $\theta$ maps $(\ka_2)_{\kb}$ to $(\ka'_2)_{\kb}$, so that
$\ka_2$ and $\ka'_2$ have the same type. Suppose that $\ka_2\neq0$. Since the Dynkin diagrams of
type $B_n$ and $C_n$ have no nontrivial automorphism, Lemma~\ref{lem:polo} shows that all the
automorphisms of $\ka_2$ over an algebraically closed field are inner. It follows that
\begin{equation}\label{eq:automatic}
    \text{every Lie isomorphism }(\ka_2)_{K_1}\to(\ka'_2)_{K_1}\text{ agrees with }\tau
    \text{ on }(\Sym\ka_2)^{\ka_2}
\end{equation}
for every extension field $K_1$ of $k$, because this holds for the restriction of $\theta$. By
Theorem~\ref{thm:orbitmap} the hypotheses of Subsection~\ref{ssec:setting} are satisfied for a
suitable field $F$, and Theorem~\ref{thm:simplylaced} provides an isomorphism $\ka_1\to\ka'_1$ over
$k$ which agrees with $\tau$ on the invariants. As the algebra $(\Sym\ka)^{\ka}$ is generated by
$(\Sym\ka_1)^{\ka_1}$ and $(\Sym\ka_2)^{\ka_2}$, Proposition~\ref{prop:kernels} is a consequence of
the following statement, which we prove in the next two subsections: \emph{if $\ka_2\neq0$, then the
Lie algebras $\ka_2$ and $\ka'_2$ are isomorphic over $k$}.

We use Proposition~\ref{prop:minimal} in the following form. We number the vertices of the Dynkin
diagram of $\ka_2$ from $1$ to $n$ in the usual way, so that the multiple edge joins the vertices
$n-1$ and $n$. This diagram is the only connected component of $I_0$ with a multiple edge, and it
has no nontrivial automorphism. The $*$-action preserves $I_0$, which is the type of a parabolic
subalgebra over $k$. Hence it fixes each of these vertices, and the subsets $I_0\setminus\{i\}$ are
stable under it. By Proposition~\ref{prop:minimal} the isomorphism of diagrams $\varphi_*$ maps
$I_0$ onto the type of the minimal parabolic subalgebras of $\s'$, that is, onto the Dynkin diagram
of $\ka'$. Hence it maps $\operatorname{Dyn}(\ka_2)$ onto $\operatorname{Dyn}(\ka'_2)$ and the
vertex $i$ to the vertex $i$. The parabolic subalgebras of a direct sum are the direct sums of
parabolic subalgebras of the summands. Hence, for an extension field $K_1$ of $k$, the Lie algebra
$(\ka_2)_{K_1}$ has a parabolic subalgebra of type $\operatorname{Dyn}(\ka_2)\setminus\{i\}$ if and
only if $\ka_{K_1}$ has a parabolic subalgebra of type $I_0\setminus\{i\}$, and by
Proposition~\ref{prop:minimal} this is the case if and only if $\ka'_{K_1}$ has a parabolic
subalgebra of type $\varphi_*(I_0\setminus\{i\})$. We obtain that
\begin{equation}\label{eq:vertexi}
    \begin{gathered}
    (\ka_2)_{K_1}\text{ has a parabolic subalgebra of type }
    \operatorname{Dyn}(\ka_2)\setminus\{i\}\text{ if and only if}\\
    (\ka'_2)_{K_1}\text{ has a parabolic subalgebra of type }
    \operatorname{Dyn}(\ka'_2)\setminus\{i\}
    \end{gathered}
\end{equation}
for every extension field $K_1$ of $k$ and for $1\leq i\leq n$.

\subsection{Type \texorpdfstring{$B$}{B}}
Suppose that $\ka_2$ is of type $B_n$ with $n\geq2$. The Lie algebras of this type are the Lie
algebras $\mathfrak{so}(q)$ of the nondegenerate quadratic forms $q$ of dimension
$2n+1$~\cite{KMRT}. Thus we may assume that $\ka_2=\mathfrak{so}(q)$ and $\ka'_2=\mathfrak{so}(q')$
for two such forms over $k$.

\begin{proposition}\label{prop:typeB}
The quadratic forms $q$ and $q'$ are similar. In particular $\ka_2\iso\ka'_2$.
\end{proposition}

\begin{proof}
Let $K_1$ be an extension field of $k$ and let $1\leq i\leq n$. Over an algebraic closure of $K_1$,
the parabolic subalgebras of type $\operatorname{Dyn}(\ka_2)\setminus\{i\}$ are the stabilisers of
the totally isotropic subspaces of dimension $i$ of the space of $q$, and the subspace is determined
by its stabiliser. Hence the parabolic subalgebras of $\mathfrak{so}(q)_{K_1}$ of this type are the
stabilisers of the totally isotropic subspaces of dimension $i$ of $q_{K_1}$, and they exist if and
only if the Witt index of $q_{K_1}$ is at least $i$. By~\eqref{eq:vertexi} the quadratic forms $q$
and $q'$ have the same Witt index over every extension of $k$. Since they have the same odd
dimension, a theorem of Izhboldin~\cite{Izhboldin}, in the form of~\cite[Theorem~27.3]{EKM}, says
that they are similar, that is, $q'$ is isometric to $cq$ for some $c\in k^\times$. As
$\mathfrak{so}(cq)=\mathfrak{so}(q)$, the Lie algebras $\ka_2$ and $\ka'_2$ are isomorphic.
\end{proof}

\subsection{Type \texorpdfstring{$C$}{C}}\label{ssec:typeC}
Suppose that $\ka_2$ is of type $C_n$ with $n\geq3$. For an algebra $A$ with an involution $\sigma$
we write $\Skew(A,\sigma)$ for the Lie algebra of the elements $x$ of $A$ such that $\sigma(x)=-x$.
The Lie algebras of type $C_n$ over $k$ are the Lie algebras $\Skew(A,\sigma)$, where $A$ is a
central simple algebra of degree $2n$ over $k$ and $\sigma$ is a symplectic involution of
$A$~\cite{KMRT}. Hence we may assume that $\ka_2=\Skew(A,\sigma)$ and $\ka'_2=\Skew(A',\sigma')$ for
two such algebras with involution.

The dimension of a right ideal of a central simple algebra of degree $m$ is a multiple $rm$ of $m$,
and $r$ is called the \emph{reduced dimension} of the ideal. Let $K_1$ be an extension field of $k$,
let $\Om$ be an algebraic closure of $K_1$ and write $A_{\Om}=\End(W)$ for a vector space $W$ of
dimension $2n$ over $\Om$. Then $\sigma$ is the adjoint involution of a nondegenerate alternating
form on $W$. For $1\leq i\leq n$ the parabolic subalgebras of $(\ka_2)_{\Om}$ of type
$\operatorname{Dyn}(\ka_2)\setminus\{i\}$ are the stabilisers of the totally isotropic subspaces of
dimension $i$ of $W$, and the subspace is determined by its stabiliser. On the other hand, the right
ideals of reduced dimension $i$ of $\End(W)$ are the spaces $I=\Hom(W,W_1)$, where $W_1$ is a
subspace of dimension $i$ of $W$, and $W_1$ is totally isotropic if and only if $\sigma(I)I=0$. The
stabiliser of $W_1$ is the set of the elements $y$ of $(\ka_2)_{\Om}$ such that $yI\subseteq I$, so
that the bijection between these ideals and the parabolic subalgebras commutes with the action of
$\Gal(\Om/K_1)$. Therefore
\begin{equation}\label{eq:idealsC}
    \begin{gathered}
    (\ka_2)_{K_1}\text{ has a parabolic subalgebra of type }
    \operatorname{Dyn}(\ka_2)\setminus\{i\}\text{ if and only if}\\
    A_{K_1}\text{ has a right ideal }I\text{ of reduced dimension }i\text{ with }\sigma(I)I=0,
    \end{gathered}
\end{equation}
see also~\cite{KMRT}. The same holds for $\ka'_2$ and $(A',\sigma')$.

\begin{lemma}\label{lem:sameclass}
The algebras $A$ and $A'$ are isomorphic.
\end{lemma}

\begin{proof}
Let $K_1$ be an extension field of $k$. Since a line is always totally isotropic for an alternating
form, every right ideal $I$ of reduced dimension one of $A_{K_1}$ satisfies $\sigma(I)I=0$. Such an
ideal exists if and only if the algebra $A_{K_1}$ is split. By~\eqref{eq:idealsC}
and~\eqref{eq:vertexi} for $i=1$ we conclude that $A_{K_1}$ is split if and only if $A'_{K_1}$ is
split. By the theorem of Amitsur~\cite{Amitsur} the classes of $A$ and $A'$ generate the same
subgroup of the Brauer group $\Br(k)$. Both classes have order at most two, because the two algebras
have involutions which are the identity on $k$. Hence the classes are equal, and since $A$ and $A'$
have the same degree, they are isomorphic.
\end{proof}

By the lemma we may assume that $A'=A$. The two symplectic involutions $\sigma$ and $\sigma'$ of $A$
differ by an inner automorphism, and there is an element $u\in A^\times$ with
\begin{equation}\label{eq:sigmaprime}
    \sigma(u)=u,
    \qquad
    \sigma'(a)=u^{-1}\sigma(a)u\quad\text{for }a\in A ,
\end{equation}
see~\cite[Proposition~2.7]{KMRT}.

Let $F$ and $f\colon\mathbb{O}\to\mathbb{O}'$ be as in Theorem~\ref{thm:orbitmap}. We restrict $f$
to the second component. For $i=1,2$ let $J_i$ be the algebra of invariants of $\Sym(\ka_i)_F$, so
that $J=J_1\otimes_FJ_2$. Let $k_0$ be the field of fractions of $\Sym(\ka_1)_F$. It is a finitely
generated purely transcendental extension of $k$, and it contains $J_1$. The field
$K_0=\Frac(k_0\otimes_FJ_2)$ contains the field of fractions $K$ of $J$, and it is the field of
fractions of the algebra of invariants of $\Sym(\ka_2)_{k_0}$. Let $\mathbb{O}_2$ and
$\mathbb{O}'_2$ be the generic orbits of $(\ka_2)_{k_0}$ and $(\ka'_2)_{k_0}$, both regarded as
varieties over $K_0$, the latter by means of $\tau$. The inclusion of $\Sym(\ka_1)_F$ in $k_0$ is a
point $y_1$ of $\ka_1$ with values in $k_0$. If $x$ is a point of $\mathbb{O}_2$ with values in an
extension $K_1$ of $K_0$, then the pair $(y_1,x)$ is a point of $\mathbb{O}$ with values in $K_1$,
and we let $f_2(x)$ be the second component of $f(y_1,x)$. This defines a morphism of
$K_0$-varieties $f_2\colon\mathbb{O}_2\to\mathbb{O}'_2$.

\begin{lemma}\label{lem:component}
Let $\Om$ be an algebraically closed extension field of $K_0$ and let
$\beta_2\colon(\ka_2)_{\Om}\to(\ka'_2)_{\Om}$ be an isomorphism of Lie algebras. Then the
homomorphisms $f_2^*$ and $\beta_2^*$ from $\Pic((\mathbb{O}'_2)_{\Om})$ to
$\Pic((\mathbb{O}_2)_{\Om})$ are equal.
\end{lemma}

\begin{proof}
Let $\beta_1\colon(\ka_1)_{\Om}\to(\ka'_1)_{\Om}$ be the restriction of the extension of $\theta$ to
$\Om$. By~\eqref{eq:automatic} the isomorphism $\beta=\beta_1\oplus\beta_2$ induces $\tau$, and
Proposition~\ref{prop:picpullback} gives $f^*=\beta^*$ on $\Pic(\mathbb{O}'_{\Om})$. Let
$\iota\colon(\mathbb{O}_2)_{\Om}\to\mathbb{O}_{\Om}$ be the morphism $x\mapsto(y_1,x)$ and let
$p\colon\mathbb{O}'_{\Om}\to(\mathbb{O}'_2)_{\Om}$ be the projection. Then $f_2=p\circ f\circ\iota$
and $\beta_2=p\circ\beta\circ\iota$. Hence $f_2^*=\iota^*f^*p^*=\iota^*\beta^*p^*=\beta_2^*$.
\end{proof}

Let $x$ be an element of $\ka_2=\Skew(A,\sigma)$. Since $\sigma(x)=-x$, the reduced characteristic
polynomial of $x$ is of the form $X^{2n}+r_1(x)X^{2n-2}+\dots+r_n(x)$. Over $\kb$ the eigenvalues of
an element of a Cartan subalgebra form $n$ pairs of opposite elements, and the Weyl group of type
$C_n$ permutes the pairs and exchanges the elements of each pair. Hence, by Chevalley's restriction
theorem~\cite{Dixmier}, the functions $r_1,\dots,r_n$ are algebraically independent generators of
the algebra of invariants $(\Sym\ka_2)^{\ka_2}$. Hence $K_0=k_0(r_1,\dots,r_n)$, and the points of
$\mathbb{O}_2$ with values in an extension $K_1$ of $K_0$ are the elements of $(\ka_2)_{K_1}$ whose
reduced characteristic polynomial is $X^{2n}+r_1X^{2n-2}+\dots+r_n$. Over an algebraically closed
field all the symplectic involutions of the algebra of matrices of size $2n$ are conjugate. Thus the
isomorphism $\beta_2$ in the lemma may be chosen as the restriction of an isomorphism of algebras
with involution $(A,\sigma)_{\Om}\to(A,\sigma')_{\Om}$. It then preserves the reduced characteristic
polynomials, and by~\eqref{eq:automatic} we conclude that $\tau$ maps the functions $r_i$ on $\ka_2$
to the corresponding functions on $\ka'_2$. In particular \emph{the points $x$ and $f_2(x)$ have the
same reduced characteristic polynomial}. We write $X^{2n}+r_1X^{2n-2}+\dots+r_n=\prod_i(X^2-d_i)$
and $d_i=\lambda_i^2$, where the $\lambda_i$ belong to an algebraic closure of $K_0$, and we put
$\Lambda=k_0(d_1,\dots,d_n)$. This field contains $K_0$, and the elements $d_1,\dots,d_n$ are
algebraically independent over $k_0$. For $1\leq i\leq n$ consider the polynomials
\[
    p_i(X)=\prod_{j\neq i}\frac{X^2-d_j}{d_i-d_j},
    \qquad
    e_{\pm i}(X)=p_i(X)\,\frac{\lambda_i\pm X}{2\lambda_i}
\]
with coefficients in $\Lambda$ and in $\Lambda(\lambda_i)$. If $x$ is a point of $\mathbb{O}_2$ or
of $\mathbb{O}'_2$, then $e_i(x)$ and $e_{-i}(x)$ are the projections onto the eigenspaces of $x$
for the eigenvalues $\lambda_i$ and $-\lambda_i$ which vanish on the other eigenspaces, and
$p_i(x)=e_i(x)+e_{-i}(x)$. For a point $x$ of $\mathbb{O}_2$ we have
\begin{equation}\label{eq:idempotents}
    \sigma(p_i(x))=p_i(x),
    \qquad
    \sigma(e_i(x))=e_{-i}(x),
\end{equation}
because $\sigma(x)=-x$. The same formulas hold for $\sigma'$ and the points of $\mathbb{O}'_2$.

\begin{lemma}\label{lem:generators}
There are elements $c_1,\dots,c_n\in\Lambda^\times$ and a morphism
$S\colon(\mathbb{O}_2)_\Lambda\to A_\Lambda$ of varieties over $\Lambda$ such that
\[
    \sigma(S(x))\,u\,S(x)=\sum_{i=1}^nc_i\,p_i(x)
\]
for every point $x$ of $\mathbb{O}_2$ with values in an extension field of $\Lambda$.
\end{lemma}

\begin{proof}
For a point $x$ of $\mathbb{O}_2$ we write $x'=f_2(x)$. Let $1\leq i\leq n$, put
$\Lambda_i=\Lambda(\lambda_i)$, a quadratic extension of $\Lambda$, and let $\Om$ be an algebraic
closure of $\Lambda_i$. We write $A_{\Om}=\End(W)$ for a vector space $W$ over $\Om$.

Let $\LL_i$ be the line bundle on $(\mathbb{O}_2)_{\Om}$ whose fibre at a point $x$ is $e_i(x)W$,
and let $\LL'_i$ be the line bundle on $(\mathbb{O}'_2)_{\Om}$ whose fibre at a point $y$ is
$e_i(y)W$. We choose an isomorphism of algebras with involution
$(A,\sigma)_{\Om}\to(A,\sigma')_{\Om}$. It is of the form $a\mapsto gag^{-1}$ for an invertible
linear map $g$ from $W$ to itself, and we let $\beta_2$ be its restriction to $(\ka_2)_{\Om}$. Then
$g$ maps $e_i(x)W$ onto $e_i(\beta_2(x))W$, so that $\LL_i$ is isomorphic to $\beta_2^*\LL'_i$. By
Lemma~\ref{lem:component} it is also isomorphic to $f_2^*\LL'_i$.

The spaces $e_i(x')Ae_i(x)$ are the fibres of a vector bundle $\mathcal{M}_i$ on
$(\mathbb{O}_2)_{\Lambda_i}$, a direct summand of the trivial bundle with fibre $A$. Over $\Om$ its
fibre at $x$ is the space of the linear maps from $e_i(x)W$ to $e_i(x')W$. Hence $\mathcal{M}_i$ has
rank one, and the isomorphism between $\LL_i$ and $f_2^*\LL'_i$ is a nowhere vanishing section of it
over $(\mathbb{O}_2)_{\Om}$. The invertible functions on $(\mathbb{O}_2)_{\Om}$ are constant, by
Lemma~\ref{lem:picard} for $\ka_2$ and $k_0$ in the place of $\ka$ and $F$. Hence this section is
unique up to a factor in $\Om^\times$, and by Hilbert's Theorem~90 one of these sections is fixed by
$\Gal(\Om/\Lambda_i)$. We obtain a morphism $s_i\colon(\mathbb{O}_2)_{\Lambda_i}\to A_{\Lambda_i}$
which does not vanish at any point and which satisfies $s_i(x)=e_i(x')s_i(x)e_i(x)$. Let $s_{-i}$ be
its conjugate under the nontrivial automorphism of $\Lambda_i$ over $\Lambda$, which maps
$\lambda_i$ to $-\lambda_i$. Then $s_{-i}(x)=e_{-i}(x')s_{-i}(x)e_{-i}(x)$.

From~\eqref{eq:idempotents} and~\eqref{eq:sigmaprime} we get
\[
    \sigma(e_{-i}(x))=e_i(x)
    \qquad\text{and}\qquad
    \sigma(e_{-i}(x'))=u\,\sigma'(e_{-i}(x'))\,u^{-1}=u\,e_i(x')\,u^{-1},
\]
and the same formulas with $i$ and $-i$ exchanged. Hence
\begin{equation}\label{eq:sigmas}
    \sigma(s_{-i}(x))\,u=e_i(x)\,\sigma(s_{-i}(x))\,u\,e_i(x') .
\end{equation}
The element $\sigma(s_{-i}(x))\,u\,s_i(x)$ belongs therefore to $e_i(x)Ae_i(x)$, which is the line
generated by $e_i(x)$. It is not zero, because $s_i(x)$ maps $e_i(x)W$ isomorphically onto
$e_i(x')W$ and $\sigma(s_{-i}(x))u$ is a nonzero map which factors through the projection onto
$e_i(x')W$. Thus it is the product of $e_i(x)$ and of an invertible function of $x$, which is
constant by Lemma~\ref{lem:picard}. We obtain an element $c_i\in\Lambda_i^\times$ with
\[
    \sigma(s_{-i}(x))\,u\,s_i(x)=c_i\,e_i(x) .
\]
If we apply $\sigma$ to this equality, we find $\sigma(s_i(x))\,u\,s_{-i}(x)=c_i\,e_{-i}(x)$. If we
apply the nontrivial automorphism of $\Lambda_i$ over $\Lambda$, we find the same equality with the
conjugate of $c_i$ in the place of $c_i$. Hence $c_i$ belongs to $\Lambda$.

The morphism $S=\sum_{i=1}^n(s_i+s_{-i})$ is defined over $\Lambda$. When we expand the product
$\sigma(S(x))\,u\,S(x)$, by~\eqref{eq:sigmas} only the products of $\sigma(s_{-i}(x))u$ with
$s_i(x)$, and of $\sigma(s_i(x))u$ with $s_{-i}(x)$, are different from zero, since
$e_i(x')e_j(x')=0$ for $i\neq j$. We obtain
\[
    \sigma(S(x))\,u\,S(x)=\sum_{i=1}^nc_i\bigl(e_i(x)+e_{-i}(x)\bigr)=\sum_{i=1}^nc_i\,p_i(x) .
    \qedhere
\]
\end{proof}

Let $E$ be an extension field of $k_0$ such that the index of $A_E$ is two. Then we can write
$A_E=\End_D(V)$, where $D$ is a quaternion division algebra over $E$ and $V$ is a right vector space
of dimension $n$ over $D$. We denote by $d\mapsto\bar d$ the canonical involution of $D$ and by
$\Nrd(d)=d\bar d$ the reduced norm. Since $\sigma$ is symplectic, there is a nondegenerate hermitian
form $h$ on $V$ with respect to the canonical involution such that $h(av,w)=h(v,\sigma(a)w)$ for
$a\in A_E$ and $v,w\in V$~\cite{KMRT}. As $\sigma(u)=u$, the formula $h'(v,w)=h(v,uw)$ defines a
second nondegenerate hermitian form, and~\eqref{eq:sigmaprime} shows that it is related to $\sigma'$
in the same way as $h$ is related to $\sigma$. For $a_1,\dots,a_n\in E^\times$ we write
$\langle a_1,\dots,a_n\rangle$ for the hermitian form which has an orthogonal basis on which it
takes the values $a_1,\dots,a_n$. If a basis vector $v$ is replaced by $vd$ with $d\in D^\times$,
the value $h(v,v)$ is multiplied by $\Nrd(d)$. A hermitian form $h$ on $V$ gives the quadratic form
$q_h(v)=h(v,v)$ on the vector space $V$ over $E$, which has dimension $4n$. We write $N$ for the
quadratic form $d\mapsto\Nrd(d)$ on $D$. Then the quadratic form attached to the hermitian form
$\langle a\rangle$ is $aN$.

We shall use three classical facts. First, an anisotropic quadratic form over $E$ remains
anisotropic over the field of Laurent series $E((T))$, hence also over $E(T)$, since an isotropic
vector can be multiplied by a power of $T$ in such a way that its coordinates belong to $E[[T]]$ and
do not all vanish for $T=0$. Applied to $N$, this shows that $D$ remains a division algebra over
these fields. Therefore the index of $A$ is still two over every field which is obtained from $E$ by
adjoining finitely many variables in one of these two ways. Second, by a theorem of
Jacobson~\cite{Scharlau}, two hermitian forms $h_1$ and $h_2$ over $D$ are isometric if and only if
the quadratic forms $q_{h_1}$ and $q_{h_2}$ are isometric. Third, by a theorem of
Springer~\cite[Lemma~19.10]{EKM}, two nondegenerate quadratic forms over $E$ are isometric if they
become isometric over $E((T))$. More precisely, every nondegenerate quadratic form over $E((T))$ is
of the form $q_1\perp Tq_2$, where $q_1$ and $q_2$ are defined over $E$, and the classes of $q_1$
and $q_2$ in the Witt group of $E$ are determined by it.

\begin{lemma}\label{lem:hermitian}
There is an element $c\in k_0^\times$ such that, for every extension field $E$ of $k_0$ for which
the index of $A_E$ is two, the hermitian forms $h'$ and $ch$ are isometric.
\end{lemma}

\begin{proof}
We first show that $h'$ is obtained from a diagonalisation of $h$ by multiplying its coefficients by
constants $b_1,\dots,b_n$ which do not depend on $E$, and then we compare these constants.

Let $R$ be a field of characteristic zero. A nonzero element of the field of Laurent series $R((d))$
is the product of an element of $R^\times$, of a power of $d$ and of an element of $1+dR[[d]]$, and
the last factor is a square. By induction on $n$, every nonzero element of the field
$k_0((d_1))\cdots((d_n))$ of iterated Laurent series is the product of an element of $k_0^\times$,
of a monomial in $d_1,\dots,d_n$ with integral exponents and of a square. This field contains
$\Lambda$. Hence there are $b^\circ_i\in k_0^\times$ and integers $m_{il}$ such that $c_i$ is the
product of $b^\circ_i\prod_ld_l^{m_{il}}$ and of a square. We fix these elements and we put
$m_i=\sum_lm_{il}$ and $b_i=(-1)^{m_i}\,b^\circ_i\in k_0^\times$.

Let $E$ be as in the statement, let $v_1,\dots,v_n$ be an orthogonal basis of $V$ for $h$ and put
$a_i=h(v_i,v_i)$. These are elements of $E^\times$. Choose a nonzero $j\in D$ with $\bar j=-j$ and
put $\delta=j^2\in E^\times$, so that $\Nrd(j)=-\delta$. We consider the field
$\widehat{E}=E((T_1))\cdots((T_n))$ and the $D_{\widehat{E}}$-linear endomorphism $x$ of
$V_{\widehat{E}}$ with $x(v_i)=v_i\,jT_i$. From $h(xv_i,v_i)=\bar jT_ia_i=-a_ijT_i=-h(v_i,xv_i)$ we
see that $\sigma(x)=-x$, so that $x$ belongs to $(\ka_2)_{\widehat{E}}$. Moreover
$x^2(v_i)=v_i\,\delta T_i^2$, and the reduced characteristic polynomial of $x$ is
$\prod_i(X^2-\delta T_i^2)$. The elements $\delta T_1^2,\dots,\delta T_n^2$ are algebraically
independent over $k_0$. Hence we may regard $\widehat{E}$ as an extension of $\Lambda$ in such a way
that $d_i=\delta T_i^2$, and then $x$ is a point of $\mathbb{O}_2$ with values in $\widehat{E}$. The
element $p_i(x)$ is the projection of $V_{\widehat{E}}$ onto $v_iD_{\widehat{E}}$ which vanishes on
the other basis vectors. By Lemma~\ref{lem:generators} we have
\[
    h'\bigl(S(x)v,S(x)w\bigr)=h\bigl(v,\sigma(S(x))\,u\,S(x)w\bigr)
    =h\Bigl(v,\sum_{i=1}^nc_i\,p_i(x)w\Bigr)
\]
for $v,w\in V_{\widehat{E}}$. The right-hand side is the hermitian form
$\langle c_1a_1,\dots,c_na_n\rangle$, which is nondegenerate, so that $S(x)$ is invertible and this
form is isometric to $h'_{\widehat{E}}$. The embedding of $\Lambda$ into $\widehat{E}$ extends to
$k_0((d_1))\cdots((d_n))$. Hence, up to squares in $\widehat{E}$, the image of $c_i$ in
$\widehat{E}$ is equal to
\[
    b^\circ_i\prod_{l=1}^n(\delta T_l^2)^{m_{il}}\equiv b^\circ_i\,\delta^{m_i}
    =b_i\,(-\delta)^{m_i}=b_i\,\Nrd(j)^{m_i} .
\]
Squares in $\widehat{E}$ are reduced norms, and the coefficients of a diagonal form may be
multiplied by reduced norms. Therefore $h'$ and $\langle b_1a_1,\dots,b_na_n\rangle$ are isometric
over $\widehat{E}$. Both forms are defined over $E$, and the theorems of Springer and Jacobson show
that they are isometric over $E$. We have proved that
\begin{equation}\label{eq:diagonal}
    h'\iso\langle b_1h(v_1,v_1),\dots,b_nh(v_n,v_n)\rangle
\end{equation}
\emph{for every extension $E$ as in the statement and for every orthogonal basis $v_1,\dots,v_n$ of
$V$ for $h$}, where the constants $b_1,\dots,b_n\in k_0^\times$ do not depend on $E$ and on the
basis.

We claim that $c=b_1$ satisfies the lemma. Suppose first that $h$ is isotropic. Then $V$ is the
orthogonal sum of a hyperbolic plane and of a subspace $V_1$. Let $2\leq i\leq n$. Over the field
$E((T))$ the hyperbolic plane has an orthogonal basis on which $h$ takes the values $T$ and $-T$. We
use these two vectors as the first and the $i$-th vector of an orthogonal basis of $V_{E((T))}$, and
we complete them by an orthogonal basis of $V_1$ over $E$. By~\eqref{eq:diagonal}, applied to the
extension $E((T))$ of $k_0$, the form $h'$ is isometric over $E((T))$ to the orthogonal sum of
$\langle b_1T,-b_iT\rangle$ and of a form which is defined over $E$. As $h'$ is defined over $E$,
the theorem of Springer shows that the quadratic form $b_1N\perp(-b_i)N$ is zero in the Witt group
of $E$. Hence $b_1N$ and $b_iN$ are isometric, and there is $d\in D^\times$ with $b_i=b_1\Nrd(d)$.
This holds for every $i$. By~\eqref{eq:diagonal} for an orthogonal basis of $V$ over $E$, the form
$h'$ is isometric to $\langle b_1h(v_1,v_1),\dots,b_1h(v_n,v_n)\rangle$, that is, to $b_1h$.

Suppose now that $h$ is anisotropic. We show that $h'$ is anisotropic as well. The right ideals of
$A_E=\End_D(V)$ are the spaces $I=\Hom_D(V,V_1)$, where $V_1$ is a subspace of $V$ over $D$, and
those of reduced dimension two are given by the lines $V_1$. Since $h(av,bw)=h(v,\sigma(a)bw)$ for
$a,b\in I$, the condition $\sigma(I)I=0$ means that $h$ vanishes on $V_1$. By~\eqref{eq:idealsC} for
$i=2$ the Lie algebra $(\ka_2)_E$ has a parabolic subalgebra of type
$\operatorname{Dyn}(\ka_2)\setminus\{2\}$ if and only if $h$ is isotropic. The same holds for
$\ka'_2$ and $h'$, and~\eqref{eq:vertexi} shows that $h'$ is anisotropic. Let $v$ be the generic
vector of the vector space $V$ of dimension $4n$ over $E$, whose coordinates are variables
$T_1,\dots,T_{4n}$. Over the field $E(T_1,\dots,T_{4n})$ the form $h$ is still anisotropic. Hence
$v$ is the first vector of an orthogonal basis for $h$, and~\eqref{eq:diagonal} over this field
shows that $q_{h'}$ represents the element $b_1q_h(T_1,\dots,T_{4n})$. By the representation theorem
for quadratic forms~\cite[Theorem~17.12]{EKM}, applied to the anisotropic forms $q_{h'}$ and
$b_1q_h$, the form $b_1q_h$ is isometric to a subform of $q_{h'}$. As the two forms have the same
dimension, they are isometric, and by the theorem of Jacobson $h'$ is isometric to $b_1h$.
\end{proof}

\begin{proposition}\label{prop:typeC}
The algebras with involution $(A,\sigma)$ and $(A,\sigma')$ are isomorphic. In particular
$\ka_2\iso\ka'_2$.
\end{proposition}

\begin{proof}
Let $c$ be the element of Lemma~\ref{lem:hermitian}. We first show that there is an element $S_0$ of
$A_{k_0}^\times$ with
\begin{equation}\label{eq:multiplier}
    \sigma(S_0)\,u\,S_0=c .
\end{equation}
We write $A_{k_0}=\End_{D_0}(V_0)$, where $D_0$ is a central division algebra over $k_0$ and $V_0$
is a right vector space over $D_0$. The algebra $D_0$ has an involution which is the identity on
$k_0$, and $\sigma$ is the adjoint involution of a form $h_0$ on $V_0$ which is nondegenerate and
either hermitian or skew-hermitian with respect to it~\cite{KMRT}. As $\sigma(u)=u$, the formula
$h'_0(v,w)=h_0(v,uw)$ defines a second form of the same kind. For $S_0\in A_{k_0}^\times$ we have
$h'_0(S_0v,S_0w)=h_0(v,\sigma(S_0)\,u\,S_0w)$, so that~\eqref{eq:multiplier} holds if and only if
$S_0$ is an isometry from $ch_0$ to $h'_0$. Let $\Sigma$ be the adjoint involution of the form
$h'_0\perp(-ch_0)$ on $V_0\oplus V_0$. It is an involution of the algebra $M_2(A_{k_0})$, and it is
symplectic because $\sigma$ is~\cite{KMRT}. An involution $\Sigma$ is called \emph{hyperbolic} if
there is an idempotent $e$ with $\Sigma(e)=1-e$. For the adjoint involution of a form this means
that the module is the direct sum of two submodules on which the form vanishes, namely the image and
the kernel of $e$. Over a division algebra, two nondegenerate forms of the same kind and of the same
dimension with this property are isometric. For instance, $ch_0\perp(-ch_0)$ vanishes on the
subspaces of the vectors $(v,v)$ and of the vectors $(v,-v)$. Hence, if $\Sigma$ is hyperbolic, then
$h'_0\perp(-ch_0)$ is isometric to $ch_0\perp(-ch_0)$, and Witt's cancellation
theorem~\cite{Scharlau} shows that $h'_0$ is isometric to $ch_0$. Therefore it is enough to prove
that $\Sigma$ is hyperbolic.

Let $E$ be the function field of the variety of the right ideals of reduced dimension two in
$M_2(A_{k_0})$. By a theorem of Tignol~\cite[Theorem~1]{Tignol} a symplectic involution which is not
hyperbolic remains so over the function field of this variety. Hence it is enough to prove that
$\Sigma_E$ is hyperbolic. We claim that there is an element $S_1\in A_E^\times$ with
$\sigma(S_1)\,u\,S_1=c$. The index of $A_E$ divides two, because $M_2(A_E)$ has a right ideal of
reduced dimension two. If it is two, then by Lemma~\ref{lem:hermitian} there is an isometry from
$ch$ to $h'$, and as above it is an element $S_1$ with this property. If the index is one, then
$A_E=\End(V)$ for a vector space $V$ over $E$, the involution $\sigma$ is the adjoint involution of
a nondegenerate alternating form $h$ on $V$, and $h(\cdot,u\,\cdot)$ is a second one. Since all the
nondegenerate alternating forms on $V$ are isometric, there is an isometry from $ch$ to
$h(\cdot,u\,\cdot)$, and it is again an element $S_1$ as in the claim. The form $h'_0\perp(-ch_0)$
over $E$ vanishes on the submodules of the vectors $(S_1v,v)$ and of the vectors $(S_1v,-v)$, and
the module is their direct sum. This shows that $\Sigma_E$ is hyperbolic, and~\eqref{eq:multiplier}
is proved.

By~\eqref{eq:sigmaprime} and~\eqref{eq:multiplier} we have, for $a\in A_{k_0}$,
\[
    \sigma'(S_0aS_0^{-1})=\bigl(\sigma(S_0)u\bigr)^{-1}\sigma(a)\,\sigma(S_0)u
    =c^{-1}S_0\,\sigma(a)\,c\,S_0^{-1}=S_0\,\sigma(a)\,S_0^{-1} .
\]
Hence $a\mapsto S_0aS_0^{-1}$ is an isomorphism from $(A,\sigma)_{k_0}$ to $(A,\sigma')_{k_0}$. The
isomorphisms from $(A,\sigma)$ to $(A,\sigma')$ are the points of an affine variety over $k$. It has
a point with values in the finitely generated purely transcendental extension $k_0$ of $k$, and as
in the proof of Theorem~\ref{thm:simplylaced} it has a $k$-rational point.
\end{proof}

By Propositions~\ref{prop:typeB} and~\ref{prop:typeC} the Lie algebras $\ka_2$ and $\ka'_2$ are
isomorphic if they are not zero. As we have explained in Subsection~\ref{ssec:components}, this
proves Proposition~\ref{prop:kernels}.

\subsection{End of the proof of the comparison theorem}\label{ssec:gluing}

\begin{proposition}\label{prop:gluing}
Let $\s$ and $\s'$ be isotropic semisimple Lie algebras over $k$ and let
$\varphi\colon U(\s)\to U(\s')$ be an isomorphism of $k$-algebras. Let $\ka$, $\ka'$ and $\tau$ be
as in Section~\ref{sec:kernel}. If there is an isomorphism of Lie algebras
$\vartheta\colon\ka\to\ka'$ over $k$ which induces $\tau$, then $\varphi$ is induced on the centre
by a Lie isomorphism over $k$.
\end{proposition}

\begin{proof}
Let $\theta\in\Theta_\varphi$ be an isomorphism which maps $\pp_{\kb}$ to $\pp'_{\kb}$ and
$\lL_{\kb}$ to $\lL'_{\kb}$, as in Section~\ref{sec:kernel}. By~\eqref{eq:tau} its restriction to
$\mathfrak{z}_{\kb}$ is the extension of the restriction $\mathfrak{z}\to\mathfrak{z}'$ of $\tau$,
which is defined over $k$. The isomorphisms $\theta|_{\ka_{\kb}}$ and $\vartheta$ both induce $\tau$
on the invariants of $\Sym\ka$, so that they differ by an inner automorphism of $\ka'_{\kb}$. The
stabiliser $L'$ of $\pp'$ and $\lL'$ in $G'$ is a connected group with Lie algebra
$\mathfrak{z}'\oplus\ka'$ (Subsection~\ref{ssec:varieties}). It acts on $\ka'$ through the adjoint
group of $\ka'$, and $L'(\kb)$ maps onto the group of the inner automorphisms of $\ka'_{\kb}$. Hence
we may replace $\theta$ by its composite with an element of $L'(\kb)$, which has the same properties
as $\theta$, and assume that its restriction to $\ka_{\kb}$ is the extension of $\vartheta$. Then
the restriction of $\theta$ to $\lL_{\kb}$ is defined over $k$.

Let $L$ be the stabiliser of $\pp$ and $\lL$ in $G$, a connected group with Lie algebra $\lL$, and
let $C$ be its centre. For $\sigma\in\Gk$ we put $g_\sigma=\theta^{-1}\sigma(\theta)$. By
Lemma~\ref{lem:torsor} this is an inner automorphism of $\s_{\kb}$, and it is the identity on
$\lL_{\kb}$. Let $\car$ be a Cartan subalgebra of $\s_{\kb}$ which is contained in $\lL_{\kb}$. An
element of $G(\kb)$ which fixes $\car$ pointwise belongs to the maximal torus with Lie algebra
$\car$, which is contained in $L$, and an element of this torus which acts trivially on $\lL_{\kb}$
belongs to the centre of $L$. Therefore $g_\sigma\in C(\kb)$. From
$\sigma\gamma(\theta)=\sigma(\theta g_\gamma)=\theta g_\sigma\sigma(g_\gamma)$ for
$\sigma,\gamma\in\Gk$ we see that $\sigma\mapsto g_\sigma$ is a cocycle of $\Gk$ with values in
$C(\kb)$. It is continuous, because $\theta$ is defined over a finite extension of $k$.

We show that $H^1(k,C)$ is trivial. Let $(\car,\Delta)$ be a pair of $\s_{\kb}$ which is adapted to
$(\pp_{\kb},\lL_{\kb})$ in the sense of Subsection~\ref{ssec:varieties}, so that
$\pp_{\kb}=\pp_{I_0}$ and $\lL_{\kb}=\lL_{I_0}$. The group of characters of the maximal torus of $G$
with Lie algebra $\car$ is the free abelian group with basis $\Delta$, and $C$ is the subgroup of
this torus on which the elements of $I_0$ are trivial. Hence the group of characters of $C$ is the
quotient of $\Z\Delta$ by $\Z I_0$. It is a free abelian group, so that $C$ is a torus, and the
images of the elements of $\Delta\setminus I_0$ form a basis of it. The weights of $C$ on
$\n_{\kb}$ are the images of the positive roots which are not combinations of elements of $I_0$.
They are nonzero combinations of the elements of this basis with nonnegative integral coefficients,
and the elements of the basis are among them. Hence this basis consists of the weights of $C$ on
$\n_{\kb}$ which are not sums of two or more weights. As $\n$ and $C$ are defined over $k$, the
group $\Gk$ permutes the weights of $C$ on $\n_{\kb}$, and it permutes the elements of the basis.
Therefore $C$ is a product of tori of the form $\mathrm{R}_{k_1/k}(\mathbb{G}_m)$, where $k_1$ is a
finite extension of $k$ and $\mathrm{R}_{k_1/k}$ is the restriction of scalars. By Shapiro's lemma
and Hilbert's Theorem~90~\cite{Serre} we have
$H^1(k,\mathrm{R}_{k_1/k}(\mathbb{G}_m))=H^1(k_1,\mathbb{G}_m)=0$, and $H^1(k,C)$ is trivial.

Consequently there is an element $z\in C(\kb)$ such that $g_\sigma=z\,\sigma(z)^{-1}$ for every
$\sigma\in\Gk$. Put $\theta_0=\theta z$. Then
$\sigma(\theta_0)=\theta g_\sigma\sigma(z)=\theta z=\theta_0$ for every $\sigma\in\Gk$. Moreover
$\theta_0=(\theta z\theta^{-1})\theta$ is the composite of $\theta$ and of an inner automorphism of
$\s'_{\kb}$, so that $\theta_0\in\Theta_\varphi$. By the second statement of Lemma~\ref{lem:torsor}
the isomorphism $\varphi$ is induced on the centre by a Lie isomorphism over $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
By Proposition~\ref{prop:absolutelysimple} it is enough to prove the theorem, over every field $k$
of characteristic zero, when $\s$ and $\s'$ are absolutely simple. If $\s$ is anisotropic, we apply
Proposition~\ref{prop:anisotropic}. If $\s$ is isotropic, then so is $\s'$, as we have seen at the
beginning of Subsection~\ref{ssec:components}. If $\ka=0$, then $\ka'=0$ by
Proposition~\ref{prop:minimal}, and the zero map satisfies the hypothesis of
Proposition~\ref{prop:gluing}. If $\ka\neq0$, the hypothesis is satisfied by
Proposition~\ref{prop:kernels}, which we have deduced from Theorems~\ref{thm:orbitmap}
and~\ref{thm:simplylaced} and from Propositions~\ref{prop:typeB} and~\ref{prop:typeC}. In both
cases Proposition~\ref{prop:gluing} gives the result.
\end{proof}

\section{The main theorem}\label{sec:main}

Theorem~\ref{thm:reduction} solves the isomorphism problem for Lie algebras without nonzero
semisimple ideals under a hypothesis on the Levi factors, and Theorem~\ref{thm:comparison} says
that the hypothesis always holds. It remains to cancel the semisimple ideals.

\begin{theorem}\label{thm:main}
Let $k$ be a field of characteristic zero and let $\g$ and $\h$ be finite-dimensional Lie algebras
over $k$. If the enveloping algebras $U(\g)$ and $U(\h)$ are isomorphic as associative $k$-algebras,
then $\g$ and $\h$ are isomorphic as Lie algebras over $k$.
\end{theorem}

\begin{proof}
Let $\Phi\colon U(\g)\to U(\h)$ be an isomorphism of $k$-algebras. Composing it with a translation,
as in Section~\ref{sec:prelim}, we may assume that $\Phi$ is augmented. Let $\s_0$ and $\s'_0$ be
the largest semisimple ideals of $\g$ and $\h$, and let $\g_1$ and $\h_1$ be their centralisers, so
that $\g=\s_0\oplus\g_1$ and $\h=\s'_0\oplus\h_1$ as Lie algebras (Subsection~\ref{ssec:s0}). We
choose Levi factors $\s_1$ of $\g_1$ and $\s'_1$ of $\h_1$. Then $\s=\s_0\oplus\s_1$ and
$\s'=\s'_0\oplus\s'_1$ are Levi factors of $\g$ and $\h$.

By Lemma~\ref{lem:killing} the isomorphism $\Phi$ gives rise to an isomorphism of $k$-algebras
$U(\s)\to U(\s')$, and Theorem~\ref{thm:comparison} shows that $\s\iso\s'$. By
Proposition~\ref{prop:s0}, $\Phi$ induces an augmented isomorphism
$\Phi_1\colon U(\g_1)\to U(\h_1)$, and by Subsection~\ref{ssec:s0} the Lie algebras $\g_1$ and
$\h_1$ have no nonzero semisimple ideals. Hence $\g_1$, $\h_1$ and $\Phi_1$ satisfy the hypotheses
of the standing situation of Subsection~\ref{ssec:standing}, with the Levi factors $\s_1$ and
$\s'_1$, and Proposition~\ref{prop:tensor} provides an isomorphism of $k$-algebras
$\alpha_0\colon U(\s_1)\to U(\s'_1)$. By Theorem~\ref{thm:comparison} it is induced on the centre
by a Lie isomorphism over $k$. Hence Theorem~\ref{thm:reduction} applies to $\g_1$, $\h_1$ and
$\Phi_1$, and it gives an isomorphism of Lie algebras $\g_1\iso\h_1$ over $k$. In particular
$\s_1\iso\s'_1$.

A semisimple Lie algebra is the direct sum of its simple ideals. The simple ideals of $\s$ are
those of $\s_0$ together with those of $\s_1$, and likewise for $\s'$. Cancelling the simple ideals
of $\s_1\iso\s'_1$ from those of $\s\iso\s'$, we find that $\s_0$ and $\s'_0$ have the same simple
ideals up to isomorphism, with the same multiplicities. Hence $\s_0\iso\s'_0$, and
$\g=\s_0\oplus\g_1$ is isomorphic to $\s'_0\oplus\h_1=\h$.
\end{proof}

\section{Formal verification}\label{sec:final}

The statement of Theorem~\ref{thm:main} has been formalised in the proof assistant \textsc{Lean}~4,
over the library \textsc{Mathlib}, in the following form.

\par\medskip\noindent\begin{minipage}{\linewidth}
\begin{verbatim}
variable {K : Type u} [Field K] [CharZero K]
  {g : Type v} [LieRing g] [LieAlgebra K g] [FiniteDimensional K g]
  {h : Type w} [LieRing h] [LieAlgebra K h] [FiniteDimensional K h]

theorem thm_main
    (Φ : UniversalEnvelopingAlgebra K g ≃ₐ[K]
         UniversalEnvelopingAlgebra K h) :
    Nonempty (g ≃ₗ⁅K⁆ h)
\end{verbatim}
\end{minipage}\par\medskip

Here \texttt{UniversalEnvelopingAlgebra K g} is the enveloping algebra of \textsc{Mathlib}, the
symbol \texttt{≃ₐ[K]} denotes an isomorphism of associative $K$-algebras, and \texttt{≃ₗ⁅K⁆} an
isomorphism of Lie algebras over $K$.

The formal proof is not complete. At the time of writing, \textsc{Lean} checks the argument of
Section~\ref{sec:main}: it derives \texttt{thm\_main} from formal statements of
Theorems~\ref{thm:reduction} and~\ref{thm:comparison} and from Propositions~\ref{prop:J}
and~\ref{prop:s0} and Lemma~\ref{lem:killing}, which are formalised together with their proofs. The
proofs of Theorems~\ref{thm:reduction} and~\ref{thm:comparison} are not yet formalised, so that
\texttt{thm\_main} depends on these two statements as on hypotheses. The formal statement of
Theorem~\ref{thm:reduction} assumes that every isomorphism between the enveloping algebras of the
Levi factors is induced on the centre by a Lie isomorphism over the ground field, which suffices for
the derivation. Theorem~\ref{thm:solvable} is formalised together with its proof, and so are two
special cases of Theorem~\ref{thm:main}: the case in which the ground field is algebraically closed,
and the case in which it contains an algebraic closure of~$\Q$.

\section*{Statement on the use of AI}

The original proof of the main theorem of this paper was obtained with GPT-6.3 Astra. The present text
was written with Claude Fable 5.2. The Lean formalization of the results is in progress; it is
being carried out by AI agents, namely GPT-6.3 Astra, Claude agents and GPT agents, working in a
shared repository.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}